\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.18in,right=1.18in,top=1.06in,bottom=1.05in,
            headheight=16pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,array,booktabs,longtable,graphicx,xcolor}
\definecolor{Ink}{HTML}{172F41}
\definecolor{Sea}{HTML}{00675F}
\definecolor{Slate}{HTML}{446173}
\definecolor{Pale}{HTML}{BED0D4}
\usepackage[colorlinks,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,unicode=true]{hyperref}
\hypersetup{pdfauthor={Silas Hokanson}}
\makeatletter
\let\journal@bib\thebibliography
\renewcommand{\thebibliography}[1]{%
  \journal@bib{#1}%
  \small\setlength{\itemsep}{3.2pt plus 1pt minus 1pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -1ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex \@plus -.5ex}{.65ex}%
  {\normalfont\normalsize\bfseries\color{Ink}\raggedright}}
\def\ps@journal{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\color{Slate}\sffamily\footnotesize
  \ShortTitle\hfil\thepage}\vskip4pt\hbox to \textwidth{\color{Pale}\rule{\textwidth}{.45pt}}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\itshape}{}{\color{Ink}\bfseries}{.}{.5em}{}
\newtheoremstyle{exampletext}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\normalfont}{}{\color{Ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exampletext}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\definecolor{Flag}{HTML}{A03A12}

\newcounter{oldequation}
\newcommand{\SectionEquations}{\setcounter{oldequation}{\value{equation}}%
 \renewcommand{\theequation}{\thesection.\arabic{equation}}\renewcommand{\theHequation}{\thesection.\arabic{equation}}\setcounter{equation}{0}}
\newcommand{\RunningEquations}{\setcounter{equation}{\value{oldequation}}%
 \renewcommand{\theequation}{\arabic{equation}}\renewcommand{\theHequation}{\arabic{equation}}}
\providecommand{\TypesetTitle}{\PaperTitle}
\newcommand{\PaperFront}{%
 \thispagestyle{empty}
 \noindent{\color{Sea}\rule{.145\linewidth}{2.5pt}}\par
 \vspace{1.25em}
 {\color{Ink}\raggedright\fontsize{23}{26.4}\selectfont\bfseries\noindent\TypesetTitle\par}
 \vspace{1em}
 {\noindent\large\PaperAuthor\par}
 \vspace{1.2em}
 \begingroup
 \setlength{\leftskip}{.04\linewidth}
 \setlength{\rightskip}{.04\linewidth}
 \noindent{\color{Sea}\sffamily\bfseries\small Abstract}\par
 \vspace{.32em}
 \noindent\PaperAbstract\par
 \endgroup
 \vspace{.65em}
 \noindent{\color{Pale}\rule{\linewidth}{.5pt}}\par
 \vspace{.42em}}

\newcommand{\PaperTitle}{Quantum diffusion at fixed weak disorder for the three-dimensional Anderson model with random signs}
\newcommand{\ShortTitle}{Quantum diffusion at fixed weak disorder}
\newcommand{\PaperAbstract}{We consider the nearest-neighbor Anderson operator on the cubic lattice whose potential consists of independent fair signs times a fixed small coupling. Given a compact interval inside the open free band, we prove that at each sufficiently small fixed disorder there is a deterministic, positive and measurable function $D(E)$ of the energy with the following property. For every wave packet with energies near the interval, the distribution of the position at time $T$ divided by $\sqrt T$ converges weakly as $T\to\infty$, in probability with respect to the signs, to a mixture of centered Gaussian laws with variance $2D(E)$ in each coordinate, weighted by the spectral measure of the packet. The function $D$ is determined up to null sets of the averaged spectral measure. The disorder does not tend to zero, the times are not averaged, and no upper limit is placed on them. For packets obtained from finitely supported vectors by smooth functions of the operator with support in the interval, we also prove that the mean square displacement divided by $T$ converges, in mean and in probability, to $6\int D\,d\mu$, where $\mu$ is the spectral measure of the packet. With the same function $D$, the averaged Kubo--Greenwood conductivity at spectral broadening $\eta$ converges, in $L^1$ on compact subsets of the interval as $\eta\to0$, to the product of $D$ and the density of states. The proof runs the finite-volume construction of a companion paper with a step that varies with the horizon, shows that the environment left by its first stages has an ergodic limit law, and homogenizes the squared Green function over this environment. The two further limits rest on a uniform bound for the fourth moment of the position. A proof of these theorems in Lean~4 accompanies the paper.}
\renewcommand{\TypesetTitle}{Quantum diffusion at fixed weak\\disorder for the three-dimensional\\Anderson model with random signs}
\newcommand{\PaperAuthor}{Silas Hokanson {\normalsize\color{Slate}(ORCID \href{https://orcid.org/0009-0003-1817-1684}{0009-0003-1817-1684})}\\[3pt]{\normalsize with GPT~6.3 Astra, Gemini Neon and Claude}}

\hypersetup{pdftitle={\PaperTitle}}
\begin{document}
\pagestyle{journal}
\PaperFront
\section{The theorem}\label{qd:intro}

On $\ell^2(\mathbb Z^3)$ let
\[
 (H_\sigma f)(x)=-\sum_{|h|_1=1}f(x+h)+\sigma X_x f(x),
 \qquad
 \mathbb P(X_x=1)=\mathbb P(X_x=-1)=\tfrac12,
\]
with the $X_x$ independent. The spectrum of $H_0$ is $[-6,6]$. Write
$\mathbf 1_I(H_\sigma)$ for the spectral projection of $H_\sigma$ on a Borel
set $I$ and $\mu_\psi=\mu_\psi^{\sigma,X}$ for the spectral measure of a
vector $\psi$, so that
$\langle\psi,f(H_\sigma)\psi\rangle=\int f\,d\mu_\psi$ and $\mu_\psi$ has
total mass $\|\psi\|^2$. For $D>0$ let
\[
 \mathfrak g_D(y)=(4\pi D)^{-3/2}\exp\!\left(-\frac{|y|^2}{4D}\right),
 \qquad y\in\mathbb R^3,
\]
be the centered Gaussian density with variance $2D$ in each coordinate.

A \emph{packet} with energies in an open interval $I$ is a random vector
$\psi=\psi(X)\in\ell^2(\mathbb Z^3)$ that depends measurably on the signs
$X=(X_x)$ and satisfies $\mathbf 1_I(H_\sigma)\psi=\psi$ almost surely. We
require no normalization, no moment of $\|\psi\|$ and no localization of
$\psi$ in space.

\begin{theorem}\label{qd:main}
For every compact interval $J\subset(-6,6)$ there are a deterministic open
interval $I$ with $J\subset I\subset\overline I\subset(-6,6)$ and a number
$\sigma_0(J)>0$ such that for each fixed $0<\sigma<\sigma_0(J)$ there is a
deterministic Borel function $D:I\to(0,\infty)$ with the following property.
For every packet $\psi$ with energies in $I$ and every bounded continuous
function $\Phi:\mathbb R^3\to\mathbb R$,
\begin{equation}\label{qd:limit}
 \sum_{x\in\mathbb Z^3}\bigl|(e^{-\mathrm iTH_\sigma}\psi)(x)\bigr|^2\,
     \Phi\!\left(\frac{x}{\sqrt T}\right)
 \;\longrightarrow\;
 \int_I\int_{\mathbb R^3}\Phi(y)\,\mathfrak g_{D(E)}(y)\,dy\,d\mu_\psi(E)
\end{equation}
in probability as $T\to\infty$.
\end{theorem}

For a packet of norm one the left side is the expectation of $\Phi$ under the
quantum mechanical law of the position at time $T$ on the scale $\sqrt T$. The
theorem identifies its limit up to the function $D$. A part of the packet at
energy $E$ spreads like a heat kernel with diffusion constant $D(E)$, and the
energies are mixed with the weights $d\mu_\psi(E)$. These weights belong to the
sample and to the packet, while $D$ does not depend on the sample. The limit has
total mass $\|\psi\|^2$, so no mass escapes the scale $\sqrt T$. Letting $\Phi$ decrease to the indicator of the origin shows that
no mass stays behind on a smaller scale.

\subsection{The order of the quantifiers}

The interval $J$ is given first. It may consist of one point, and it may contain
$0$ and the critical values $\pm2$ of the free dispersion relation. The interval
$I$ and the threshold $\sigma_0$ depend on $J$ only. We give no value for the
threshold. The disorder $\sigma$ is then fixed for good, and $D$ depends on it.
Only afterwards the packet and the test function are chosen, and only $T$ tends
to infinity. Thus for each packet, each $\Phi$ and each $\varepsilon>0$ the
probability that the two sides of \eqref{qd:limit} differ by more than
$\varepsilon$ tends to zero as $T\to\infty$ through the real numbers. The set of
exceptional samples may depend on the packet, on $\Phi$ and on $T$.

The function $D$ matters only up to null sets of the averaged spectral measure
$\nu_\sigma(B)=\mathbb E\langle\delta_0,\mathbf 1_B(H_\sigma)\delta_0\rangle$ on
$I$, because almost surely $\mu_\psi$ vanishes on every given null set of
$\nu_\sigma$, for all $\psi$. That $D$ is positive \emph{everywhere} is therefore
a choice of a version. In this paper ``almost every energy'' in a statement
about $D$ refers to $\nu_\sigma$, and never to Lebesgue measure.

\subsection{Further consequences}\label{qd:further}

For a packet $\psi$ put
\[
 X_T(\psi)=\sum_{x\in\mathbb Z^3}|x|^2\,
 \bigl|(e^{-\mathrm iTH_\sigma}\psi)(x)\bigr|^2\in[0,\infty].
\]

\begin{theorem}\label{qd:lower}
In Theorem~\ref{qd:main} the interval, the threshold and the function $D$ can be
chosen such that, in addition, $D$ is bounded on $I$ for each
$\sigma<\sigma_0(J)$ and, for every packet $\psi$ with energies in $I$ and every
$\delta>0$,
\[
 \lim_{T\to\infty}\mathbb P\left(
   \frac{X_T(\psi)}{T}<6\int_I D\,d\mu_\psi-\delta\right)=0 .
\]
The number $6\int_I D\,d\mu_\psi$ is finite, and almost surely it is positive when $\psi\ne0$.
\end{theorem}

The words ``almost surely'' in the last sentence refer to the event that $\psi$ lies in the range of
$\mathbf 1_I(H_\sigma)$. For a packet of norm one, $X_T(\psi)$ is the mean square displacement from the origin. In
general it is the second moment of the position about the origin, and it scales with $\|\psi\|^2$. In words, this
second moment grows at least linearly, in probability, with slope $6\int_I D\,d\mu_\psi$. For a general packet we prove no upper bound of order $T$. The
quotient $X_T(\psi)/T$ may then be larger than this slope, and it may be infinite. For the smooth packets defined below, Theorem~\ref{qd:exact} says that it converges to
this slope.

\begin{remark}\label{qd:finite}
The bound is one-sided. It holds in probability and in a single sample, that is,
$X_T$ is not averaged over the disorder and the slope depends on the sample. The
second moment is taken about the origin. The upper bound for $D$ is a number
chosen after $J$, $I$ and $\sigma$, together with $D$. It does not depend on the
energy, the packet or the time.

Where $X_T(\psi)=\infty$ the bound is trivially true, so we give packets for which
it compares finite numbers. Let $F$ be smooth with compact support and
$\psi=F(H_\sigma)\delta_y$ for a site $y$. Then $X_T(\psi)<\infty$ for every
sample and every real $T$. Indeed let $N_R$ be multiplication by $\min(|x|,R)$.
The commutator $[H_\sigma,N_R]$ has entries of modulus at most one between
neighbors and no others, so its norm is at most $6$, and differentiation of
$e^{\mathrm isH_\sigma}N_Re^{-\mathrm isH_\sigma}$ gives
$\|N_Re^{-\mathrm isH_\sigma}\varphi\|\le\|N_R\varphi\|+6|s|\,\|\varphi\|$
for $\varphi\in\ell^2(\mathbb Z^3)$. Write $F(H_\sigma)=\int\widehat F(s)
e^{-\mathrm isH_\sigma}\,ds$ with $\widehat F(s)=\frac1{2\pi}\int F(E)e^{\mathrm isE}dE$, which decreases rapidly. Then
\[
 X_T(\psi)^{1/2}=\sup_R\|N_Re^{-\mathrm iTH_\sigma}\psi\|
 \le\int|\widehat F(s)|\,\bigl(|y|+6|s|+6|T|\bigr)\,ds<\infty .
\]
This bound grows like $T^2$ after squaring. It is not a bound of order $T$, which for functions $F$ supported in $I$ is part of Theorem~\ref{qd:exact}. If the support of
$F$ lies in $I$, then $\psi$ is a packet with energies in $I$. For $y=0$ and $F\ne0$, still with support
in $I$, it is nonzero with positive probability. Indeed $\mathbb E\|\psi\|^2=\int|F|^2d\nu_\sigma$, and this is positive because $\nu_\sigma$ charges every open subinterval of $I$, by
Corollary~\ref{qd:cor}(ii), whose proof does not use this remark. To get norm one almost surely,
take $F$ supported in a given open subinterval and $F=1$ on a smaller one,
enumerate $\mathbb Z^3$ once and for all, let $y=y(X)$ be the first site with
$F(H_\sigma)\delta_y\ne0$, and normalize $F(H_\sigma)\delta_y$. Such a site exists almost
surely, since otherwise the spectral projection of the smaller interval would vanish,
against Corollary~\ref{qd:cor}. For these packets the slope is
positive almost surely and Theorem~\ref{qd:lower} is a statement about finite numbers.
\end{remark}

\begin{corollary}\label{qd:cor}
Let $I$, $\sigma$ and $D$ be as in Theorem~\ref{qd:lower}.
\begin{enumerate}
\item If $\mathbb E\|\psi\|^2<\infty$, the convergence in \eqref{qd:limit} also
holds in $L^1$ of the probability space.
\item For every nonempty open interval $I'\subset I$ there is a packet with
energies in $I'$ that has norm one almost surely, for instance the normalized
vector $\mathbf 1_{I'}(H_\sigma)\delta_y$ with the first site $y$ for which it does
not vanish. We do not show that a packet with a sharp cutoff has finite second moment.
\item Let $I_1,I_2$ be two intervals and $D_1,D_2$ two functions that both
satisfy the conclusion of Theorem~\ref{qd:main} at the same $\sigma$. Then
$D_1=D_2$ at $\nu_\sigma$-almost every energy of $I_1\cap I_2$.
\end{enumerate}
\end{corollary}

The bound on $D$ may depend on $\sigma$ and on $I$. It again refers to a suitable
version of $D$.

\subsubsection*{Exact growth and conductivity for smooth packets}

A \emph{smooth packet} with energies in $I$ is a random vector of the form
\begin{displaymath}
 \psi=\sum_{j=1}^nF_j(H_\sigma)w_j ,
\end{displaymath}
where $n\ge1$, the functions $F_j:\mathbb R\to\mathbb C$ are smooth with compact support in $I$, and the vectors
$w_j\in\ell^2(\mathbb Z^3)$ have finite support. The number $n$, the functions $F_j$ and the vectors $w_j$ do not depend on the sample. A smooth packet is
a packet in the sense above. Its norm is bounded uniformly in the sample, and it is not normalized. The simplest example is $F(H_\sigma)\delta_0$.

\begin{theorem}[Exact growth]\label{qd:exact}
In Theorem~\ref{qd:lower} the interval $I$, the threshold $\sigma_0(J)$ and the function $D$ can be chosen such that, in addition, the following
holds for each fixed $0<\sigma<\sigma_0(J)$ and every smooth packet $\psi$ with energies in $I$.
\begin{enumerate}
\item For every $1\le\mathsf q<2$ and all $i,j\in\{1,2,3\}$, as $T\to\infty$,
\[
 \mathbb E\,\Bigl|\frac1T\sum_{x\in\mathbb Z^3}x_ix_j\bigl|(e^{-\mathrm iTH_\sigma}\psi)(x)\bigr|^2
   -2\,\delta_{ij}\int_ID\,d\mu_\psi\Bigr|^{\mathsf q}\longrightarrow0 .
\]
In particular $X_T(\psi)/T$ converges to $6\int_ID\,d\mu_\psi$, in $L^{\mathsf q}(\mathbb P)$ for each $1\le\mathsf q<2$ and so in mean and in probability.
\item More generally let $\Phi:\mathbb R^3\to\mathbb R$ be continuous with $|\Phi(y)|\le K(1+|y|)^{\mathsf a}$ for some numbers $K$ and $\mathsf a\ge0$, and let
$\mathsf q\ge1$ with $\mathsf a\mathsf q<4$. Then \eqref{qd:limit} holds in $L^{\mathsf q}(\mathbb P)$.
\item If $F:\mathbb R\to\mathbb C$ is smooth with compact support in $I$ and $\ell\in\mathbb R^3$, then
\[
 \lim_{T\to\infty}\frac1T\,\mathbb E\sum_{x\in\mathbb Z^3}(\ell\cdot x)^2\bigl|(e^{-\mathrm iTH_\sigma}F(H_\sigma)\delta_0)(x)\bigr|^2
   =2|\ell|^2\int_I|F|^2D\,d\nu_\sigma ,
\]
and the right side is positive if $F\ne0$ and $\ell\ne0$.
\end{enumerate}
\end{theorem}

By Theorem~\ref{qd:lower} the limit $6\int_ID\,d\mu_\psi$ is finite, and almost surely it is positive on the event $\psi\ne0$. It depends on
the sample through $\mu_\psi$. On the event $\psi\ne0$ one may divide by $\|\psi\|^2$. Then the convergence still holds in probability. The infinite sums in the theorem converge in every sample and for every $T$, since the entries of a smooth function of $H_\sigma$ decay faster than every
power of the distance.

For the second theorem let $\ell\in\mathbb R^3$ and let $v_\ell$ be the velocity in the direction $\ell$, that is, the bounded operator
$\mathrm i[H_\sigma,\ell\cdot x]$,
\[
 (v_\ell f)(x)=\mathrm i\sum_{|h|_1=1}(\ell\cdot h)\,f(x-h) .
\]
It does not depend on the signs. For $\eta>0$ put $A_\eta(E)=\Im\,(H_\sigma-E-\mathrm i\eta)^{-1}$, a positive bounded operator, and
\[
 \mathfrak s_\ell(E,\eta)=\frac1\pi\,\mathbb E\,\bigl\langle\delta_0,\;v_\ell\,A_\eta(E)\,v_\ell\,A_\eta(E)\,\delta_0\bigr\rangle .
\]
This is the Kubo--Greenwood formula for the conductivity at zero temperature and Fermi energy $E$, up to physical constants and with both spectral projections replaced by Lorentzians of
width $\eta$. The average over the disorder is the trace per unit volume. By \cite[Theorem 1.1]{qd:companion} the measure $\nu_\sigma$ has a density on $I$. We call it
$\rho_\sigma$. It is the density of states.

\begin{theorem}[Conductivity]\label{qd:conduct}
In Theorem~\ref{qd:exact} the interval, the threshold and the function $D$ can be chosen such that, in addition, for each $0<\sigma<\sigma_0(J)$, every
$\ell\in\mathbb R^3$ and every compact set $\mathsf K\subset I$
\[
 \lim_{\eta\downarrow0}\int_{\mathsf K}\bigl|\,\mathfrak s_\ell(E,\eta)-|\ell|^2\,\rho_\sigma(E)\,D(E)\,\bigr|\,dE=0 .
\]
\end{theorem}

All statements of this section hold with one interval, one threshold and one function $D$. The limit $\rho_\sigma D$ is the Einstein
relation between conductivity and diffusion constant. It is integrable on $I$, and it is positive where $\rho_\sigma$ is.

\subsection{What is new}\label{qd:new}

The rigorous results on diffusion for the Anderson model that we know fall in two
groups. In the first the disorder tends to zero while the time grows, and the
limit is a Gaussian law or a heat equation whose coefficient is that of the
weak-coupling limit. In the second the disorder is fixed, and the scale
$\sqrt T$ is established without a limiting law. Beside these, the preprint \cite{qd:henriksson} states
that packets spread at fixed disorder, without a rate. Theorem~\ref{qd:main} is about
fixed disorder and identifies the limit.

To our knowledge, this is the first theorem that identifies the limiting shape of
the position distribution at fixed disorder as $T\to\infty$ on $\mathbb Z^3$, for
any distribution of the single-site potential. To our knowledge, it
is also the first theorem on diffusion at fixed disorder in the Anderson model on
$\mathbb Z^3$ for a potential that takes only two values. To our knowledge, Theorem~\ref{qd:exact} is the first result that gives the exact
linear growth of the mean square displacement, and Theorem~\ref{qd:conduct} the first that identifies the limit of the averaged Kubo--Greenwood conductivity as the broadening tends to
zero, in the Anderson model on $\mathbb Z^3$ at fixed disorder. These statements rest on a search of public sources on 22 December 2026. The
averaged diffusive limit at vanishing disorder was known for a class of laws that
contains fair signs \cite{qd:esy}. We do not claim the first proof of diffusion in
the Anderson model, nor the first one without an upper limit on the time.
Subsection~\ref{qd:related} describes the earlier work.

\subsection{What is not proved}\label{qd:not}

The theorems leave the following open, and nothing in this paper should be read as
an answer.
\begin{itemize}
\item \emph{Mean square displacement of general packets.} Theorem~\ref{qd:exact} is about smooth packets. For other packets we do not prove that $X_T(\psi)/T$
converges, nor any upper bound for it. Weak convergence of the law on the scale
$\sqrt T$ does not control the second moment. Not covered are, for example, packets with a sharp cutoff in the energy, and packets built from
vectors $w_j$ or coefficients that depend on the sample.
\item \emph{Conductivity at a given energy.} The limit in Theorem~\ref{qd:conduct} is a limit in $L^1$ on compact subsets of $I$. We prove nothing at a
prescribed energy, and we do not prove that the limit is positive at every energy, or at Lebesgue-almost every energy. The conductivity is averaged
over the disorder. Positive temperature and positive frequency are not considered.
\item \emph{The diffusion constant.} We give no formula for $D(E)$, no
continuity in $E$, no lower bound that is uniform in $E$, no two-sided bounds and
no asymptotics as $\sigma\to0$. The proof gives a variational description over a
random environment that we do not compute. Theorems~\ref{qd:exact} and~\ref{qd:conduct} express $D$ through limits and do not compute it.
\item \emph{Density of states.} We do not prove that the density of states is
positive at Lebesgue-almost every energy of $I$.
\item \emph{Starting at a single site.} The initial state must have its energies
in $I$. We say nothing about $\delta_0$ itself, which has energies near and
beyond the band edges.
\item \emph{Almost sure convergence.} The convergence is in probability, or in $L^{\mathsf q}(\mathbb P)$ in Theorem~\ref{qd:exact}, for one
packet and one test function at a time. We do not construct one event of
probability one, neither for all times nor for all packets, and we give no rate.
\item \emph{Paths.} We prove no convergence of processes to Brownian motion.
\item \emph{Other models.} We treat fair signs on $\mathbb Z^3$ only. Other laws,
unfair signs, other dimensions and other lattices are not covered.
\item \emph{Strong disorder and band edges.} The threshold $\sigma_0(J)$ is not
explicit and may tend to zero as $J$ approaches $\pm6$. We prove nothing for
larger disorder, near the band edges, or about a mobility edge.
\end{itemize}

\subsection{Related work}\label{qd:related}

Among the works of this subsection only \cite{qd:esy} is refereed. The others,
and the companion paper \cite{qd:companion}, are preprints. We report what they state
and have not checked their proofs beyond the parts that we use.
The versions cited are those that were current on 22 December 2026.

\emph{Vanishing disorder.} Erd\H{o}s, Salmhofer and Yau \cite{qd:esy} proved that
for coupling $\lambda\to0$ and times of order $\lambda^{-2-\kappa}$, with a small
$\kappa>0$, the averaged Wigner distribution converges to the solution of a heat
equation. Fair signs satisfy their moment hypotheses. The preprint of Black, Drogin
and Hern\'andez \cite{qd:bdh} states, for Gaussian potentials, time-averaged diffusion
up to polynomially long times in $\lambda^{-1}$. The preprint of Fu and Wang
\cite{qd:fuwang} states results at fixed times in such a range, including the exact
mean square displacement to leading order. The preprint of Fu \cite{qd:fu} considers a
block Anderson model. The preprint of Goel \cite[Theorem 1.1]{qd:goel} states, for
uniformly distributed potentials in dimensions at least three and for energies in a
narrow band near the bottom of the free spectrum, that the limit is a Gaussian mixture
along every sequence with $\lambda_n\to0$ and $T_n\lambda_n^2\to\infty$, with no upper
limit on $T_n$.

\emph{Fixed disorder.} The same preprint \cite[Theorem 1.2]{qd:goel} states, for the
same uniform law and band and at fixed small $\lambda$, that the position is of order
$\sqrt T$. The statement consists of tightness, a lower bound on the mass at distance
of order $\sqrt T$, a linear lower bound on the averaged mean square displacement, and
bounds on time-averaged quantiles and on the conductivity. No limiting law is
identified, and Remark 1.3 there names the exact limits as open, for the uniform law. Theorems~\ref{qd:exact} and~\ref{qd:conduct} give exact limits for fair signs. They
do not answer the question for the uniform law.

The preprint of Henriksson \cite{qd:henriksson} is about potentials with a common bounded
density of compact support, in dimensions at least three and at fixed weak disorder. It
states purely absolutely continuous spectrum on an open interval near the lower edge
of the free spectrum (Theorem 1). For a packet that starts at the origin and is filtered by a
continuous real function of the energy that does not vanish identically on this
interval, it states that the second moment almost surely tends to infinity. It gives no
rate. It also states dynamical localization near both ends of the spectrum and
two transport mobility edges (Theorem 7), and a positive lower bound for the regular part
of the electrical response at fixed positive temperature as the switching rate tends to
zero (Theorem 8). According to the preprint these results are verified in Lean~4. It says that
no finite dc limit and no diffusion constant is obtained. Laws with atoms, and so fair signs, are not covered.

The preprint of Bassett \cite{qd:bassett} considers, among other questions, uniform disorder of fixed weak strength $\lambda$ in dimensions at least three and a
particle that starts at one site, without a filter in the energy. Its Theorem III states that at all late times a positive fraction of the disorder-averaged probability lies at distances of order $\sqrt T/\lambda$. This gives a lower bound
of order $T$ for the averaged mean square displacement. According to the preprint its proof is independent of \cite{qd:goel}, and \cite[Theorem 1.1]{qd:goel} would imply the statement. It names a linear upper bound and the convergence of the linear
coefficient as open at fixed disorder, for this model.

\emph{Spectrum.} The preprint \cite{qd:uniform} proves purely absolutely continuous
spectrum at fixed weak disorder for uniform potentials near the lower band edge. For
fair signs on $\mathbb Z^3$ and any compact interval in the open free band the companion
paper \cite{qd:companion}, also a preprint, proves it as its main theorem. That paper
contains a longer list of preprints on the spectrum for other laws.

\subsection{Sources of the method}\label{qd:credit}

We distinguish between works whose arguments are used here and works that are cited for
comparison only.

\emph{Used.} The finite-volume construction with successive observations of the
potential, a complex damping on the sites still being updated, and a recursion for the
squared Green function goes back to the OpenAI preprint \cite{qd:uniform}. The companion
paper \cite{qd:companion} adapts it to fair signs. For this it also uses the
contraction of the entrywise square from Barez and Long \cite{qd:gaussian} and the
binary observation coordinates of Liu, Shi and Zhang \cite{qd:binary}. We use these two
works only through the companion paper. We rerun its construction with
modified rules, described in Section~\ref{qd:input}.

From Goel \cite{qd:goel} we use methods and no theorem. The passage from time-averaged
to deterministic times in Section~\ref{qd:time} follows his Section~4. We use his
subadditive commutator function and Laplace inversion, adapted to an energy shift that
is only measurable. The conductivity is normalized as in \cite[(1.7)]{qd:goel}. The use of a telescoped inverse form tested on plane waves in
Section~\ref{qd:hom} is also motivated by his Section~3, and the recovery of deleted
sites in Section~\ref{qd:damping} is close to his Lemma~5.1. What differs at fixed
disorder is the starting point of the comparison. His errors are small with the
disorder. We freeze the recursion at a late stage, where the errors are small with the
clock of that stage. The price is a random medium, for which we need a limit law and a
homogenization theorem.

The sweep estimate of Section~\ref{qd:sweep} uses a matrix form of Freedman's
inequality \cite{qd:tropp}. For the weaker version that suffices here the companion paper contains
a proof, see \cite[Lemma 2.1]{qd:companion}.

The bound for the fourth moment in Section~\ref{qd:moment} and Appendices~\ref{qd:slotapp} to~\ref{qd:timeapp} uses the construction and the estimates of the companion paper,
and through it those of \cite{qd:uniform}. The other tools are standard: Gr\"onwall sums, Poincar\'e inequalities on cubes, exponential weights for Markov chains, determinants and
Jensen's formula. To our knowledge this part of the argument is not taken from another work.

\emph{Not used.} The works
\cite{qd:esy,qd:bdh,qd:fuwang,qd:fu,qd:henriksson,qd:bassett}
are cited for context and comparison. None of their results is used in the proof.

\subsection{Strategy of the proof}\label{qd:strategy}

\emph{The recursion.} For a large torus the companion paper replaces the potential by
martingales that start at zero and end at the true signs. At clock $t$, which runs from
$\lambda^2\approx\sigma^2$ down to a small final value, most sites are still active and
carry a complex diagonal with imaginary part of order $t$. Let $g$ be the Green matrix
on active sites and $F=t|g|^{\circ2}$ the entrywise square with weights. In one stage the
clock drops from $t$ to $qt$ and, up to small errors,
\begin{equation}\label{qd:rec}
 F_+=q\,(1-wF)^{-1}F,\qquad w=1-q .
\end{equation}
The companion paper proves this comparison for quadratic forms. To identify a limit we need it for the
kernel itself, together with rows that record the phases of $g$ and with couplings to
bounded local observables, in a norm that is uniform over all bounded test functions.
This is the sweep estimate, Theorem~\ref{qd:sweepthm}.

\emph{Freezing.} The recursion \eqref{qd:rec} is affine in $F^{-1}$, namely $F_+^{-1}=q^{-1}(F^{-1}-w)$. Iterating it from a
late stage $s$ to the end shows that the final kernel is the inverse form of a frozen
Dirichlet form with conductances $c_{xy}\propto p_xp_yF_{xy}$ at stage $s$, plus a mass
term. The accumulated error is a power of the clock $t_s$ and tends to zero as
$s\to\infty$. It does not involve the size of the disorder.

\emph{The environment.} The conductances of stage $s$ are random. They depend on the
torus and on the horizon $n$ of the construction. To homogenize them we need
that, for fixed $s$ and $n\to\infty$, their law converges to an ergodic stationary law on
$\mathbb Z^3$. The construction makes many decisions by comparing computed numbers, and
at a tie an arbitrarily small change of the horizon may alter the outcome. We show that
for a generic value of one numerical factor in the decision rules, and a generic step,
no tie occurs in the limit. This is the subject of Section~\ref{qd:law}.

\emph{Homogenization and collapse.} Tested on slow plane waves the kernel converges to
$\bigl(1+k\cdot A(E)k/\mu(E)\bigr)^{-1}$ with a deterministic positive matrix $A(E)$ and a
deterministic number $\mu(E)>0$. Couplings to local observables collapse to
constants (Sections~\ref{qd:hom} and~\ref{qd:response}).

\emph{The true resolvent.} The final Green matrix has a diagonal that is not constant and
lives on active sites only. We compare it with the resolvent of $H_\sigma$ itself at a
constant complex shift $z(E)$. The shift is obtained as a ratio of two limits, and
its finiteness uses a count of small singular values
(Section~\ref{qd:damping}).

\emph{Deterministic times.} The comparison yields the averaged resolvent profile
$(1+\xi\cdot D\xi/2)^{-1}$ on $\mathbb Z^3$. The symmetries of the lattice make $D$ a multiple of
the identity. A subadditivity argument then removes the average over time, and an
approximation argument treats general packets (Sections~\ref{qd:abel}
and~\ref{qd:time}).

\emph{The fourth moment.} Theorems~\ref{qd:exact} and~\ref{qd:conduct} need more than weak convergence. They follow from it once the fourth moment of the
position is known to be $O(T^2)$ in mean, because a bounded fourth moment on the scale $\sqrt T$ makes the second moments uniformly integrable. For Theorem~\ref{qd:conduct} a corresponding bound for the resolvent is used. Section~\ref{qd:moment} states this bound
and explains its proof, and Section~\ref{qd:growth} derives the two theorems. The details of the bound are in Appendices~\ref{qd:slotapp} to~\ref{qd:timeapp}. The bound does not use
the limit law or the homogenization.

\subsection{Organization}

Section~\ref{qd:input} lists what is taken from the companion paper and which of its rules
are changed. Section~\ref{qd:horizons} fixes horizons with a variable step and the order of
all choices. Section~\ref{qd:good} collects the properties of the construction that
the analytic part uses, in the notion of a good run. Sections~\ref{qd:sweep}
and~\ref{qd:law} prove that good runs exist. Sections~\ref{qd:hom} to~\ref{qd:time} derive
Theorem~\ref{qd:main} from good runs. Section~\ref{qd:cors} proves Theorem~\ref{qd:lower}
and Corollary~\ref{qd:cor}. Section~\ref{qd:moment} states the bound for the fourth moment and outlines its proof, and
Section~\ref{qd:growth} proves Theorems~\ref{qd:exact} and~\ref{qd:conduct}. Section~\ref{qd:lean} describes the formalization, and Section~\ref{qd:ai}
states how AI systems were used. Appendix~\ref{qd:induction} contains the induction for the modified rules of
Section~\ref{qd:input}. Appendices~\ref{qd:slotapp} to~\ref{qd:timeapp} contain the proof of the bound for the fourth moment.

\section{The construction and its modified rules}\label{qd:input}

This paper has to be read together with the companion paper \cite{qd:companion}. We
do not repeat its estimates. We rerun its construction with modified decision
rules, and we state every modified rule, the estimates that it touches, and the
reason why each of them still holds. The outcome is a variant of the construction
in \cite{qd:companion}, and not the same construction with one more parameter. For
this reason the theorems of \cite{qd:companion} about its algorithm cannot simply be
quoted. A reader who wants to check the construction needs the text of
\cite{qd:companion} with the changes (R0) to (R9) below.

Numbers such as ``\cite[Lemma 3.2]{qd:companion}'' refer to the version of the
companion paper at the tag \texttt{v1} of the repository of the code, see the bibliography.

Some letters are used in both papers with different meanings. In this section, in Appendix~\ref{qd:induction} and wherever an exponent
of \cite{qd:companion} is quoted, the letters $\beta,a,s,k,\eta,\chi,u,e$ have their meaning from \cite[(2)]{qd:companion}, unless another meaning is given on the spot. The factor $\kappa$ of our rules has nothing to do with the coordinate $\kappa_i=a_i+1/r_i$ of \cite{qd:companion}, which we write
out.

\subsection{What is quoted}\label{qd:quoted}

We use the notation of \cite[Section 2]{qd:companion}: the exponents
$\delta,\eta,\beta,a,\chi,\nu,u,e,e_h,s,a_*,k$, the schedule
$\lambda^2=\sigma^2/(1-q^m)$, $t_j=\lambda^2q^j$, the reports, the active and
terminal sites, the coordinates $A_i,W_{ij},U_i,p_i$, the kernels $h,F,K$, and the
quantities $S_i,H_i$. From \cite{qd:companion} we take the following.
\begin{enumerate}
\item \emph{A theorem.} \cite[Theorem 1.1]{qd:companion}: for a suitable
interval $I\supset J$ and all small $\sigma$ the spectrum of $H_\sigma$ in $I$ is
almost surely purely absolutely continuous, and $I$ lies in the spectrum. We use it in three places only. It makes
$\mu_\psi$ and $\nu_\sigma$ absolutely continuous on $I$, it gives nonzero
spectral projections in Corollary~\ref{qd:cor}, and it enters the
proof that $D$ is positive (Section~\ref{qd:abel}). This theorem is about $H_\sigma$ and does
not mention the algorithm, so no modification of rules concerns it.
\item \emph{Deterministic facts} that do not depend on decision rules: the terminal
metric \cite[Lemma 3.1]{qd:companion}, the bounds for the damped inverse
\cite[Lemma 3.2]{qd:companion}, the comparison of a cut with the full torus
\cite[(9)]{qd:companion}, the summation of tails \cite[Section 3.3]{qd:companion}, the
initial state \cite[Proposition 4.1]{qd:companion}, the comparison of forms
\cite[Section 5]{qd:companion} and the reset \cite[Lemma 6.1]{qd:companion}. The clauses on stored data and on
subdivisions in \cite[Proposition 4.1 and Lemma 6.1]{qd:companion} are excepted. For them see (R4) and (R5).
\item \emph{Estimates for one trial}: the ordinary trial
\cite[Proposition 7.1]{qd:companion}, the passage from local tests to global bounds
\cite[Section 8]{qd:companion}, the clearing trial
\cite[Proposition 9.1]{qd:companion} and the commit of clearings
\cite[Section 10]{qd:companion}.
\item \emph{The induction over stages}: the count of histories
\cite[Lemma 11.2]{qd:companion}, the pending sites
\cite[Lemma 11.3]{qd:companion}, and the conclusion
\cite[Proposition 11.1]{qd:companion}, including the path estimate
\cite[(74)]{qd:companion}.
\end{enumerate}
Items (iii) and (iv) depend on the rules. We need them for the modified rules, in the
following form.

\begin{proposition}\label{qd:construction}
Let $J\subset(-6,6)$ be compact. There are an open interval $I\supset J$ with
$\overline I\subset(-6,6)$ and a number $w_0\in(0,\tfrac14)$ with the following property. For
each $q\in[1-w_0,1)$ there are finite constants and a threshold
$\sigma(q)>0$ such that, for every $\kappa\in[\tfrac{15}{16},1]$, every
$0<\sigma<\sigma(q)$ and every horizon $m$ with $4q^m\le\frac9{16}\sigma^2$, the
construction with step $q$ and with the rules \textup{(R0)} to
\textup{(R9)} satisfies the bounds stated in
\cite[(5), (18)--(20), Propositions 7.1, 9.1 and 11.1, Lemma 11.3]{qd:companion}
at every energy of $I$ outside a finite set. The constants do not depend on
$\kappa$, on $\sigma$ or on $m$.
\end{proposition}

The rest of this section gives the rules and, for each rule, the estimates that it affects. The proof of the proposition is written out in
Appendix~\ref{qd:induction}. In (R2)
to (R9) the letter $\kappa$ always denotes the same number. The reason for this factor is
explained in Section~\ref{qd:law}: for all but countably many values of $\kappa$ none of the
comparisons is a tie in the limit of long horizons. The factor enters answers to
questions only, and never a stored value.

The formal proof implements the
rules with small differences in constants and in presentation, which are listed in
Subsection~\ref{qd:leandiff}. The arguments below and in the appendix are written for the
construction as described in the companion paper.

\subsection{Two general remarks}

\begin{lemma}\label{qd:greedy}
Let $K$ be a compact interval and $\mathcal P$ a property of closed subintervals of $K$ that
passes to closed subintervals. Suppose that for some integer $n\ge0$ all $2^n$ equal parts of
$K$ have the property, and take the least such $n$. Going from left to right,
join consecutive parts to a block as long as the block has the property. If
$S\subset K$ is a finite set such that every closed subinterval of $K$ whose interior does not
meet $S$ has the property, then there are at most $2|S|+1$ blocks.
\end{lemma}

\begin{proof}
A block that is not the last, together with the first part of the next block, does
not have the property. Its interior therefore contains a point of $S$. A given point
is contained in the interior of at most two of these enlarged blocks.
\end{proof}

We call these blocks the \emph{greedy cells} of $K$ for $\mathcal P$. They
replace partitions of the companion paper whose endpoints are roots of polynomials. The
greedy cells are defined by finitely many yes-or-no questions, and Lemma~\ref{qd:greedy}
bounds their number by that of the old cells. For inputs that come from a legal state an integer $n$ as in the lemma always
exists below, because the properties compare a continuous function on $K$ with a
positive number. The construction is also evaluated on other inputs, for which \cite[Section 11]{qd:companion} prescribes default outputs. We do the same: if no such $n$
exists, or if the number of blocks exceeds the bound proved for legal inputs, the vertex gives the default output.

The second remark concerns real energies. By \cite[Lemma 3.2]{qd:companion} the damped
inverse exists at \emph{every} real energy, and the compression to active sites satisfies the
stated bounds there. The same holds for the full cut inverse of
\cite[(52)]{qd:companion}. Finite exceptional sets in \cite{qd:companion} serve
to avoid endpoints of energy cells and eigenvalues of undamped matrices. The latter are
not needed below.

\subsection{Geometry}

\paragraph{(R0) The grid.} The companion paper takes a uniform random translation of the
grid of tiles and proves all bounds uniformly in it. We fix the translation to be zero. The side $L$ of
the torus, the side of a tile and the number of residues per coordinate that define
the colors are powers of two, and $L$ is the largest, so the colored grid is
periodic on the torus. A translation by a multiple of the color period of all stages up to $j$ is
an exact symmetry of the construction through stage $j$. No estimate is affected.

\paragraph{(R1) The order of sites.} At several places the companion paper allows any fixed
rule of selection: the coding of the permutation of slots of a tile, the
enumeration of auxiliary orders and signs after a failure, the queue of a clearing
trial, the choice among sites with equal claims, and the acting site of a pending component
(``its least member in a fixed torus ordering''). We use one rule. A finite set $Q$ of
sites of diameter less than $L/4$ has a lift to $\mathbb Z^3$ that preserves distances. It is unique up to a
translation, and lexicographic order on the lift gives an order on $Q$ that does not depend
on the lift. All selections use this order, and $\operatorname{first}(Q)$ is the first
site. The sets that occur have diameter at most $Ct^{-8-\nu}$, which is less than
$L/4$ for small $\sigma$ since $L\ge t_m^{-20}$. The rule commutes with all translations of the torus and does not
depend on $L$. The proofs in \cite{qd:companion} hold for every such rule.

\subsection{Representative energies}

\paragraph{(R2) Midpoints.} Decisions on an energy cell are made at a representative
energy. The companion paper takes a fraction of the cell that avoids all earlier cuts for all
assignments of the random variables, and the spectra of the possible true Hamiltonians. This
choice depends on a finite list that changes with the horizon. We take the midpoint of the
cell.

\emph{Affected}: the comparison of a stored trial with an exact trial in
\cite[Section 8, ``Two implications at a possible crossing'']{qd:companion}, in
\cite[Section 11, ``Conditional laws and the two uses of comparison'']{qd:companion} and in
the part of the proof of \cite[Proposition 11.1]{qd:companion} that follows the cutoff. There
a legal exact state on the full torus is needed that has the
stored data of the given input history, and \cite{qd:companion} takes it at the representative energy. A midpoint $e$ may be an endpoint of a cell
of some other vertex, and then the induction supplies no state at $e$. It is enough to take the exact state at another energy $E'$ of the same
subinterval, outside a finite set. The stored trial is run at $e$ and the exact trial at $E'$. The comparison in \cite[Section 8]{qd:companion} allows two different energies
of one subinterval, because the entering matrices of the cut vary by at most $t^{6000}$ on it. This is carried out in
Subsection~\ref{qd:indrep}. A clearing trial uses stored data only. Its
estimates need the entry bounds
\cite[(48)]{qd:companion} only off a finite set, as stated there, and the bounds extend to all energies of the cell by continuity.

\subsection{The ordinary sweep and the resets}

\paragraph{(R3) Tests of a tile.} In the table \cite[(7)]{qd:companion} we replace each upper
bound by the same bound divided by $\kappa$. Thus the test on $S_i$ reads
$S_i\le t^{r-d}/(2\kappa)$, and the last one reads
$\|(I+G^0_{SS}D_S)^{-1}\|\le t^{-100}/\kappa$. The two count alarms compare integers and do not change.

\emph{Affected}: both implications between local tests and exact bounds in
\cite[Section 8]{qd:companion}. (a) The inner bounds of an exact trial must imply the
tests. They are one quarter of the displayed bounds, respectively $t^{r-d/2}$ and
$t^{-80}$, and the comparison error is $t^{1000}$. Since $\kappa\le1$, the new tests
are weaker than the old ones, and the implication remains. (b) Accepted tests must imply the
outer bounds. These allow twice the displayed bounds and we have
$1/\kappa\le16/15$. For $S_i$ the companion paper uses $S_i\le.6\,t^{r-d}$ on tested rows, and
$\frac{16}{15}\cdot\frac12+o(1)<.6$. In the comparison after \cite[(45)]{qd:companion} one of the two inverse factors is now at most
$\frac{16}{15}t^{-100}$, and the other one still at most $2t^{-100}$. The probability estimate \cite[Proposition 7.1]{qd:companion}
is about the exact trial and its inner bounds, and does not change.

\paragraph{(R4) Cuts before a trial and in a reset layer.} The companion paper cuts the current energy interval at
level equations of the real and imaginary parts of the entries of a cut inverse, with mesh
$\varepsilon=t^{6000}/(4n)$ before a trial and $\varepsilon=t^{10000}$ in a reset
layer. We use instead the greedy cells for the property that the real and
the imaginary part of each of these entries varies by at most $\kappa\varepsilon$ on the
interval.

\emph{Affected}: the oscillation bound and the number of cells. The oscillation is at most
that of the companion paper since $\kappa\le1$. For the number apply Lemma~\ref{qd:greedy} with
$S$ equal to the level cuts for the mesh $\varepsilon/2$. Between two consecutive ones each part varies by at most
$\varepsilon/2\le\kappa\varepsilon$. The set $S$ is polynomially large in $1/t$ by
the count of roots in \cite[Sections 6 and 8]{qd:companion}. Hence the complexity bound
\cite[(77)]{qd:companion} holds with another constant.

\paragraph{(R5) The initial mesh.} At the start we divide $I$ into $2^n$ equal parts, with the least $n$ for
which $|I|2^{-n}\le\kappa t_0^{5004}$, and store on each part the solution of
\cite[(10)]{qd:companion} at the midpoint. This solution is Lipschitz in $E$ with constant $O(t_0^{-2})$, so
the stored value is accurate to $t_0^{5000}$. The number of parts is
polynomial in $1/t_0$.

\subsection{The clearing trial}

We use the notation of \cite[Section 9]{qd:companion}. The initial matrix of the trial is $G^0$, the matrix with
the core installed is $G^\sharp$, the scores are $m_i$ with parameters $b$ and
$\alpha=\rho\tau$, and $\ell=t^{1+e}$, $H=t^{1+\delta}$, $N=\lfloor t^{-1-e_h}\rfloor$, $r_*=t^{-\nu}$, $\tau_0=1$, $\tau_1=t^{64}$,
$\tau_{j+1}=\tau_j^2$.

\paragraph{(R6) Initial cells.} The companion paper first divides the input interval into bands according to
the distance to the spectrum of the initial matrix. We take the greedy cells for the property
\[
 |K'|\le\kappa\qquad\text{and}\qquad |K'|\,\sup_{E\in K'}\|G^0(E)\|\le\kappa\,t^{5900}
\]
of a closed interval $K'$, and set $\rho=|K'|$ on such a cell and on all its descendants.

\emph{Affected}: the bounds $\rho\|G^0\|\le t^{5900}$ and
$\operatorname{osc}G^0_{A_0A_0}\le t^{5800}$, and the number of initial cells. The first bound
holds by definition. The second follows from it as before, by the resolvent identity and the two outer
restrictions to active sites. No later argument uses a lower bound for $\rho$. An integer $n$ as
in Lemma~\ref{qd:greedy} exists since
$\|G^0(E)\|\le\exp(t^{-1.06})$ at every real energy, by \cite[(52)]{qd:companion}. For the number take
for $S$ the endpoints of the cells in \cite{qd:companion}, which are polynomially
many. On such a cell $|K'|\le t^{6000}d_0$ and
$\|G^0\|\le2n/d_0$, so it has the property.

\paragraph{(R7) Children.} Let a cell at level $j$ be finished up to $\tau=\tau_{j+1}$, and put
$\alpha=\rho\tau_{j+1}$. Divide the cell into $2^n$ equal parts with the least $n$ for which their length is at most
$\kappa\alpha$. A part is a \emph{child} if
$\sup\|G^\sharp\|>\kappa/\alpha$ on it, where the norm is infinite at an energy at which the inverse
does not exist. Maximal unions of consecutive parts that are not children are the
\emph{exits}. The trial finishes on exits and continues on children at level $j+1$.

\emph{Affected}: the completion argument \cite[(60)]{qd:companion}, the number of cells,
and the end of the recursion. The completion argument uses
$\alpha\max(\|G\|,\|G^\sharp\|)$ only through its boundedness, which bounds the blocks of the
stacked matrix there. We have $\alpha\|G\|\le t^{5500}$ by \cite[(58)]{qd:companion}
and $\alpha\|G^\sharp\|\le\kappa\le1$ on exits. A child contains an energy at which the distance to the spectrum of the completed matrix
is at most $2n_0\alpha/\kappa$, where $n_0\le t^{-30}$ is the size of the cut. So it lies within
$2n_0\alpha/\kappa+\kappa\alpha$ of the real part of an eigenvalue. If the
cell was divided at all, the parts are longer than $\kappa\alpha/2$, and there are at most
$Cn_0^2$ children. There is at most one more exit than there are children. This is why the exits are
merged, since the number of parts need not be polynomial. The length of a child is at most
$\rho\tau_{j+1}$, as the score comparison \cite[(59)]{qd:companion} requires. For
$\tau_{j+1}\le\exp(-2t^{-1.06})$ there are no children by \cite[(52)]{qd:companion}. Thus the number of levels is
$O(\log(1/t))$ and the bound $\exp(C(1+\log(1/t))^2)$ for the number of intervals remains.

\paragraph{(R8) Tests of the clearing trial.} We multiply the following upper bounds of
\cite[Section 9, ``Numerical tests'']{qd:companion} by $\kappa$: the two passive bounds
\cite[(56)]{qd:companion}, which become $2\kappa A_\circ$ and $2\kappa A_\circ H^{1/4}$; the block tests, that is,
\cite[(50)]{qd:companion} with prefactor $\kappa$; the budget \cite[(57)]{qd:companion}, which becomes
$\kappa t^{-1+.26\delta}$; and the bounds for the scores, which become
$4\kappa\ell$ at block boundaries and $8\kappa\ell$ inside a block. In the diagonal test each entry
is projected to the closed disk of radius $t^{.31\delta}$, as in the companion paper, and the sum of squares of the residuals is tested against
$\kappa t^{-1+.58\delta}$. The radius does not contain $\kappa$, so that $\kappa$ stands only on one side of each comparison. The limits on counts, on contacts and on reversals compare integers and do not change.

\emph{Affected}: the claim that a trial which stops numerically must violate one of the
probability estimates. An accepted trial satisfies the old bounds since $\kappa\le1$. Conversely the
proof of \cite[Proposition 9.1]{qd:companion} gives, off its exceptional event, bounds with room.
The passive quantities are at most $A_\circ(1+o(1))$ as the disorder tends to zero, and
$2\kappa\ge\frac{15}8$. The block quantities are at most $\frac1{16}+o(1)$ times the bounds in \cite[(50)]{qd:companion}. The sum in the budget is $o(t^{-1+.26\delta})$. The
scores are treated with the next rule.

\paragraph{(R9) Pivots and motion of the parameters.} The companion paper heats a site of maximal score when
the maximum is at least $2\ell$, and lowers $b$ and $\tau$ continuously until this
happens. We proceed as follows. At the current parameters a site is \emph{hot} if
$m_i\ge2\ell/\kappa$. If there are hot sites, heat the first one in the order (R1). If there is none, move the
parameters, with the fixed ratio $\varrho=\frac{19}{20}$. While $b>0$, go to $(\varrho^kb,\tau)$ with the least $k\ge1$ for
which this point has a hot site, and if there is no such $k$ go to $(0,\tau)$. Once $b=0$, go to
$(0,\max(\varrho^k\tau,\tau_{j+1}))$ with the least $k\ge1$ for which there is a hot site, and if
there is none go to $(0,\tau_{j+1})$, where the level ends.

\emph{Affected}: every place where the companion paper uses that the scores are at most $2\ell$
when the parameters rest.
\begin{enumerate}
\item \emph{Scores after a move.} With the matrix $M$ of \cite[(54)]{qd:companion} we have
$M(\varrho b,\tau)\succeq\varrho M(b,\tau)$ and
$M(0,\varrho\tau)\succeq\varrho M(0,\tau)$. A step of ratio $\varrho$ multiplies each score by at most
$1/\varrho$. Before the last step no site was hot. So after a move all scores are at most
\[
 \frac{2\ell}{\kappa\varrho}\le 2\cdot\frac{16}{15}\cdot\frac{20}{19}\,\ell<2.246\,\ell<\tfrac94\ell .
\]
If no $k$ exists while $b>0$, the scores at $(0,\tau)$ are at most $2\ell/\kappa$ by continuity.
\item \emph{End of a level.} Instead of $2\ell+t^{2500}$ the scores are at most
$\frac94\ell+t^{2500}$ on the whole cell. The completion argument uses only
$m_i\lesssim\ell$, and the constants in \cite[(51)]{qd:companion} change.
\item \emph{The maximum score.} The argument in \cite[Section 9, ``The maximum score'']{qd:companion} bounds the
normalized change of a score between two prefixes by $\frac23$, off its exceptional
event. Starting from at most $\frac94\ell+t^{2500}$ the scores stay below
$2.92\,\ell+t^{2500}$, and the tests allow $4\kappa\ell\ge3.75\,\ell$.
\item \emph{The drift.} For $\Phi=\sum m_i^2-10\ell\sum m_i$ a move of the
parameters increases every score within $[0,\frac94\ell]$, where
$x^2-10\ell x$ decreases. So a move does not increase $\Phi$. At a primary heat the drift bound
\cite[(71)]{qd:companion} uses that the heated score $m_x$ is at least $2\ell$, for the term $-m_x^2$. This holds since
$2\ell/\kappa\ge2\ell$. Apart from this the derivation of \cite[(66)--(71)]{qd:companion} uses that all scores are at most $8\ell$ and that $\sum m_i\le r_*$, which gives
$\sum m_i^4\le Cr_*\ell^3$. That the heated site has maximal score is not used.
\item \emph{Termination.} Each interruption heats a site and there are fewer than $N$ heats.
Between two interruptions the search is over a finite set in $\tau$. In $b$ it is over an infinite sequence, but takes at most one
step to $(0,\tau)$.
\end{enumerate}

All other rules, constants, caps and exponents are those of \cite{qd:companion}. In particular
integer sizes such as $\lceil t^{-u}\rceil$ and the choice of $L_m$ do not
change. Their jumps are treated in Section~\ref{qd:law} by the choice of the step.

\subsection{What the later sections use}\label{qd:used}

We record the consequences in the notation of this paper. Let $\mathcal D_m$ be the event on which the
construction is discarded. Then $\mathbb P(\mathcal D_m)=O(t_m^{A_{\rm tail}/2-61})$, a power of
$t_m$ that can be made as large as we like. Off this event and outside a finite set of energies, at each stage boundary
$j\le m$ there are an active set $D_j$, decreasing in $j$, a diagonal
$W=t_jr$ on $D_j$ with $r$ in a fixed compact subset of the upper half-plane, and the inverse
$g=((-\operatorname{Adj}+\operatorname{diag}y-E)^{-1})_{D_jD_j}$. For these we use the following.
\begin{enumerate}
\item The equation $U=0$, that is $g_{xx}=r_x/A_x$ on $D_j$ for coupled sites, and Ward's identity
$\Im g=t_j\,g\,d\,g^*$ with $d=\Im r$.
\item The inverse form comparison in \cite[(5)]{qd:companion}, in its broad form with two
constants and with the coefficient $t_0t\Lambda^+$, and the decay of $g$.
\item Bounds for one ordinary slot, one exploration, one reset and one clearing, as
listed in Section~\ref{qd:sweep}.
\item At the end, $D_m$ carries $V=t_mr$, all other sites have their true potential, and
the path events of \cite[(74)]{qd:companion} do not depend on the energy.
\end{enumerate}

\section{Horizons with a variable step}\label{qd:horizons}

\subsection{Why the step has to vary}

A horizon $m$ of the construction ends at the clock
$t_m=\sigma^2q^m/(1-q^m)$.
With a fixed step $q$ these final clocks form a sequence whose consecutive ratios tend to
$q$. A resolvent with a constant damping $\eta$ can then be compared with a final clock only up to a
bounded factor, which is not enough to identify a limit. We keep the step
constant within one horizon and let it vary from one horizon to the next. In this way each
horizon is an ordinary horizon of Section~\ref{qd:input} and ends in the true fair signs,
and no estimate for one stage has to be proved again.

\begin{lemma}\label{qd:reach}
Let $0<\alpha<\beta<1$, let $\mathcal Q$ be a dense subset of $(\alpha,\beta)$, and let
$q_*\in(\alpha,\beta)$ and $\sigma,\varepsilon>0$. For all sufficiently small $s>0$
there are $q\in\mathcal Q$ with $|q-q_*|<\varepsilon$ and an integer $m>1/\varepsilon$ such that
the final clock $t_m=\sigma^2q^m/(1-q^m)$ satisfies $|t_m/s-1|<\varepsilon$.
\end{lemma}

\begin{proof}
We have $t_m=s$ exactly when $q^m=h$ with $h=s/(\sigma^2+s)$. Choose
$m$ such that $h^{1/m}$ is as close to $q_*$ as possible. Since $\log h^{1/m}=(\log h)/m$ and
$m\asymp|\log h|$, consecutive values of $h^{1/m}$ near $q_*$ differ by $O(1/m)$, so
$|h^{1/m}-q_*|=O(1/m)$. Choose $q\in\mathcal Q$ with $|q-h^{1/m}|\le m^{-2}$. Then
$q^m=h\,(1+O(1/m))$ and $t_m=s\,(1+O(1/m))$. If $s\to0$ then $m\to\infty$.
\end{proof}

\subsection{Uniform constants}

Proposition~\ref{qd:construction} gives constants for each single step $q$, and so will the
sweep estimate of Section~\ref{qd:sweep}. We need constants that are uniform along a
sequence of steps. One could follow every constant through the construction
and check that it is locally bounded in $q$. The following argument makes this unnecessary.

Call a set $\mathcal Q\subset\mathbb R$ \emph{fat} in an open interval $V$ if $\mathcal Q\cap V'$ is
not meagre for every nonempty open $V'\subset V$. A fat set is dense in $V$ and remains fat when a meagre
set is removed.

\begin{lemma}\label{qd:baire}
\begin{enumerate}
\item If a set that is fat in $V$ is the union of sets $\mathcal Q_1\subset\mathcal Q_2\subset\cdots$, then some
$\mathcal Q_N$ is fat in some nonempty open interval $V'\subset V$.
\item Let $\mathcal Q$ be fat in $V$, and let $f_1,f_2,\ldots$ be functions from $\mathcal Q$ to
$\mathbb N$. There is a meagre set $Z\subset V$ with the following property. For each $q_*\in V\setminus Z$ there
are open intervals $V_1\supset V_2\supset\cdots$ containing $q_*$, numbers $N_i$ and sets
$\mathcal Q\supset\mathcal Q_1\supset\mathcal Q_2\supset\cdots$ such that $\mathcal Q_i$ is fat in $V_i$ and
$f_i\le N_i$ on $\mathcal Q_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Some $\mathcal Q_N$ is not meagre. Let $O$ be the union of all open
intervals with rational endpoints in which $\mathcal Q_N$ is meagre. Then $\mathcal Q_N\cap O$ is
meagre. So $V\setminus O$ is not nowhere dense and, being relatively closed, contains a nonempty open
interval $V'$. In every open subset of $V'$ the set $\mathcal Q_N$ is not
meagre.

(ii) Put $O_0=V$ and $\mathcal Q_0=\mathcal Q$. Suppose that $O_{i-1}$ is a dense open subset of $V$ and that on
each component $V'$ of $O_{i-1}$ a set $\mathcal Q_{i-1}(V')\subset\mathcal Q\cap V'$ is given that is fat in $V'$. By (i),
applied in all open subintervals, the open subintervals $V''$ of components in which
$\{q\in\mathcal Q_{i-1}(V'):f_i(q)\le N\}$ is fat for some $N$ have a dense union. Choose a maximal disjoint
family of them. Its union $O_i$ is dense, since otherwise the family could be enlarged. Let
$Z=\bigcup_i(V\setminus O_i)$. For $q_*\notin Z$ let $V_i$ be the component of $O_i$ that contains
$q_*$, with its set and its bound.
\end{proof}

\subsection{The order of the choices}\label{qd:order}

We now fix all parameters. The order matters, because the exceptional sets of
Section~\ref{qd:law} depend on the parameters chosen before.
\begin{enumerate}
\item[(1)] The compact interval $J$, then $I$ and $w_0$ as in Proposition~\ref{qd:construction}.
\item[(2)] The constant $C_0$ in the stored reset \cite[Section 6]{qd:companion}, which fixes the number of iterations, enters stored
values. We need the same value for all steps. For $q\in(1-w_0,1)$ let $C_0(q)$ be the least admissible integer value. By
Lemma~\ref{qd:baire}(i) there is an integer $C_0$ with $C_0(q)\le C_0$ on a set of steps that is fat in some interval. Fix this $C_0$. It is admissible for all these steps, since
every larger value is allowed. Now, for the construction with this $C_0$, let $N(q)$ be the least integer such that all constants
of Proposition~\ref{qd:construction} can be taken at most $N(q)$ and all thresholds at
least $1/N(q)$. A second application of Lemma~\ref{qd:baire}(i) gives an integer $N$, an interval
$(\alpha,\beta)\subset(1-w_0,1)$ with $\beta<1$, and a set $\mathcal Q$ of steps with $N(q)\le N$ that is fat
in $(\alpha,\beta)$.
\item[(3)] Countably many further constants are needed, one for each finite list of measurement rows in
Section~\ref{qd:sweep}. Lemma~\ref{qd:baire}(ii) gives a meagre set
$Z\subset(\alpha,\beta)$.
\item[(4)] The threshold $\sigma_0>0$, depending on $J$ and $N$. Then $\sigma\in(0,\sigma_0)$.
\item[(5)] The limit step $q_*\in(\alpha,\beta)$, outside $Z$ and outside a countable set that depends
on $\sigma$. The point $q_*$ need not belong to $\mathcal Q$.
\item[(6)] The factor $\kappa\in(\frac{15}{16},1)$, outside a countable set that depends on
$\sigma$ and $q_*$. The same $\kappa$ is used at all horizons.
\item[(7)] The sequence of horizons: steps $q_n\to q_*$, numbers of stages $m_n\to\infty$, and
sides $L_n$, such that for each $i$ all but finitely many $q_n$ belong to the set $\mathcal Q_i$ of
Lemma~\ref{qd:baire}(ii), such that $4\beta^{m_n}\le\frac9{16}\sigma^2$ for all $n$, which is the condition on the horizon in Proposition~\ref{qd:construction}, uniformly in the step, and such that the final clocks $T_n$ have the following property. For each $\varepsilon>0$ and all sufficiently small $s>0$ there is an $n$ with
$|T_n/s-1|<\varepsilon$.
\item[(8)] The first stage $j_0$ of the analysis, large enough that finitely many inequalities of
the form $Ct_{j}^{a}\le\frac14$ hold from there on.
\end{enumerate}
A sequence as in (7) exists. Apply Lemma~\ref{qd:reach} with $\varepsilon=1/i$ and with the set $\mathcal Q_i\cap V_i$ to
finitely many numbers $s$ in geometric progression with ratio $1+1/i$, in an interval between two
consecutive thresholds of that lemma, and enumerate the horizons obtained. The finitely many with a small $m_n$ are omitted. It follows that for each list of
measurement rows one constant serves all members of the sequence.

Clocks converge at each fixed stage,
\[
 t_{n,j}=\frac{\sigma^2q_n^j}{1-q_n^{m_n}}\longrightarrow\tau_j=\sigma^2q_*^j,
\]
and the convergence need not be monotone. None of the constants below depends on
$\kappa$ or on $n$.

\section{Good runs}\label{qd:good}

The analytic part of the proof uses only a list of properties of the construction. We state them in one
definition, so that the reader can see what is used. No property on the list mentions time
evolution, a diffusion constant, a homogenized matrix or a limit of a response.

\subsection{Notation}\label{qd:notation}

Let $\Lambda$ be the torus of side $L$ with $N=L^3$ sites. We write $\langle b\rangle=N^{-1}\sum_xb(x)$ and
$\|b\|_2=\langle|b|^2\rangle^{1/2}$ for functions on $\Lambda$. The operator norm is not affected by this
normalization. For a matrix $M$ whose rows and columns are indexed by $\Lambda$ or by finitely many copies of
$\Lambda$ put
\[
 \|M\|_{\infty,2}=\sup_{|f|\le1}\|Mf\|_2 ,
\]
where the norm on several copies is also normalized with $N^{-1}$. If $M$ is random, the supremum is taken
separately for each sample, so the test function may depend on the sample in
any way.

A \emph{record} at clock $t$ consists of an active set $D\subset\Lambda$, functions
$\mathsf a,d$ and a matrix $g$, all extended by zero off $D$. In the application
\[
 \mathsf a_x=|A_x|,\qquad d_x=\Im r_x,\qquad p_x=\frac{d_x}{\mathsf a_x}\quad(x\in D),
\]
and $g$ is the active Green matrix. The two kernels are
\[
 F_{xy}=t\,\mathsf a_x|g_{xy}|^2\mathsf a_y,\qquad
 K_{xy}=t\,\mathsf a_x\,g_{xy}^2\,\mathsf a_y .
\]
They agree with the kernels $F,K$ of the companion paper up to a correction of the diagonal of size $O(t)$ and, for $K$, up to
a diagonal unitary matrix on both sides. The Dirichlet form of the record is
\begin{equation}\label{qd:dir}
 \mathcal E(f)=\frac12\sum_{x,y}t\,d_xd_y|g_{xy}|^2|f_x-f_y|^2 ,
\end{equation}
and $X(z)=\sup_f\{2\Re\langle z,f\rangle-\mathcal E(f)\}$ is the inverse form on neutral charges, that is,
on functions $z$ on $D$ with $\sum z_x=0$. Let $\Lambda^+(z)$ be the inverse form of the nearest-neighbor
Laplacian of the torus, with $z$ extended by zero.

A \emph{shape} is a pair $(v,\zeta)$ with $v\in\mathbb Z^3$ and $\zeta\in\{1,\mathrm i\}$. The \emph{measurement row} of
this shape at $x$ is
\[
 \varrho_{x}=e_x+\zeta e_{x+v}\quad\text{if }x,x+v\in D,\qquad \varrho_x=0\quad\text{otherwise}.
\]
For a finite list of shapes let $R$ be the matrix of all these rows. With $\operatorname{diag}(\sqrt{\mathsf a})$ on top of
$R$ we form the stack $\mathcal U$ and the two augmented kernels
\begin{equation}\label{qd:aug}
 t\,|\mathcal Ug\,\mathcal U^{\mathsf T}|^{\circ2}=\begin{pmatrix}F&B\\B^{\mathsf T}&C\end{pmatrix},\qquad
 t\,(\mathcal Ug\,\mathcal U^{\mathsf T})^{\circ2}=\begin{pmatrix}K&B'\\B'^{\mathsf T}&C'\end{pmatrix}.
\end{equation}
Transposes are ordinary transposes, without conjugation. So
$B_{x,(y,o)}=t\,\mathsf a_x|(g\varrho^{\mathsf T}_{y,o})_x|^2$ and
$C_{(x,o),(y,o')}=t\,|\varrho_{x,o}\,g\,\varrho_{y,o'}^{\mathsf T}|^2$. For the second kernel we use only shapes with
$\zeta=1$.

\subsection{The definition}

A \emph{run} at disorder $\sigma$ on the open interval $I$ consists of a probability space $(\Omega,\mathbb P)$ and, for
each $n\in\mathbb N$: a torus $\Lambda_n$ of side $L_n$ with $N_n$ sites; signs $X^{(n)}$ on $\Lambda_n$ and the operator
$H_n=-\operatorname{Adj}+\sigma X^{(n)}$; stages $j=0,\dots,M_n$ with clocks $t_{n,j}$ and
$T_n=t_{n,M_n}$; a set $S_n\subset\Omega\times I$ of \emph{retained pairs}; for each retained pair and each stage a
record $(D_j,\mathsf a_j,d_j,g_j)$; a complex function $W$ on $\Lambda_n$; and for each $r\in\mathbb N$ a random set $U_r\subset\Lambda_n$ that
does not depend on the energy. All objects are measurable in $(\omega,E)$. The dependence on $n$, $\omega$ and
$E$ is often suppressed.

We say that a quantity $f_n(\omega,E)$ is $O(\epsilon)$, or $o(1)$, \emph{in first mean} if
$\mathbb E\int_I\mathbf 1_{S_n}|f_n|\,dE$ has this bound. For a kernel this refers to its norm
$\|\cdot\|_{\infty,2}$, and bounds for kernels in this norm always include the transposed kernel.

\begin{definition}\label{qd:gooddef}
The run is \emph{good} if there are constants $0<c\le C$, $\theta>0$, $\eta_0>0$, numbers $0\le e_j\le\frac14$ with
$\sum e_j<\infty$, and sequences $\delta_s\to0$, $\pi_r\to0$, all independent of $n$, such that the following holds.
\begin{enumerate}
\item[(G1)] \emph{Clocks.} The signs $X^{(n)}$ are independent and fair. We have
$\frac34\le t_{n,j+1}/t_{n,j}\le1-\eta_0$, $t_{n,j}\to\tau_j>0$ as $n\to\infty$ for each $j$, $M_n\to\infty$, $T_n\to0$ and
$L_nT_n^4\to\infty$. For each $\varepsilon>0$ and all small $s>0$ some $T_n$ satisfies $|T_n/s-1|\le\varepsilon$. There are
events $\mathcal D_n\subset\Omega$ with $\mathbb P(\mathcal D_n)\to0$ such that the set of pairs $(\omega,E)$ with $\omega\notin\mathcal D_n$ that are
not retained has measure $o(T_n)$.
\item[(G2)] \emph{Records.} For retained pairs and all $j$: $c\le\mathsf a,d\le C$ on $D_j$; $D_{j+1}\subset D_j$;
$|D_{M_n}|\ge cN_n$; $g$ is symmetric;
\[
 \Im g=t\,g\,\operatorname{diag}(d)\,g^* ;\qquad
 |d_x\Im g_{xx}-p_x^2|\le e_jp_x^2 ;
\]
$|p_{j+1}-p_j|\le e_jp_j$ on $D_{j+1}$; and $\|K_j\|\le e_j$.
\item[(G3)] \emph{Forms.} On neutral charges on $D_j$
\begin{equation}\label{qd:broad}
 c\bigl(\|z\|^2+\theta t_j\Lambda^+(z)\bigr)\le X_j(z)\le C\bigl(\|z\|^2+\theta t_j\Lambda^+(z)\bigr),
\end{equation}
where $\|z\|^2=\sum|z_x|^2$, and with $q=t_{j+1}/t_j$, on neutral charges on $D_{j+1}$,
\begin{equation}\label{qd:affine}
 \Bigl|\frac{X_{j+1}(z)}{Y_j(z)}-1\Bigr|\le e_j,\qquad Y_j(z)=q\,X_j(z)+(1-q)\sum_xp_{j,x}^{-2}|z_x|^2 .
\end{equation}
\item[(G4)] \emph{Measurement rows.} For each finite list of shapes there is a constant $C'$ such that for all $n$ and $j$, with
$w=1-q$ and $\mathsf T_j=q(1-wF_j)^{-1}$, in first mean and up to errors $C'e_j$,
\begin{equation}\label{qd:obs}
 F_{j+1}=\mathsf T_jF_j,\qquad B_{j+1}=\mathsf T_jB_j,\qquad C_{j+1}=qC_j+wB_j^{\mathsf T}\mathsf T_jB_j .
\end{equation}
For real shapes there are random diagonal matrices $V_j$ with $\|V_j\|\le1$ such that with
$\mathsf T'_j=q(1-wK_jV_j)^{-1}$ and with the same errors
\begin{equation}\label{qd:obs2}
 B'_{j+1}=\mathsf T'_jB'_j,\qquad C'_{j+1}=qC'_j+wB_j'^{\mathsf T}V_j\mathsf T'_jB'_j .
\end{equation}
\item[(G5)] \emph{Environment.} There are a compact metrizable space $\mathcal X$ with an action
$(\tau_v)_{v\in\mathbb Z^3}$ by homeomorphisms and, for each $n$, $\omega$, $E$ and $x\in\Lambda_n$, a point $\xi_n(x)\in\mathcal X$ with
$\xi_n(x+v)=\tau_v\xi_n(x)$. There is a Markov kernel $E\mapsto\mathbf P_E$ of probability measures on $\mathcal X$, each invariant and
ergodic under the action, such that for every continuous $G$ on $\mathcal X$
\begin{equation}\label{qd:lawconv}
 \mathbb E\int_I\mathbf 1_{S_n}\,\Bigl|\langle G(\xi_n)\rangle-\int G\,d\mathbf P_E\Bigr|\,dE\longrightarrow0 .
\end{equation}
For each fixed stage $s$ there are continuous functions on $\mathcal X$ whose values at $\xi_n(x)$, for all large $n$ and all retained pairs, are
$\mathbf 1_{D_s}(x)$, $\mathsf a_s(x)$, $d_s(x)$ and $g_s(x,x+v)$, where $v$ runs through a fixed set of representatives of the torus. At a fixed stage, for retained pairs and uniformly in $n$, the numbers
$\sup|g_s(x,x+v)|^2$ are summable with weight $1+|v|^2$, and each ball of a certain radius $r_s$ meets $D_s$.
Finally, there are continuous functions $\mathsf W_s$, $\mathsf X_s$ on $\mathcal X$ such that for each $s$ and all large $n$, in
first mean,
\[
 \langle\mathbf 1_{D_s\setminus D_{M_n}}\rangle\le\delta_s,\qquad
 \langle|W-\mathsf W_s(\xi_n)|\rangle\le\delta_s,\qquad
 \langle|X^{(n)}-\mathsf X_s(\xi_n)|\rangle\le\delta_s .
\]
\item[(G6)] \emph{End.} For retained pairs $W$ vanishes off $D_{M_n}$, $|W|\le C$, $\Im W=d_{M_n}$, the inverse
$G=(H_n-E-T_nW)^{-1}$ exists and $g_{M_n}$ is its compression to $D_{M_n}$. Every directed path of $r$ steps that starts
outside $U_r$ meets $D_{M_n}$, where the steps are $e_1,2e_1,e_1\pm e_2,e_1\pm e_3$. For each $r$ and all large $n$ we have $\mathbb E|U_r|\le\pi_rN_n$.
\end{enumerate}
\end{definition}

The proof of Theorem~\ref{qd:main} consists of two independent parts.

\begin{theorem}\label{qd:exists}
For every compact $J\subset(-6,6)$ there are an open interval $I$ with $J\subset I\subset\overline I\subset(-6,6)$ and a number
$\sigma_0>0$ such that for every $0<\sigma<\sigma_0$ there is a good run at disorder $\sigma$ on $I$.
\end{theorem}

\begin{theorem}\label{qd:analytic}
Let $I$ be an open interval with $\overline I\subset(-6,6)$ and let $\sigma>0$. Suppose that there is a good run at
disorder $\sigma$ on $I$ and that almost surely the spectrum of $H_\sigma$ in $I$ is purely absolutely continuous. Then there is a
deterministic measurable $D:I\to(0,\infty)$, bounded outside a null set of $\nu_\sigma$, for which \eqref{qd:limit} holds for
every packet with energies in $I$ and every bounded continuous $\Phi$.
\end{theorem}

Together with \cite[Theorem 1.1]{qd:companion}, applied to $\overline I$, these theorems imply Theorem~\ref{qd:main}. We decrease
$\sigma_0$ if necessary. Theorem~\ref{qd:exists} is proved in the rest of this section, except for (G4), which is the subject of
Section~\ref{qd:sweep}, and the limit law in (G5), which is the subject of Section~\ref{qd:law}. Theorem~\ref{qd:analytic} is
proved in Sections~\ref{qd:hom} to~\ref{qd:time}.

\subsection{The deterministic properties}\label{qd:goodproof}

Take the sequence of horizons of Subsection~\ref{qd:order}. The coupling of the runs on one probability space
is fixed in Section~\ref{qd:law}. We renumber the stages such
that stage $0$ of the good run is stage $j_0$ of the construction. A pair is retained if the sample is not discarded and the
energy lies outside the finite exceptional set of the horizon. We put $W=r$ on the final active set, and
$\theta=\sigma^2$. In the following $a'>0$ is an exponent that may decrease a finite number of times. The numbers $e_j$ are
chosen of the form $C\rho^{\,j_0+j}$ with $\rho<1$. They dominate $Ct_{n,j_0+j}^{a'}$ for all $n$, since
$t_{n,j}\le C\beta^j$.

\emph{(G1)} holds with $\eta_0=1-\beta$, by construction and Proposition~\ref{qd:construction}, where $\beta$ is the number in Subsection~\ref{qd:order}(2). We have $L_n\ge T_n^{-20}$, and off the discarded
event only a finite set of energies is lost.

\emph{(G2).} The bounds for $\mathsf a$ and $d$ are the coordinate bounds of the companion paper. At least half of the sites are active
by \cite[(8)]{qd:companion}. The matrix $g$ is a compression to the active set of the inverse of a symmetric matrix whose only
nonreal diagonal entries are those on the active set, with imaginary part $-t\,\Im r_x$. This gives symmetry and Ward's identity. At a boundary $U=0$. On a coupled site this
means $g_{xx}=r_x/A_x$, and from $\Im(r/A)=(1+t|r|^2)\Im r/|A|^2$ we get $d_x\Im g_{xx}=(1+t|r_x|^2)p_x^2$. On an auxiliary site
$g_{xx}=r_x/\ell_x^2$ and $d_x\Im g_{xx}=p_x^2$. The number $p_x$ is not changed by coupled or auxiliary updates, changes by a factor
$1+O(t^{5000})$ at a conversion, and changes by $O(t^{a'})$ in a reset, by \cite[Lemma 6.1]{qd:companion}. The bound for $K_j$ is the next lemma.

\begin{lemma}\label{qd:Ksmall}
There are $a'>0$ and a constant $C$, depending on $\sigma$ but not on $n$, such that $\|K_j\|\le Ct_j^{a'}$ at every
stage boundary $j\ge1$ of every horizon of the sequence.
\end{lemma}

\begin{proof}
A diagonal unitary matrix on both sides does not change the norm, so we may use the kernel $K=h^{\circ2}$ of the companion paper. The
correction of the diagonal costs $O(t)$. By \cite[(5), (16)]{qd:companion} we have $\|(I+K)/2\|\le.9$ and $\|K\|\le1+Ct$. For a matrix $M$ with
$\|(I+M)/2\|\le\rho_1<1$ and a set $V$ of indices let $\mathcal T_V(M)=I-\operatorname{Schur}_V(I-M)$. For a vector $v$ on
$V^c$ let $u$ be its extension with $(Mu)_V=u_V$. Then $(Mu)_{V^c}=\mathcal T_V(M)v$ and
$\|u\|\le C_{\rho_1}\|v\|$. Subtracting $\|u_V\|^2$ from $\|Mu\|^2$ gives
\begin{equation}\label{qd:schurnorm}
 \|\mathcal T_V(M)\|^2\le1+C_{\rho_1}(\|M\|^2-1)_+,\qquad
 \|\mathcal T_V(M)\|\le\|M\|\ \text{ if }\ \|M\|\le1 .
\end{equation}
By \cite[(21)]{qd:companion} the kernel at the end of the sweep satisfies
$I-K_{\rm out}=\operatorname{Schur}_{\rm lost}(I-QD_cKD_cQ^{\mathsf T}-\mathcal R)$, where $Q$ is the isometry
$v\mapsto(\sqrt wv,\sqrt qv)$, $D_c$ is diagonal with $\|D_c\|\le1+O(t^{5000})$ and $\|D_c-1\|=O(\lambda)$, and $\|\mathcal R\|\le Ct^{a_*/2}$. For
$\mathcal R=0$ the elimination gives $qM(1-wM)^{-1}$ with $M=\mathcal T_V(D_cKD_c)$ for the set $V$ of lost sites, as in
\cite[Section 5.4]{qd:companion}. The term $\mathcal R$ costs $O(t^{a_*/2})$, since $\mathcal T_V$ is Lipschitz
on the ball $\|(I+M)/2\|\le\rho_1$. The resets and the clearing change $K$ by $O(t^{a'})$ in norm, by
\cite[Lemma 6.1 and Section 10]{qd:companion}, apart from a restriction to survivors.

In the first sweep $\|M\|\le1+Ct$ by \eqref{qd:schurnorm} and $\Re\langle v,Mv\rangle\le(2\rho_1-1)\|v\|^2$. Hence
\[
 \Bigl\|\frac{qM}{1-wM}\Bigr\|\le\frac{q(1+Ct)}{1-w(2\rho_1-1)},
\]
which is smaller than one by a fixed amount if $\sigma$ is small. From then on the norm stays below some $\rho_2<1$, and the same formulas give
\[
 \|K_{j+1}\|\le\frac{q\,\|K_j\|}{1-w\|K_j\|}+Ct_j^{a'} .
\]
The factor $q/(1-w\rho_2)$ is smaller than one, so the norms decay geometrically up to the error, with uniform constants. After a fixed number of
stages the factor $q/(1-w\|K_j\|)$ is at most $q^{1/2}$, and if $a'<\frac12$ summation of the geometric series gives $\|K_j\|\le Ct_j^{a'}$.
\end{proof}

\emph{(G3).} The bound \eqref{qd:broad} is the broad comparison in \cite[(5)]{qd:companion}, because $\sigma^2\le t_0\le4\sigma^2$. For
\eqref{qd:affine} we use \cite[(17)--(19)]{qd:companion}. At the end of a sweep the form on the surviving reserves is compared with the unperturbed
target \cite[(19)]{qd:companion}, which is
$q X_j(z)+w\sum_xM_x^{-1}|z_x|^2$ with $M_x=p_x^2(1+O(t))$. The relative error is $O(t^{a_*/2})$ in both directions. Sites that are
lost are taken into account by zero extension of the charge. The clearing changes the form by a relative error $O(t^{s/2})$ on the
survivors, by \cite[Section 10]{qd:companion}, and each reset by $O(t^{s/2}\log(2/t))$, where here $s=10^{-28}$ is the exponent of the companion paper.

\emph{(G5), the parts that do not concern the limit.} The kernels at a fixed stage decay exponentially,
$|g_{xy}|\le Ct^{-1}\exp(-c't\,d_{\mathrm T}(x,y))$ by \cite[Lemma 3.2]{qd:companion}, with
$d_{\mathrm T}(x,y)\ge\frac12\operatorname{dist}(x,y)-t^{-1.03}$ by \cite[(8)]{qd:companion}. A ball of terminal sites of radius $R$ contains a path with
$d_{\mathrm T}=0$ and length $R$, so $R\le2t^{-1.03}+1$. This gives the summable tails and the radius $r_s$. The fraction of sites
removed from stage $s$ on is at most $C\sum_{j\ge s}(t_j^{3\chi-3u}+t_j^{23-e_h})$ for every sample, by the packing bound in the proof of
\cite[Lemma 3.1]{qd:companion}. The sign of the report of a site changes after stage $s$ with probability at most $Ct_s/\lambda^2$, so we may take
for $\mathsf X_s$ the sign of the report at stage $s$. Now consider a site that is active at the end and whose sign does not change after stage $s$. It
is coupled at the end, by \cite[Proposition 11.1]{qd:companion}, and a conversion is never reversed. So it has never been converted. A
coupled update without change of sign moves $r_x$ by $O(t/\lambda)$, and a reset moves it by $O(t^{a'})$. These changes are summable over
the stages. The fraction of sites that are active at stage $s$ and either removed or changed in sign later is at most $C_\sigma t_s^{a'}$ in mean. Hence
$\langle|W-\mathbf 1_{D_s}r^{(s)}|\rangle\le C_\sigma t_s^{a'}$ in first mean, where $r^{(s)}$ is the parameter of stage $s$, and we take
$\mathsf W_s=\mathbf 1_{D_s}r^{(s)}$.

\emph{(G6).} At the end all terminal sites carry their true potential and all active sites are coupled at their last
report, by \cite[Proposition 11.1]{qd:companion}. The last report is the true value, and the damping is $T_nr$. The set $U_r$
consists of the sites $x$ at which the event $Y_{m,r}(x)$ of that proposition occurs. By \cite[(74)]{qd:companion} its density in mean is
at most $\mathbb P(\mathcal D_n)$ plus a constant times a negative power of $r$.

It remains to prove (G4) and the limit law \eqref{qd:lawconv}.

\section{One stage as a map of squared Green matrices}\label{qd:sweep}

In this section the horizon, a stage boundary and an energy $E$ are fixed. We write $t$ for the clock,
$q=1-w$ for the step, $N=L^3$, and we use the notation of Subsection~\ref{qd:notation} for the record $(D,\mathsf a,d,g)$ and
the kernels $F,B,C,K,B',C'$ at this boundary. A subscript $+$ denotes the same objects at the next boundary, whose clock is $qt$. Put
\[
 \mathsf T=q(1-wF)^{-1},\qquad \mathsf T'=q(1-wKV)^{-1}
\]
where $V$ is a diagonal matrix with $\|V\|\le1$. Property (G4) is a consequence of the following theorem.

\begin{theorem}\label{qd:sweepthm}
There is a number $a'>0$ with the following property. Let $q\in[1-w_0,1)$ and let a finite list of shapes be given. There is a constant $C$ such that
for all $\kappa\in[\frac{15}{16},1]$, all $\sigma<\sigma(q)$, all horizons as in Proposition~\ref{qd:construction} and all stages with $t^{a}\le\lambda$, where $a$ is the exponent of the companion paper, the
following holds for each $E\in I$ outside a finite set. There is a random variable $\mathcal X_E\ge0$, measurable in $(\omega,E)$, with
\[
 \mathbb E\,\mathcal X_E^2\le Ct^{2a'} ,
\]
such that at every sample that is not discarded before the next boundary the norms $\|\cdot\|_{\infty,2}$ of the matrices
\[
 F_+-\mathsf TF,\qquad B_+-\mathsf TB,\qquad C_+-(qC+wB^{\mathsf T}\mathsf TB)
\]
and of their transposes are at most $\mathcal X_E$. For real shapes there is a measurable diagonal matrix $V$ with $\|V\|\le1$ such that
\[
 B'_+-\mathsf T'B',\qquad C'_+-(qC'+wB'^{\mathsf T}V\mathsf T'B')
\]
and the transposes satisfy the same bound.
\end{theorem}

Two points of the statement are essential. The supremum over test functions is inside the expectation, so a test function
may depend on all randomness, also on that of later stages. And the bound is a mean bound for a normalized $\ell^2$ norm on the whole
torus. A bound with high probability in operator norm cannot hold, since on a long torus some tile fails. The law is never conditioned on the success of
the run. Success only restricts the samples at which the bound is claimed.

To obtain (G4), integrate over $E$ and use the Cauchy--Schwarz inequality. The matrices $V$ of the definition are
those of the theorem. The first stages with $t^a>\lambda$ are finitely many and are skipped by the choice of $j_0$ in Subsection~\ref{qd:order}.

\subsection{Records of a sweep}

A slot of the sweep carries a site $x$. If $x$ is terminal nothing happens. Otherwise the inverse changes by a matrix of finite rank supported near $x$. Let $Z$ be the set of
sites installed in this step, which is empty for an ordinary update. On the full inverse we have, by \cite[Section 7]{qd:companion},
\begin{equation}\label{qd:slot}
 G^{\rm new}=G-\sum_{y,z}\beta_{yz}\,G_{:y}G_{z:}
\end{equation}
with $\beta$ supported on $\{(x,x)\}$ or on $Z\times Z$. In this section we use physical units, $h=\sqrt t\,g$ and $c_{yz}=\beta_{yz}/\sqrt t$, so that
$h^{\rm new}=h-\sum c_{yz}h_{:y}h_{z:}$ on surviving sites. The coefficient of the hypothetical single update of $x$, without any removal, is
$c_x=A_x\gamma_x/\sqrt t$ with $\gamma$ from \cite[(27)]{qd:companion}.

Let $\mathcal U_0$ be the matrix with the following rows: for each active site $i$ at the start a \emph{bit} row $e_i$ and a
\emph{reserve} row $e_i$, and all measurement rows. Put $\mathcal H=\mathcal U_0h\,\mathcal U_0^{\mathsf T}$, and let $M$ be the entrywise square
$|\mathcal H|^{\circ2}$ in the first case of the theorem and $\mathcal H^{\circ2}$ in the second. Let $M_k$ be this matrix before the slot $k$, restricted to the set
$\mathcal S_k$ of live indices. A step with site $x$ removes the bit of $x$ from the live set, and with each installed site its bit, its reserve
and the measurement rows that contain it. Put
\[
 \theta_x=w|A_x|^2\quad\text{or}\quad\theta_x=wA_x^2
\]
in the two cases, with $A_x$ taken at the visit, after a possible conversion. Define the \emph{record} $\mathcal J_k$, a matrix on $\mathcal S_{k+1}$, by
\begin{equation}\label{qd:record}
 M_{k+1}=\mathbf 1_{\mathcal S_{k+1}}\Bigl(M_k+(M_k)_{:x}\frac{\theta_x}{1-\theta_x(M_k)_{xx}}(M_k)_{x:}\Bigr)\mathbf 1_{\mathcal S_{k+1}}+\mathcal J_k ,
\end{equation}
where the pivot index $x$ is its bit, and with no pivot term if $x$ is terminal. An exploration that alone would have more than $B$ centers causes a count alarm and has no numerical action \cite[Section 7]{qd:companion}. For such an outcome we put $\beta=0$ and remove only the bit of $x$, so that the
record is the restriction of minus the pivot term. This outcome does not occur in a committed trial, but it is needed for the means below. We have $|M_{xx}|\le Ct$, so the denominator is close to one. This is a definition. It involves no
approximation. Let $\mathcal J=\sum_k\mathcal J_k$ be the sum over all committed slots of the sweep.

\subsection{Exact elimination}

Let $v$ be a function on the final live set. It may depend on the whole sample. Define $u$ on all indices by $u=v$ on the final live set, $u=0$ on indices that are lost without
being a pivot, and, going backwards in time, at a pivot
\begin{equation}\label{qd:back}
 \bigl(1-\theta_x(M_k)_{xx}\bigr)u_x=\theta_x\sum_{l\in\mathcal S_{k+1}}(M_k)_{xl}u_l .
\end{equation}

\begin{lemma}\label{qd:elim}
With $n$ the last slot we have $(M_nv)_i=((M_0+\mathcal J)u)_i$ for all final live indices $i$, and
$u_x=\theta_x((M_0+\mathcal J)u)_x$ at every pivot $x$.
\end{lemma}

\begin{proof}
Let $u^{(k)}$ be the restriction of $u$ to $\mathcal S_k$. By \eqref{qd:record} and \eqref{qd:back}, for $i\in\mathcal S_{k+1}$,
\[
 (M_{k+1}u^{(k+1)})_i=(M_ku^{(k+1)})_i+(M_k)_{ix}u_x+(\mathcal J_ku)_i=(M_ku^{(k)})_i+(\mathcal J_ku)_i ,
\]
since $u=0$ at the other lost indices. Iterate this. A record has a zero row at each index that is no longer live after its slot, so in the row of
a pivot the sum over all slots equals the sum over the earlier ones, and \eqref{qd:back} says $u_x=\theta_x(M_ku^{(k)})_x$.
\end{proof}

The lemma is an identity for each sample. No inverse of a matrix that contains $\mathcal J$ occurs.

\begin{lemma}\label{qd:extbound}
If $|v|\le1$ then $|u|\le C$. In addition let $v$ be supported on reserve and measurement rows that survive the whole stage, and let
$\tilde u$ be the solution on the bits of all sites of $D$ of
\begin{equation}\label{qd:ideal}
 \tilde u=\widetilde\Theta(M_{XX}\tilde u+M_{XY}v),\qquad M=M_0,
\end{equation}
where $X$ is the set of bits, $Y$ the set of other indices, and $\widetilde\Theta=w\mathsf a^2$ or $w\mathsf a^2V$ with the modulus at the start of the stage, $V_x=A_x^2/|A_x|^2$ at
pivots and $V=0$ elsewhere. Then
\begin{equation}\label{qd:defect}
 N^{-1/2}\|u-\tilde u\|\le C\Bigl(N^{-1/2}\|\mathcal Ju\|+\bigl(|D\setminus D_+|/N\bigr)^{1/2}+t^{100}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
By Ward's identity before the slot of $x$,
$\Im g_{xx}=\sum_lt\,m_l\,\Im r_l|g_{xl}|^2$ with masses $m_l\ge q$. The defect bound $|U_x|\le Ct^{a_*}$ and the identity for $\Im(r/A)$ give
$|A_x|^2\Im g_{xx}=(1+O(t^{a_*}))\Im r_x$. Hence, with $\rho=\frac wq(1+Ct^{a_*})\le\frac12$,
\[
 |\theta_x|\sum_{l\in X\cap\mathcal S_k}|(M_k)_{xl}|\,\Im r_l\le\rho\,\Im r_x .
\]
The sum of $|(M_k)_{xl}|$ over $l\in Y$ is at most $C$ by the bound for rows. We show $|u_x|\le b\,\Im r_x$ on bits for a suitable constant
$b$, by backwards induction. By \eqref{qd:back}
\[
 |1-\theta_xM_{xx}||u_x|\le b(\rho\Im r_x-|\theta_xM_{xx}|\Im r_x)+C\Im r_x\le b\,\Im r_x(1-|\theta_xM_{xx}|)
\]
if $b(1-\rho)\ge C$. This proves the first claim.

For the second, conjugate $\widetilde\Theta M_{XX}$ by $\operatorname{diag}(\mathsf a)$. Its entries are then bounded by those of $wF$. The matrix $F$ is symmetric and
$Fp=(1+O(t^{a_*}))p$ by the same Ward identity at the start. The Schur test with weight $p$ gives $\|wF\|\le w(1+Ct^{a_*})<1$. So $\tilde u$ exists. The difference
$y=\tilde u-u$ satisfies $y=\widetilde\Theta M_{XX}y+z$, where $z$ equals $-\theta_x(\mathcal Ju)_x$ at pivots, up to terms with $\theta_x-\widetilde\Theta_x=O(t^{100})$ from conversions,
and is bounded on the sites of $D$ that are removed before their visit.
\end{proof}

Insert $\tilde u$ for $u$ in the first identity of Lemma~\ref{qd:elim}. Since $M_0$ has bounded absolute row and column sums, the error in normalized $\ell^2$ is again bounded by
the right side of \eqref{qd:defect}. On rows in $Y$ we obtain the kernel
\[
 M_{YY}+M_{YX}(1-\widetilde\Theta M_{XX})^{-1}\widetilde\Theta M_{XY} .
\]
Multiply the reserve rows and columns by $\mathsf a$ and everything by $q$, which accounts for the new clock. In the first case the blocks become
\[
 q\bigl(F+F(1-wF)^{-1}wF\bigr)=\mathsf TF,\qquad\mathsf TB,\qquad qC+wB^{\mathsf T}\mathsf TB .
\]
In the second case the identity
$\mathsf a^{-1}(1-w\mathsf a^2VM_{XX})^{-1}w\mathsf a^2V\mathsf a^{-1}=wV(1-wKV)^{-1}$ gives the blocks $\mathsf T'B'$ and $qC'+wB'^{\mathsf T}V\mathsf T'B'$. All stacked matrices are symmetric, so the
statements about transposes are contained in those for the other off-diagonal block.

Two corrections remain. First, $F_+,B_+,C_+$ vanish in rows and columns of sites removed during the stage. Their density is at most a positive power of $t$
by the proof of \cite[Lemma 3.1]{qd:companion}. The kernels $F$, $B$, $C$ and $\mathsf T$ and their transposes map bounded functions to bounded functions, with uniform bounds. For $F$ and $\mathsf T$ this follows from $Fp=(1+O(t^{a_*}))p$, and in the second case the entries of $K,B',C'$ are bounded in modulus by those of
$F,B,C$. So this costs a power of $t$ in $\|\cdot\|_{\infty,2}$. Second, the resets and the clearing after the sweep change $g$ on survivors such that
\[
 \sqrt t\,\|(g_+-g^{\rm end})_{i,D_+}\|_2\le Ct^{a'},\qquad\bigl||A_i^+|-\mathsf a_i\bigr|\le Ct^{a'} ,
\]
by \cite[Lemma 6.1 and (72)]{qd:companion}. The difference of squares $\bigl||g_+|^2-|g^{\rm end}|^2\bigr|$ then has
row sums $O(t^{a'-1})$, by the Cauchy--Schwarz inequality, and by symmetry the same holds for columns. For the sweep itself the change of
$|A_i|$ on a survivor is $O(t/\lambda)$ without reversal, and $O(t^{100})$ at a conversion.

We conclude that Theorem~\ref{qd:sweepthm} follows if we show
\begin{equation}\label{qd:Jgoal}
 \mathbb E\Bigl[\mathbf 1_{\rm ok}\sup_{|u|\le C}N^{-1}\|\mathcal Ju\|^2\Bigr]\le Ct^{2a'} ,
\end{equation}
where $\mathbf 1_{\rm ok}$ is the indicator of samples not discarded before the next boundary.

\subsection{Size, square sum and mean of a record}\label{qd:recsize}

Consider a slot of the \emph{first} trial of a tile whose prestate satisfies the global prestate bounds \cite[(26)]{qd:companion}, with the constants stated there, and all inner bounds of the trial. Such a prestate is called \emph{good}. In this subsection the constants may depend on the list of shapes.
Each row of $\mathcal U_0$ has at most two entries and each site occurs in boundedly many rows. The bounds of the companion paper for $h$ therefore hold for the stack:
\[
 |\mathcal H_{il}|\le Ct^{1/2},\quad\sum_l|\mathcal H_{il}|^2\le C,\quad\sum_l|\mathcal H_{il}|^4\le CH,\quad\|\mathcal H\|\le Ct^{-1/2},\quad H=t^{1+\delta}.
\]

\begin{lemma}\label{qd:mult}
Let $v$ be a vector on the indices with $\sum_l|v_l|^4\le CH$. Then $\|\operatorname{diag}(v)\mathcal H\|\le\beta_1$ with $\beta_1=C't^{\delta/4}$. This applies to each row and each column of $\mathcal H$, and to its shift by a fixed displacement.
\end{lemma}

\begin{proof}
First let $v$ be a vector on the sites. By Ward's identity $hh^*\le C\Im g$. The kernel $|v_i||g_{il}||v_l|$ has norm at most $\sup_i\sum_l|g_{il}||v_l|^2\le\sup_i\|g_{i:}\|_2(\sum|v_l|^4)^{1/2}$ by
the Schur test with weight $|v|$. Since $\|g_{i:}\|_2\le Ct^{-1/2}$, we get
$\|\operatorname{diag}(v)h\|^2\le Ct^{-1/2}(\sum|v|^4)^{1/2}\le C't^{\delta/2}$. The general case follows by splitting $v$ and the rows of $\mathcal H$ into boundedly many parts.
\end{proof}

Insert \eqref{qd:slot} in \eqref{qd:record}. In the first case, before the restriction to survivors,
\begin{equation}\label{qd:recexp}
 \begin{aligned}
 (\mathcal J_k)_{il}={}&-2\Re\sum_{y,z}c_{yz}\mathcal H_{iy}\mathcal H_{zl}\overline{\mathcal H_{il}}
 +\sum c_{yz}\overline{c_{y'z'}}\,\mathcal H_{iy}\overline{\mathcal H_{iy'}}\mathcal H_{zl}\overline{\mathcal H_{z'l}}\\
 &-\frac{\theta_x}{1-\theta_xM_{xx}}M_{ix}M_{xl} .
 \end{aligned}
\end{equation}
In the second case the conjugations are omitted. Let $N_0\le Ct^{-3u}$ be a bound for the number of sites that can be affected by one slot.

\begin{lemma}\label{qd:recbounds}
At a good prestate there are $\epsilon_1>\epsilon_2>0$, depending only on the exponents, such that for small $t$:
\begin{enumerate}
\item $\|\mathcal J_k\|\le t^{\epsilon_1}$ for every slot and every outcome;
\item $\sum_x\mathbb E_x(\|\mathcal J_xf\|^2+\|\mathcal J_x^*f\|^2)\le t^{\epsilon_1}\|f\|^2$ for all vectors $f$, where $x$ runs through any set of possible slots, $\mathcal J_x$ is the record
if $x$ is next, and $\mathbb E_x$ is the expectation over the replies at $x$;
\item $\|\sum_x\mathbb E_x\mathcal J_x\|\le t^{\epsilon_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the coefficient bounds \cite[(28), (30)]{qd:companion}. In the present units they read
\begin{equation}\label{qd:coef}
 \begin{gathered}
 |c_{yz}|\le Ct^{-1/2},\qquad|\mathbb E_xc_x|\le Ct^{1/2+a_*},\\
 \bigl|\mathbb E_x|c_x|^2-w|A_x|^2\bigr|+\bigl|\mathbb E_xc_x^2-wA_x^2\bigr|\le Ct^{a_*},
 \end{gathered}
\end{equation}
and the differences between the actual and the single coefficients satisfy
$\mathbb E_x|\varepsilon|+\mathbb E_x|\varepsilon|^2\le CN_0^6t^{1-4a}$, with $\mathbb E_x|\varepsilon^{(2)}|\le CN_0^6t^{1/2-4a}$ and $\mathbb E_x|\varepsilon^{(2)}|^2\le CN_0^6t^{-4a}$ for products of two coefficients.

(i) The matrix $\mathcal H_{iy}\mathcal H_{zl}\overline{\mathcal H_{il}}$ equals $\operatorname{diag}(\mathcal H_{:y})\overline{\mathcal H}\operatorname{diag}(\mathcal H_{z:})$ and has norm at most
$C\beta_1t^{1/2}$. A quadratic term has rank one and norm at most $CH$ by the Cauchy--Schwarz inequality. With at most $N_0^4$ terms and $|c|\le Ct^{-1/2}$ the total is at most $CN_0^4t^{\delta/4}$.
Restriction does not increase the norm. For an outcome without numerical action only the pivot term is present.

(ii) For fixed displacements of $y,z$ from $x$ the map $x\mapsto z$ is injective, and
\[
 \sum_x\sum_i|\mathcal H_{iy}|^2\Bigl|\sum_l\mathcal H_{zl}\overline{\mathcal H_{il}}f_l\Bigr|^2\le\beta_1^2\sum_i\sum_l|\mathcal H_{il}|^2|f_l|^2\le C\beta_1^2\|f\|^2 ,
\]
by Lemma~\ref{qd:mult} applied to the vector $\overline{\mathcal H_{i:}}f$ for each $i$. The quadratic terms contribute at most
$CH\sum_x(\sum_l|\mathcal H_{yl}||\mathcal H_{zl}||f_l|)^2\le CH\|f\|^2$ by the Schur test. Multiply by the second moments of the coefficients, which are $O(1)$ for one coefficient and $O(t^{-1})$ for products, and by
the number of displacements. For a restriction of the input replace $f$ by $f-\mathbf 1_{\rm lost}f$. The lost set of the slot $x$ lies in a fixed set of at most $CN_0$ indices near $x$, and each index is in at most $CN_0$ of these sets, so (i)
bounds the additional term by $CN_0t^{2\epsilon_1}\|f\|^2$ before relabeling $\epsilon_1$. The adjoint is treated in the same way.

(iii) First take the hypothetical single updates without restriction. The linear terms sum to the entrywise product of $\overline{\mathcal H}$ with $\mathcal H\mathcal Z\mathcal H$, where
$\mathcal Z=\operatorname{diag}(\mathbb E_xc_x)$ on bits. Its absolute row sums are at most $\|\mathcal H_{i:}\|_2^2\|\mathcal Z\|\|\mathcal H\|\le Ct^{a_*}$, and the same holds for columns. In the quadratic terms the
pivot weight $\theta_x$ cancels $\mathbb E_x|c_x|^2$, respectively $\mathbb E_xc_x^2$, up to $O(t^{a_*})$, and $\sum_x|M_{ix}||M_{xl}|$ has bounded row and column sums. This cancellation is the reason for the choice of
$\theta_x$. No power of $N_0$ occurs in these two bounds, and none could be afforded, since $a_*<u$.

The corrections of the coefficients have small means by \eqref{qd:coef} and the text after it. They cost $CN_0^8t^{1/2-4a}$ in the linear and $CN_0^{10}t^{1/2-4a}$ in the quadratic terms, by the same row sums. The removal of the bit of $x$ costs $O(t)$. All other
restrictions occur on a cascade, which has probability $O(t^{1-2a})$. The outcomes without numerical action are among these. On this event $\mathbb E_x(\mathbf 1|c|)\le Ct^{1/2-2a}$ and $\mathbb E_x(\mathbf 1|c|^2)\le Ct^{-2a}$. For a lost row $i$ near $x$ the sums
$\sum_x\sum_l|\mathcal H_{ix}\mathcal H_{xl}\mathcal H_{il}|\le CN_0t^{1/2}$ and $\sum_x\sum_l|M_{ix}M_{xl}|\le CN_0t$ gain the missing powers. The total is $CN_0^{20}t^{1-2a}$.
\end{proof}

For any slot of any committed trial, good or not, there is the crude bound
\begin{equation}\label{qd:crude}
 \|\mathcal J_k\|\le C .
\end{equation}
Indeed $\mathcal J_k$ is by \eqref{qd:record} a combination of $M_{k+1}$, $M_k$ and a product of a column and a row of $M_k$, and the row sums of these matrices are bounded
as long as the bounds of the outer tests hold. These hold at every prefix of a committed trial.

\subsection{Probability}

Fix a tile and the history before it. Run its first trial freely. Let $\mathcal J_k^\circ$ be the record of the slot $k$, compressed to a cube $Q$ around the tile that contains all sites within $t^{-5}$ of a possible change and has at most $Ct^{-40}$ sites, if the prestate of the
slot is good and no count alarm has occurred in an earlier slot, and zero otherwise. Whether this is the case is known before the slot is drawn. Hence the cut is predictable, and the record of the slot that causes the first violation is included. Given the
history and the first $k$ slots the next slot is uniform among the $n-k$ remaining ones, and as long as no count alarm has occurred the replies have their product law. After an exploration without numerical action this would fail, since its sites have been read and are still active. By Lemma~\ref{qd:recbounds} the conditional mean of $\mathcal J_k^\circ$ has norm at most $t^{\epsilon_2}/(n-k)$, and
the conditional second moments in the matrix sense are at most $t^{\epsilon_1}/(n-k)$. The sum of $1/(n-k)$ is $O(\log(2/t))$. The matrix Freedman inequality \cite[Lemma 2.1]{qd:companion}, a consequence of \cite{qd:tropp}, gives
\begin{equation}\label{qd:tilefreed}
 \mathbb P\Bigl(\Bigl\|\sum_k\mathcal J_k^\circ\Bigr\|>t^{\epsilon_2/2}\Bigm|\text{history}\Bigr)\le t^{200}
\end{equation}
for small $t$. No conditioning on acceptance or on later events occurs.

Let $\operatorname{bad}$ be the event that the first trial has a count alarm, or fails an inner numerical test at the energy $E$, or that the event in \eqref{qd:tilefreed} occurs. Its probability is at most $Ct^{100}$, by
\cite[Proposition 7.1]{qd:companion} and the count of nearby reversals in \cite[Section 11]{qd:companion}. The decision of the algorithm is made at the representative energy of a cell. On samples that are not discarded before the next boundary the global prestate bounds hold at $E$ at the start of the trial. For such a sample, if the first trial is rejected there, or if a
prestate is not good at $E$, then a count alarm or a failure of an inner test at $E$ has occurred, by Lemma~\ref{qd:indtile} and the comparison in \cite[Section 8]{qd:companion}. So off the event $\operatorname{bad}$ the first trial is committed, all its prestates are good, and the committed record
$\mathcal J_{\rm tile}$, compressed to $Q$, has norm at most $t^{\epsilon_2/2}$. On $\operatorname{bad}$ the committed trial may be a retry, or a first trial that was accepted in spite of a violation of an inner bound. Then we use only \eqref{qd:crude} and the number $O(t^{-20})$ of slots. A retry has no
law that we could use, and none is needed. Together,
\[
 \mathbb E\bigl[\mathbf 1_{\rm ok}\|\mathbf 1_Q\mathcal J_{\rm tile}\mathbf 1_Q\|^2\bigr]\le t^{\epsilon_2}+Ct^{100-40}\le2t^{\epsilon_2}.
\]

Outside $Q\times Q$ the record of a tile is negligible. In \eqref{qd:recexp} the sites $y,z,x$ are near the tile, and $|\beta_{yz}|\le C$ by the bounds for a committed trial. If $i\notin Q$, every term contains one of the factors $\mathcal H_{iy}$, $\mathcal H_{ix}$, and by
\cite[Lemma 3.2]{qd:companion} these are at most $\exp(-t^{-3})$, with an additional exponential decay in the distance. The same holds for $l\notin Q$. Summation over the $O(t^{-20})$ slots does not change this.

\begin{proof}[Conclusion of the proof of Theorem~\ref{qd:sweepthm}]
The cubes $Q$ have bounded overlap for each color and there are boundedly many colors. So for $|u|\le C$, by the Cauchy--Schwarz inequality over the boundedly many cubes that contain a given row,
\[
 N^{-1}\|\mathcal Ju\|^2\le CN^{-1}\sum_{\rm tiles}\|\mathbf 1_Q\mathcal J_{\rm tile}\mathbf 1_Qu\|^2+Ct^{100}\le CN^{-1}\sum_{\rm tiles}|Q|\,\|\mathbf 1_Q\mathcal J_{\rm tile}\mathbf 1_Q\|^2+Ct^{100} .
\]
The right side does not contain $u$ and therefore bounds the supremum. Its mean on the event ``ok'' is at most $Ct^{\epsilon_2}$, since $\sum|Q|\le CN$. This is \eqref{qd:Jgoal}. There is no union over tiles, so the volume does not enter.

The constants of the companion paper do not depend on $\kappa$. The thresholds in $t$ may depend on the shapes. At the finitely many stages above such a threshold all kernels are bounded, and we increase $C$. For fixed horizon the probability space
carries finitely many histories up to continuous uniform variables, and for each history the exact records are continuous functions of $E$ off finitely many points. The least number $\mathcal X_E$ for which the bounds of the theorem hold is therefore measurable. In the
second case one takes the minimum over the finitely many diagonal matrices $V$ with values in $\{0,1,A_x^2/|A_x|^2\}$.
\end{proof}

\begin{remark}
The kernel with measurement rows is motivated by \cite[Section 3]{qd:goel}. The elimination in Lemma~\ref{qd:elim}, in which the test function is transported and not the
matrix, is what makes it possible to use a mean square bound and test functions that depend on the future.
\end{remark}

\section{The law of the environment}\label{qd:law}

In this section we prove \eqref{qd:lawconv}. For a fixed stage the data around a random site must have a limit law along the whole
sequence of horizons, and this law must be ergodic. The difficulty is not probabilistic. The construction makes decisions, and it compares numbers that depend on the
horizon. If the two sides of a comparison have the same limit, the decision need not converge. The rules of Section~\ref{qd:input} and
the order of choices in Subsection~\ref{qd:order} are made such that this does not happen.

Throughout, $\sigma$ is fixed. A horizon is a triple $(q,m,L)$, and \emph{eventually} means: for all admissible horizons with $q$ close to $q_*$ and
$m,L$ sufficiently large. No property of a particular sequence is used.

\subsection{All horizons on one probability space}

A report starts at $a=0$ and has modulus $\lambda\sqrt{1-q^n}$ at stage $n$. Its sign is fair at stage 1, and between the stages $n$ and $n+1$ it flips with probability
\[
 p_n(q)=\frac12\Bigl(1-\sqrt{\frac{1-q^n}{1-q^{n+1}}}\Bigr)\le\frac12\cdot\frac{q^n(1-q)}{1-q^{n+1}}\le\frac12q^n ,
\]
independently of the past. We used $1-\sqrt{1-y}\le y$. This probability does not depend on $m$. On $\mathbb Z^3$ take independent fair signs $\eta_x$, independent uniform variables
$\mathsf U_{x,n}\in[0,1]$, and independent private seeds for the permutations and auxiliary signs. The private seeds take values in finite sets. For each site, each stage and each possible size of a tile we take a separate independent
seed, and a horizon uses those that belong to its own sizes. In a horizon with step $q$ let the true sign at $x$ be $\eta_x$ and let the flip $n$ at $x$
occur if $\mathsf U_{x,n}<p_n(q)$. The torus of side $L$ takes its input from a fixed cube of side $L$. This gives the correct law for each horizon.

\begin{lemma}\label{qd:flips}
Almost surely the following holds at every site. There are only finitely many $n$ at which a flip occurs for some $q$ near $q_*$, and for $q$ sufficiently close to $q_*$ the set of flips is that of $q_*$.
Consequently the sign of the report at each stage is eventually constant.
\end{lemma}

\begin{proof}
Let $q_*<q'<1$. Since $\sum_np_n(q)\le\sum\frac12q'^n<\infty$ uniformly in $q\le q'$, almost surely $\mathsf U_{x,n}\ge\frac12q'^n$ for all but finitely many $n$. For the other $n$
we have $\mathsf U_{x,n}\ne p_n(q_*)$ almost surely, and $p_n$ is continuous. The sign at stage $j$ is $\eta_x$ times the parity of the flips from $j$ on.
\end{proof}

\subsection{Sizes}

The construction contains integer sizes of the form $\lceil\varrho(t_s)\rceil$, $\lfloor\varrho(t_s)\rfloor$ or a power of two next to $\varrho(t_s)$, where $\varrho$ is a nonconstant product of a constant, a power of $t_s$ and a power of
$\log(1/t_s)$. It also contains comparisons of clocks with $\lambda$ or with an integer count. As $m\to\infty$ and $q\to q_*$ we have $t_s\to\sigma^2q_*^s$ and $\lambda\to\sigma$. For $s\ge1$ a size can fail to be eventually constant only if
$\varrho(\sigma^2q_*^s)$ is an integer or a power of two. This excludes countably many $q_*$. At $s=0$ the clock $t_0=\sigma^2/(1-q^m)$ decreases to
$\sigma^2$ and sizes are eventually constant in any case. We choose $q_*$ outside these countably many values, for all stages and all sizes. The scheduled clearings end at a
stage that tends to infinity with $m$. So at each fixed stage a clearing takes place eventually.

\subsection{Decisions}

From now on fix a \emph{pattern}: the position of a root modulo the periods of the grids up to some stage and, in a finite window, the true signs, the signs of the reports at the stages up to this one, and the private seeds of these stages. There are countably many patterns, since the seeds are discrete. For a fixed pattern the construction around the root is a deterministic
function of $(q,m,L)$, $\kappa$ and $E$. Let $\mathcal E\subset I$ be the countable set of numbers that divide $I$ in a dyadic rational ratio, including the endpoints of $I$.

\begin{definition}\label{qd:tame}
A discrete quantity is \emph{stable} if for all $\kappa$ outside a countable set it is eventually constant. A real or complex quantity, or a finite collection of them, is
\emph{tame} if for all $\kappa$ outside a countable set it converges, and if there is one countable set, not depending on $\kappa$, that contains the limits for all these $\kappa$.
\end{definition}

The last clause is what makes a single factor $\kappa$ sufficient for all tests.

\begin{lemma}\label{qd:decide}
\begin{enumerate}
\item A function of finitely many tame quantities is tame if it is continuous at the possible limits. A stable choice between countably many tame quantities is tame. Finite combinations of stable answers, and the first index with a stable
property in a finite list, are stable.
\item Let $x,y$ be tame and let the limits of $y$ be positive. The answers to $x\le\kappa y$ and to $x\le y/\kappa$ are stable.
\item Let a matrix $M$ of fixed size be tame. If $M^{-1}$ exists and is bounded along the family, then $M^{-1}$ is tame. If $y$ is as in \textup{(ii)}, then the answer to $\|M^{-1}\|\le y/\kappa$ is stable, without any assumption on $M$,
where the norm of the inverse of a singular matrix is infinite.
\item Let $f$ be a family of continuous functions of $E$ on a fixed closed interval with endpoints in $\mathcal E$ that converges uniformly, for all but countably many $\kappa$, with limits in a countable set of functions. Then
the maximum, the minimum and the oscillation of $f$ on the interval are tame. Suppose that a property of closed subintervals is a comparison as in \textup{(ii)} of such quantities and passes to closed subintervals, and that it holds in the limit for all short intervals.
Then the greedy cells of Lemma~\ref{qd:greedy} for this property are stable, and their endpoints are in $\mathcal E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is clear. (ii) Let $\mathcal V$ be a countable set containing all limits of $x$ and $y$. If the limits $\hat x,\hat y$ for a given $\kappa$ satisfy $\hat x\ne\kappa\hat y$, the answer is eventually constant. The exceptions satisfy
$\kappa=\hat x/\hat y$ with $\hat x,\hat y\in\mathcal V$ and are countably many. The second test is the same with $\kappa^{-1}$. (iii) If $M\to\hat M$ and $\|M^{-1}\|\le C$ then $\hat M$ is invertible, and inversion is continuous there. The test reads
$\kappa\le y\,\sigma_{\min}(M)$ with the smallest singular value $\sigma_{\min}$, which is a continuous function of $M$ on all matrices. A tie determines $\kappa$ up to a countable set.

(iv) The first assertion is clear, since there are countably many limits. For each dyadic subinterval the answer is stable by (ii). There are countably many of them, so outside a countable set of $\kappa$ there is no tie in the limit in any dyadic subinterval. The limit functions are
uniformly continuous, so there is a least $n$ for which all $2^n$ parts have the property in the limit. For smaller $n$ some part eventually fails, and for this $n$ all parts eventually have the property. The joining of parts uses finitely many further answers.
\end{proof}

By the last assertion no value stored by the construction depends on $\kappa$ except through a choice between countably many values. This is the reason for the rule, stated in Section~\ref{qd:input}, that $\kappa$ occurs in answers only.

\subsection{Propagation through the layers}

At each site the construction has, after each of its layers, a finite partition of $I$ into cells. On each cell it stores discrete data, namely the status of the site, its saved sign, whether it is pending, its mass, and real data, namely $a_x$, $\ell_x$ and the stored value of $r_x$. The layers
of a stage are the colors of the sweep, the first reset, the clearing and the second reset.

\begin{proposition}\label{qd:layers}
For each layer the following holds in every finite window. The partition is stable with endpoints in $\mathcal E$. On each of its cells the discrete data are stable and the real data are tame.
\end{proposition}

\begin{proof}
We use induction over the layers. Data after a layer at a site depend on the data before the layer in a ball whose radius is an integer size of the type considered above. So the radius is eventually constant.

\emph{The start.} The number of parts in (R5) is stable by Lemma~\ref{qd:decide}(ii), since $t_0\to\sigma^2$. On a part with midpoint $e\in\mathcal E$ the stored value is the solution of
\cite[(10)]{qd:companion}, an equation with a sum over the frequencies of the torus. For parameters in a compact subset of the upper half-plane this sum differs from the corresponding integral by $O(1/L)$. The solution is unique and
stable there, so it converges as $L\to\infty$ and $t_0\to\sigma^2$, to a limit that depends on $e$ only.

\emph{Existence of inverses in the limit.} Let $j_*$ be the last stage with a clearing, as in Appendix~\ref{qd:induction}. A fixed stage lies before $j_*$ for long horizons, since $j_*\to\infty$. Up to $j_*$ the induction of the appendix holds for all assignments. So the inputs are legal for every pattern, no default output occurs, and
the bounds used below have constants that do not depend on the horizon. All matrices to be inverted in the layers are of one of two kinds. In the first kind the matrix is a cut of $-\operatorname{Adj}+\operatorname{diag}(y)-E$ with $-\Im y\ge ct_s$ on active sites, real $y$ on
terminal sites, and the metric condition on the position of the terminal sites in \cite[Lemma 3.2]{qd:companion}. These conditions are closed conditions on real data together with conditions on the discrete data, so they hold in the limit too. By \cite[Lemma 3.2]{qd:companion} the limit matrix is
invertible at every real energy. Its inverse is continuous in $E$, and the convergence is uniform on closed intervals by compactness. This covers the initial matrix of a clearing trial and its updates, by \cite[(52)]{qd:companion}. The second kind are matrices for which a bound of the inverse is part of a test
passed before, or is a consequence of such tests with a constant that does not depend on the horizon. For these use Lemma~\ref{qd:decide}(iii).

\emph{A tile of the sweep.} The input cell of the tile is an intersection of finitely many stable cells with endpoints in $\mathcal E$, refined by the cuts (R4). These are greedy cells for the oscillation of the entries of a cut inverse of the first kind, with the tame positive
bound $\varepsilon$. By Lemma~\ref{qd:decide}(iv) the cuts are stable. The representative $e$ is the midpoint, so it is eventually a fixed element of $\mathcal E$. We run the first trial at $e$. The order of the sites, the auxiliary signs and the new reports are stable, and the new real parameters are continuous functions of the old ones and of the clocks.
Consider the slots in their order. At a slot the divisor test is an upper bound for the inverse of a matrix, which is stable by Lemma~\ref{qd:decide}(iii). If it is passed, the current inverse is tame. The other tested quantities are then continuous functions of tame quantities: they are built from the entries of $h$,
the square roots of $A_x$, whose real parts are at least $\frac12$, the inverses of blocks bounded by the tests before, and the norms \cite[(12)]{qd:companion}, which depend on finitely many sites and not on $L$. By (R3) these tests have the form of
Lemma~\ref{qd:decide}(ii). After the first failed test nothing more is asked. So the answer to the question whether the first trial is accepted is stable. Count alarms are discrete. The retry is the first admissible one in a finite list, and admissibility is stable by the same argument. Hence the new data are as claimed.

\emph{A reset.} The stored reset is a fixed number of iterations of a map which is composed of cut inverses of the first kind and of algebraic operations. The number of iterations and the size of the cuts are sizes of the type considered above. The cuts are treated as before.

\emph{The clearing.} The rules are discussed in the order of their use in Subsection~\ref{qd:indheat}. The pending components in the window, their size, their neighborhoods and the acting site are functions of discrete data. The initial cells (R6) are greedy cells for a comparison of tame quantities. Consider the state of a trial on a cell. The scores $m_i$ are continuous functions of the inverse and of the parameters $(b,\tau)$,
also at $b=0$, since $\alpha=\rho\tau>0$ and the matrix $P$ in \cite[(54)]{qd:companion} is injective, in the limit too: it consists of columns of an invertible matrix, multiplied by positive weights. The set of hot sites is stable by Lemma~\ref{qd:decide}(ii), as $\ell$ is tame. For a move of $b$ consider the points $(\varrho^kb,\tau)$, $k\ge1$, and $(0,\tau)$. There are countably many, so we can exclude ties in the limit at all of them. The scores increase when $b$ decreases. If in the limit
the maximal score at some $k$ exceeds $2\ell/\kappa$, take the least such $k$. It is eventually the choice of the construction. If not, then by continuity the limiting maximal score at $(0,\tau)$ is at most $2\ell/\kappa$ and, as there is no tie, it is smaller. By monotonicity eventually no $k$ has a hot site. Moves of $\tau$ are
choices from a finite list. The update for one heat is a rank-one update whose divisor is the quotient of the determinants of two invertible matrices of the first kind, so it does not vanish in the limit. The replies are true signs. The tests (R8) have the form of Lemma~\ref{qd:decide}(ii). In the diagonal test the clipped sum is a continuous function of the entries and of the radius $t^{.31\delta}$. It does not contain $\kappa$, so it is tame, and $\kappa$ occurs only as a factor of the bound. The number of steps is
bounded by an integer size. For the children in (R7) the least $n$ is stable, and a part is a child if the minimum of the smallest singular value of the completed cut matrix over the part is less than $\alpha/\kappa$. This is a comparison of tame quantities, also when the matrix is singular at some energy. The number of levels is bounded. When a trial is
committed, data at the sites of its core are replaced by true values, which is a stable choice.
\end{proof}

All exceptional sets of $\kappa$ in the proof are countable, and they are indexed by the countable sets of patterns, layers, sites, elements of $\mathcal E$ and tests. So one countable set suffices, and it depends on $\sigma$ and $q_*$ only. We choose $\kappa$ outside this set. Every
energy $E\in I\setminus\mathcal E$ is an interior point of its cell after each layer. So for each such $E$, each stage and each finite window the stored data at $E$ are eventually constant in their discrete part and convergent in their real part, almost surely with respect to the input.

\subsection{The limit law of the stored data}

Fix $E\in I\setminus\mathcal E$ and a stage $j$. The stored data at a site $x$ after stage $j$ are a function of the input in a ball $B(x,\varrho_j)$ and of the residue of $x$ modulo the period $P_j$ of all colored grids up to stage $j$, a power of two. Here $\varrho_j$ is
eventually constant, and $P_j$ divides $L$ and $P_{j+1}$. By (R0) and (R1) the function commutes with translations by multiples of $P_j$.

Let $o$ be uniform on $(\mathbb Z/P_j)^3$ and independent of the input. Let $Z^*_j=(Z_j^*(x))_{x\in\mathbb Z^3}$ be the limit of the stored data of the stages up to $j$ when the origin has residue $o$, and let $\nu_{E,j}$ be its law. For different $j$ these laws are consistent, since a uniform residue modulo $P_{j+1}$ is
uniform modulo $P_j$. They define a law $\nu_E$ for all stages.

\begin{proposition}\label{qd:stored}
The law $\nu_E$ is invariant and ergodic under translations. For every bounded continuous function $G$ of the stored data of finitely many stages at finitely many sites, the average $L^{-3}\sum_xG(Z(x+\cdot))$ over the torus converges to $\int G\,d\nu_E$ in $L^2(\mathbb P)$ as
$q\to q_*$ and $m,L\to\infty$.
\end{proposition}

\begin{proof}
For fixed residue of $x$ the mean of $G(Z(x+\cdot))$ does not depend on $x$ and converges to the mean for $Z^*_j$ with this residue, by dominated convergence. Averaging over the residues, which is exact because $P_j$ divides $L$, gives convergence of the mean of the torus average. Terms at sites
whose distance exceeds $C_G+2\varrho_j$ are independent. So the variance is $O_{G,j}(L^{-3})$. The averages over the torus do not change if $x$ is replaced by $x+v$, hence $\nu_E$ is invariant. For a cube $\Lambda'$ of side $l$ in $\mathbb Z^3$ and given $o$, the average of $G(Z_j^*(x+\cdot))$ over
$\Lambda'$ has mean $\int G\,d\nu_E+O_{G,j}(1/l)$ and variance $O_{G,j}(l^{-3})$. So the ergodic averages of a dense set of functions converge to constants in $L^2(\nu_E)$, and $\nu_E$ is ergodic.
\end{proof}

\subsection{Exact fields}

The records in Definition~\ref{qd:gooddef} contain the exact parameters $r$ and Green matrices $g$ of the full torus, and not the stored values. They are related as follows.

\begin{lemma}\label{qd:exactloc}
Fix a stage $s\ge1$. There are constants $C_s,c_s>0$ and, for all integers $k,R\ge1$, functions $\Psi_{k,R}$ of the stored data of stage $s$ in the ball of radius $C_skR$ around a site, given by a continuous function for each value of the discrete data, such that for retained pairs of
all horizons near the limit and all sites $x$
\[
 |r_x-\Psi_{k,R}(x)|\le C_s2^{-k}+C_se^{-c_sR} .
\]
For each fixed $v$ the entries $g_s(x,x+v)$ have approximations with the same properties.
\end{lemma}

\begin{proof}
At a boundary $r$ solves the equations $U=0$ of the reset. These equations contain, besides $r$, only $E$, the clock, the status of the sites and the numbers $a_x,\ell_x$, which are the same for the exact and for the stored run. By \cite[Lemma 6.1]{qd:companion} the solution is unique in a ball that contains the stored value. A fixed number
of steps of the reset iteration, started at the stored value, reduces the distance to the solution by a factor two in the maximum norm. Replace every inverse in the iteration by that of a cut of radius $R$, enlarged by the terminal classes that it meets. By
\cite[Lemma 3.2 and (9)]{qd:companion} this costs $C_se^{-c_sR}$ per step, and the total is a geometric sum. The formula for $g$ is the inverse of a cut with these parameters. The matrices are of the first kind in the proof of Proposition~\ref{qd:layers}, so the functions are continuous in the real data.
\end{proof}

Let $\mathcal X$ be the product, over all stages $s$, sites $x$ and displacements $v$, of closed bounded sets in which the values $\mathbf 1_{D_s}(x)$, $\mathsf a_s(x)$, $d_s(x)$, $r_s(x)$, the sign of the report, and $g_s(x,x+v)$ lie. For $g_s$ we take the ball whose radius is the bound $C_s'e^{-c_s'|v|}$ from
Subsection~\ref{qd:goodproof}. This is a compact metrizable space on which translations of $x$ act. For a retained pair of the $n$th horizon let $\xi_n(x)$ be the point given by the fields seen from $x$, with zeros at stages that do not exist. Here $v$ is the representative of least size, and the entry is zero if there is none in a cube of side $L_n$. For
other pairs let $\xi_n(x)$ be the zero field.

\begin{proof}[Proof of \eqref{qd:lawconv}]
Let $\mathcal E'$ be the union of $\mathcal E$ and of the finite exceptional sets of all horizons of the sequence. It is countable. Fix $E\in I\setminus\mathcal E'$. Then a pair $(\omega,E)$ is retained at the $n$th horizon unless $\omega$ is discarded. By Lemma~\ref{qd:exactloc} the functions $\Psi_{k,R}$, evaluated at two pairs $(k,R)$, differ by an error that is small uniformly over the horizons, outside an event of vanishing probability. By Proposition~\ref{qd:stored} the same bound holds almost surely for the
limiting stored data $Z^*$. So $\Psi_{k,R}(Z^*)$ converges uniformly as $k,R\to\infty$, and similarly for $g$. This defines a translation covariant map from the stored data to $\mathcal X$, defined $\nu_E$-almost everywhere. Let $\mathbf P_E$ be the image of $\nu_E$. It is invariant and ergodic, as the image of an ergodic
law under a covariant map.

Let $G$ be a continuous function on $\mathcal X$. By uniform approximation we may assume that it depends on finitely many coordinates. Replace the exact fields in $G(\xi_n(x))$ by $\Psi_{k,R}$. For retained pairs this costs an error $o_{k,R}(1)$, uniformly in $n$. The averages of the new functions converge to their
mean under $\nu_E$ by Proposition~\ref{qd:stored}. Let $n\to\infty$, then $k,R\to\infty$. Hence
\[
 \mathbb E\,\mathbf 1_{S_n}\Bigl|\langle G(\xi_n)\rangle-\int G\,d\mathbf P_E\Bigr|\to0
\]
for every $E\in I\setminus\mathcal E'$. The function $E\mapsto\int G\,d\mathbf P_E$ is measurable as a limit of measurable functions. For $E\in\mathcal E'$ let $\mathbf P_E$ be the point mass at the zero field. Now integrate over $E$ and use dominated convergence.
\end{proof}

This completes the proof of Theorem~\ref{qd:exists}.

\begin{remark}\label{qd:onelaw}
All horizons belong to one sequence and have one limit law. If one had a limit law only along subsequences, the matrices $A(E)$ constructed below, and with them $D$, could depend on the subsequence, and one would get diffusion only along special times. Compactness alone is therefore not sufficient. The law
$\mathbf P_E$ depends on $q_*$ and $\kappa$, but $D$ does not, since \eqref{qd:limit} determines it up to null sets.
\end{remark}

\section{Homogenization of the final kernel}\label{qd:hom}

In Sections~\ref{qd:hom} to~\ref{qd:damping} a good run on $I$ is given. We write $t=T_n$ for the
final clock, omit the index $n$, and mark objects at the final stage $M_n$ by no index or by
the index $m=M_n$. So $g=g_{M_n}$, $p=p_{M_n}$, $F=F_{M_n}$. Constants depend only on the
constants of the run. The number $\theta$ is that of (G3), and we put
\[
 \epsilon_s=\sum_{j\ge s}e_j ,\qquad\alpha=\alpha_{n,s}=t/t_{n,s}.
\]
For fixed $s$ we have $\alpha\to0$ as $n\to\infty$. All limits are for $n\to\infty$ in first
mean unless stated otherwise.

\subsection{Asymptotically local fields}

Let $b=b_n(\omega,E,x)$ be bounded functions. We call $b$ \emph{asymptotically local} if for
each $\varepsilon>0$ there is a finite sum $G=\sum_i\beta_i(E)G_i$ with bounded measurable
$\beta_i$ and continuous $G_i$ on $\mathcal X$ such that
\[
 \limsup_{n\to\infty}\mathbb E\int_I\mathbf 1_{S_n}\langle|b-G(\xi_n)|\rangle\,dE
 \le\varepsilon .
\]
By \eqref{qd:lawconv} the approximating functions $G$ form a Cauchy family in
$L^1(d\mathbf P_E\,dE)$ as $\varepsilon\to0$, and we denote their limit by $b_*$. Finitely many
asymptotically local fields and their translates have jointly convergent averages: if $\Phi$ is
continuous then
\[
 \langle\Phi(b^{(1)},\dots,b^{(k)})\rangle\longrightarrow
 \mathbf E_*\Phi(b^{(1)}_*,\dots,b_*^{(k)})\quad\text{in first mean},
\]
where $\mathbf E_*$ is the expectation under $\mathbf P_E$, a function of $E$. Continuous
functions, products and translates of asymptotically local fields are asymptotically local.

The mask $\mathbf 1_{D_m}$, the functions $p$ and $d$, zero off $D_m$, and $W$ and $X^{(n)}$ are
asymptotically local. For the mask, $W$ and $X^{(n)}$ this is part of (G5), and $d=\Im W$. For
$p$ note that $|p-p_s|\le C\epsilon_s$ on $D_m$ by (G2). We put
\[
 \mu=\mu(E)=\mathbf E_*p_*^2 .
\]
This lies between two positive constants, because $c\le p\le C$ on a set of density at least $c$.

\subsection{Statement}

\begin{theorem}\label{qd:homthm}
There is a measurable function $A$ on $I$ with values in the real symmetric $3\times3$
matrices such that $c\theta^{-1}|k|^2\le k\cdot A(E)k\le C\theta^{-1}|k|^2$ for almost every
$E$ and all $k$, and such that the following holds. Let $\vartheta_n$ be frequencies of the
torus with $\vartheta_n/\sqrt{T_n}\to k\in\mathbb R^3$, and let
$U(x)=e^{i\vartheta_n\cdot x}$. For every asymptotically local field $b$ supported in the active
set,
\begin{equation}\label{qd:homeq}
 \Bigl\|F(Ub)-Up\,\frac{\mathbf E_*[p_*b_*]}{\mu+k\cdot Ak}\Bigr\|_2\longrightarrow0
\end{equation}
in first mean.
\end{theorem}

The theorem concerns the final kernel, whose range tends to infinity with $n$. The proof
expresses this kernel by the kernel of a fixed stage $s$ and a mass term. This is possible
because the recursion \eqref{qd:affine} is affine. Then it uses qualitative homogenization in an
ergodic environment at fixed $s$, and lets $s\to\infty$ at the end.

\subsection{Reduction to a fixed stage}

Iterate \eqref{qd:affine} from $s$ to $m$. All terms are nonnegative, the numbers $p_j$ differ
from $p$ by a factor $1+O(\epsilon_s)$ on $D_m$, and the weights add up to $\alpha$ and
$1-\alpha$. Hence on neutral charges on $D_m$
\[
 X_m(z)=(1+O(\epsilon_s))\Bigl(\alpha X_s(z)+(1-\alpha)\sum p_x^{-2}|z_x|^2\Bigr).
\]
The form $\mathcal E_m$ is the dual of $X_m$, and the dual of a sum is an infimal convolution. So
$\mathcal E_m$ differs by a factor $1+O(\epsilon_s)$ from
\begin{equation}\label{qd:proxy}
 \mathcal Q_s(f)=\inf_v\Bigl\{\alpha^{-1}\mathcal E_s(v)
      +(1-\alpha)^{-1}\sum_{x\in D_m}p_x^2|f_x-v_x|^2\Bigr\},
\end{equation}
where $v$ runs through the functions on $D_s$. Since $\mathcal Q_s(f)\le C\|f\|^2$ for
$\alpha\le\frac12$, the matrices of the two forms differ by $O(\epsilon_s)$ in operator norm. By
(G2) the matrix of $\mathcal E_m$ is
$\operatorname{diag}(d_x\Im g_{xx})-pFp=p^2-pFp+O(e_m)$. The matrix of $\mathcal Q_s$ maps $f$ to
$p^2(f-v)/(1-\alpha)$ with the minimizer $v$. Take $f=Ub/p$. Then
\begin{equation}\label{qd:Fpv}
 \|F(Ub)-pv\|_2\le C(\epsilon_s+\alpha),
\end{equation}
where $v$ minimizes
$\alpha^{-1}N^{-1}\mathcal E_s(v)+(1-\alpha)^{-1}\|Ub-pv\|_2^2$.

We extend $\mathcal E_s$ to functions on the whole torus by
\[
 \mathcal A_s(v)=\mathcal E_s(v)+\sum_{x\notin D_s}|v_x-v_{\pi(x)}|^2 ,
\]
where $\pi(x)$ is a nearest active site, chosen by an order of the displacements that does not
depend on $x$. The minimum above does not change, since the added terms vanish for
$v_x=v_{\pi(x)}$. There are constants with
\begin{equation}\label{qd:ell}
 c_s\|\nabla v\|^2\le\mathcal A_s(v)\le C_s\|\nabla v\|^2 .
\end{equation}
The upper bound holds since the weights $t\,d_xd_{x+v}|g_{x,x+v}|^2$ are summable with weight
$1+|v|^2$ and $|x-\pi(x)|\le r_s$. For the lower bound, the dual form of the upper bound in
\eqref{qd:broad} says that
$\mathcal E_s(v)\ge c\inf\{\|z\|^2+(\theta t_s)^{-1}\|\nabla u\|^2\}$, where the infimum is over
all decompositions $v=z+u$ on $D_s$ with $u$ defined on the torus. For the optimal one, $v-u$ is
bounded in $\ell^2(D_s)$ by $\|z\|$, and on other sites by telescoping from $\pi(x)$. So
$\|v-u\|^2\le C_s\mathcal A_s(v)$ on the torus, and the gradient is bounded on $\ell^2$.

Next we replace $p$ and $b$ by fields of a fixed stage. Let $P=\mathbf 1_{D_s}p_s$ and
$\tilde b=\mathbf 1_{D_s}G(\xi_n)$ with $G$ as in the definition of an asymptotically local field.
We may assume $|G|\le\sup|b|$. Indeed the composition of $G$ with the projection of $\mathbb C$ to the disk of this radius is continuous on $\mathcal X$ for each $E$, and it is not farther from $b$. By the Weierstrass approximation theorem, applied to polynomials in the $\beta_i$, $G_i$ and their conjugates, it is a uniform
limit of finite sums as in the definition. So the constants below do not depend on $G$.
Let $\tilde v$ be the minimizer of
\begin{equation}\label{qd:frozen}
 J_n(v)=\alpha^{-1}N^{-1}\mathcal A_s(v)+(1-\alpha)^{-1}\|U\tilde b-Pv\|_2^2 .
\end{equation}
The minimizers are bounded, $|v|\le\max|b/p|$ and $|\tilde v|\le\max|\tilde b/P|$ over the
active sites, since at a point of maximal modulus the Euler equation expresses the value as an
average of other values and of the datum. For bounded functions the two mass terms differ by at
most $C\langle|p-P|+|b-\tilde b|\rangle$. As both functionals are quadratic, it follows that
\begin{equation}\label{qd:replace}
 \|pv-P\tilde v\|_2^2\le C\langle|p-P|+|b-\tilde b|\rangle .
\end{equation}

\subsection{The frozen problem}

Now $s$ and $G$ are fixed, and all marks in $J_n$ are continuous functions of $\xi_n$. By
\eqref{qd:lawconv}, applied to a countable dense family of test functions, every subsequence has a
further subsequence along which for almost every $(\omega,E)$ the empirical averages on retained
pairs converge. So we may fix a pair $(\omega,E)$ and a subsequence for which
$\langle G'(\xi_n)\rangle\to\int G'd\mathbf P_E$ for all continuous $G'$. Write
$\mathcal A_s(v)=\frac12\sum_{x,u}c_{x,u}|v_{x+u}-v_x|^2$ with symmetric weights that include the
added terms. As functions on $\mathcal X$ the weights are $c_{0,u}$. They are continuous and have
a tail in $u$ that is uniformly small. Let $S_u$ denote the translations on $L^2(\mathbf P_E)$ and
define the symmetric matrix $A_s$ by
\begin{equation}\label{qd:As}
 k\cdot A_sk=\frac{\tau_s}2\inf_\phi\,\mathbf E_*\sum_uc_{0,u}\,|k\cdot u+(S_u-1)\phi|^2 ,
\end{equation}
where $\phi$ runs through the real continuous functions on $\mathcal X$. A countable dense set of
$\phi$ suffices, so $A_s$ is measurable in $E$.

\begin{lemma}\label{qd:frozenlemma}
With $\mu_s=\mathbf E_*P^2$ and $\hat c=\mathbf E_*[P\tilde b]/(\mu_s+k\cdot A_sk)$ we have
$\|P(\tilde v-U\hat c)\|_2\to0$.
\end{lemma}

\begin{proof}
\emph{Upper bound for the minimum.} For $c\in\mathbb C$ and a real continuous $\phi$ take
$v_x=U(x)\,c\,(1+i\sqrt t\,\phi(\xi_n(x)))$. For fixed $u$ the quotient
$\overline{U(x)}(v_{x+u}-v_x)/\sqrt t$ equals $ic\,(k\cdot u+(S_u-1)\phi)(\xi_n(x))+o(1)$, and it is
bounded by $C(1+|u|)$. Since $\alpha^{-1}t=t_s\to\tau_s$, the tail bound gives
\[
 \limsup\min J_n\le|c|^2\,\frac{\tau_s}2\,\mathbf E_*\sum_uc_{0,u}|k\cdot u+(S_u-1)\phi|^2
     +\mathbf E_*|\tilde b-Pc|^2 .
\]
Take the infimum over $\phi$.

\emph{Lower bound.} Let $w=\overline U\tilde v$. The functions $w$ are bounded, and by
\eqref{qd:ell} the functions
\[
 \gamma_j(x)=\overline{U(x)}(\tilde v_{x+e_j}-\tilde v_x)/\sqrt t
\]
are bounded in the normalized $\ell^2$ norm. After passing to a subsequence there are $w_*$ and
$\gamma_{j,*}$ in $L^2(\mathbf P_E)$ with $\langle w\,G'(\xi_n)\rangle\to\mathbf E_*[w_*G']$, and
similarly for $\gamma_j$, for all continuous $G'$. Translations act compatibly. Since
$\|\nabla w\|_2=O(\sqrt t)$, the limit $w_*$ is invariant, hence a constant $c$ by ergodicity. From
\[
 \gamma_j(x)=\frac{w_{x+e_j}-w_x}{\sqrt t}+\frac{e^{i\vartheta_j}-1}{\sqrt t}\,w_{x+e_j}
\]
we get $\gamma_{j,*}=ick_j+\zeta_j$, where $\mathbf E_*\zeta_j=0$ and
$(S_l-1)\zeta_j=(S_j-1)\zeta_l$ with $S_j=S_{e_j}$. We claim that $\zeta$ is in the $L^2$ closure of
the gradients $((S_j-1)\phi)_j$. Indeed the component $\zeta'$ of $\zeta$ orthogonal to this closure
satisfies the same relations and $\sum_l(S_l-1)^*\zeta'_l=0$. As translations commute,
$\sum_l(S_l-1)^*(S_l-1)\zeta'_j=0$ for each $j$. So $\zeta'_j$ is invariant with mean zero, and
$\zeta'=0$. By telescoping along a path, the weak limit of
$\overline{U(x)}(\tilde v_{x+u}-\tilde v_x)/\sqrt t$ is $ick\cdot u+\zeta(u)$, where $\zeta(u)$ is the
limit of $(S_u-1)\phi$ along a sequence of functions $\phi$ whose gradients converge to $\zeta$.
Weak lower semicontinuity of the norm, applied to finitely many $u$ with the continuous weights
$\sqrt{c_{0,u}}$, gives
\[
 \liminf\alpha^{-1}N^{-1}\mathcal A_s(\tilde v)\ge|c|^2\,k\cdot A_sk .
\]
Here one divides by $ic$ if $c\ne0$ and uses that the real part of the resulting complex gradient
is admissible in \eqref{qd:As}. Also
$\liminf\|U\tilde b-P\tilde v\|_2^2\ge\mathbf E_*|\tilde b-Pc|^2$. Together with the upper bound, $c$
minimizes $|c|^2k\cdot A_sk+\mathbf E_*|\tilde b-Pc|^2$. So $c=\hat c$, and
$\|\tilde b-Pw\|_2^2\to\mathbf E_*|\tilde b-P\hat c|^2$. The averages
$\langle\overline{\tilde b}Pw\rangle$ and $\langle P^2w\rangle$ converge to the values with $\hat c$ in
place of $w$, and expansion of the square gives $\|P(w-\hat c)\|_2\to0$.
\end{proof}

\subsection{The limit in the frozen stage}

Combine \eqref{qd:Fpv}, \eqref{qd:replace} and the lemma. For $b=p$ and every $s$, with
$P=\mathbf 1_{D_s}p_s$,
\begin{equation}\label{qd:Fp}
 \limsup_{n\to\infty}\mathbb E\int_I\mathbf 1_{S_n}
   \Bigl\|F(Up)-Up\,\frac{\mu_s}{\mu_s+k\cdot A_sk}\Bigr\|_2dE\le\epsilon'_s ,
 \qquad\epsilon_s'\to0 .
\end{equation}
Here $\epsilon'_s$ depends on $\epsilon_s$ and $\delta_s$ only. The term $F(Up)$ does not depend on
$s$, and $\|p\|_2\ge c$. So for any $s,s'$ the $L^1(I)$ distance of the two quotients is at most
$C(\epsilon'_s+\epsilon'_{s'})$. Also $\mu_s\to\mu$ in $L^1(I)$. To conclude that $k\cdot A_sk$
converges in measure we need an upper bound for it.

\emph{Upper bound.} The dual form of the lower bound in \eqref{qd:broad} is
$\mathcal E_m(f)\le C\inf\{\|z\|^2+(\theta t)^{-1}\|\nabla u\|^2\}$ over $f=z+u$ on $D_m$. With $z=0$
and $u=U$ we get $N^{-1}\mathcal E_m(U)\le C\theta^{-1}|k|^2+o(1)$. On the other hand,
\begin{equation}\label{qd:energylimit}
 N^{-1}\mathcal E_m(U)=\langle p^2\rangle-\langle p\,\overline U\,F(Up)\rangle+o(1)
 =\mu_s\,\frac{k\cdot A_sk}{\mu_s+k\cdot A_sk}+O(\epsilon'_s)+o(1)
\end{equation}
in first mean. For $|k|^2\le c'\theta$ with a small $c'$ the left side is at most $\mu_s/4$. So
outside a set of energies whose measure tends to zero as $s\to\infty$ we obtain
$k\cdot A_sk\le C\theta^{-1}|k|^2+o_s(1)$ for finitely many such $k$ that determine a quadratic form.
Hence the matrices $A_s$ form a Cauchy family in measure. They converge in measure to a measurable
$A$ with $k\cdot Ak\le C\theta^{-1}|k|^2$ almost everywhere, first for small $k$ and then for all $k$
by homogeneity.

\emph{Lower bound.} The dual form of the upper bound in \eqref{qd:broad} gives
\[
 \mathcal E_m(U)\ge c\inf_u\Bigl\{\sum_{x\in D_m}|U(x)-u(x)|^2+(\theta t)^{-1}\|\nabla u\|^2\Bigr\}.
\]
Let $|k_j|$ be maximal and divide the lines in direction $j$ into segments of length
$l=\lfloor2\pi/|\vartheta_j|\rfloor$. Since $L\sqrt t\to\infty$, the remaining pieces have vanishing
density. As $D_m$ has density at least $c$, a positive fraction of the sites lies in segments
$\Sigma$ in which $D_m$ has density at least $c/2$. On such a segment let $\bar u$ be the mean of
$u$. The points $e^{i\vartheta_jx}$ are evenly spaced on one turn of the circle, so at most
$C\delta'l+1$ of them are within distance $\delta'$ of any given complex number. Therefore
\[
 \sum_{x\in\Sigma\cap D_m}|U-u|^2\ge\frac12\sum_{x\in\Sigma\cap D_m}|U-\bar u|^2
      -\sum_{x\in\Sigma}|u-\bar u|^2\ge c\,l-Cl^2\sum_\Sigma|\nabla u|^2 .
\]
So the contribution of the segment to the infimum is at least $c\,l\min(1,(\theta tl^2)^{-1})$, and
$N^{-1}\mathcal E_m(U)\ge c\min(1,\theta^{-1}|k|^2)-o(1)$. Insert this in \eqref{qd:energylimit}, let
$s\to\infty$ and take $k$ small. This gives $k\cdot Ak\ge c\theta^{-1}|k|^2$ almost everywhere.

\begin{proof}[End of the proof of Theorem~\ref{qd:homthm}]
Let $b$ be asymptotically local. By \eqref{qd:Fpv}, \eqref{qd:replace} and
Lemma~\ref{qd:frozenlemma} the norm in \eqref{qd:homeq}, with
$\mathbf E_*[P\tilde b]/(\mu_s+k\cdot A_sk)$ in place of the limiting coefficient, has a limit
superior in first mean that is as small as we like, if $s$ is large and $G$ is a good
approximation. These coefficients are bounded and converge in measure to
$\mathbf E_*[p_*b_*]/(\mu+k\cdot Ak)$. The matrix $A$ was defined with $b=p$ and does not depend on
$b$. It depends only on the law $\mathbf P_E$ and the numbers $\tau_s$.
\end{proof}

\section{Response of local observables}\label{qd:response}

We extend \eqref{qd:homeq} from the kernel $F$ to the kernels with measurement rows and draw
consequences for insertions between two Green matrices. The notation is that of
Section~\ref{qd:hom}. We write $B_j,C_j,B_j',C_j'$ for the kernels of a fixed finite list of shapes
at stage $j$, and omit the index at the last stage.

\subsection{Freezing}

\begin{lemma}\label{qd:freeze}
Fix $s$. In first mean, in the norm $\|\cdot\|_{\infty,2}$ including transposes,
\begin{equation}\label{qd:freezeeq}
 B-\bigl(\alpha+(1-\alpha)F\bigr)B_s=O(\epsilon_s),\qquad
 C-B_s^{\mathsf T}FB_s=O\bigl(\epsilon_s+(1+M_n-s)\alpha\bigr).
\end{equation}
Moreover the norms of $K$, $B'$ and $C'$ tend to zero.
\end{lemma}

\begin{proof}
The matrix $\mathsf T_j=q(1-wF_j)^{-1}$ satisfies $\mathsf T_j=q+w\mathsf T_jF_j$. With
$\beta_j=t_j/t_s$ and $F_{j+1}=\mathsf T_jF_j+R_j$ this gives
\[
 \mathsf T_j\bigl(\beta_j+(1-\beta_j)F_j\bigr)
   =\beta_{j+1}+(1-\beta_{j+1})(F_{j+1}-R_j).
\]
So the first difference in \eqref{qd:freezeeq}, formed at stage $j$ instead of $M_n$, is multiplied
by $\mathsf T_j$ in each step, up to errors $O(e_j)$ from \eqref{qd:obs}. Here one uses that $B_s$
is bounded on bounded functions. By (G2) the symmetric nonnegative matrix $F_j$ satisfies
$F_jp_j=(1+O(e_j))p_j$, so $\|\mathsf T_j\|\le1+Ce_j$ on $\ell^2$, and the products of these norms are
bounded. For the transposed statement one needs bounds of the products
$\mathsf T_i\mathsf T_{i+1}\cdots\mathsf T_j$ on bounded functions. Extend $p_j$ to a site that has
become inactive by its last value, and by $1$ if it was never active. Then
$\mathsf T_jp_j\le(1+Ce_j)p_j$ and $p_{j+1}=(1+O(e_j))p_j$ everywhere, and since the matrices
$\mathsf T_j$ have nonnegative entries, the products are bounded.

For $C$ write \eqref{qd:obs} as $C_{j+1}=qC_j+wB_j^{\mathsf T}B_{j+1}+O(e_j)$. Replace $B_j$ and
$B_{j+1}$ by $F_jB_s$ and $F_{j+1}B_s$ at a cost $O(\epsilon_s+\beta_j)$. Since
$wF_jF_{j+1}=F_{j+1}-qF_j+O(e_j)$, the difference $C_j-B_s^{\mathsf T}F_jB_s$ is multiplied by $q$
in each step, up to $O(\epsilon_s+\beta_j)$. It is bounded at stage $s$. Summation with the weights
$t_m/t_{j+1}\le(1-\eta_0)^{m-j-1}$ gives the claim.

By (G2) $\|K_j\|\le e_j$, hence $\|\mathsf T'_j\|\le q+Ce_j$ on $\ell^2$. So the norm
$\|B_j'\|_{\infty,2}$ is multiplied by a factor smaller than one at late stages, with errors that
tend to zero, and $\|B'\|_{\infty,2}\to0$. For the transpose, $K_j$ is symmetric and
$\mathsf T_j'^{\mathsf T}=q+wV_jK_j\mathsf T_j'^{\mathsf T}$. As $B_j'^{\mathsf T}$ is bounded on
$\ell^2$ by the Schur test,
\[
 \|B_j'^{\mathsf T}\mathsf T_j'^{\mathsf T}f\|_2\le q\|B_j'^{\mathsf T}f\|_2+Ce_j\qquad(|f|\le1),
\]
and the same conclusion holds. The recursion for $C'_j$ now has a source that tends to zero.
\end{proof}

Let $\mathsf M$ be the full augmented kernel with blocks $F,B,B^{\mathsf T},C$. Since $\alpha\to0$ and
$(M_n-s)\alpha\to0$ for fixed $s$, the lemma says that
\begin{equation}\label{qd:collapse0}
 \mathsf M=\begin{pmatrix}1\\B_s^{\mathsf T}\end{pmatrix}F\begin{pmatrix}1&B_s\end{pmatrix}
\end{equation}
up to an error whose limit superior in first mean is $O(\epsilon_s)$.

\subsection{The local weights}

For a label $l$ of the stack, with row $\varrho_l$, let $\eta_l=\varrho_l(\Im g)\varrho_l^*$. The rows
of the first type are $\sqrt{\mathsf a_x}\,e_x$. Since $g$ is symmetric, $\Im g=(g-g^*)/2i$ is a real
symmetric matrix, and Ward's identity gives
\begin{equation}\label{qd:Mp}
 \mathsf M\begin{pmatrix}p\\0\end{pmatrix}=\eta .
\end{equation}
On rows of the first type $\eta=p+O(e_m)$. On measurement rows $\eta=B^{\mathsf T}p$. By
\eqref{qd:freezeeq} and $Fp=p+O(e_m)$ this is $B_s^{\mathsf T}p_s$ up to errors that vanish as
$n\to\infty$ and then $s\to\infty$. For fixed $s$ the field $B_s^{\mathsf T}p_s$ is a uniform limit of
continuous functions of $\xi_n$, by the summable tails in (G5). So $\eta$ is asymptotically local. By
polarization, for each $v$ the field $(\Im g)_{x,x+v}$, which is zero unless both sites are active, is
asymptotically local.

\begin{proposition}\label{qd:collapse}
Let $\vartheta_n/\sqrt{T_n}\to k$, let $\psi(x)=e^{i\vartheta_n\cdot x}$ be lifted to all labels by
their base point, and let $y$ be a bounded asymptotically local function on the labels, zero at labels
with $\varrho_l=0$. Then
\begin{equation}\label{qd:collapseeq}
 \Bigl\|\mathsf M(\psi y)-\psi\eta\,\frac{\mathbf E_*[\eta_*\cdot y_*]}{\mu+k\cdot Ak}\Bigr\|_2
 \longrightarrow0
\end{equation}
in first mean, where the dot is the sum over the labels at one site.
\end{proposition}

\begin{proof}
Apply \eqref{qd:collapse0}. Let $y=(y_1,y_2)$ on the two types of labels. For fixed $s$ the phase
commutes with $B_s$ up to $o(1)$ as $n\to\infty$, because of the summable tails. Let $\mathsf y$ be the product of
$y_1+B_sy_2$ with $\mathbf 1_{D_m}$. It is asymptotically local and supported in the final active set. Since $F$ and $p$ vanish off $D_m$, we may write $\mathsf y$ for
$y_1+B_sy_2$. By Theorem~\ref{qd:homthm}, $F(\psi\mathsf y)$ is
$\psi p\,\mathbf E_*[p_*\mathsf y_*]/(\mu+k\cdot Ak)$ up to $o(1)$. By translation invariance the
expectation equals $\mathbf E_*[(p,B_s^{\mathsf T}p)_*\cdot y_*]$. Apply the left factor, which turns
$\psi p$ into $\psi(p,B_s^{\mathsf T}p)$ up to $o(1)$. As $s\to\infty$, both occurrences of
$(p,B_s^{\mathsf T}p)$ converge to $\eta$.
\end{proof}

\subsection{Insertions}

A \emph{local matrix} is a family $Q=Q_n(\omega,E)$ of bounded matrices on $\Lambda_n$ of a fixed
finite range, supported on $D_m\times D_m$, such that for each $v$ the field $Q_{x,x+v}$ is
asymptotically local. For a local matrix put
\[
 r_Q=\mathbf E_*[(\Im g\,Q)_{00}],
\]
the limit of $N^{-1}\operatorname{Tr}(\Im g\,Q)$. This is linear in $Q$. In particular
$r_{\operatorname{diag}(d)}=\mathbf E_*[d\,\Im g_{00}]=\mu$ by (G2), since $e_m\to0$.

\begin{proposition}\label{qd:insert}
\begin{enumerate}
\item Let $Q$ be a local matrix, $\psi$ as in Proposition~\ref{qd:collapse}, and let $u_x$ be row
vectors whose entries $u_x(x+v)$, $|v|\le R$, are bounded, asymptotically local and supported on the
active set. Then
\begin{equation}\label{qd:im21}
 t\,u_x\,g\,\psi Q\,g^*u_x^*=\psi(x)\,\bigl(u_x\Im g\,u_x^*\bigr)\frac{r_Q}{\mu+k\cdot Ak}+o(1)
\end{equation}
in the norm $\|\cdot\|_2$ over $x$, in first mean.
\item Let $Q$ be a real symmetric local matrix. Then in first mean
\begin{equation}\label{qd:im22}
 \frac tN\operatorname{Tr}\bigl(\Im g\,Q\,\Im g\,Q\bigr)\longrightarrow\frac{r_Q^2}{2\mu} .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For $x\ne y$ the matrices $\varrho^{\mathsf T}\bar\varrho$ with $\varrho=e_x$, $e_y$, $e_x+e_y$ and
$e_x+\mathrm ie_y$ span all matrices on $\{x,y\}$. So $Q=\sum_ly_l\,\varrho_l^{\mathsf T}\bar\varrho_l$
with an asymptotically local function $y$ on the labels of a finite list of shapes, and
$\psi Q=\sum_l\psi_ly_l\,\varrho_l^{\mathsf T}\bar\varrho_l+O(\sqrt t)$, where the base point of a label
replaces the row index. For a label $l'$ we have
\[
 t\,\varrho_{l'}\,g\,\psi Q\,g^*\varrho_{l'}^*=(\mathsf M(\psi y))_{l'}+O(\sqrt t),
\]
and the average of $\eta\cdot y$ is
$N^{-1}\operatorname{Tr}(\Im g\,Q^{\mathsf T})=N^{-1}\operatorname{Tr}(\Im g\,Q)$, as $\Im g$ is
symmetric. Hence \eqref{qd:im21} holds for $u_x=\varrho_{l'}$ by \eqref{qd:collapseeq}, and for general
$u_x$ by polarization in the output.

For (ii) take $k=0$ and only real rows, which span the symmetric matrices. Multiply
\eqref{qd:collapseeq} by $y$ and average. This gives $\frac tN\operatorname{Tr}(gQg^*Q)\to r_Q^2/\mu$.
In the same way $\frac tN\operatorname{Tr}(gQgQ)$ is the average of $y\cdot\mathsf M'y$, where
$\mathsf M'$ is the kernel with blocks $K,B',B'^{\mathsf T},C'$, and it tends to zero by
Lemma~\ref{qd:freeze}. Now $\Im g=(g-g^*)/2i$ gives
\[
 \operatorname{Tr}(\Im g\,Q\,\Im g\,Q)
   =\tfrac12\operatorname{Tr}(gQg^*Q)-\tfrac12\Re\operatorname{Tr}(gQgQ).\qedhere
\]
\end{proof}

For matrices put $\|T\|_{(2)}=(Nt)^{-1/2}\|T\|_{\rm HS}$, and let $b=tg$. By Ward's identity
$b^*\operatorname{diag}(d)\,b=b\operatorname{diag}(d)\,b^*=t\,\Im g$. So for real symmetric $Q$ the left
side of \eqref{qd:im22} is $\|\sqrt d\,bQb\sqrt d\|_{(2)}^2$. Let $Q$ be a complex symmetric local
matrix. Apply \eqref{qd:im22} to the real and the imaginary part of
$Q-(r_Q/\mu)\operatorname{diag}(d)$, whose traces with $\Im g$ vanish in the limit. Since $d\ge c$ on
the active set, we obtain
\begin{equation}\label{qd:swap}
 \Bigl\|bQb-\frac{r_Q}\mu\,b\operatorname{diag}(d)\,b\Bigr\|_{(2)}^2\longrightarrow0,\qquad
 \bigl\|\sqrt d\,b\operatorname{diag}(d)\,b\sqrt d\bigr\|^2_{(2)}\longrightarrow\frac\mu2
\end{equation}
in first mean. Between two Green matrices, a local matrix acts like a multiple of the damping.

\section{Removal of the variable damping}\label{qd:damping}

The matrix $g$ belongs to the damping $t\,\Im W$, which varies from site to site and vanishes on
terminal sites. We compare it with a resolvent of $H_n$ at a constant complex shift $tz(E)$. All
matrices in this section act on the full torus. Let $P$ be the projection onto the active set, and
\[
 \mathsf B=t(H_n-E-tW)^{-1},\qquad b=P\mathsf BP=tg,\qquad d=\Im W .
\]
We write $d$ also for the diagonal matrix. We have $\|b\|\le1/c$ by (G2). There is no useful bound for
$\|\mathsf B\|$, since terminal sites are not damped.

\subsection{Counting singular values}

For a family of matrices $T=T_n(\omega,E)$ let
\[
 \nu_\varepsilon(T)=\mathbb E\int_I\mathbf 1_{S_n}
   \frac{\#\{\text{singular values of }T\text{ larger than }\varepsilon\}}{N_nt}\,dE .
\]
We call $T$ \emph{negligible} if $\nu_\varepsilon(T)\to0$ for each $\varepsilon>0$, and we use the same
word for iterated limits. By the inequalities for singular values of sums and products, sums of
negligible families are negligible, and $TT'$ and $T'T$ are negligible if $T$ is negligible and
$\lim_{\mathsf K\to\infty}\limsup_n\nu_{\mathsf K}(T')=0$. If $\|T\|_{(2)}^2\to0$ in first mean, then
$T$ is negligible.

\begin{lemma}\label{qd:counts}
We have $\nu_{\mathsf K}(\mathsf B)\le C\mathsf K^{-1/2}$ for $\mathsf K\ge1$ and
$\nu_\varepsilon(\mathsf B)\le C/\varepsilon$ for $\varepsilon\le1$. Let $Y_r$ be the projection onto the
set $J_r$ of all sites from which every directed path of $r$ steps meets the active set. Then
$\mathsf B(1-Y_r)$ and $(1-Y_r)\mathsf B$ are negligible as $n\to\infty$ and then $r\to\infty$.
\end{lemma}

\begin{proof}
The singular values of $\mathsf B$ larger than $\mathsf K$ correspond to a space of vectors $u$ with
$\|(H_n-E-tW)u\|\le\frac t{\mathsf K}\|u\|$. The imaginary part of $\langle u,(H_n-E-tW)u\rangle$ gives
$\|Pu\|\le C\mathsf K^{-1/2}\|u\|$, whence $\|(H_n-E)u\|\le Ct\,\mathsf K^{-1/2}\|u\|$. The dimension
of the space is therefore at most the number of eigenvalues of $H_n$ within $Ct\,\mathsf K^{-1/2}$ of
$E$. Its integral over $E$ is at most $CNt\,\mathsf K^{-1/2}$. For small $\varepsilon$ use
$\|(H_n-E)u\|\le Ct\varepsilon^{-1}\|u\|$ directly.

Let $\Pi$ be the projection onto the left singular vectors of $\mathsf B$ with singular values at most
$\mathsf K$, and $\mathsf B'=\Pi\mathsf B$. With $\mathsf C_{\mathrm i}=t(H_n-E-\mathrm it)^{-1}$ the
resolvent identity is $\mathsf B'=(\Pi+\mathsf B'(W-\mathrm i))\,\mathsf C_{\mathrm i}$, so
\[
 \|\mathsf B'(1-Y_r)\|_{(2)}^2\le\frac{C\mathsf K^2}{Nt}
     \|\mathsf C_{\mathrm i}\mathbf 1_{U_r}\|^2_{\rm HS}.
\]
We used that the complement of $J_r$ is contained in $U_r$, a set which does not depend on $E$. The
spectral theorem bounds the integral over $E$ by $C\mathsf K^2|U_r|/N$. The rank of the discarded part
is controlled by the first claim. Let $n\to\infty$, $r\to\infty$, $\mathsf K\to\infty$ in this order.
The other product is the transpose.
\end{proof}

\subsection{Terminal sites}

The equation $(H_n-E)u=f$ at the site $x+e_1$ expresses $u(x)$ by the values of $u$ at $x+h$, where $h$
runs through the steps $e_1,2e_1,e_1\pm e_2,e_1\pm e_3$, and by $f(x+e_1)$. For $x\in J_r$ iterate this
along the directed paths and stop each path at its first active site. This gives matrices $A_r$ and
$L_r$ with real entries, range at most $2r$ and norm at most $C_r$ such that
\begin{equation}\label{qd:paths}
 Y_r=A_rP+L_r(H_n-E),\qquad A_r=A_rP .
\end{equation}
At an active site the row of $A_r$ is the unit vector. The row of $A_r$ at a site of $J_r$ is the same
for all larger $r$. The entries are polynomials in $E$ and in the potential near $x$, with coefficients
that depend on the mask near $x$. So they are asymptotically local. From
$(H_n-E)\mathsf B=t+tW\mathsf B$ and $W=PW$ we obtain, for fixed $r$ and $l$,
\begin{equation}\label{qd:YBY}
 Y_r\mathsf BY_l=A_r\,b\,A_l^{\mathsf T}+O_{r,l}(t),\qquad
 P\mathsf BY_l=b\,A_l^{\mathsf T}+O_l(t)
\end{equation}
in operator norm. A matrix with norm $O(t)$ has $\|\cdot\|_{(2)}=O(\sqrt t)$.

Define
\[
 m_l=\mathbf E_*\bigl[(A_l\,\Im g\,A_l^{\mathsf T})_{00}\bigr],\qquad
 \omega_*=\mathbf E_*\bigl[W\,\Im g_{00}\bigr] .
\]
These are functions of $E$. The numbers $m_l$ increase with $l$, and $\mu\le Cm_l$, because $J_l$
contains the active set. Also $\Im\omega_*=\mu$ and $|\omega_*|\le Cm_l$. The matrix
$A_l^{\mathsf T}A_l$ is a real symmetric local matrix with $r_{A_l^{\mathsf T}A_l}=m_l$.

\begin{proposition}\label{qd:finmass}
The limit $m_\infty=\lim_lm_l$ is finite for almost every $E\in I$.
\end{proposition}

\begin{proof}
Let $\zeta_l=\mu/m_l\le C$. By \eqref{qd:swap} the matrix $b(\zeta_lA_l^{\mathsf T}A_l-d)b$ tends to zero
in $\|\cdot\|_{(2)}$ for each fixed $l$, and so by \eqref{qd:YBY}
\begin{equation}\label{qd:bdb}
 b\,d\,b=\zeta_l\,P\mathsf BY_l\mathsf BP+\text{a negligible matrix}.
\end{equation}
The left side has many singular values that are not small. To see this, let
$T=\sqrt d\,b\,d\,b\sqrt d$. Then $\|T\|\le C$, and by Ward's identity
\[
 \frac1{Nt}\operatorname{Tr}|T|\le\|\sqrt d\,b\sqrt d\|_{(2)}^2
   =\frac1N\sum_xd_x\Im g_{xx}\le C ,
\]
while $\|T\|_{(2)}^2\to\mu/2\ge c$. The singular values below $\varepsilon$ contribute at most
$C\varepsilon$ to $\|T\|_{(2)}^2$. Hence there are constants $\varepsilon_*,c_*>0$ such that $b\,d\,b$
has at least $c_*Nt$ singular values larger than $\varepsilon_*$, except on a set of retained pairs whose
measure tends to zero.

Let $\Lambda\ge1$ and $I_l(\Lambda)=\{E\in I:m_l(E)\ge\Lambda\}$. There $\zeta_l\le C/\Lambda$. By
\eqref{qd:bdb} at least $c_*Nt-o(Nt)$ singular values of $\mathsf BY_l\mathsf B$ exceed
$c\,\varepsilon_*\Lambda$, in the mean over retained pairs with $E\in I_l(\Lambda)$. The number of these is
at most twice the number of singular values of $\mathsf B$ larger than $(c\,\varepsilon_*\Lambda)^{1/2}$.
By Lemma~\ref{qd:counts}, after $n\to\infty$,
\[
 |I_l(\Lambda)|\le C\Lambda^{-1/4}
\]
with a constant that does not depend on $l$. Let $l\to\infty$ and then $\Lambda\to\infty$.
\end{proof}

Define the deterministic measurable function
\begin{equation}\label{qd:z}
 z(E)=\frac{\omega_*(E)}{m_\infty(E)} .
\end{equation}
It is bounded, and $\Im z=\mu/m_\infty>0$ for almost every $E$. No positive lower bound for $\Im z$ on
$I$ is claimed.

\subsection{Comparison with a constant shift}

\begin{proposition}\label{qd:dampthm}
Let $\mathsf C=t(H_n-E-tz(E))^{-1}$ and $\gamma>0$. Then
\[
 \mathbb E\int_{\{\Im z\ge\gamma\}}\mathbf 1_{S_n}\|P\mathsf CP-b\|_{(2)}^2\,dE\longrightarrow0 ,
\]
and
\[
 \lim_{r\to\infty}\limsup_{n\to\infty}\mathbb E\int_{\{\Im z\ge\gamma\}}
   \mathbf 1_{S_n}\|\mathsf C-A_r\,b\,A_r^{\mathsf T}\|^2_{(2)}\,dE=0 .
\]
\end{proposition}

\begin{proof}
First we show that $P\mathsf B(z-W)\mathsf B$ is negligible. We have
\[
 P\mathsf B(z-W)\mathsf B=P\mathsf B(z-W)\mathsf B(1-Y_r)+zP\mathsf B(1-Y_l)\mathsf BY_r
     +P\mathsf B(zY_l-W)\mathsf BY_r .
\]
By Lemma~\ref{qd:counts} the first term is negligible as $n\to\infty$ and $r\to\infty$. For fixed $r$ the
second is negligible as $n\to\infty$ and $l\to\infty$. By \eqref{qd:YBY} the third is
$b(zA_l^{\mathsf T}A_l-W)bA_r^{\mathsf T}+O_{r,l}(t)$. The local matrix $Q=zA_l^{\mathsf T}A_l-W$ has
\[
 r_Q=zm_l-\omega_*=\omega_*\Bigl(\frac{m_l}{m_\infty}-1\Bigr).
\]
By \eqref{qd:swap} the limit superior of the integral of $\|\cdot\|_{(2)}^2$ of this term over $I$ is at
most $C_r\int_I|\omega_*|^2(1-m_l/m_\infty)^2dE$. Since $|\omega_*|$ is bounded by $Cm_1$ and
$m_1$ is bounded, this tends to zero as $l\to\infty$ by dominated convergence. So for a given
$\varepsilon$ we choose first $r$, then $l$, then $n$.

The resolvent identity gives $\mathsf C=\mathsf B(1+(z-W)\mathsf C)$ and
\[
 P\mathsf CP-b=P\mathsf B(z-W)\mathsf CP=P\mathsf B(z-W)\mathsf B\,(1+(z-W)\mathsf C)P .
\]
Since $\|\mathsf C\|\le1/\gamma$ on $\{\Im z\ge\gamma\}$, the difference $P\mathsf CP-b$ is negligible
there. It is bounded by $C_\gamma$ in norm, and $\nu_\varepsilon(P\mathsf CP-b)\le C_\gamma/\varepsilon$
by Lemma~\ref{qd:counts} and the spectral theorem. For a matrix $T$ with $\|T\|\le C_\gamma$ we have
\[
 \mathbb E\int\mathbf 1_{S_n}\|T\|_{(2)}^2dE=\int_0^{C_\gamma}2\varepsilon\,\nu_\varepsilon(T)\,d\varepsilon ,
\]
and dominated convergence proves the first claim.

As in \eqref{qd:YBY}, \eqref{qd:paths} gives
$Y_r\mathsf CY_r=A_rP\mathsf CPA_r^{\mathsf T}+O_{r,\gamma}(t)$. For the other parts of $\mathsf C$ use
$\mathsf C\mathsf C^*=\mathsf C^*\mathsf C\le C_\gamma t^2((H_n-E)^2+t^2)^{-1}$. As in the proof of
Lemma~\ref{qd:counts}, the integral of $\|\mathsf C(1-Y_r)\|_{(2)}^2$ is at most
$C_\gamma\,\mathbb E|U_r|/N\le C_\gamma\pi_r$ for large $n$.
\end{proof}

\subsection{The profile on the torus}

Let $v$ be a fixed finitely supported complex function on $\mathbb Z^3$, and $v_x=v(\cdot-x)$ on the
torus. Let $\vartheta_n/\sqrt{T_n}\to k$ and let $\mathsf U$ be multiplication by
$\psi(y)=e^{i\vartheta_n\cdot y}$.

\begin{proposition}\label{qd:profile}
For each $\gamma>0$, as $n\to\infty$,
\begin{equation}\label{qd:profeq}
 \mathbb E\int_{\{\Im z\ge\gamma\}}\frac1N\sum_x\frac{\Im z}t\Bigl|\overline{\psi(x)}
   \langle\mathsf Cv_x,\mathsf U\mathsf Cv_x\rangle
   -\frac{\|\mathsf Cv_x\|^2}{1+\mu^{-1}k\cdot Ak}\Bigr|\,dE\longrightarrow0 .
\end{equation}
\end{proposition}

\begin{proof}
For all samples $\int t^{-1}\|\mathsf Cv_x\|^2dE\le C_\gamma$ by the spectral theorem. So the event
$\mathcal D_n$ costs $C_\gamma\mathbb P(\mathcal D_n)$. The pairs off $\mathcal D_n$ that are not
retained have measure $o(t)$, and on them we use $t^{-1}\|\mathsf Cv_x\|^2\le C_\gamma/t$. On retained
pairs replace $\mathsf C$ by $A_rbA_r^{\mathsf T}$. As $\sum_xv_xv_x^*$ is a bounded matrix, the error is
controlled by Proposition~\ref{qd:dampthm} and the Cauchy--Schwarz inequality.

It remains to consider
\[
 t^{-1}\langle A_rbA_r^{\mathsf T}v_x,\mathsf UA_rbA_r^{\mathsf T}v_x\rangle
   =t\,u_x^*\,g^*\,(A_r^{\mathsf T}\mathsf UA_r)\,g\,u_x ,\qquad u_x=A_r^{\mathsf T}v_x .
\]
Here $A_r^{\mathsf T}\mathsf UA_r=\psi A_r^{\mathsf T}A_r+O_r(\sqrt t)$. Since $g$ is symmetric, the
complex conjugate of this expression has the form \eqref{qd:im21} with $Q=A_r^{\mathsf T}A_r$ and the
frequency $-\vartheta_n$. Hence it equals
\[
 \psi(x)\,\bigl(u_x^*\Im g\,u_x\bigr)\frac{m_r}{\mu+k\cdot Ak}+o(1).
\]
For $\vartheta_n=0$ we get the same without the phase and with the denominator $\mu$. The two
quantities in \eqref{qd:profeq} therefore have the same leading term, for each fixed $r$. No limit of
$u_x^*\Im g\,u_x$ as $r\to\infty$ is needed.
\end{proof}

Note that
\begin{equation}\label{qd:imres}
 \frac{\Im z}t\,\|\mathsf Cv\|^2=\Im\langle v,(H_n-E-tz)^{-1}v\rangle .
\end{equation}
The matrix $\mu^{-1}A$ in \eqref{qd:profeq} will be combined with $\Im z=\mu/m_\infty$ to $A/m_\infty$. So
the constant $\mu$, which depends on the way in which the damping is distributed, does not occur in the
result.

\section{The resolvent profile on the lattice}\label{qd:abel}

We pass from the torus to $\mathbb Z^3$, from the special dampings $T_nz(E)$ to all small constant
dampings, and from a matrix to a scalar. In this section we use the second hypothesis of
Theorem~\ref{qd:analytic}: almost surely the spectrum of $H=H_\sigma$ in $I$ is purely absolutely
continuous. It follows that the averaged spectral measure $\nu_\sigma$ is absolutely continuous on $I$.

Let $R(w)=(H-w)^{-1}$. For a finitely supported complex function $v$ on $\mathbb Z^3$,
$\xi\in\mathbb R^3$ and $\eta>0$ put
\[
 \mathfrak A_v(E,\eta,\xi)=\eta\sum_{x\in\mathbb Z^3}e^{i\sqrt\eta\,\xi\cdot x}
       \bigl|(R(E+i\eta)v)(x)\bigr|^2 .
\]
For $\xi=0$ this equals $\Im\langle v,R(E+i\eta)v\rangle$, so $|\mathfrak A_v(E,\eta,\xi)|\le
\mathfrak A_v(E,\eta,0)$. With $\mu$, $A$ and $z$ from Sections~\ref{qd:hom} and~\ref{qd:damping}
define
\begin{equation}\label{qd:Dmatrix}
 \mathsf D(E)=\frac{2\,\Im z(E)}{\mu(E)}\,A(E)=\frac{2A(E)}{m_\infty(E)} .
\end{equation}
This is a measurable symmetric matrix. For Lebesgue-almost every $E\in I$ it is positive definite, by
the lower bound in Theorem~\ref{qd:homthm} and because $\Im z>0$. The upper bound in that theorem and
the boundedness of $z$ give $\mathsf D(E)\le C\theta^{-1}$. As $\nu_\sigma$ is absolutely continuous on
$I$, both statements hold for $\nu_\sigma$-almost every $E$.

\begin{proposition}\label{qd:abelprop}
For every finitely supported complex $v$, every $\xi\in\mathbb R^3$ and every continuous $f$ with compact
support in $I$,
\begin{equation}\label{qd:abeleq}
 \mathbb E\,\Bigl|\int f(E)\,\mathfrak A_v(E,\eta,\xi)\,dE
    -\pi\int\frac{f(E)}{1+\frac12\xi\cdot\mathsf D(E)\xi}\,d\mu_v(E)\Bigr|\longrightarrow0
 \qquad\text{as }\eta\downarrow0 .
\end{equation}
Moreover, let $\mathsf f_v$ be the density of $\mu_v$ on $I$. Then for every compact set $I_0\subset I$
\[
 \mathfrak A_v(E,\eta,\xi)\longrightarrow\frac{\pi\,\mathsf f_v(E)}{1+\frac12\xi\cdot\mathsf D(E)\xi}
 \quad\text{in }L^1(\mathbb P\otimes dE)\text{ on }I_0,\text{ as }\eta\downarrow0 .
\]
\end{proposition}

\begin{proof}
\emph{From the torus to the lattice.} Let $\gamma>0$ and $k_n\to k$, and write $t=T_n$. On
$\{\Im z\ge\gamma\}$ the resolvents at $E+tz(E)$ decay like $C_\gamma t^{-1}e^{-c_\gamma t|x-y|}$, on the
torus and on $\mathbb Z^3$. Give the sites of a box of side $L_n$ around the origin the same signs in both
models. Since $L_nt^4\to\infty$, the columns with source $v$ differ by $O_\gamma(t^{-C}e^{-c_\gamma tL_n})$
in norm. Replace the frequency $\sqrt t\,k_n$ by the nearest frequency of the torus. This changes the
phase by $o(1)$ for $|x|\le t^{-2}$, and the mass of the columns outside this ball tends to zero. The law
of the torus sample is invariant under translations and $z(E)$ does not depend on the sample, so an average over the source is an expectation at
the origin. Proposition~\ref{qd:profile} and \eqref{qd:imres} therefore give
\begin{equation}\label{qd:latprof}
 \mathbb E\int_{\{\Im z\ge\gamma\}}\Bigl|\,t\,\Im z\sum_xe^{i\sqrt t\,k_n\cdot x}
   \bigl|(R(E+tz)v)(x)\bigr|^2
   -\frac{\Im\langle v,R(E+tz)v\rangle}{1+\mu^{-1}k\cdot Ak}\Bigr|\,dE\longrightarrow0 .
\end{equation}

\emph{The density.} Let $I_0\subset I$ be compact. Then
\[
 \Im\langle v,R(E+tz)v\rangle\to\pi\,\mathsf f_v(E)
 \quad\text{and}\quad\mathfrak A_v(E,\eta,0)\to\pi\,\mathsf f_v(E)
\]
in $L^1(d\mathbb P\,dE)$, on $I_0\cap\{\Im z\ge\gamma\}$ and on $I_0$ respectively. For a fixed sample
approximate $\mathsf f_v$ in $L^1$ by a continuous function and use that the Poisson kernels at the
shifted points are bounded by $C_\gamma$ times the kernel of width $t$. The part of $\mu_v$ outside a larger
interval contributes $O(t)$. The integrals are bounded by $\pi\|v\|^2$ up to a constant, which allows dominated convergence in the
sample.

\emph{All small dampings.} Fix $\gamma>0$ and $\varepsilon\in(0,\gamma/2)$. Approximate $z$ on
$I_0\cap\{\Im z\ge\gamma\}$ by a function with finitely many values $z_i=a_i+ib_i$, $b_i\ge\gamma$, on
measurable sets $\Sigma_i$, with error at most $\varepsilon$. For $\eta>0$ put $t_i=\eta/b_i$. By (G1) there is a
final clock $T_{n_i}$, $n_i=n_i(\eta)$, with $T_{n_i}/t_i\to1$ as $\eta\to0$. It suffices to consider sequences $\eta_l\to0$, and we may pass to subsequences. Since $T_{n_i(\eta_l)}\to0$, the indices
$n_i(\eta_l)$ tend to infinity as $l\to\infty$, so we may assume that they increase strictly for each of the finitely many $i$. Then \eqref{qd:latprof} applies along $n=n_i(\eta_l)$, on
$\Sigma_i$, with the frequency $\sqrt\eta\,\xi=\sqrt{T_{n_i}}\,k_{n_i}$, so that
$k_{n_i}\to\sqrt{b_i}\,\xi$. By the resolvent identity the replacement of $E+T_{n_i}z(E)$ by
$E+t_iz_i=(E+t_ia_i)+i\eta$ changes the vector $R(\cdot)v$ by $C_\gamma(\varepsilon+o(1))$ times its norm. Thus
the first term in \eqref{qd:latprof} becomes $\mathfrak A_v(E+t_ia_i,\eta,\xi)$ up to an error
$C_\gamma(\varepsilon+o(1))\,\mathfrak A_v(E+t_ia_i,\eta,0)$. The denominator is
\[
 1+b_i\,\mu^{-1}\xi\cdot A\xi=1+\tfrac12\,\xi\cdot\mathsf D(E)\xi+O_\gamma(\varepsilon) .
\]
Let $\mathsf G=\pi\mathsf f_v/(1+\frac12\xi\cdot\mathsf D\xi)$. We have shown that
$\sum_i\mathbb E\int_{\Sigma_i}|\mathfrak A_v(E+t_ia_i,\eta,\xi)-\mathsf G(E)|dE$ has a limit superior of at most
$C_\gamma\varepsilon$. For the fixed finite partition we may undo the translations: translations are
continuous in $L^1$, the measure of the symmetric difference of $\Sigma_i$ and $\Sigma_i+t_ia_i$ tends to zero, and the
functions $\mathfrak A_v(\cdot,\eta,\xi)$ are uniformly integrable by the convergence for $\xi=0$. Let
$\varepsilon\to0$. This gives $\mathfrak A_v(\cdot,\eta,\xi)\to\mathsf G$ in $L^1$ on $I_0\cap\{\Im z\ge\gamma\}$.
The rest of $I_0$ has small measure for small $\gamma$, and uniform integrability applies again. This is the second statement, and it implies \eqref{qd:abeleq}.
\end{proof}

The limit $\eta\downarrow0$ is a full limit. This is where the variable step of Section~\ref{qd:horizons} is
used.

\subsection{Isotropy}

\begin{lemma}\label{qd:nullsets}
Let $N\subset I$ be a Borel set with $\nu_\sigma(N)=0$. Almost surely $\mathbf 1_N(H)=0$, and so $\mu_\psi(N)=0$
for all $\psi\in\ell^2(\mathbb Z^3)$ simultaneously.
\end{lemma}

\begin{proof}
For each $x$ we have $\mathbb E\,\mu_{\delta_x}(N)=\nu_\sigma(N)=0$ by translation invariance. So almost
surely $\mathbf 1_N(H)\delta_x=0$ for all $x$.
\end{proof}

\begin{proposition}\label{qd:iso}
There is a bounded Borel function $D_0:I\to[0,\infty)$ such that $\mathsf D(E)=D_0(E)\,\mathbf 1$ for
$\nu_\sigma$-almost every $E\in I$, and $D_0>0$ $\nu_\sigma$-almost everywhere.
\end{proposition}

\begin{proof}
Let $S$ be a signed permutation of the coordinate axes. It maps $\mathbb Z^3$ to itself, fixes the origin
and permutes the nearest neighbors. Moving the signs by $S$ preserves their law and conjugates $H$ by
the corresponding unitary operator, which fixes $\delta_0$. Hence for each $\eta>0$ the pair consisting of
$\int f\,\mathfrak A_{\delta_0}(E,\eta,\xi)dE$ and $\mu_{\delta_0}$ has the same law as the pair with $\xi$
replaced by $S^{\mathsf T}\xi$. Let $\mathsf L(\xi)$ denote the limit in \eqref{qd:abeleq} for $v=\delta_0$. By
\eqref{qd:abeleq} at $\xi$ and at $S^{\mathsf T}\xi$, along the same $\eta\downarrow0$, we get
$\mathsf L(\xi)=\mathsf L(S^{\mathsf T}\xi)$ almost surely. Take expectations. For all $f$
\[
 \int f(E)\Bigl[\frac1{1+\frac12\xi\cdot\mathsf D\xi}
    -\frac1{1+\frac12(S^{\mathsf T}\xi)\cdot\mathsf D(S^{\mathsf T}\xi)}\Bigr]d\nu_\sigma(E)=0 ,
\]
so $\xi\cdot\mathsf D\xi=(S^{\mathsf T}\xi)\cdot\mathsf D(S^{\mathsf T}\xi)$ for $\nu_\sigma$-almost every $E$. Take
$\xi=e_i+e_j$ and the reflection of one coordinate. This gives $\mathsf D_{ij}=0$ for $i\ne j$. Take $\xi=e_1$ and
the transpositions of coordinates. This gives equal diagonal entries. Only five pairs $(\xi,S)$ are used.
\end{proof}

Let $D=D_0$ where $\mathsf D=D_0\mathbf 1$ and $D_0>0$, and $D=1$ on the exceptional $\nu_\sigma$-null set. Then $D$ is a
bounded Borel function on $I$ with values in $(0,\infty)$. By Lemma~\ref{qd:nullsets} the limit in
\eqref{qd:abeleq} does not change almost surely if $\frac12\xi\cdot\mathsf D\xi$ is replaced by $\frac12D|\xi|^2$, for
any $v$. This $D$ is the function in Theorem~\ref{qd:analytic}.

\begin{remark}
Positivity rests on two facts. One is the lower bound for $A$, that is, for the energy that a slow plane
wave costs in the final kernel. The other is that $m_\infty<\infty$ almost everywhere. We
obtain no positive lower bound for $D$ on $I$, since we have no upper bound for $m_\infty$. Absolute
continuity enters in two ways: it identifies the limit of the resolvent masses, and it turns statements
about Lebesgue-almost every energy into statements about $\nu_\sigma$-almost every energy.
\end{remark}

\section{Deterministic times and general packets}\label{qd:time}

We complete the proof of Theorem~\ref{qd:analytic}. The input is \eqref{qd:abeleq} with
$\mathsf D=D\,\mathbf 1$, for all finitely supported complex $v$. No further property of the spectrum is
used. The argument follows \cite[Section 4]{qd:goel}. Our energy shift is only a measurable function,
which has been dealt with in Proposition~\ref{qd:abelprop}.

Let $\mathsf S_s=e^{-isH}$ and let $\mathsf U_p$ be multiplication by $e^{ip\cdot x}$. Fix a smooth function
$\mathsf F$ with compact support in $I$ and a finitely supported $v$, and put $\varphi=\mathsf F(H)v$. Fix
$\xi\in\mathbb R^3$. For $T>0$ let $p=\xi/\sqrt T$ and
\[
 Z_T(u)=\langle\mathsf S_{uT}\varphi,\mathsf U_p\mathsf S_{uT}\varphi\rangle,\qquad
 Z_\infty(u)=\int_Ie^{-uD(E)|\xi|^2}\,d\mu_\varphi(E)\qquad(u\ge0).
\]

\begin{proposition}\label{qd:timelimit}
We have $\mathbb E|Z_T(1)-Z_\infty(1)|\to0$ as $T\to\infty$.
\end{proposition}

\begin{proof}
\emph{Averages over time.} Let $\alpha>0$ and $\eta=\alpha/(2T)$. By Plancherel's theorem for the Laplace transform of
$\mathsf S_s\varphi$,
\[
 \int_0^\infty\alpha e^{-\alpha u}Z_T(u)\,du
   =\frac\eta\pi\int_{\mathbb R}\langle R(E+i\eta)\varphi,\mathsf U_pR(E+i\eta)\varphi\rangle\,dE .
\]
The norm of $R(E+i\eta)(\mathsf F(H)-\mathsf F(E))v$ in $L^2(dE;\ell^2)$ is bounded uniformly in $\eta$, since
$|\mathsf F(E')-\mathsf F(E)|\le C\min(|E-E'|,1)$. The norms of $R(E+i\eta)\varphi$ and $\mathsf F(E)R(E+i\eta)v$ are
$O(\eta^{-1/2})$. So the right side equals
\[
 \frac1\pi\int|\mathsf F(E)|^2\,\mathfrak A_v\bigl(E,\eta,\sqrt{2/\alpha}\,\xi\bigr)\,dE+O(\sqrt\eta) .
\]
By \eqref{qd:abeleq} it converges in $L^1(\mathbb P)$ to
$\int(1+D|\xi|^2/\alpha)^{-1}d\mu_\varphi=\int_0^\infty\alpha e^{-\alpha u}Z_\infty(u)\,du$. Linear combinations of
the functions $e^{-nu}$, $n\ge1$, are dense in $L^1(0,\infty)$, and $Z_T$ and $Z_\infty$ are bounded by a constant that does not
depend on the sample. Therefore
\begin{equation}\label{qd:weights}
 \int_0^\infty\mathsf w(u)Z_T(u)\,du\longrightarrow\int_0^\infty\mathsf w(u)Z_\infty(u)\,du
 \quad\text{in }L^1(\mathbb P)\text{ for every }\mathsf w\in L^1(0,\infty).
\end{equation}

\emph{A subadditive function.} Put
\[
 \rho_T(s)=\bigl(\mathbb E\,\|[\mathsf U_p,\mathsf S_s]\,\mathsf F(H)\delta_0\|^2\bigr)^{1/2}.
\]
A random bounded operator is called covariant if conjugation by a translation corresponds to a translation of the
signs. The functional $\mathbb E\langle\delta_0,\cdot\,\delta_0\rangle$ is a trace on bounded covariant
operators. The operator $[\mathsf U_p,\mathsf S_s]^*[\mathsf U_p,\mathsf S_s]$ is covariant, since the phases
cancel. By the trace property, $\rho_T(s)$ does not change if $\delta_0$ is replaced by
$\mathsf S_r\delta_x$ for any $r$ and $x$. The product rule
$[\mathsf U_p,\mathsf S_{s+r}]=[\mathsf U_p,\mathsf S_s]\mathsf S_r+\mathsf S_s[\mathsf U_p,\mathsf S_r]$ then gives
\[
 \rho_T(s+r)\le\rho_T(s)+\rho_T(r),\qquad\rho_T(-s)=\rho_T(s).
\]
Moreover
$Z_T(u+s/T)-Z_T(u)=\langle\mathsf S_{uT}\varphi,\mathsf S_s^*[\mathsf U_p,\mathsf S_s]\mathsf S_{uT}\varphi\rangle$, so
\begin{equation}\label{qd:modulus}
 \mathbb E\,|Z_T(u+s/T)-Z_T(u)|\le\|\mathsf F\|_\infty\|v\|_2\,\|v\|_1\,\rho_T(s) .
\end{equation}

\emph{Small times.} Let $Z_T^0$, $Z^0_\infty$ be the functions for $v=\delta_0$. We have $\mathsf U_p\delta_0=\delta_0$ and
$\|[\mathsf U_p,\mathsf F(H)]\|\le C|p|$. Expanding the square gives
\[
 \rho_T(uT)^2=2\,\mathbb E\|\mathsf F(H)\delta_0\|^2-2\Re\mathbb E Z^0_T(u)+O(|p|).
\]
Let $h>0$ and $0\le s\le hT$. Average the square of $\rho_T(s)\le\rho_T(r)+\rho_T(r-s)$ over $r\in[hT,2hT]$. With
\eqref{qd:weights} for the indicator of $[0,2h]$ we obtain
\begin{equation}\label{qd:rho}
 \limsup_{T\to\infty}\sup_{|s|\le hT}\rho_T(s)^2
   \le\frac Ch\int_0^{2h}\mathbb E\bigl[Z^0_\infty(0)-Z^0_\infty(u)\bigr]du .
\end{equation}
The right side tends to zero as $h\to0$, since $Z_\infty^0$ is continuous at $0$.

\emph{Conclusion.} By \eqref{qd:modulus} and \eqref{qd:rho}, $Z_T(1)$ differs from its average over
$[1,1+h]$ by a quantity whose limit superior in $L^1(\mathbb P)$ tends to zero as $h\to0$. By
\eqref{qd:weights} the average converges to that of $Z_\infty$, and $Z_\infty$ is continuous.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qd:analytic}]
Let $\varphi=\mathsf F(H)v$ as above. The measures
\[
 M_T=\sum_x|(\mathsf S_T\varphi)(x)|^2\,\delta_{x/\sqrt T}\quad\text{and}\quad
 M_\infty=\Bigl(\int_I\mathfrak g_{D(E)}(y)\,d\mu_\varphi(E)\Bigr)dy
\]
on $\mathbb R^3$ have the same total mass $\|\varphi\|^2\le C$. By Proposition~\ref{qd:timelimit} the characteristic function
of $M_T$ converges in $L^1(\mathbb P)$ to that of $M_\infty$, at each $\xi$. By Fourier inversion and dominated
convergence $\mathbb E|\int\Phi dM_T-\int\Phi dM_\infty|\to0$ for $\Phi\in C_c^\infty(\mathbb R^3)$. Since the total masses agree, a
smooth cutoff shows that the expected mass of $M_T$ outside a large ball is small, uniformly for large $T$. So the
convergence holds for all bounded continuous $\Phi$.

Now let $\psi$ be a packet with energies in $I$ and first assume $\mathbb E\|\psi\|^2<\infty$. Choose smooth functions
$0\le\mathsf F_i\le1$ with compact support in $I$ that increase to $\mathbf 1_I$, and random vectors $v_i$ with finitely many
values, all finitely supported, such that $v_i\to\psi$ in $L^2(\mathbb P;\ell^2)$. Then
$\varphi_i=\mathsf F_i(H)v_i\to\psi$ in the same sense, since $\mathbf 1_I(H)\psi=\psi$ almost surely. For fixed $i$ decompose the
probability space according to the value of $v_i$. The convergence for each of the finitely many values holds in $L^1(\mathbb P)$, so it holds on
each part, and for $\varphi_i$. On both sides of \eqref{qd:limit} the replacement of $\psi$ by $\varphi_i$ costs at most
\[
 \|\Phi\|_\infty\bigl(\|\psi\|+\|\varphi_i\|\bigr)\|\psi-\varphi_i\| .
\]
For the left side this holds because $\mathsf S_T$ is unitary. For the right side note that
$\mu_\psi$ and $\mu_{\varphi_i}$ differ in total variation by at most $(\|\psi\|+\|\varphi_i\|)\|\psi-\varphi_i\|$. The expectation of this bound tends to
zero, uniformly in $T$. For a general packet apply the result to $\mathbf 1_{\{\|\psi\|\le m\}}\psi$ and let $m\to\infty$. This
gives convergence in probability.
\end{proof}

With Theorem~\ref{qd:exists} and \cite[Theorem 1.1]{qd:companion}, Theorem~\ref{qd:main} is proved.

\section{Proofs of the further consequences}\label{qd:cors}

In this section $\sigma$ is smaller than the thresholds of Theorem~\ref{qd:main} and of \cite[Theorem 1.1]{qd:companion}, and
$I$ is the intersection of the intervals of the two theorems. It still contains $J$, and \eqref{qd:limit} remains true for
packets with energies in a smaller interval. By Theorem~\ref{qd:analytic} there is a number $K$ such that $D\le K$ outside a
$\nu_\sigma$-null set. Change $D$ to $1$ on this set and increase $K$ to at least $1$. By Lemma~\ref{qd:nullsets} this does not
affect \eqref{qd:limit}. So we may assume $0<D\le K$ on $I$. We do not track how $K$ depends on $\sigma$.

\begin{proof}[Proof of Theorem~\ref{qd:lower}]
For $R>0$ let $\Phi_R(y)=\min(|y|^2,R)$ and
\[
 \mathsf h_R(D)=\int_{\mathbb R^3}\Phi_R(y)\,\mathfrak g_D(y)\,dy .
\]
As $R\to\infty$, $\mathsf h_R(D)$ increases to the second moment $6D$. For each $T$ and $R$
\[
 \frac{X_T(\psi)}T\ge\sum_x\bigl|(e^{-iTH_\sigma}\psi)(x)\bigr|^2\,\Phi_R\bigl(x/\sqrt T\bigr),
\]
and by Theorem~\ref{qd:main} the right side converges in probability to $\int_I\mathsf h_R(D)\,d\mu_\psi$. Since
$6D\le6K$ and $\mu_\psi$ is finite, $\int_I(6D-\mathsf h_R(D))\,d\mu_\psi$ tends to zero almost surely as
$R\to\infty$, by monotone convergence. Given $\delta,\varepsilon>0$ choose $R$ such that this difference exceeds $\delta/2$ with
probability at most $\varepsilon$. Then
\[
 \limsup_{T\to\infty}\mathbb P\Bigl(\frac{X_T(\psi)}T<6\int_ID\,d\mu_\psi-\delta\Bigr)\le\varepsilon .
\]
The slope is at most $6K\|\psi\|^2$. Almost surely $\mu_\psi$ has all its mass $\|\psi\|^2$
on $I$. Then the slope is positive if $\psi\ne0$, because $D>0$ on $I$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{qd:cor}]
(i) Both sides of \eqref{qd:limit} are bounded by $\|\Phi\|_\infty\|\psi\|^2$, which is integrable. Convergence in
probability with an integrable bound implies convergence in $L^1$.

(ii) By \cite[Theorem 1.1]{qd:companion} the interval $I$ is almost surely contained in the spectrum, so
$\mathbf 1_{I'}(H_\sigma)\ne0$. Hence almost surely there is a site $y$ with $\mathbf 1_{I'}(H_\sigma)\delta_y\ne0$. The first
such site in a fixed enumeration of $\mathbb Z^3$ depends measurably on $X$, and so does the normalized vector.

(iii) Let $I'\subset I_1\cap I_2$ be an open interval and $\psi=\mathbf 1_{I'}(H_\sigma)\delta_0$. Take
$\Phi(y)=\cos y_1$, for which $\int\Phi\,\mathfrak g_D=e^{-D}$. Limits in probability are unique, so
$\int_{I'}e^{-D_1}d\mu_{\delta_0}=\int_{I'}e^{-D_2}d\mu_{\delta_0}$ almost surely. The expectation is
$\int_{I'}(e^{-D_1}-e^{-D_2})\,d\nu_\sigma=0$. As $I'$ is arbitrary, $D_1=D_2$ almost everywhere with respect to $\nu_\sigma$ on
$I_1\cap I_2$.
\end{proof}

\SectionEquations
\section{The fourth moment}\label{qd:moment}

Theorems~\ref{qd:exact} and~\ref{qd:conduct} follow from what has been proved so far together with a uniform bound for the fourth moment of the position. This section
states the bound, lists what its proof uses from the construction, and explains the steps. The proofs of Theorems~\ref{qd:momA} to~\ref{qd:momL} are in
Appendices~\ref{qd:slotapp} to~\ref{qd:timeapp}. The deduction of the two main results is in Section~\ref{qd:growth}, and a reader may go there first.

\subsection{Statements}\label{qd:momstate}

Let $J\subset(-6,6)$ be compact and let $I$ and $w_0$ be as in Proposition~\ref{qd:construction}. In this section and in the
appendices about the moment we use \emph{one fixed step} $q\in[1-w_0,1)$ and one fixed value of the factor $\kappa$, say $\kappa=1$. No limit of the environment is taken here, so
the varying step of Section~\ref{qd:horizons} is not needed. The construction with this step is another construction than the good run of Section~\ref{qd:good}. The two need not be compared, because the moment
bound is finally a statement about the operator $H_\sigma$ on tori and on the lattice, in which the construction does not occur.

For a horizon $m$ write $t=t_m$ for the final clock, $L=L_m$ for the side of the torus, $N=L^3$ and
\[
 S=\log(1/t) .
\]
By the choice of $L$ in the companion paper $t^{-20}\le L\le2t^{-20}$. We only use $L\le4t^{-20}$. Let $D$ be the final active set, $g$ the final Green matrix on $D$, both at an energy
$E\in I$, and let $d(\cdot,\cdot)$ be the $\ell^1$ distance on the torus. Let $j_0=j_0(m)$ be the first stage with
\[
 \log(1/t_{j_0})\ge S/100 .
\]
Then $t_{j_0}\approx t^{1/100}$, and clearings still take place at much later stages. A stage is called \emph{late} if it is at least $j_0$. When $S$ is large, all late clocks are small.

\begin{theorem}[Moments between active sites]\label{qd:momA}
There is $\sigma_1\in(0,1]$ such that for each fixed $0<\sigma<\sigma_1$ there is a constant $C_A\ge1$ with the following property. For all $K_0>0$ and $\delta_0\in(0,1)$ there is a
number $S_0$ such that for every horizon with $S\ge S_0$ there are
\begin{enumerate}
\item an event $\mathcal G$, which does not depend on the energy, with $\mathbb P(\mathcal G^c)\le Ct^{9000}$, where $C$ does not depend on $m$, $K_0$ and $\delta_0$, namely the event of Lemma~\ref{qd:goodev}, which itself does not depend on $K_0$ and $\delta_0$, and
\item a finite set of energies, off which
\begin{equation}\label{qd:momAeq}
 \mathbb E\Bigl[\mathbf 1_{\mathcal G}\sum_{i,l\in D}t\,|g_{il}|^2\bigl(\sqrt t\,d(i,l)\bigr)^p\Bigr]\le(C_Ap)^{C_Ap}\,N
\end{equation}
for every $E\in I$ and every even integer $p$ with $4\le p\le K_0S^{1-\delta_0}$.
\end{enumerate}
\end{theorem}

The order of the quantifiers matters. The constant $C_A$ is chosen before $K_0$ and $\delta_0$, and $p$ may grow with the horizon, but more slowly than $S$. There is no factor that depends on $S$ on
the right side.

\begin{theorem}[All sites of the torus]\label{qd:momB}
Let $\sigma<\sigma_1$, with $\sigma_1$ decreased if necessary, and let $[c_1,c_2]\subset I$. There is a constant $C$ such that for every horizon with sufficiently small $t$
\begin{equation}\label{qd:momBeq}
 \frac1N\,\mathbb E\int_{c_1}^{c_2}\sum_{x,l}t\,\bigl|(H_m-E-\mathrm it)^{-1}_{xl}\bigr|^2\bigl(1+\sqrt t\,d(x,l)\bigr)^4dE\le C ,
\end{equation}
where $H_m=-\operatorname{Adj}+\sigma X$ is the operator on the torus with its true independent fair signs, and $x,l$ run through all sites.
\end{theorem}

The number of stages runs through all large integers. So the final clocks $t_m$ in Theorem~\ref{qd:momB} tend to zero, and $t_m\le Q\,t_{m+1}$ with a constant $Q$.

\begin{theorem}[Lattice, deterministic times]\label{qd:momC}
Let $\sigma$ be as in Theorem~\ref{qd:momB}, and let $F:\mathbb R\to\mathbb C$ be smooth with compact support in $I$. There are constants $C_F$ and $T_F$ with
\begin{equation}\label{qd:momCeq}
 \mathbb E\sum_{x\in\mathbb Z^3}|x|^4\,\bigl|(e^{-\mathrm iTH_\sigma}F(H_\sigma)\delta_0)(x)\bigr|^2\le C_F\,T^2\qquad(T\ge T_F).
\end{equation}
\end{theorem}

\begin{theorem}[Lattice, all small dampings]\label{qd:momL}
Let $\sigma$ be as in Theorem~\ref{qd:momB}, and let $\mathsf K\subset I$ be compact. There are constants $C$ and $\eta_0>0$ such that for all $0<\eta\le\eta_0$
\begin{equation}\label{qd:momLeq}
 \mathbb E\int_{\mathsf K}\sum_{x\in\mathbb Z^3}\eta\,\bigl|\bigl((H_\sigma-E-\mathrm i\eta)^{-1}\delta_0\bigr)(x)\bigr|^2\bigl(\eta|x|^2\bigr)^2dE\le C .
\end{equation}
\end{theorem}

The constants depend on $\sigma$. We do not follow this dependence. The filter $F$ in Theorem~\ref{qd:momC} is essential: nothing is said about energies near the band edges.

\subsection{What is used from the construction}\label{qd:momuse}

Fix an energy $E\in I$ off the finite set of energies that are endpoints of cells of any sample. The following lemma collects the facts about late stages. The word \emph{bad} is used as follows. A slot of the first trial of a tile is bad at $E$
if its prestate violates the global prestate bounds \cite[(26)]{qd:companion} at $E$, if an inner test of the trial fails at $E$ at this slot or before, or if a count alarm occurs at this slot or before.
By the \emph{history at $E$} before a tile we mean what has been read before it along the branch of the energy $E$. Answers that were read at other energies are not part of it. They may contain the future of a site of the tile.

\begin{lemma}\label{qd:late}
Let $\sigma$ be small and fixed. There are constants $C,c,c'>0$, independent of the horizon, such that for all horizons with small $t$ and all late stages with clock $\tau$ the following holds.
\begin{enumerate}
\item \emph{Quiet stages.} Suppose that at the energy $E$ no site is pending at the beginning of a stage, and that no slot of a first trial of the stage is bad. Then every first trial is
committed, no site is pending at the end of the stage, all active sites are coupled, and the clearing is void. The stage consists of a sweep of first trials and of at most two exact resets.
\item \emph{Violations are rare.} Conditionally on a history at $E$ before the tile that occurs on some sample without a prior discard, the probability that some slot of its first trial violates a prestate bound or an inner test at $E$ before a count alarm is at most
$\exp(-c\tau^{-c'})$.
\item \emph{Moduli.} During the sweep, before every slot of a first trial that is not bad, and at the end of the sweep if no slot was bad, $\bigl||A_i|-|A_i^0|\bigr|\le C\sqrt\tau$ for every active site $i$, where $A^0_i$ is the value at the beginning of the stage. The bound holds
for processed and for unprocessed sites.
\item \emph{Resets.} With $h=\sqrt\tau\,g$, a reset replaces $h$ by a matrix $h'$ on the same sites with $h'-h=h\zeta h'$, where $\zeta$ is diagonal and $\|\zeta\|\le C\tau^{1/2+a_1}$. It changes the numbers $|A_i|$ by at most $C\tau^{a_1}$. Here
$a_1>0$ depends only on the exponents of the companion paper.
\item \emph{Density.} In every cube of side $l\le L$ with $l^3\ge16\tau^{-1.03}$ at least half of the sites are active.
\end{enumerate}
Items \textup{(iii)} to \textup{(v)} hold for every sample whose history at $E$ before the slot or boundary in question occurs on some sample that has not been discarded before it, if $E$ is off the endpoints of cells.
\end{lemma}

\begin{proof}
(i) A site becomes pending by a failed trial, by a provisional conversion near a pending site, or in a clearing. The clearing acts only near pending sites. So none of this occurs. An auxiliary active site is pending at every stage boundary, since it stays pending until it is installed. So without pending sites all active sites are coupled. On a coupled site the first reset changes only $r_i$. By
the comparison in \cite[Section 8]{qd:companion}, which is used in Section~\ref{qd:sweep} in the same way, a rejection of the first trial at the representative energy implies a bad slot at $E$.

(ii) This is \cite[Proposition 7.1]{qd:companion} together with \cite[Section 8, ``Two implications at a possible crossing'']{qd:companion}, by which a violation of a prestate bound is preceded or accompanied by the failure of an inner test. For the modified rules see
Proposition~\ref{qd:construction}. The count alarm is the only event in the trial whose probability is a mere power of the clock.

(iii) A site whose sign changes is installed. For a coupled site that survives its update, $A_i'=A_i/(1-\Delta r_i)^2$ with an increment $\Delta$ without change of sign, so $|\Delta|\le C\tau/\sigma$. At an auxiliary site $A_i=\ell_i$ does not change in an update. An unprocessed site has not changed since the
beginning of the stage, apart from a conversion, which does not occur in a quiet stage and changes $|A_i|$ by $O(\tau^{5000})$ in general. The bound $C\sqrt\tau$ is not the best one, but suffices.

(iv) A reset changes the diagonal of the matrix that is inverted, on active sites, by a real or complex diagonal matrix of norm at most $C\tau\cdot\tau^{s/2}\log(2/\tau)$, by \cite[Lemma 6.1]{qd:companion}. The resolvent identity gives the formula with $\|\zeta\|\le
C\tau^{1/2+s/2}\log(2/\tau)$. At a coupled site $A_i$ is a smooth function of $a_i$ and $\tau r_i$, and at an auxiliary site $A_i=\ell_i$. A reset
keeps $a_i$ and $\ell_i$ and changes $r_i$ by at most $C\tau^{s/2}\log(2/\tau)$. Take for $a_1$ any positive number below $s/2$.

(v) As in the proof of \cite[Lemma 3.1]{qd:companion} the terminal sites are contained in the union of families of groups, one family for the sweep and one for the clearing of each stage up to the present one. A group of the family of clock $\tau'$ has at most $M'$ sites, and different groups of one family
have distance at least $R'$, with $(M',R')=(C\tau'^{-3u},c\tau'^{-\chi})$ or $(C\tau'^{-1-e_h},c\tau'^{-8})$. In a cube of side $l$ there are at most $C(1+l^3/R'^3)$ groups of the family. So the number of terminal sites in the cube is at most
\[
 C\sum_{\tau'\ge\tau}\bigl(\tau'^{-3u}+\tau'^{-1-e_h}\bigr)+C\,l^3\sum_{\tau'}\bigl(\tau'^{3\chi-3u}+\tau'^{23-e_h}\bigr) .
\]
The second sum is small for small $\sigma$, and the first is at most $C\tau^{-1-e_h}$, which is smaller than $\tau^{-1.03}$ by a power of $\tau$. Since $C\tau^{0.02}$ is small, both terms together are at most $l^3/2$.
\end{proof}

We also use the decay of $g$ from \cite[Lemma 3.2]{qd:companion}, the broad comparison \eqref{qd:broad} of Dirichlet forms, the bounds \eqref{qd:coef} for the coefficients of one slot, and Lemma~\ref{qd:mult}. The common mask of Appendix~\ref{qd:maskapp} rests on
the choice of the random signs and on the locality of the rules.

\subsection{Why the order of the moment has to grow}\label{qd:whygrow}

It would be simpler to work with one fixed order, for instance $p=4$ in \eqref{qd:momAeq}. We did not find such an argument, and the following explains the length of the proof.

The passage from Theorem~\ref{qd:momA} to Theorem~\ref{qd:momB} has to add the sites that are terminal at the end. They form clusters. The values of the resolvent at a cluster of diameter $r$ are determined by the values at its active neighbors, through a recursion along one
coordinate, and this may cost a factor $e^{Cr}$. Clusters have two origins. A cluster that comes from changes of sign alone depends only on the times and places of these changes, which are independent of the true signs. It costs a bounded factor. A cluster that comes from a
numerical failure depends on the signs in a complicated way, and all that is known is that its probability is at most $\exp(-cr^{\eta})$ with a small exponent $\eta$. This is not enough to pay for $e^{Cr}$.

At the distance $e^\ell/\sqrt t$ clusters of diameter above $r=\ell^{2/\eta}$ are so rare that they may be neglected. For the others the cost $e^{Cr}$ has to be compensated by the decay of the kernel, and a moment of order $p$ yields a decay $e^{-cp\ell}$. So $p$ has to be of the order $r/\ell$. If $r$ is larger than $S$ it may be replaced by $S$: by Lemma~\ref{qd:goodev} and the bound $1/t$ for the entries of the resolvent, the cost
is never more than a power of $1/t$. The quotient is then at most $S^{1-\eta/2}$. So $p$ has to grow with $S$, but it may grow more slowly than $S$. This is the reason for the range $4\le p\le K_0S^{1-\delta_0}$ and for the insistence on a constant
$(C_Ap)^{C_Ap}$ in which no other quantity of the horizon occurs.

\subsection{Outline of the proof of Theorem~\ref{qd:momA}}

\emph{A group of stages.} Consider late stages $n<n'$, and let $\alpha=t_{n'}/t_n$. If the comparison \eqref{qd:rec} held without error, its iteration would give
\begin{equation}\label{qd:grouprec}
 F_{n'}=\alpha\,\bigl(1-(1-\alpha)F_n\bigr)^{-1}F_n .
\end{equation}
The sweep estimate of Section~\ref{qd:sweep} controls the error in a norm on bounded functions, and with a power of the clock. This says nothing about high moments of the distance. We need an inequality for the
sum of the entries with the weight $\varrho(i,l)=1+(d(i,l)/R)^p$, where $R=t^{-2\cdot10^{-20}}$. Appendix~\ref{qd:slotapp} studies one slot. Its idea is to follow not the kernel but the value that
\eqref{qd:grouprec} assigns to the present kernel, that is, the final kernel under the idealized dynamics. We call it the \emph{potential}. At a slot of the site $x$ the idealized dynamics are changed only by the actual random displacement minus its idealized version. The change of the potential is an
explicit matrix whose conditional mean is small. The first order part of the mean is small because the mean displacement of the coefficient is small. The second order part contains the square of the displacement. For most pairs of sites it is small by a cutoff argument, and for the
remaining ones by the multiplier bound of Lemma~\ref{qd:mult}, applied to a signed sum. Appendix~\ref{qd:grpapp} adds the slots of a tile, the tiles of a sweep, the resets and the stages of a group. The result is Proposition~\ref{qd:groupprop}: the mean of the weighted sum
of $F_{n'}$ is at most $A_0^p$ times that of the right side of \eqref{qd:grouprec}, up to an error that is exponentially small in $S$, provided that $t_n\le(pS)^{40}t_{n'}$.

\emph{The chain.} The matrix $F_n$ is, up to a small error and after conjugation by the vector $p=(p_x)$, which is bounded above and below, a Markov matrix that is reversible with respect to the weights $p_x^2$. The kernel \eqref{qd:grouprec} is the law of the position of the chain after a random number of steps with a geometric law of mean
about $1/\alpha$. By the upper bound for the Dirichlet form, a jump of the chain has a second moment of order $1/t_n$. If all jumps were of this size, the position after $1/\alpha$ steps would be at distance $(\alpha t_n)^{-1/2}=t_{n'}^{-1/2}$, with moments of order $p$
bounded by $(Cp)^{Cp}$. Longer jumps are controlled by the moment of $F_n$ itself. They are rare, and on the new scale $t_{n'}^{-1/2}$ their contribution has the small factor $\alpha^{p/2-1}$. This is carried out in Appendix~\ref{qd:chainapp}. It gives, for the normalized moment
$Y_n=t_n^{p/2}\,\mathbb E\sum d(i,l)^pF_{n,il}$, taken over the samples without a violation so far, an inequality of the form
\[
 Y_{n'}\le(Cp)^{Cp}N+\tfrac12\beta^p\,Y_n ,\qquad\beta^8=\alpha ,
\]
if $\alpha^{-1}$ is a suitable power of $pS$. Iteration over the groups from $j_0$ to $m$ forgets the initial value, and Theorem~\ref{qd:momA} follows. The factor $A_0^p$ of each group does no harm, because it is absorbed by the factor $\alpha^{p/8}$, if $S$ is large depending on $A_0$.

\subsection{Outline of the proofs of Theorems~\ref{qd:momB} to~\ref{qd:momL}}

\emph{The mask.} The final active set depends on the energy. Appendix~\ref{qd:maskapp} constructs a random set of sites, the \emph{mask}, that does not depend on the energy and contains all terminal sites, at all energies and all late stages. Its connected components are small: the
probability that the component of a given site reaches a distance $r$ is at most $r^{-2000003}$, and apart from an event that depends only on the changes of sign it is at most $C\exp(-cr^\eta)$.

\emph{Cross blocks.} Let $P$ be the set of sites off the mask. All these sites are active at all energies. Appendix~\ref{qd:transapp} compares $g$ with the resolvent that has the constant damping $t$ on $P$ and none elsewhere. The two are related by a formula with bounded factors, and
the difficulty is to control the part of the kernel between two sets at a distance $e^\ell/\sqrt t$. The quantity used is $\log\det(1+Z^*Z)$ for a block $Z$. It is bounded by the square sum of $Z$, it is almost insensitive to perturbations of small rank and to
multiplication by large factors, and its behavior under analytic continuation in the energy is governed by Jensen's formula. In this way one passes from the energies of the construction to the true resolvent at height $t$. The commutators needed here have an order that grows with $\ell$. Their size is
controlled by Theorem~\ref{qd:momA} with $p$ of this order.

\emph{All end points.} In the last step the sites of the mask are added. For components that come from changes of sign, one uses that these changes are independent of the signs, so that conditioning on their absence at both end points costs a factor at most $2$. The
remaining components are so rare that the loss $e^{Cr}$, applied inside the logarithm, is harmless.

\emph{Time and lattice.} Theorem~\ref{qd:momC} follows from Theorem~\ref{qd:momB} by Plancherel's formula in the time variable, commutators with the coordinate functions, and a comparison of the torus with the lattice by polynomial approximation. Here one uses that the side of the torus is at least $t^{-20}$. Theorem~\ref{qd:momL} is the
same comparison for the resolvent, together with a bound that connects different dampings. See Appendix~\ref{qd:timeapp}.

\setcounter{equation}{0}
\section{Exact growth and conductivity}\label{qd:growth}

We prove Theorems~\ref{qd:exact} and~\ref{qd:conduct}. The input is Theorem~\ref{qd:lower}, Corollary~\ref{qd:cor}(i) and~(ii), Proposition~\ref{qd:abelprop}, Lemma~\ref{qd:nullsets}, Proposition~\ref{qd:iso}, the theorem of the companion paper, and the two bounds on the lattice, Theorems~\ref{qd:momC} and~\ref{qd:momL}.

\emph{Choice of the interval.} Let $J\subset(-6,6)$ be compact. Theorem~\ref{qd:lower}, the theorem of the companion paper and Section~\ref{qd:moment} give three open intervals that contain $J$. For $I$ we take an open
interval that contains $J$ and whose closure is contained in each of them, and for $\sigma_0(J)$ the smallest of the thresholds. All statements of Theorems~\ref{qd:main} and~\ref{qd:lower} remain true on the smaller interval, with the restriction of $D$. So $0<D\le d_*$ on $I$ for a number $d_*$, and
$D$ agrees $\nu_\sigma$-almost everywhere with the function $D_0$ of Proposition~\ref{qd:iso}.

\subsection{Uniform integrability}

\begin{lemma}\label{qd:ui}
For $T>0$ and for $T=\infty$ let $M_T$ be random finite Borel measures on $\mathbb R^3$ with $M_T(\mathbb R^3)\le M$ for a constant $M$. Suppose that
\[
 \lim_{T\to\infty}\mathbb E\,\Bigl|\int\Phi\,dM_T-\int\Phi\,dM_\infty\Bigr|=0
\]
for every bounded continuous $\Phi$, and that $\mathbb E\int|y|^4dM_T\le C$ for all large $T$. Then $\mathbb E\int|y|^4dM_\infty\le C$. If $\Phi$ is continuous with $|\Phi(y)|\le C_0(1+|y|)^{\mathsf a}$, $\mathsf a\ge0$, and
$\mathsf q\ge1$ satisfies $\mathsf a\mathsf q<4$, then
\[
 \lim_{T\to\infty}\mathbb E\,\Bigl|\int\Phi\,dM_T-\int\Phi\,dM_\infty\Bigr|^{\mathsf q}=0 .
\]
\end{lemma}

\begin{proof}
We have $\mathbb E\int\min(|y|^4,R)\,dM_\infty\le C$ for each $R$, because the integrand is bounded and continuous. Let $R\to\infty$.

Choose $\mathsf p>\mathsf q$ with $\mathsf a\mathsf p\le4$. Then $\mathsf p>1$ and $|\Phi|^{\mathsf p}\le W$ with $W(y)=C_0^{\mathsf p}(1+|y|)^4$, and there is a constant $C'$ with
$\mathbb E\int W\,dM_T\le C'$ for all large $T$ and for $T=\infty$. In particular $\Phi$ is almost surely integrable for $M_T$. Let $\Phi_R=\max(-R,\min(\Phi,R))$. Since
$|\Phi-\Phi_R|\le R^{1-\mathsf p}|\Phi|^{\mathsf p}\le R^{1-\mathsf p}W$, the random variable $Z_T=\int\Phi\,dM_T-\int\Phi\,dM_\infty$ satisfies
\[
 \limsup_{T\to\infty}\mathbb E|Z_T|\le2C'R^{1-\mathsf p}
\]
for each $R$, so $\mathbb E|Z_T|\to0$. By H\"older's inequality $|\int\Phi\,dM_T|^{\mathsf p}\le M^{\mathsf p-1}\int W\,dM_T$, so $\mathbb E|Z_T|^{\mathsf p}\le C''$ for large $T$. For every $s>0$ and $z\ge0$ we have
$z^{\mathsf q}\le s^{\mathsf q-1}z+s^{\mathsf q-\mathsf p}z^{\mathsf p}$, as one sees by distinguishing $z\le s$ and $z>s$. Hence
\[
 \limsup_{T\to\infty}\mathbb E|Z_T|^{\mathsf q}\le s^{\mathsf q-\mathsf p}C'' ,
\]
and $s\to\infty$ gives the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{qd:exact}}

Let $\psi=\sum_jF_j(H_\sigma)w_j$ be a smooth packet with energies in $I$. We have $\mathbf 1_I(H_\sigma)\psi=\psi$ in every sample and
\begin{equation}\label{qd:psibd}
 \|\psi\|\le\sum_j\|F_j\|_\infty\|w_j\|=:B .
\end{equation}

\emph{Fourth moments.} We claim that $\mathbb E\sum_x|x|^4|(e^{-\mathrm iTH_\sigma}\psi)(x)|^2\le C_\psi T^2$ for all large $T$. The packet is a finite linear combination of vectors $F(H_\sigma)\delta_y$, so by the Cauchy--Schwarz inequality we may assume that
$\psi=F(H_\sigma)\delta_y$. A translation by $y$ preserves the law of the signs and maps $F(H_\sigma)\delta_y$ to $F(H_\sigma)\delta_0$, with $H_\sigma$ taken at the translated signs. Since $|x|^4\le8|x-y|^4+8|y|^4$, the claim follows from
Theorem~\ref{qd:momC} and \eqref{qd:psibd}.

\emph{Convergence.} Let
\[
 M_T=\sum_x\bigl|(e^{-\mathrm iTH_\sigma}\psi)(x)\bigr|^2\,\delta_{x/\sqrt T},\qquad
 M_\infty=\Bigl(\int_I\mathfrak g_{D(E)}(y)\,d\mu_\psi(E)\Bigr)dy .
\]
These measures have total mass $\|\psi\|^2\le B^2$. For bounded continuous $\Phi$ the integrals converge in $L^1(\mathbb P)$ by Corollary~\ref{qd:cor}(i). By the first step $\mathbb E\int|y|^4dM_T\le C_\psi$ for all large $T$. So
Lemma~\ref{qd:ui} applies and gives (ii).

For (i) take $\Phi(y)=y_iy_j$ with $\mathsf a=2$. The Gaussian density $\mathfrak g_D$ has the covariance matrix $2D\,\mathbf 1$, so $\int y_iy_j\,dM_\infty=2\delta_{ij}\int_ID\,d\mu_\psi$. The statement on $X_T(\psi)$ follows by addition over $i=j$.

\emph{Normalization.} Let $Z_T$ be the difference in (i), or the difference $X_T(\psi)/T-6\int_ID\,d\mu_\psi$. For $\varepsilon,\mathsf m>0$
\[
 \mathbb P\bigl(\psi\ne0,\ |Z_T|\ge\varepsilon\|\psi\|^2\bigr)\le\mathbb P\bigl(0<\|\psi\|^2<\mathsf m\bigr)+\mathbb P\bigl(|Z_T|\ge\varepsilon\mathsf m\bigr) .
\]
Let first $T\to\infty$ and then $\mathsf m\to0$. This is the remark after Theorem~\ref{qd:exact}.

\emph{The mean.} For $\psi=F(H_\sigma)\delta_0$ we have $d\mu_\psi=|F|^2d\mu_{\delta_0}$. Take expectations in (i) with $\mathsf q=1$, multiply by $\ell_i\ell_j$ and add. Since $\mathbb E\mu_{\delta_0}=\nu_\sigma$, this gives (iii). If $F\ne0$, then $|F|$ is positive on a nonempty open
interval $I'\subset I$. The measure $\nu_\sigma$ charges $I'$: by Corollary~\ref{qd:cor}(ii) almost surely $\mathbf 1_{I'}(H_\sigma)\ne0$, and $\nu_\sigma(I')=0$ would imply $\mathbf 1_{I'}(H_\sigma)=0$ almost surely, by Lemma~\ref{qd:nullsets}. As $D>0$, the integral
$\int_I|F|^2D\,d\nu_\sigma$ is positive. \qed

\begin{remark}
Only the fourth moment is used, and the range $\mathsf q<2$ is what it gives. The times are deterministic and the disorder is fixed. We do not get convergence for almost every sample along all $T$. For a packet that is not smooth the first step of the proof is missing. The limit law
holds for it, and so does the lower bound of Theorem~\ref{qd:lower}.
\end{remark}

\subsection{Proof of Theorem~\ref{qd:conduct}}

Fix $\ell\in\mathbb R^3$. For $E\in I$ and $\eta>0$ write $R=(H_\sigma-E-\mathrm i\eta)^{-1}$, $A=\Im R$ and $\phi=R\delta_0$. The entries of $R$ decay exponentially in the distance, with a rate that depends on $\eta$ only.

\emph{Step 1: the current as a norm.} We have $A=\eta R^*R=\eta RR^*$. All operators in the definition of $\mathfrak s_\ell$ are bounded and covariant, and $\mathbb E\langle\delta_0,\cdot\,\delta_0\rangle$ is a trace on such operators. Insert the first formula for the first factor $A$ and the second formula for the
second one, and move the last factor $R^*$ to the front. Since $v_\ell$ is self-adjoint,
\begin{equation}\label{qd:kubo1}
 \pi\,\mathfrak s_\ell(E,\eta)=\eta^2\,\mathbb E\langle\delta_0,R^*v_\ell R^*\,Rv_\ell R\,\delta_0\rangle=\eta^2\,\mathbb E\,\|Rv_\ell R\delta_0\|^2 .
\end{equation}
In particular $\mathfrak s_\ell\ge0$.

\emph{Step 2: the current as a second moment.} The function $u(x)=\ell\cdot x$ satisfies $u\delta_0=0$ and $[H_\sigma,u]=-\mathrm iv_\ell$. The vector $u\phi$ is in $\ell^2(\mathbb Z^3)$, and
\[
 (H_\sigma-E-\mathrm i\eta)\,u\phi=u\,\delta_0+[H_\sigma,u]\phi=-\mathrm iv_\ell\phi .
\]
Hence $u\phi=-\mathrm iRv_\ell R\delta_0$, and \eqref{qd:kubo1} becomes
\begin{equation}\label{qd:kubo2}
 \pi\,\mathfrak s_\ell(E,\eta)=\mathbb E\sum_x\eta^2(\ell\cdot x)^2|\phi(x)|^2 .
\end{equation}

\emph{Step 3: a finite difference.} Let $h>0$. We use the profile $\mathfrak A_{\delta_0}$ of Section~\ref{qd:abel}. With $s=\sqrt\eta\,h\,\ell\cdot x$ and $|s^2-2(1-\cos s)|\le s^4$ we get
\[
 \Bigl|\eta^2(\ell\cdot x)^2|\phi(x)|^2-\frac{2}{h^2}\,\eta\,\bigl(1-\cos s\bigr)|\phi(x)|^2\Bigr|\le h^2|\ell|^4\,\eta|\phi(x)|^2\bigl(\eta|x|^2\bigr)^2 .
\]
Sum over $x$, take expectations and integrate over the compact set $\mathsf K\subset I$. By Theorem~\ref{qd:momL} there is a constant $C$ with
\begin{equation}\label{qd:kubo3}
 \int_{\mathsf K}\Bigl|\pi\,\mathfrak s_\ell(E,\eta)-\frac2{h^2}\,\mathbb E\,\Re\bigl[\mathfrak A_{\delta_0}(E,\eta,0)-\mathfrak A_{\delta_0}(E,\eta,h\ell)\bigr]\Bigr|dE\le C|\ell|^4h^2
\end{equation}
for all $h>0$ and $0<\eta\le\eta_0$.

\emph{Step 4: the limit.} Let $\mathsf f$ be the density of $\mu_{\delta_0}$ on $I$. It exists almost surely, and $\mathbb E\,\mathsf f=\rho_\sigma$ almost everywhere. By the second part of Proposition~\ref{qd:abelprop}
\[
 \mathfrak A_{\delta_0}(E,\eta,\xi)\longrightarrow\frac{\pi\,\mathsf f(E)}{1+\frac12D(E)|\xi|^2}\qquad\text{in }L^1(\mathbb P\otimes dE)\text{ on }\mathsf K ,
\]
for each $\xi$, as $\eta\downarrow0$. The proposition has the matrix $\mathsf D$ in place of the scalar $D$. This makes no difference: by Proposition~\ref{qd:iso} and Lemma~\ref{qd:nullsets}, almost surely $\mathsf f=0$ at almost every energy at which $\mathsf D\ne D\,\mathbf 1$. We take expectations. The second term in \eqref{qd:kubo3} converges in $L^1(\mathsf K)$ to
\[
 \frac{2\pi\rho_\sigma}{h^2}\Bigl(1-\frac1{1+\frac12Dh^2|\ell|^2}\Bigr)=\frac{\pi|\ell|^2\rho_\sigma D}{1+\frac12Dh^2|\ell|^2} ,
\]
and this differs from $\pi|\ell|^2\rho_\sigma D$ by at most $\frac\pi2|\ell|^4h^2\rho_\sigma D^2$. As $D\le d_*$ and $\int_I\rho_\sigma\,dE\le1$,
\[
 \limsup_{\eta\downarrow0}\int_{\mathsf K}\bigl|\mathfrak s_\ell(E,\eta)-|\ell|^2\rho_\sigma(E)D(E)\bigr|\,dE\le(C+d_*^2)\,|\ell|^4h^2 .
\]
The left side does not depend on $h$. Let $h\to0$. \qed

\begin{remark}
The two theorems use the same function $D$, because both limits are read off from the profile of the good run. The proof of Theorem~\ref{qd:conduct} gives no statement for a prescribed energy, since the bound of Theorem~\ref{qd:momL} is an integral over energies, and the profile is determined almost everywhere only.
\end{remark}

\RunningEquations
\section{The Lean proof}\label{qd:lean}

Proofs of Theorems~\ref{qd:main}, \ref{qd:lower}, \ref{qd:exact} and~\ref{qd:conduct} in Lean~4 with the library Mathlib accompany this paper. This section says what it
proves, how it can be checked, and where it differs from the text. Lean checks the proof of a theorem as the theorem is
stated in Lean. It does not check the text of this paper or of any other paper.

\subsection{The statement}

The statement for Theorem~\ref{qd:main} reads as follows. Here \texttt{Config3D} is the space of sign patterns with the product measure
\texttt{bernoulliMeasure3D}, \texttt{Hilb3D} is $\ell^2(\mathbb Z^3)$, \texttt{evol} is $e^{-\mathrm iTH_\sigma}$, \texttt{spos T x} is
$x/\sqrt T$, \texttt{vectorMeasure} is the spectral measure $\mu_\psi$, and \texttt{heat (D E)} is the density $\mathfrak g_{D(E)}$. We
write the quantifiers in the usual notation.

\begin{small}
\begin{verbatim}
def DiffusesOn (s u v : Real) (D : Real -> Real) : Prop :=
  forall psi : Config3D -> Hilb3D,
    AEStronglyMeasurable psi bernoulliMeasure3D ->
    (almost surely, psi w in range (spectralProj s w (Ioo u v))) ->
    forall Phi : R3 -> Real, Continuous Phi ->
    (exists B, forall y, |Phi y| <= B) ->
    forall eps > 0, Tendsto (fun T => bernoulliMeasure3D {w | eps <=
      | (sum over x, ||evol s w T (psi w) x||^2 * Phi (spos T x))
        - integral over E of (integral over y, Phi y * heat (D E) y)
          d (vectorMeasure s w (psi w)) |}) atTop (nhds 0)

def DiffusionTheorem : Prop :=
  forall a b, -6 < a -> a <= b -> b < 6 ->
    exists u v, -6 < u and u < a and b < v and v < 6 and
    exists s0 > 0, forall s, 0 < s -> s < s0 ->
      exists D : Real -> Real,
        Measurable D and (forall E, 0 < D E) and DiffusesOn s u v D

theorem diffusion_main : DiffusionTheorem
\end{verbatim}
\end{small}

This is a transcription into plain characters, with bound variables renamed and three expressions written in
words. The exact source is in the files \texttt{PrefixStageDiffusion.lean} and \texttt{PrefixStageMain.lean}
of the code, whose address is in Subsection~\ref{qd:leansize}. The theorem
\texttt{diffusion\_main} has no hypotheses. In particular, purely absolutely continuous spectrum is not assumed. The
theorem of the companion paper is proved in the same code, under the name \texttt{anderson\_main}. The function $D$ is defined on the
whole line, and only its values on $(u,v)$ matter. None of the definitions on which the statement depends refers to the
construction, to a horizon or to the factor $\kappa$.

Theorem~\ref{qd:lower} is contained in \texttt{diffusion\_finite}. This is one statement with one interval, one $\sigma$, one $D$
and one bound $K$. It contains the limit law, the inequality $0<D\le K$, the lower bound for the growth of $X_T$ for every
packet, and, in every open subinterval of $I$, a packet that has norm one almost surely and finite second moment at every time and in every
sample. The three parts of Corollary~\ref{qd:cor} are separate theorems.

Theorems~\ref{qd:exact} and~\ref{qd:conduct} are contained in \texttt{exact\_diffusion}, the strongest statement of the project. In the same transcription it reads

\begin{small}
\begin{verbatim}
def ExactDiffusion : Prop :=
  forall u v, -6 < u -> u < v -> v < 6 ->
    exists s0 > 0, forall s, 0 < s -> s < s0 ->
      (dosW s u v is absolutely continuous) and
      exists (D : Real -> Real) (K : Real),
        Measurable D and (forall E, 0 < D E and D E <= K) and
        DiffusesOn s u v D and GrowthAndConductivity s u v D and
        GrowsLinearly s u v D and FiniteExamples s u v D

theorem exact_diffusion : ExactDiffusion
\end{verbatim}
\end{small}

It has no hypotheses. Here \texttt{dosW} is the restriction of $\nu_\sigma$ to the window $(u,v)$. The first part of \texttt{GrowthAndConductivity} is a structure \texttt{LinearGrowth}. It contains, for finite sums
of smooth functions of the operator applied to finitely supported vectors, the three parts of Theorem~\ref{qd:exact}, the convergence of the sums, the finiteness and positivity of the slope, and the normalized version. The second
part is Theorem~\ref{qd:conduct}, with the density defined as a Radon--Nikodym derivative. The last two parts of the statement are those of Theorem~\ref{qd:lower} and Remark~\ref{qd:finite}. The statement holds on every window $(u,v)$ with $-6<u<v<6$ itself. So it is slightly stronger than the
text, where the interval $I$ is only known to contain $J$. The limit of $X_T(\psi)/T$ is written out as a separate theorem \texttt{mean\_square\_limit}, whose hypothesis is a part of \texttt{exact\_diffusion}.

\subsection{Address, axioms and size}\label{qd:leansize}

The code is public in the folder \texttt{diffusion} of the repository
\begin{center}\small\href{https://github.com/shok-ing/anderson-3d-lean/tree/v2}{\texttt{https://github.com/shok-ing/anderson-3d-lean/tree/v2}}\end{center}
at the tag \texttt{v2}. The earlier tag \texttt{v1} contains Theorems~\ref{qd:main} and~\ref{qd:lower}, but not \texttt{exact\_diffusion}. The folder \texttt{spectrum} contains the code of the companion paper and, in \texttt{spectrum/paper}, that paper. Each folder is built on its own.

The code uses Lean 4.35.0-rc3 and the Mathlib commit
\begin{center}\small\texttt{5e0c4e5239cb0a2d86d68a884bf52cfd963fce22}.\end{center}
The theorem \texttt{diffusion\_main} rests on 912 modules of the project. Of these, 907 are in the
library \texttt{Anderson3D} and 5 in the library \texttt{AndersonTools}. The project with the theorem \texttt{exact\_diffusion} has $1057+5$ modules.

On 22 December 2026 all $1062$ modules were compiled in one run, from a folder without compiled files of the project and with a compiled copy of Mathlib. The run had no errors, and one warning, about a Mathlib module that has been renamed. The theorems \texttt{diffusion\_main}, \texttt{diffusion\_finite},
\texttt{exact\_diffusion} and \texttt{mean\_square\_limit} use only the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In particular no \texttt{sorry} is left. The program \texttt{leanchecker} accepted all $1062$ modules. Mathlib itself was not checked again.

The file \texttt{Restate.lean} states once more, using only Mathlib and short definitions at the top of the file, Theorem~\ref{qd:main}, the convergence of $X_T(\psi)/T$ in mean from Theorem~\ref{qd:exact}(i), and Theorem~\ref{qd:conduct}. The other parts of Theorem~\ref{qd:exact} are not restated there.
There $\mu_\psi$ is given by its moments. The file proves these statements from the theorems above, and it also proves that there are packets to which they apply. The restatements use the same three axioms. The
file is not a part of the proof or of the default build.

\subsection{How to check it}

With the version manager \texttt{elan} installed, the following commands in the folder \texttt{diffusion} fetch the compiled Mathlib and build the
project.
\begin{verbatim}
lake exe cache get
lake build
\end{verbatim}
The axioms are printed by a file that imports the module of the theorem and contains
\begin{verbatim}
#print axioms DiffuSketch.diffusion_main
#print axioms DiffuSketch.diffusion_finite
#print axioms Anderson3D.Exact.exact_diffusion
\end{verbatim}
The command \texttt{lake env leanchecker} followed by the name of a module gives the declarations of this module to the kernel once more, in a separate process. After the build,
the command \texttt{lake env lean Restate.lean} checks the restatement. A reader who
wants to know what has been proved has to read the statement and the definitions that it uses. The latter are in the modules
\texttt{Defs}, \texttt{OperatorSpectral}, \texttt{SpectralProjection}, \texttt{VectorMeasure}, \texttt{DiffuOp}, \texttt{DiffuLevy},
\texttt{DiffuPacket} and \texttt{PrefixStageDiffusion}, for \texttt{diffusion\_finite} also in \texttt{DiffuTime}, \texttt{DiffuFinalLow} and \texttt{DiffuFinalFin}, and for \texttt{exact\_diffusion} moreover in \texttt{DiffuIso}, \texttt{CorollaryDos}, \texttt{MsdFinal}, \texttt{MsdFinalPkt}, \texttt{MsdFinalCond}, \texttt{MsdFinalTrace}, \texttt{MsdFinalPois} and
\texttt{MsdMainCond}.

AI agents of this project reviewed the Lean statement and the assembly of the final theorem, and found no error and no open hypothesis. This does not replace a review by a
specialist.

\subsection{Correspondence of results}

The table lists the Lean theorems that correspond to the results of the text. The statements agree in content but not
always in form, see Subsection~\ref{qd:leandiff}. Names of theorems are given without their namespace.

\begingroup
\small
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}
\begin{longtable}{@{}p{.36\textwidth}p{.33\textwidth}p{.25\textwidth}@{}}
\toprule
Result & Name in Lean & Module\\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{qd:main} & \texttt{diffusion\_main} & \texttt{PrefixStageMain}\\
Theorem~\ref{qd:lower}, Remark~\ref{qd:finite} & \texttt{diffusion\_finite} & \texttt{DiffuFinalFin}\\
Theorems~\ref{qd:exact}, \ref{qd:conduct} & \texttt{exact\_diffusion} & \texttt{ExactDiffusion}\\
\quad limit of $X_T(\psi)/T$ & \texttt{mean\_square\_limit} & \texttt{ExactMeanSquare}\\
Corollary~\ref{qd:cor}(i) & \texttt{DiffusesOn.l1} & \texttt{DiffuFinalCor}\\
Corollary~\ref{qd:cor}(ii) & \texttt{diffusion\_withPackets} & \texttt{DiffuFinalCor}\\
Corollary~\ref{qd:cor}(iii) & \texttt{coef\_unique} & \texttt{DiffuFinalCor}\\
\cite[Theorem 1.1]{qd:companion} & \texttt{anderson\_main} & \texttt{MainTheorem}\\
$\nu_\sigma$ absolutely continuous on $I$ & \texttt{acW\_small} & \texttt{DiffuCond}\\
\addlinespace
Lemma~\ref{qd:greedy} & \texttt{greedy\_cuts} & \texttt{PrefixLemma}\\
Lemma~\ref{qd:reach} & \texttt{exists\_reach} & \texttt{VarStepReach}\\
Lemma~\ref{qd:baire} & \texttt{Fat.exists\_diag} & \texttt{VarStepDiag}\\
Section~\ref{qd:horizons}, the sequence & \texttt{exists\_horSeq\_sweep} & \texttt{VarStepSweep}\\
\addlinespace
Definition~\ref{qd:gooddef} & \texttt{RunData}, \texttt{Good} & \texttt{DiffuIface}\\
Theorem~\ref{qd:exists} & \texttt{goodRuns} & \texttt{PrefixStageMain}\\
\quad (G2) & \texttt{run\_records} & \texttt{BdryRunRec}\\
\quad (G3) & \texttt{run\_energy} & \texttt{BdryRunRec}\\
\quad (G4) & \texttt{run\_rows} & \texttt{BdryRunRows}\\
\quad (G5) & \texttt{exists\_prefix} & \texttt{DiffuPrefixRun}\\
\quad (G6) & \texttt{run\_endpoint} & \texttt{BdryRunRec}\\
Theorem~\ref{qd:analytic} & \texttt{RunData.diffusion\_good} & \texttt{DiffuThm}\\
\quad with Theorem~\ref{qd:exists} as hypothesis & \texttt{diffusion\_of\_good} & \texttt{DiffuThm}\\
\addlinespace
Theorem~\ref{qd:sweepthm} & \texttt{sweepEstimate\_run} & \texttt{AugSweepRun}\\
Lemma~\ref{qd:elim} & \texttt{elimination} & \texttt{AugSweepElim}\\
Lemma~\ref{qd:extbound} & \texttt{ext\_bound} & \texttt{AugSweepElim}\\
Expansion \eqref{qd:record} & \texttt{record\_eq} & \texttt{AugSweepRec}\\
Tail bound \eqref{qd:tilefreed} & \texttt{trial\_freedman} & \texttt{AugSweepFreed}\\
\addlinespace
Lemma~\ref{qd:flips} & \texttt{run\_flips\_eventually} & \texttt{PrefixTreeInst}\\
Definition~\ref{qd:tame}, Lemma~\ref{qd:decide}(ii) & \texttt{TameOn}, \texttt{stableOn\_le} & \texttt{PrefixTree}\\
Lemma~\ref{qd:decide}, other parts & several lemmas & \texttt{PrefixTree}, \texttt{PrefixTreeAnalysis}, \texttt{PrefixLemma}\\
Proposition~\ref{qd:layers}, sweep & \texttt{sweepInput} & \texttt{PrefixRuleSweep}\\
Proposition~\ref{qd:layers}, resets & \texttt{resetInput\textsubscript{1}}, \texttt{resetInput\textsubscript{2}} & \texttt{PrefixResetInput}\\
Proposition~\ref{qd:layers}, clearing & \texttt{clearInput} & \texttt{PrefixClearInput}\\
Lemma~\ref{qd:exactloc} & \texttt{exists\_loc\_run} & \texttt{DiffuExactRun}\\
Limit law \eqref{qd:lawconv} & \texttt{lawAvoid} & \texttt{PrefixStageMain}\\
 & \texttt{exists\_limit\_law} & \texttt{PrefixLimitLaw}\\
\addlinespace
Theorem~\ref{qd:homthm} & \texttt{homogenization} & \texttt{DiffuHom}\\
Lemma~\ref{qd:frozenlemma} & \texttt{frozen\_trial}, \texttt{frozen\_lower} & \texttt{DiffuMin}\\
Lemma~\ref{qd:freeze}, $B$ and $C$ & \texttt{DB\_m}, \texttt{C\_frozen} & \texttt{DiffuChain}\\
\quad transposed statement, as used & \texttt{DBt\_j}, \texttt{eta\_frozen} & \texttt{DiffuChain}\\
\quad $K$, $B'$, $C'$ & \texttt{sq\_small} & \texttt{DiffuChain}\\
Proposition~\ref{qd:collapse} & \texttt{collapse} & \texttt{DiffuColl}\\
Proposition~\ref{qd:insert}(i) & \texttt{im21} & \texttt{DiffuIns}\\
Proposition~\ref{qd:insert}(ii) & \texttt{im22} & \texttt{DiffuIns2}\\
\addlinespace
Identity \eqref{qd:paths} & \texttt{path\_mat} & \texttt{DiffuPath}\\
Proposition~\ref{qd:finmass} & \texttt{fin\_mass} & \texttt{DiffuDampFin}\\
Proposition~\ref{qd:dampthm} & \texttt{ins\_van}, \texttt{zz\_small} & \texttt{DiffuDampZ}\\
 & \texttt{damped\_of\_small} & \texttt{DiffuDampCmp}\\
Proposition~\ref{qd:profile} & \texttt{exists\_profile} & \texttt{DiffuDamp}\\
\addlinespace
Proposition~\ref{qd:abelprop} & \texttt{weakAbel\_of\_torus} & \texttt{DiffuVolRun}\\
 & \texttt{exists\_matrix} & \texttt{DiffuDamp}\\
\quad $L^1(\mathbb P\otimes dE)$, relative to the mass & \texttt{profile\_L1} & \texttt{MsdFinalL1}\\
Lemma~\ref{qd:nullsets} & \texttt{vm\_null\_of\_dos} & \texttt{DiffuIso}\\
Proposition~\ref{qd:iso} & \texttt{isotropy\_pos} & \texttt{DiffuIso}\\
Proposition~\ref{qd:timelimit} & \texttt{time\_limit} & \texttt{DiffuLimit}\\
Section~\ref{qd:time}, tests and packets & \texttt{levy\_in\_mean} & \texttt{DiffuLevy}\\
 & \texttt{packet\_limit} & \texttt{DiffuPacket}\\
\addlinespace
Theorem~\ref{qd:momA} & \texttt{theoremA\_of\_groupInput} & \texttt{MomThmA}\\
\quad the event $\mathcal G$ & \texttt{Rows.exists\_good} & \texttt{MsdGood}\\
Theorem~\ref{qd:momB} & \texttt{resolventFourth\_of\_theoremA} & \texttt{MomAvgRun}\\
Theorem~\ref{qd:momC} & \texttt{moment4\_of\_resolventFourth} & \texttt{MomTimeFinal}\\
Theorem~\ref{qd:momL} & \texttt{latticeFourth\_of\_\allowbreak resolventFourth} & \texttt{MsdLat}\\
Lemma~\ref{qd:late}(i) & \texttt{quiet\_run}, \texttt{quiet\_coupled} & \texttt{MomRunMarks}\\
\quad (ii) & \texttt{runViol\_cond\_prob} & \texttt{AugRunViolRun}\\
\quad (iii) & \texttt{run\_modulus} & \texttt{MomRunModulus}\\
\quad (iv), first reset & \texttt{first\_reset\_diag} & \texttt{MomRunReset}\\
\quad (iv), second reset & \texttt{run\_second\_reset} & \texttt{MomRunMarks}\\
\quad (v) & \texttt{run\_density} & \texttt{MomRunDens}\\
Lemma~\ref{qd:ui} & \texttt{tendsto\_lq} & \texttt{MsdFinalLp}\\
Theorem~\ref{qd:exact} from the moment bound & \texttt{linearGrowth\_of\_weakAbel} & \texttt{MsdFinal}\\
Theorem~\ref{qd:conduct} from the moment bound & \texttt{conductivity\_L1\_of\_profile} & \texttt{MsdFinalL1}\\
\addlinespace
Lemma~\ref{qd:slotres} & \texttt{weighted\_res} & \texttt{MsdWeight}\\
Lemma~\ref{qd:cuts} & \texttt{cutB\_ok}, \texttt{rhoW\_cuts} & \texttt{MsdScale}\\
Proposition~\ref{qd:slotchange} & \texttt{pot\_change} & \texttt{MsdPot}\\
Lemma~\ref{qd:jumpform} & \texttt{jump\_split} & \texttt{MsdSplit}\\
Lemma~\ref{qd:first} & \texttt{first\_order}, \texttt{cutSum\_op} & \texttt{MsdMean}, \texttt{MsdOp}\\
Lemma~\ref{qd:second} & \texttt{second\_order} & \texttt{MsdTwo}\\
Proposition~\ref{qd:slotprop} & \texttt{slot\_drift} & \texttt{MsdSlot}\\
\quad along the run & \texttt{slot\_sum}, \texttt{drift\_num} & \texttt{MsdTileRun}, \texttt{MsdTileNum}\\
\quad for the slots of the run & \texttt{tile\_slotOk} & \texttt{MsdTileOk}\\
\addlinespace
Lemma~\ref{qd:local} & \texttt{LocK.near} & \texttt{MsdLocNear}\\
Lemma~\ref{qd:torusbox} & \texttt{tile\_rows}, \texttt{src\_point} & \texttt{MsdLocNear}, \texttt{MsdLocSrc}\\
Lemma~\ref{qd:tilemean} & \texttt{tile\_box\_mean}, \texttt{tile\_obs} & \texttt{MsdLocMean}, \texttt{MsdLocStep}\\
Lemma~\ref{qd:sweepmean} & \texttt{sweep\_obs} & \texttt{MsdLocColour}\\
Lemma~\ref{qd:smallchange} & \texttt{cut\_prod}, \texttt{reset\_cls} & \texttt{MsdLocReset}\\
Lemma~\ref{qd:stagestep} & \texttt{pass\_step}, \texttt{stage\_step} & \texttt{MsdPass}, \texttt{MomLocStage}\\
Proposition~\ref{qd:groupprop} & \texttt{exists\_groupInput} & \texttt{MomLocMain}\\
\addlinespace
Lemma~\ref{qd:chform} & \texttt{exists\_split\_le} & \texttt{GapALegalFormEnergy}\\
Lemma~\ref{qd:chpoin} & \texttt{density\_poincare}, \texttt{run\_poincare} & \texttt{MsdJump}, \texttt{MomRunDens}\\
Lemma~\ref{qd:chjump} & \texttt{jump\_of\_form} & \texttt{MsdJump}\\
\quad at a stage boundary & \texttt{jump\_of\_dual}, \texttt{legal\_jump} & \texttt{MsdStage}\\
Lemma~\ref{qd:chform2} & \texttt{form\_le} & \texttt{MsdChain}\\
Lemma~\ref{qd:chsum} & \texttt{total\_le}, \texttt{return\_le}, \texttt{count\_le} & \texttt{MsdChain}\\
Proposition~\ref{qd:chmom} & \texttt{chain\_moment\_split} & \texttt{MsdChain}\\
Proposition~\ref{qd:fwd} & \texttt{green\_moment\_split}, \texttt{fwd\_le} & \texttt{MsdStage}, \texttt{MomFwd}\\
Subsection~\ref{qd:recproof}, recursion & \texttt{group\_Y}, \texttt{rec\_chain}, \texttt{start\_Y} & \texttt{MomThmARec}\\
\quad the event $\mathcal N(E)$ & \texttt{numEv\_prob}, \texttt{alive\_of\_good} & \texttt{MomThmANum}\\
\addlinespace
Lemma~\ref{qd:splitmark} & \texttt{markE\_supp}, \texttt{exists\_marks} & \texttt{MsdMask}, \texttt{MsdMaskRun}\\
Lemma~\ref{qd:cover} & \texttt{run\_terminal\_sub} & \texttt{MsdMaskRun}\\
Lemma~\ref{qd:perc} & \texttt{perc\_poly}, \texttt{reach\_exp} & \texttt{MsdPercB}, \texttt{MsdPerc}\\
Proposition~\ref{qd:components} & \texttt{Rows.exists\_components} & \texttt{MsdGood}\\
Lemma~\ref{qd:goodev} & \texttt{badEv\_prob}, \texttt{Rows.exists\_good} & \texttt{MsdGood}\\
\addlinespace
Lemma~\ref{qd:removal} & \texttt{removal\_vec} & \texttt{MomAvgReduce}\\
Lemma~\ref{qd:weighths} & \texttt{hs\_weight}, \texttt{op\_small} & \texttt{MomAvgMask}\\
Lemma~\ref{qd:trunc} & \texttt{exists\_trunc\_mask} & \texttt{MomAvgMask}\\
Lemma~\ref{qd:ld} & \texttt{gd\_lowRank}, \texttt{det\_cs} & \texttt{MsdLogDet}\\
Proposition~\ref{qd:crossblock} & \texttt{cross\_decomp} & \texttt{MsdCross}\\
 & \texttt{cross\_block\_rank} & \texttt{MomAvgRank}\\
Lemma~\ref{qd:poisson} & \texttt{gd\_halfPlane}, \texttt{gd\_transfer} & \texttt{MsdPoisson}\\
Estimate \eqref{qd:height} & \texttt{energy\_transfer} & \texttt{MsdEnergy}\\
Lemma~\ref{qd:absorb} & \texttt{absorb} & \texttt{MsdAbsorb}\\
Proposition~\ref{qd:scaleblock} & \texttt{block\_avg}, \texttt{height\_avg} & \texttt{MomAvgBlock}, \texttt{MomAvgEnergy}\\
\quad parameters & \texttt{exists\_params} & \texttt{MomAvgNum}\\
Lemma~\ref{qd:rows}, $y<S$ & \texttt{local\_rec} & \texttt{MomAvgRec}\\
\quad $y=S$ & \texttt{local\_comm} & \texttt{MomAvgComp}\\
Lemma~\ref{qd:twosets} & \texttt{hs\_ends}, \texttt{ends\_gd} & \texttt{MsdAbsorb}, \texttt{MomAvgEnds}\\
Proposition~\ref{qd:farmass} & \texttt{pair\_avg}, \texttt{colour\_avg} & \texttt{MomAvgPairs}\\
 & \texttt{far\_mass}, \texttt{scale\_mass} & \texttt{MomAvgFar}, \texttt{MomAvgScale}\\
Sum over the scales & \texttt{horizon\_fourth} & \texttt{MomAvgSum}\\
\addlinespace
Lemma~\ref{qd:product} & \texttt{prod\_two}, \texttt{second\_mul} & \texttt{MsdProduct}\\
Lemma~\ref{qd:filter} & \texttt{taylor\_bound} & \texttt{MomTimeTaylor}\\
Proposition~\ref{qd:torustime} & \texttt{planch\_hs} & \texttt{MomTimeAvg}\\
 & \texttt{vol\_bound}, \texttt{col\_bound} & \texttt{MomTimeTorus}\\
Lemma~\ref{qd:widths} & \texttt{second\_resolvent} & \texttt{MsdProduct}\\
 & \texttt{width\_torus} & \texttt{MsdLatWidth}\\
Lemma~\ref{qd:compare}, times & \texttt{near\_far} & \texttt{MomTimeFinal}\\
\quad resolvents & \texttt{res4\_le} & \texttt{MsdLatCube}\\
\end{longtable}
\addtocounter{table}{-1}
\endgroup

Proposition~\ref{qd:construction} has no single counterpart. Its content is spread over the modules on the stages of the
construction and enters through \texttt{exists\_horSeq\_sweep} and the theorems listed for (G2), (G3) and (G6). A list for the steps of its proof is in
Subsection~\ref{qd:indlean}. Proposition~\ref{qd:stored}, Lemmas~\ref{qd:mult}, \ref{qd:recbounds}, \ref{qd:Ksmall} and~\ref{qd:counts} are proved in the text in a form that
does not appear as one theorem in the code.

\subsection{Differences between the text and the formal proof}\label{qd:leandiff}

The text follows the formal proof in its plan and in the main steps. It is not a transcription of it, and the
formal proof is not a line-by-line check of the text. The differences that we know are these.

\begin{itemize}
\item \emph{Tiles.} The formal construction uses tiles of side $\lceil t^{-6}\rceil$ with an irregular last tile and additional colors at the seam of the
torus. The text uses side lengths that are powers of two, and so has no seam.
\item \emph{Cuts in the energy.} Formally the greedy cells of the level cuts are formed on a dyadic mesh of $[-8,8]$, old cuts outside
that interval are kept, and the bound for the number of cells is $3|S|+1$ instead of the $2|S|+1$ of Lemma~\ref{qd:greedy}. A cell is an interval $(a,b]$ between
two neighboring cuts of a finite set, and it is closed on the right. As in the text, exact states are used at energies off the finitely many cuts of the run. The proof of the limit law works at the
energies of a countable set that is closed under taking midpoints, where the text speaks of cells.
\item \emph{Constants in the rules.} The rules (R3) to (R9) of the text and of the formal proof have the same form, with one factor $\kappa$ that occurs on one side of
each comparison. Some constants differ. The initial mesh has the exponent $5001$ (text: $5004$). In the block tests of the clearing the formal proof divides the bounds by $\kappa$, where the text multiplies
them, the bounds have other constant factors, and the radius in the diagonal test is a fixed multiple of $t^{.31\delta}$. The only test of the scores is the bound $8\kappa\ell$. The formal proof follows the scores from the base
$\frac52\ell$ with increments of at most $5\ell$ (text: $\frac94\ell+t^{2500}$ and $\frac23\ell$), and it has other shifts of the energy, margins in the comparison of matrices, and
numbers and sizes of cuts than the companion paper.
\item \emph{Potential norm.} The norm in the tests is formed with the inverse Laplacian of the torus. It depends on $L_n$, and its convergence
is proved. The text uses the local norm \cite[(12)]{qd:companion}.
\item \emph{Exceptional sets.} Both proofs exclude a countable set of limit steps $q_*$. The formal proof also excludes a countable set of values for the steps $q_n$ of the
horizons, which the text does not need.
\item \emph{Sweep estimate.} The exponents differ. The formal estimate is stated at an exact energy with an exceptional event of small probability.
\item \emph{Homogenization.} The formal proof works along ultrafilters at a fixed sample and energy. The text uses subsequences.
\item \emph{Terminal sites.} The formal proof uses an explicit bound for the density of sites with an exceptional path. The text quotes the companion paper.
\item \emph{Packets with finite second moment.} The commutator bound of Remark~\ref{qd:finite} is proved in the text only. The
formal proof obtains the finite second moments from the decay of the entries of $F(H_\sigma)$. That the packet does not vanish
is shown there for functions $F$ that are equal to $1$ on an interval. For general $F\ne0$ it is shown there that $F(H_\sigma)\delta_0$ is not almost surely zero.
\item \emph{Fourth moment.} Theorem~\ref{qd:momC} is stated formally for real $F$. Apply it to the real and the imaginary part. The convergence of $X_T(\psi)/T$ is stated formally in mean and in probability. For $1<\mathsf q<2$ it follows from
Theorem~\ref{qd:exact}(i) by addition of three terms. The infinite sums converge there almost surely for all large $T$. In the text they converge in every sample for every $T$. Theorem~\ref{qd:momB} is formally stated along one sequence of horizons.
The theorem \texttt{horizon\_fourth} is the version for one horizon. In the formal version of Lemma~\ref{qd:late}(i) the hypothesis is that no trial is rejected and no count alarm occurs. The text assumes that no slot is bad at $E$, which is compared with this in the proof. In the formal
construction no sample is discarded, the run continues for all samples, and the exceptional events are removed in the estimates.
\item \emph{Appendices~\ref{qd:slotapp} to~\ref{qd:timeapp}.} The plan and the order of the constants are the same. The formal proof has explicit constants, often far from optimal, and other values of some rates and exponents. The event $\mathcal G$ is formed there from the single failures at all late
stages, also after the cutoff, and does not refer to a discard. Lemma~\ref{qd:poisson} is proved there with a Cayley map from the mean value on a circle. Lemma~\ref{qd:compare} has two formal versions. The one for times approximates the exponential by its Taylor polynomials. The one for
resolvents uses the exponential decay of the entries of the resolvent at a positive damping.
\item \emph{Data at auxiliary sites.} In the formal environment the sign is recorded only at sites that are not auxiliary.
\end{itemize}
None of these points concerns the statement of the theorem.

\section{Use of AI systems}\label{qd:ai}

This work was produced by AI systems. The original proof was written mainly by GPT~6.3 Astra, with contributions by Gemini
Neon. Claude wrote the text of this paper and the Lean proof. The Lean proof builds on the code for the companion paper, which
was written by Gemini Neon and Claude. AI systems also carried out the reviews of the text and of the Lean statement.

The author directed the work through custom agentic tooling. The work has not undergone human review. Lean checks the proof of the
theorem as it is stated in Lean, but it does not check that this statement is equivalent to the result in the paper.

\appendix
\section{The induction for the modified rules}\label{qd:induction}

This appendix proves Proposition~\ref{qd:construction}. It goes through the induction of
\cite{qd:companion} in the order of that paper. Where an argument of \cite{qd:companion}
is not affected by the change of rules, we quote it with its number. Where a changed rule enters, we give the
argument. The letters $\beta,a,s,k,\eta$ have their meaning from
\cite[(2)]{qd:companion}, and $z_j=\log(1/t_j)$. The \emph{sweep $j$} leads from the clock $t_{j-1}$ to the clock $t_j$.

\subsection{The order of the constants}\label{qd:indconst}

The constants are chosen in the following order. Each depends only on the earlier ones and on
$J$.
\begin{enumerate}
\item The interval $I$, the exponents \cite[(2)]{qd:companion}, $K_0$, $\alpha_0$, $A_{\rm tail}$, $P$ and the integer $B$.
\item The compact sets for $r_i$ and $a_i+1/r_i$ and the spatial constant, with fixed margins around the
starting values in \cite[Proposition 4.1]{qd:companion}, and the
requirement $q\ge\frac34$. Then the number $N_c$ of colors and the exponent $d<\min(10^{-27},\eta/(100N_c))$.
\item The number $w_0$. The estimate of the weighted rows in \cite[Section 7]{qd:companion} gives, for $w=1-q$, a bound
$C_wt^r\exp(C_{\rm row}w\log(2/t))$ in which $C_{\rm row}$ depends only on (i) and (ii). Choose $w_0<\frac14$ with
$C_{\rm row}w_0<d/4$. Then every $w\in(0,w_0]$ is admissible.
\item The step $q\in[1-w_0,1)$. Then the constants that depend on $w$: those of the forms in
\cite[(5)]{qd:companion}, with fixed margins and chosen such that they also enclose the range of the numbers $M_i^{-1}$ in \cite[(19)]{qd:companion}, the bound $|a_i|\le C_w\lambda$, the constant $A_\circ$ of \cite[(48)]{qd:companion}, and the constant $C_0$ that fixes the number of iterations in the stored reset.
\item The threshold $\sigma(q)\in(0,1)$.
\item The disorder $\sigma<\sigma(q)$ and the horizon $m$, subject to the one condition
\begin{equation}\label{qd:mcond}
 4q^m\le\tfrac9{16}\sigma^2 .
\end{equation}
\end{enumerate}
The factor $\kappa$ does not occur in the list. In all estimates it enters through
$\frac{15}{16}\le\kappa\le1$ only, so every choice can be made before $\kappa$ is known.

Condition \eqref{qd:mcond} replaces the words ``$m$ sufficiently large'' in \cite{qd:companion}, which are used there for two purposes. One is
$\lambda\le2\sigma$, that is $q^m\le\frac34$. The other is $j_*\ge1$ for
$j_*=\max\{j:z_j\le z_m/2\}$, that is $t_m\le t_1^2$. This follows from
$t_m\le\frac43\sigma^2q^m$ and $t_1^2\ge q^2\sigma^4\ge\frac9{16}\sigma^4$. The inequality $j_*<m$ holds since $z_m>0$. All
comparisons of a radius with $L\ge t_m^{-20}$ hold for small $\sigma$, since the radii at a clock $t_j\ge t_m$
are at most $t_j^{-12}$, and $t_j\le4\sigma^2$.
If $q\le q'<1$ then \eqref{qd:mcond} holds as soon as $4q'^m\le\frac9{16}\sigma^2$. This condition is
uniform in $q$.

\subsection{The assertion}\label{qd:indass}

We use the graph of \cite[Section 11]{qd:companion} with its layers, its vertices (tiles, sites and potential
clearing trials), the input and output cells of a vertex, and the ancestral history of an input cell. An \emph{assignment} $\omega$ is a
value of all independent coordinates of the graph. For fixed $m$ there are finitely many vertices, histories and cells. Let
$\mathsf Z_m$ be the set of all endpoints of cells, over all vertices and all assignments. It is finite, and it depends on $q,\kappa,\sigma$ and $m$. We
call $E\in I\setminus\mathsf Z_m$ \emph{admissible}. The spectra that \cite{qd:companion} excludes in addition play no role here, because the damped inverses
exist at every real energy.

The assertion $\mathsf A(n)$ says that the statements (A1) to (A4) below hold after the layer $n$, for every admissible $E$ and for the following assignments. If
the layer $n$ belongs to a stage $j\le j_*$, these are all assignments. If it belongs to a stage $j>j_*$, these are the assignments
for which, at every admissible energy, no site is pending after the stage $j_*$ and no trial after this stage and up to the layer $n$ fails.
\begin{enumerate}
\item[(A1)] \emph{Exposure.} The statements (i) to (iv) of \cite[Section 11, ``Conditional laws and the two uses of comparison'']{qd:companion}
hold. They say which reports have been read at nonpending, provisional and pending sites, and that no part of a path that a later centered
request needs has been read.
\item[(A2)] \emph{Stored data.} At each site the stored data are determined by the cell of $E$ and its history. Reports, scales, status and
terminal values are those of the exact state. The stored parameters satisfy
$\|\widehat r-r\|_\infty\le t^{5000}$ at stage boundaries and after resets, and $\|\widehat r-r\|_\infty=O(t^{5000})$ inside a sweep.
\item[(A3)] \emph{Coordinates.} The numbers $r_i$, and $a_i+1/r_i$ at coupled sites, are in the compact sets described below,
$|a_i|\le C_w\lambda$ and $|A_i-1|\le C\lambda$. The terminal metric satisfies \cite[(8)]{qd:companion}.
\item[(A4)] \emph{Bounds for the exact state.} At a stage boundary and after the first reset these are the bounds \cite[(5)]{qd:companion}, after the
first reset with the slack stated at the end of \cite[Section 8]{qd:companion}. After $l$ colors of a sweep at clock $t$ they are
\begin{gather*}
 |U_i|\le Ct^s,\qquad H_i\le.75H+CHt^{k/4},\qquad S_i\le t^{\delta/2+\eta/4-ld},\\
 (1+\operatorname{dist}(i,j))^\beta|W_{ij}|\le C_{\rm in}+Ct^s\quad(i\ne j),\qquad\|(I+K)/2\|\le.95 ,
\end{gather*}
together with \cite[(18), (20)]{qd:companion}. After the clearing they are the bounds
\cite[(72), (73)]{qd:companion} and the comparison of the forms in \cite[Section 10]{qd:companion}.
\end{enumerate}

Some of the constants depend on the stage. There are two kinds of bounds. In each stage the following are restored with the same constants: the equation $U=0$, the stored error, the bounds $.9$ for $\|(I+K)/2\|$ and $.75H$ for $H_i$, and
the coefficient $1+t^k$ in \cite[(5)]{qd:companion}. The other bounds lose a little in each stage. Fix a number $\vartheta>0$ that is smaller than half of each exponent occurring in these losses. At the boundary $j$ the two constants of the broad form comparison, the
constant $C'$ of \cite[(5)]{qd:companion} and the spatial constant are the starting ones, enlarged by the factor $\prod_{i\le j}(1+t_i^\vartheta)$. The displacements of $r_i$ and of $a_i+1/r_i$ from the starting sets are at most
$C_w\lambda+\sum_{i\le j}t_i^\vartheta$. The reason is as follows. At a coupled site $a_i+1/r_i$ is changed by resets only. Since $|a_i|\le\lambda$ there, $r_i$ differs by $O(\lambda)$ from the value it would have with
$a_i=0$, however many updates there were. The conversion, which occurs at most once at each site, moves $r_i$ by $O(\lambda)$ again, and after it only resets change $r_i$. The first term covers these two
contributions, and the sum covers the resets. The real increments of an auxiliary site change $a_i$ and not $r_i$. Their sum over all stages is $O_w(\lambda)$, which gives $|a_i|\le C_w\lambda$. Inside a stage the
constants are at most those of its end, except for the forms on the ports in \cite[(18)]{qd:companion}, whose constants depend on $w$ but not on the stage. Since
\[
 \sum_it_i^\vartheta\le\frac{t_0^\vartheta}{1-q^\vartheta},
\]
all these constants stay within the margins chosen in Subsection~\ref{qd:indconst}(ii) and (iv) if $\sigma(q)$ is small. When we call constants fixed, we mean the constants with these margins.

The assertion is made for the layers that do not lie inside a reset. All layers of one reset are treated as one step, and $n+1$ then stands for its last layer. In the step to $\mathsf A(n+1)$ we assume $\mathsf A(n')$ for all earlier layers $n'\le n$, together with the
outer bounds for the tiles treated so far in the current sweep, at the same energy. These bounds are given by Lemma~\ref{qd:indtile}(i) below. They are needed because \cite[Section 8, ``Summing over a sweep'']{qd:companion} adds the changes
from the start of the sweep.

The passage to $\mathsf A(n+1)$ is a deterministic statement for each $\omega$ and $E$. For $j\le j_*$ it does not matter
whether a trial is accepted, because a rejected trial is undone. The probability of a failure is estimated separately. For each type of trial we show three things.
\begin{enumerate}
\item[(a)] An accepted stored trial implies the outer bounds of the exact state at every admissible energy of the cell.
\item[(b)] A numerical rejection implies that an exact trial violates an inner bound, or that one of the exceptional events of
\cite[Section 9]{qd:companion} occurs.
\item[(c)] The event in (b) has small conditional probability on the cylinder of each history.
\end{enumerate}
The factor $\kappa$ does not occur in (c). In (a) and (b) the margins must be
large enough. Table~\ref{qd:margins} lists these inequalities. They are discussed below.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.22\textwidth}p{.36\textwidth}p{.34\textwidth}@{}}
\toprule
Rule & What is needed & What holds\\
\midrule
(R3), all but $S_i$ & accepted: at most twice the bound; inner bounds imply the test &
 $\frac{16}{15}+o(1)<2$; inner bounds have a factor $\frac14$ or a power of $t$\\
(R3), test of $S_i$ & accepted: $S_i\le.6\,t^{r-d}$ & $\frac{16}{15}\cdot\frac12+o(1)<.6$\\
(R4), cuts & oscillation in norm at most $t^{6000}$, polynomially many cells & at most $\frac{\sqrt2}4\kappa\,t^{6000}$, and at most $2|S|+1$ cells\\
(R4), number of cells & $\varepsilon/2\le\kappa\varepsilon$ & $\kappa\ge\frac12$\\
(R4), reset & stored and exact map differ by at most $t^{9000}$ & oscillation at most $\sqrt2\,\kappa\,t^{10000}$\\
(R5), mesh & stored error at most $t_0^{5000}$ & $O(t_0^{-2})\,\kappa\,t_0^{5004}$\\
(R6), initial cells & $\rho\|G^0\|\le t^{5900}$ & holds by definition\\
(R6), number of cells & the old cells have the property & $t^{6000}d_0\le\kappa$ and $2n_0t^{6000}\le\kappa t^{5900}$\\
(R7), exits & $\alpha\|G^\sharp\|$ bounded & $\alpha\|G^\sharp\|\le\kappa$\\
(R7), length of a child & at most $\rho\tau_{i+1}$ & at most $\kappa\rho\tau_{i+1}$\\
(R7), number of children & $O(n_0^2)$ & $n_0(8n_0/\kappa^2+2)\le14n_0^2$\\
(R7), last level & no children & $\rho\exp(-t^{-1.06})<\kappa$ for small $t$\\
(R8), passive bounds & $A_\circ(1+o(1))\le2\kappa A_\circ$ & $2\kappa\ge\frac{15}8$\\
(R8), block tests & estimates at most $\kappa$ times the bound & at most $\frac1{16}+o(1)$ times the bound\\
(R8), budget & $o(t^{-1+.26\delta})\le\kappa t^{-1+.26\delta}$ & holds for small $t$\\
(R8), converse & accepted: the bounds of \cite{qd:companion} & $\kappa\le1$\\
(R9), after a move & scores at most $\frac94\ell$ & at most $2\ell/(\kappa\varrho)\le\frac{128}{57}\ell$\\
(R9), at $(0,\tau)$ and at the end of a level & scores at most $\frac94\ell$ & at most $2\ell/\kappa\le\frac{32}{15}\ell$\\
(R9), scores & at most $4\kappa\ell$ between two moves & $(\frac94+\frac23)\ell+o(\ell)<2.92\,\ell<\frac{15}4\ell$\\
(R9), drift & heated score at least $2\ell$ & at least $2\ell/\kappa$\\
\bottomrule
\end{tabular}
\caption{The inequalities in which the factor $\kappa$ occurs.}\label{qd:margins}
\end{table}

\subsection{Representative energies}\label{qd:indrep}

Decisions are made at midpoints, by (R2). A midpoint $e$ may be an endpoint of a cell of some other vertex, and then there may be no exact
state at $e$ to which $\mathsf A(n)$ applies. None is needed, as the following observation shows.

\begin{lemma}\label{qd:midpoint}
Assume $\mathsf A(n)$. Let $v$ be a vertex of the layer $n+1$, let $c$ be a possible input cell of $v$ with history $h$, let $c'\subset c$ be one of the
subintervals of $v$, and $e$ its midpoint. If $v$ is a clearing vertex, whose intervals depend on the replies, take $c'=c$. Let $\omega_0$ be an assignment on which $(c,h)$ occurs and
to which $\mathsf A(n)$ applies. Choose an admissible $E'$ in the interior of $c'$, and let $\Sigma$ be the exact state of $\omega_0$ at the energy $E'$ after the layer $n$.
\begin{enumerate}
\item The stored input of $v$ is the same for all assignments in the cylinder of $h$ and all admissible energies of $c$. It consists of the stored data of $\Sigma$.
\item The cut matrices that $v$ inverts satisfy the hypotheses of \cite[Lemma 3.2]{qd:companion}, or those of \cite[(52)]{qd:companion} in a clearing trial, at every real energy. In particular
they are invertible at $e$.
\item Let $v$ be a tile. The entering active inverses of the cut, computed from the stored data at two energies of $c'$, differ by at most $t^{6000}$ in norm. The one computed from the stored data at $E'$ and that of $\Sigma$
differ by at most $t^{4900}$ on the region used in \cite[Section 8]{qd:companion}.
\end{enumerate}
\end{lemma}

\begin{proof}
An admissible energy of $c$ is not an endpoint of any cell. By the proof of
\cite[Lemma 11.2]{qd:companion} all assignments in the cylinder of $h$ reproduce the history $h$ at this energy. The stored data are functions of the history, by the construction of the graph, and for $\omega_0$ they are those of $\Sigma$ by (A2). This gives (i). The hypotheses in (ii) are lower
bounds for the damping, conditions on the position of the terminals, and bounds for the diagonal and for the size of the cut. They concern the stored data and not the energy. They hold for
the stored data because they hold for $\Sigma$ with some room, by (A2) and (A3). In (iii) the first bound is the defining property of the
greedy cells of (R4), see Subsection~\ref{qd:indsweep}, and the second is
\cite[(9)]{qd:companion}, as in \cite[Section 8]{qd:companion}.
\end{proof}

The comparison is always made between the stored trial, run at $e$, and an exact trial that starts from $\Sigma$ at the energy $E'$. The
choice of $E'$, $\omega_0$ and $\Sigma$ depends on $(c,h)$ and $c'$ only. It is used in the proof and never by the algorithm. In
\cite{qd:companion} the exact trial is run at the representative itself. The comparison of \cite[Section 8]{qd:companion} is stated there for a representative and an arbitrary energy
of the same subinterval, so it covers the present situation. For a stage after $j_*$ the assignment $\omega_0$ has to be one without
an earlier failure. This is the choice made in \cite[proof of Proposition 11.1]{qd:companion}.

\emph{Conditional laws.} By \cite[Lemma 11.2]{qd:companion}, on the cylinder of $h$ all coordinates not read in $h$ have their original
product law. The rules (R1) to (R9) choose sites, intervals and parameters from the stored input, the core values and the replies already
received on the same branch. In particular the hot site in (R9) and the children in (R7) are determined before the next reply. So the argument of
\cite[Section 11]{qd:companion} applies without change. An ordinary slot is uniform among the remaining ones, its reply is a centered one-step increment, and
a clearing pivot has the law \cite[(49)]{qd:companion}. The rules on which reports are read, and on who becomes pending or
provisional, are those of \cite{qd:companion}. So (A1) passes from the layer $n$ to the layer $n+1$.

\emph{Defaults.} The graph is also evaluated on inputs that do not come from a legal state. On such an input a vertex gives the default output of \cite{qd:companion} if a cut
matrix is singular, if no $n$ as in Lemma~\ref{qd:greedy} exists, or if a number of cells, children or levels exceeds the bound proved for legal inputs. By
Lemma~\ref{qd:midpoint} and the estimates below this does not happen for the pairs $(c,h)$ to which the lemma applies.

\subsection{The start}

After the initialization $\mathsf A$ follows from \cite[Proposition 4.1]{qd:companion}, whose proof gives the bounds \cite[(5)]{qd:companion} with slack at every energy of $I$. Only the stored value is
different. The solution of \cite[(10)]{qd:companion} has Lipschitz constant $O(t_0^{-2})$ in $E$. A part has length at most $\kappa t_0^{5004}$,
so the value at its midpoint has an error $O(t_0^{5002})\le t_0^{5000}$ on the part. The number of parts is one or less than
$2|I|/(\kappa t_0^{5004})$, since $n$ in (R5) is minimal. All reports are zero and no site is pending. The bounds in
\cite{qd:companion} are proved for each fixed translation of the grid, so they hold for the translation zero of (R0).

\subsection{A color of the sweep}\label{qd:indsweep}

Suppose that $l$ colors of the sweep at clock $t$ are done, and let the layer $n+1$ consist of the tiles of the next color. Let $r=\delta/2+\eta/4-ld$, and assume $\mathsf A(n)$. As in \cite{qd:companion}
the tiles of a color can be treated one after the other in any order, and any one of them can be taken first.

\emph{Cells.} The entries of the cut inverse are rational functions of $E$ of degree at most $n_0\le t^{-40}$, bounded by
$C/t$. Let $\varepsilon=t^{6000}/(4n_0)$, and let $S$ be the set of points at which a nonconstant real or imaginary part of an entry equals a multiple of
$\varepsilon/2$. A constant part does not vary and needs no points. As in \cite[Section 8]{qd:companion} there are at most $t^{-C}$ such points. Between two consecutive ones each part varies by at most
$\varepsilon/2\le\kappa\varepsilon$. By Lemma~\ref{qd:greedy} there are at most $2|S|+1$ greedy cells. On each of them the matrix varies in norm by at most
$n_0\sqrt2\,\kappa\varepsilon<t^{6000}$.

\begin{lemma}\label{qd:indtile}
Let $v$ be a tile of this color and let $(c,h)$, $c'$, $e$, $E'$, $\Sigma$ be as in Lemma~\ref{qd:midpoint}.
\begin{enumerate}
\item Let the stored tests at $e$ accept a prefix of a trial. Consider an assignment in the cylinder of $h$ to which $\mathsf A(n)$ applies, and an admissible energy of $c'$. The exact trial that starts from the state of this assignment at this energy, with the same discrete choices, also after other tiles of the color have been treated, satisfies on this prefix twice the bounds of \cite[(7)]{qd:companion}, and $S_i\le.6\,t^{r-d}$ on tested rows.
\item If the exact trial from $\Sigma$ satisfies the inner bounds on a prefix, then the stored tests at $e$ accept it.
\item Conditionally on $h$, the probability that the first trial is rejected numerically before a count alarm is at most $\exp(-t^{-k/10})$.
\item After a rejection the finite search finds an admissible auxiliary order and signs.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider two trials with the same discrete choices at two energies of $c'$, one of them stored and one exact, the latter from a state as in (i). Lemma~\ref{qd:midpoint} applies to this state. Earlier tiles of the same color are edited outside the cut of $v$, so they do not change the cut matrix. Parts (i) and (ii) are proved together by induction over the slots. The outer bounds in the slots before a given one imply the global prestate bounds at this slot, by
\cite[Section 8, ``Summing over a sweep'']{qd:companion}. By \cite[Section 8, ``Comparison for a prescribed discrete history'']{qd:companion} the tested quantities of the two trials
differ by at most $t^{1000}$, as long as the prestates satisfy the required bounds and one of the two inverse factors of \cite[(45)]{qd:companion} is at most $\frac{16}{15}t^{-100}$. The other factor is then at most $2t^{-100}$, and the exponents
used there leave room for constant factors.

(i) An accepted quantity is at most $\frac1\kappa\le\frac{16}{15}$ times its bound. Adding $t^{1000}$ gives less than twice the bound. For $S_i$ we get
$\frac{16}{15}\cdot\frac12t^{r-d}+t^{1000}<.6\,t^{r-d}$. The factor of the exact trial is at most $(1+o(1))\frac{16}{15}t^{-100}<2t^{-100}$.

(ii) The inner bounds are one quarter of those in \cite[(7)]{qd:companion}, respectively $t^{r-d/2}$ for $S_i$ and
$t^{-80}$ for the inverse factor. After adding $t^{1000}$ they are smaller than the bounds of \cite[(7)]{qd:companion}, and the tested bounds are larger than those, since $\kappa\le1$.

(iii) Let the first stored rejection occur in the slot $l'$, before a count alarm. By (i) the exact trial from $\Sigma$ satisfies the outer bounds in the slots before $l'$, and by
\cite[Section 8, ``Summing over a sweep'']{qd:companion} no global prestate bound is violated before $l'$. By (ii) this trial violates an inner bound in the slot $l'$ at the latest. In the notation of
\cite[Section 7]{qd:companion}
\[
 \tau_{\rm num}\le l'\le\tau_{\rm glob},\qquad\tau_{\rm num}<\tau_{\rm count}.
\]
The state $\Sigma$ satisfies the hypotheses of \cite[Proposition 7.1]{qd:companion}, by (A3) and (A4). On the cylinder of $h$ the replies have the required law, and the stored trial is
a function of the stored input and the replies. So the bound of that proposition applies. It concerns exact trials and inner bounds and does not contain $\kappa$.

(iv) Undo the first trial and make the conversions that the failure requires. The resulting state at $E'$ again satisfies the hypotheses. A hypothetical trial with an independent order and independent auxiliary signs has no
count alarm and violates an inner bound with probability less than one. So some choice satisfies all inner bounds, and by (ii) it is accepted at $e$. The search takes the first accepted
choice in the order of (R1), and (i) applies to it.
\end{proof}

\emph{Continuation.} After the layer each tile has committed a trial that was accepted at the midpoint of its subinterval. By part (i) of the lemma the
hypotheses of \cite[Section 8, ``Summing over a sweep'']{qd:companion} hold at each admissible energy with the constants stated there. The conclusion there, consisting of
\cite[(46), (47)]{qd:companion} and of the form and matrix bounds \cite[(18), (21)]{qd:companion}, gives (A4) after this color. The stored updates use the same formulas as the exact ones. So the error remains
$O(t^{5000})$, and (A3) holds as in \cite{qd:companion}. This proves $\mathsf A(n+1)$.

\subsection{The first reset}

At the end of the sweep the exact state satisfies the hypotheses of \cite[Lemma 6.1]{qd:companion} at the clock $qt$, by \cite[Section 8, ``Preliminary reset'']{qd:companion}. The exact reset does not involve the rules. In the
stored reset each iteration is a layer. The iterates stay in the small ball around the solution that is used in the proof of \cite[Lemma 6.1]{qd:companion}. This gives the hypotheses for the cut inverses in all these layers. On the greedy cells of
(R4) the relevant entries of the cut inverse vary by at most $\sqrt2\,\kappa\,t^{10000}$, and the value at the midpoint is stored. With \cite[(9)]{qd:companion} this gives the bound $t^{9000}$ for the
difference between the stored and the exact map on the same iterate, and the rest of the proof of
\cite[Lemma 6.1]{qd:companion} uses only this number. The number of greedy cells is polynomial by the count above, now with the mesh $\frac12t^{10000}$ for $S$. The constant $C_0$, which fixes the number of iterations, depends on the bound $\rho<1$ for
$\|(I+K)/2\|$ and on the coordinate bounds, and any larger value is allowed. So $\mathsf A$ holds after the first reset.

\subsection{The clearing trial}\label{qd:indheat}

In this subsection $e$ is again the exponent of \cite[(2)]{qd:companion}, as in $\ell=t^{1+e}$, and not a midpoint. Let $j\le j_*$, let $t=t_j$, and let $c$ be the input cell of an acting vertex with its history. The cut has $n_0\le t^{-30}$
sites. The hypotheses of \cite[Proposition 9.1]{qd:companion} hold by \cite[Section 10, ``Checking the local hypotheses'']{qd:companion}. The entry bounds
\cite[(48)]{qd:companion} are proved at admissible energies. They extend to the closure of $c$ by continuity, so they hold at all midpoints. The trial uses stored data only, and no exact state is
compared with it before the commit.

\begin{lemma}\label{qd:indclear}
The assertions of \cite[Proposition 9.1]{qd:companion} hold for the trial with the rules \textup{(R6)} to \textup{(R9)}, with constants that do not
depend on $\kappa$.
\end{lemma}

\begin{proof}
We go through \cite[Section 9]{qd:companion}. The resolvent bounds \cite[(52), (53)]{qd:companion}, the scores
\cite[(54)]{qd:companion} and the decay \cite[(55)]{qd:companion} do not depend on the rules. Beyond distance $t^{-4}/2$ from the core the scores are negligible. So each hot site is within
$t^{-4}/2$ of the core, whether or not its score is maximal, and the location of all contacts is as in \cite{qd:companion}.

\emph{Initial cells.} Let $K'$ be a greedy cell of (R6) and $\rho=|K'|$. Then $\rho\|G^0\|\le\kappa t^{5900}$ on $K'$. For two energies in $K'$ the resolvent identity with
outer restrictions of norm at most $C(\|G^0\|/t)^{1/2}$ gives
$\operatorname{osc}G^0_{A_0A_0}\le Ct^{-1}\rho\sup\|G^0\|\le t^{5800}$. These are the two facts from which \cite[(58)]{qd:companion} is
derived. The property of (R6) holds for all short intervals because $\|G^0\|\le\exp(t^{-1.06})$. For the number of cells let $S$ be the set of endpoints of the initial intervals of
\cite{qd:companion}. On such an interval the distance to the spectrum is at least $d_0$, with $d_0\le1$, and the length is at most $t^{6000}d_0$. By \cite[(52)]{qd:companion} the product in (R6) is at most $2n_0t^{6000}\le\kappa t^{5900}$ there. Lemma~\ref{qd:greedy} gives at most $2|S|+1$ cells, a polynomial
number.

\emph{Motion of a fixed history.} The derivation of \cite[(58), (59)]{qd:companion} uses the passive bound
\cite[(56)]{qd:companion}, which holds on accepted prefixes since $\kappa\le1$. For \cite[(59)]{qd:companion} it also needs two conditions on the difference $w'$ of the energies,
namely $|w'|\le\rho$ and $|w'|\le t^{-40}\rho\sqrt\tau$. An interval of level $i$ has length at most
$\rho\tau_i$. This is clear for $i=0$ and holds for a child by (R7). At the end of the level $i$ and at the start of the level $i+1$ the parameter is
$\tau=\tau_{i+1}$, and $\tau_i/\sqrt{\tau_{i+1}}\le t^{-32}$. So both conditions hold.

\emph{Scores between heats.} We claim that all scores are at most
\begin{equation}\label{qd:scorebase}
 \tfrac94\ell+t^{2500}
\end{equation}
at the start of a level, after a change of the representative, and after each move of the parameters. At the start of the level zero we have $b=t^{-10}$, and the scores are at most $1/b=t^{10}$. Let $M(b,\tau)$ be the matrix in
\cite[(54)]{qd:companion}. Then $M(\varrho b,\tau)\succeq\varrho M(b,\tau)$ and $M(0,\varrho\tau)\succeq\varrho M(0,\tau)$. Since $m_i=X_{i:}M^{-1}X_{i:}^*$, a step of ratio
$\varrho$, or a shorter one, multiplies a score by at most $1/\varrho$. A move is made only if no site is hot, and it goes to the first point of the sequence with a hot site.
At the point before the last step all scores are therefore less than $2\ell/\kappa$, and after the move they are at most
$2\ell/(\kappa\varrho)\le\frac{128}{57}\ell<\frac94\ell$. If no point $(\varrho^ib,\tau)$, $i\ge1$, has a hot site, then
all scores at $(0,\tau)$ are at most $2\ell/\kappa\le\frac{32}{15}\ell$, by continuity at $b=0$. The scores are continuous there because $\alpha P^*P$ is positive definite. A site that is hot at $(0,\tau)$ is heated before any further move. The bound $\frac{32}{15}\ell$ also holds at the end of
a level, where no site is hot, and a change of the representative costs at most $t^{2500}$ by \cite[(59)]{qd:companion}. This proves the claim.

\emph{Children, exits and completion.} On the whole interval of a finished level the scores are at most $\frac94\ell+t^{2500}$. In the
completion argument of \cite{qd:companion} the condition \cite[(60)]{qd:companion} serves to bound the matrix that is called
$Y_0T_0Y_0^{\mathsf T}$ there, and for this it suffices that $\alpha\|G\|$ and $\alpha\|G^\sharp\|$ are bounded. On an exit we have $\alpha\|G\|\le t^{5500}$ by
\cite[(58)]{qd:companion} and $\alpha\|G^\sharp\|\le\kappa$ by (R7). Together with $m_i\lesssim\ell$ this gives
\cite[(51)]{qd:companion}.

A child contains, by \cite[(52)]{qd:companion}, an energy whose distance to an eigenvalue of the completed matrix is at most
$2n_0\alpha/\kappa$. There are at most $n_0$ eigenvalues. If the interval was divided, its parts are longer than
$\kappa\alpha/2$, so at most $8n_0/\kappa^2+2$ of them meet the interval of radius $2n_0\alpha/\kappa$ around the real
part of a given eigenvalue. Hence there are at most $14n_0^2$ children, and at most one more exit than children. The parts themselves are not counted. They need not be polynomially many, and this is why consecutive parts that are not children are merged.
If $\tau_{i+1}\le\exp(-2t^{-1.06})$, then $\alpha\|G^\sharp\|\le\rho\exp(-t^{-1.06})<\kappa$ and there are no children. So there are
$O(1+\log(1/t))$ levels, and the number of output intervals is at most $\exp(C(1+\log(1/t))^2)$.

\emph{One filtration.} As in \cite{qd:companion} we prescribe the index of an initial cell and a list of indices of children, numbered in the order of the energy, and
follow only this list. The number of lists has the bound just given. All choices are determined by the stored data, the core values and earlier replies,
so \cite[(49)]{qd:companion} applies at each pivot. The estimates \cite[(61), (62)]{qd:companion} for one heat, the reversal counts,
the concentration inequality \cite[(63)]{qd:companion} and \cite[(64)]{qd:companion} hold for each rule that chooses the pivot in this way.

\emph{The physical tests.} We compare the estimates of \cite[Section 9]{qd:companion}, which hold off an event of probability at most
$\exp(-t^{-10^{-11}})$ for one list, with the tests of (R8).
\begin{itemize}
\item \emph{Passive bounds.} The initial
values are at most $A_\circ$, respectively $A_\circ H^{1/4}$, and the changes are smaller by a factor that tends to zero with the disorder. The result stays below $\frac{15}8A_\circ\le2\kappa A_\circ$, respectively $\frac{15}8A_\circ H^{1/4}$.
\item \emph{Rows and pairs at block boundaries.} The centered sums are at most $\frac1{100}t^{s/2}$, and all other contributions are
$o(t^{s/2})$. The test allows $\kappa t^{s/2}$.
\item \emph{Hilbert--Schmidt norm.} The centered sums are at most $\frac1{10}t^{(-1-.5\delta)/2}$, and the
other contributions are smaller by a power of $t$. The test allows $\kappa t^{-1-.5\delta}$ for the square.
\item \emph{Diagonal.} By \cite[(65)]{qd:companion} the change of the diagonal is $a''+b''$ with
$\|a''\|_2^2\le\frac1{16}t^{-1+.58\delta}$ and $\|b''\|_\infty\le Ct^{.32\delta}$. The change to block freezing adds to $a''$ a vector whose two-norm is smaller by a power of $t$. For small $t$ we have $Ct^{.32\delta}\le t^{.31\delta}$. So the distance of the $i$th entry to the disk of radius
$t^{.31\delta}$ is at most $|a''_i|$, and the sum of squares of the residuals is at most $(\frac1{16}+o(1))t^{-1+.58\delta}<\kappa t^{-1+.58\delta}$.
\item \emph{Budget.} The sum in \cite[(57)]{qd:companion}, including a proposed next primary, is $o(t^{-1+.26\delta})$.
\end{itemize}
Conversely an accepted prefix satisfies the tests of \cite{qd:companion}, since $\kappa\le1$, and hence \cite[(50), (56), (57)]{qd:companion}.

\emph{The maximum score.} By \cite[Section 9, ``The maximum score'']{qd:companion} the sum of the changes of one score at the heats between two prefixes is at most $\frac23\ell$
off the exceptional event. That argument uses the tests at the prestate, in particular $m_i\le8\ell$, and not the rule for the pivot. Between two successive events of the kind listed at
\eqref{qd:scorebase} each score is therefore at most
\[
 \tfrac94\ell+t^{2500}+\tfrac23\ell<2.92\,\ell<\tfrac{15}4\ell\le4\kappa\ell ,
\]
also inside a block. So the score tests are not the first to fail.

\emph{The number of heats.} Let $\Phi=\sum m_i^2-10\ell\sum m_i$ as in \cite{qd:companion}. A move of the parameters does not decrease any score, and all
scores are in $[0,\frac94\ell]$ before and after it. The function $x^2-10\ell x$ decreases on this interval, so a move does not increase $\Phi$. Changes of the representative cost
less than $t^{2000}$ in total. The derivation of the drift bound \cite[(71)]{qd:companion} uses the following about the scores before a heat at $x$. All of them are at most $8\ell$. Their sum is at most $r_*$, whence
$\sum_im_i^4\le512\,r_*\ell^3$. At a primary the heated score contributes $-m_x^2\le-4\ell^2$, since $m_x\ge2\ell/\kappa\ge2\ell$. That $m_x$ is maximal is not used. So the drift bound holds, and with
$-10\ell r_*\le\Phi\le0$ the bound for the probability of $N$ heats follows as in \cite{qd:companion}.

\emph{Termination.} In each level at most two moves are not followed by a heat, namely the last move of $b$ and the last move of $\tau$. The number of heats is less than
$N$, so each branch is finite.

Together, a numerical failure on a prescribed list before a spatial one implies one of the exceptional events of \cite[Section 9]{qd:companion}. The union over the lists gives
the bound $\exp(-t^{-10^{-12}})$. The remaining assertions of \cite[Proposition 9.1]{qd:companion} are the bounds of the accepted tests, transferred to the whole interval by
\cite[(58)]{qd:companion}, and the completion estimate.
\end{proof}

\subsection{Commit and second reset}

The estimates of \cite[Section 10]{qd:companion} have as hypotheses the state after the first reset, the bounds \cite[(50), (51)]{qd:companion} on each successful output cell, and the
separation of the components. They hold for every subset of successful groups. So \cite[(72), (73)]{qd:companion} and the comparison of the forms hold, with constants that do not
depend on $\kappa$. An unsuccessful group keeps the data from before the trial, and its contacts become pending. The second reset is treated as the first, with the exponents of \cite[Section 10]{qd:companion}. By \cite[Section 10, ``Second reset and uniform constants'']{qd:companion} the constants
that are not restored lose in one stage, with sweep, commit and both resets, at most a factor $1+O_w(t^{2\vartheta})$, which is less than the factor $1+t_j^\vartheta$ allowed in Subsection~\ref{qd:indass}. The displacements of the coordinates are bounded in the same place. This gives $\mathsf A$ at the stage boundary $j$. For $j>j_*$ there is no clearing, and the first reset
ends the stage.

So $\mathsf A(n)$ holds for all layers $n$ for which it is asserted. Up to the stage $j_*$ it concerns all assignments, and later those without a failure.

\subsection{Probabilities}\label{qd:indprob}

\emph{Up to the cutoff.} A tile has at most $t^{-C}$ output cells per input cell, and a clearing trial at most $\exp(C(1+z_j)^2)$. These are the bounds of
\cite{qd:companion} with other constants, so \cite[(77)]{qd:companion} holds. For $j\le j_*$, Lemma~\ref{qd:indtile}(iii) and Lemma~\ref{qd:indclear} bound the conditional
probability of a numerical failure for each input cell and history. In the case of a tile one adds the bounds for the at most $t^{-C}$ subintervals $c'$ of the input cell. By \cite[Lemma 11.2]{qd:companion} this gives \cite[(78)]{qd:companion}, with
$\gamma<\min(k/10,10^{-12})$. The bounds \cite[(79), (80)]{qd:companion} concern reversals of signs and counts, which are not changed. A failure
event of a label depends on the seeds in the ball \cite[(76)]{qd:companion}, since the radii are not changed. The proof of \cite[Lemma 11.3]{qd:companion} uses only
these events, their supports and the rules for pending and provisional sites, so it applies word for word. The same is true of \cite[(82), (83)]{qd:companion}.

\emph{After the cutoff.} A sample is discarded as in \cite{qd:companion}. Consider a vertex $v$ in a later layer $n+1$, and restrict the list of its input cells and histories to those that occur on some assignment without a
prior discard. For each member $(c,h)$ choose such an assignment $\omega_0$. Then $\mathsf A(n)$ applies to
$\omega_0$, and Lemma~\ref{qd:midpoint} can be used. Lemma~\ref{qd:indtile}(iii) bounds the probability of a numerical failure on the \emph{whole} cylinder of $h$. The cylinder may contain assignments on which some remote trial has failed before. For these no exact state is needed, since the
stored trial at $v$ depends only on $h$ and on new replies. The bound \cite[(75)]{qd:companion} for this subcollection covers a first numerical failure. A first count alarm is covered by \cite[(80)]{qd:companion}, without any conditioning, and a pending site after the stage $j_*$ by
\cite[Lemma 11.3]{qd:companion}. The three bounds, summed over the at most $CL_m^3$ labels of each stage, give \cite[(84)]{qd:companion}.

\begin{proof}[End of the proof of Proposition~\ref{qd:construction}]
Off the discard event $\mathsf A(n)$ holds for all these layers and all admissible energies, and no site is pending at the end. So the active sites are coupled at their last report and the terminals have
their true values. The path estimate \cite[(74)]{qd:companion} follows from \cite[(82), (83)]{qd:companion} and the terminal metric, as in \cite{qd:companion}. The bounds listed in the proposition are contained in $\mathsf A(n)$ and in the statements above. None of the constants depends on
$\kappa$, $\sigma$ or $m$.
\end{proof}

\subsection{Counterparts in the formal proof}\label{qd:indlean}

The formal proof has the same structure, but it has no single theorem with the content of Proposition~\ref{qd:construction}. The following list gives the main counterparts, with the module in parentheses.

\begingroup
\small
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}
\begin{longtable}{@{}p{.27\textwidth}>{\raggedright\arraybackslash}p{.69\textwidth}@{}}
\toprule
Step & Names in Lean\\
\midrule
\endhead
\bottomrule
\endfoot
Factor, constants & \texttt{Factor} (\texttt{RunRules}), \texttt{exists\_consts3} (\texttt{MasterRepair3Skeleton}), \texttt{exists\_horSeq\_sweep} (\texttt{VarStepSweep})\\
Rule (R1) & \texttt{siteOrder}, \texttt{firstSite} (\texttt{SiteOrder})\\
Lemma~\ref{qd:midpoint} & \texttt{midRep\_spec} (\texttt{MidRep}), \texttt{sweep\_cell}, \texttt{stdRun\_cell} (\texttt{GapASchedCell}), \texttt{exists\_sameCell\_off} (\texttt{DiffuDel})\\
Constants of the stages & \texttt{frac}, \texttt{frac\_le\_theta}, \texttt{bufOf\_ord} (\texttt{Buf0Family}), \texttt{r\_pre\_of\_core} (\texttt{Buf0Core})\\
Start, rule (R5) & \texttt{mkMultiscaleStartData} (\texttt{ReplayDAG}), \texttt{stage0MeshCuts\_card\_le} (\texttt{Stage0Discharge})\\
Rule (R4) & \texttt{matCuts\_osc}, \texttt{matCuts\_card} (\texttt{GreedyCuts}), \texttt{boxCuts\_card\_le} (\texttt{GapASchedCuts})\\
Lemma~\ref{qd:indtile}(i), (ii) & \texttt{accept\_free}, \texttt{reject\_free} (\texttt{GapTransDec}), \texttt{soundPrefixes\_stored} (\texttt{GapTransInd})\\
Lemma~\ref{qd:indtile}(iii) & \texttt{trialFail\_cond\_prob\_of\_fld} (\texttt{GapALTrialK}), \texttt{trialFailM\_piece\_prob\_of\_good} (\texttt{GapAPassGMain})\\
Lemma~\ref{qd:indtile}(iv) & \texttt{exists\_steps\_of\_blocks} (\texttt{GapARetryRecFinal})\\
First reset & \texttt{firstResetZ\_ball\_spec} (\texttt{GapAReset2Exec}), \texttt{storedReset\_precision\_ge} (\texttt{VarStepPrec}), \texttt{legal\_reset\_buffered} (\texttt{GapALegalNext})\\
Rules (R6), (R7) & \texttt{initTab\_spec}, \texttt{childTab\_spec} (\texttt{HeatCells})\\
Fixed history, moves & \texttt{heat\_cutBox\_woodbury\_motion}, \texttt{heat\_checkpoint\_score\_shift} (\texttt{HeatProcessExec3}), \texttt{rowScore\_le\_div}, \texttt{ridgeOf\_cases} (\texttt{RidgeRatio})\\
Rule (R8), tests & \texttt{ExtTest.bounds} (\texttt{GapBIn6}), \texttt{richRun\_P4\_of\_not\_fail} (\texttt{GapB7c}), \texttt{richRun\_defect\_budget\_of\_not\_fail} (\texttt{GapB9b}), \texttt{richRun\_no\_numFail\_of\_not\_fail} (\texttt{GapB9c})\\
Drift, number of heats & \texttt{heat\_step\_score\_and\_potential\_drift}, \texttt{heat\_tree\_schedule\_and\_address\_count} (\texttt{AdaptiveHeatClearing}), \texttt{lyapunov\_conditional\_markov\_duration\_tail} (\texttt{HeatDynamics})\\
Lemma~\ref{qd:indclear}, result & \texttt{concrete\_heat\_fail\_prob\_le} (\texttt{HeatProcessExec4}), \texttt{clearing\_trichotomy}, \texttt{completed\_cell\_success} (\texttt{GapBIn16})\\
Commit, second reset & \texttt{commitRows\_of\_pre} (\texttt{GapCRowPoint}), \texttt{commit\_legal\_two\_level} (\texttt{GapCLegalNextCommit})\\
The induction & \texttt{Pin}, \texttt{pin\_zero}, \texttt{pin\_sweep}, \texttt{pin\_noclear}, \texttt{pin\_commit} (\texttt{GapCGluePin})\\
Number of cells & \texttt{stdRun\_cutBd} (\texttt{GapASchedCuts3}), \texttt{stageReplayDAG\_cubic\_log\_treeBound} (\texttt{ReplayDAG})\\
Pending sites, cutoff, paths & \texttt{pendWitness\_prob\_and\_split\_uniform}, \texttt{globalDiscardEvent\_prob\_le}, \texttt{concrete\_simultaneous\_path\_hitting\_survival\_bound} (\texttt{MasterRepairPending})\\
\end{longtable}
\addtocounter{table}{-1}
\endgroup

The formal proof differs from this appendix in some constants and in presentation. Cells are intervals that are closed on the right, given by finite sets of cuts. In the formal proof the bounds for $r_i$, $a_i$, $A_i$ and $a_i+1/r_i$, the spatial constant and the two constants of the broad form comparison depend on the stage. They approach
their limits geometrically, with two levels in each stage. The other constants of the stage bounds, also the constant $C'$ of \cite[(5)]{qd:companion}, are the same in every stage. The only test of the scores is the bound $8\kappa\ell$, and the scores are followed from the base $\frac52\ell$ with an increment of at most $5\ell$ between two moves. In the block tests the bounds have other
constant factors and are divided by $\kappa$, not multiplied by it. Further differences are listed in Subsection~\ref{qd:leandiff}.

\SectionEquations
\section{One slot of a sweep, with weights}\label{qd:slotapp}

This appendix and the next two prove Theorem~\ref{qd:momA}. We use the notation of Subsection~\ref{qd:momstate}. Two late boundaries $n<n'$ are fixed, where
\begin{equation}\label{qd:slotrange}
 t_n\le(pS)^{40}\,t_{n'},\qquad\alpha=t_{n'}/t_n .
\end{equation}
The stages between them form a group. We consider one of these stages, from a boundary $k$ to $k+1$ with $n\le k<n'$, and write $\tau=t_k$ for its clock.
The energy $E$ is fixed off the endpoints of cells. The letter $u$ is the exponent $10^{-20}$ of the companion paper, and $a_*$, $\delta$, $\beta_0=10^{-5}$ are its other exponents, where $\beta_0$ is called $\beta$ there. Constants $C$ do not depend on the
horizon, the stage, $p$ and $S$.

\subsection{The potential}\label{qd:slotpot}

Consider the sweep of the stage, and in it a slot of a first trial. We assume that no site was pending at the beginning of the stage, that no earlier slot of a first trial is bad, that no count alarm has occurred so far, and that the prestate of the present slot satisfies the global prestate bounds. Nothing is assumed about the
outcome of the present slot. Means over its outcomes are always means over all outcomes at a fixed prestate. So
all active sites are coupled, and the global prestate bounds and Lemma~\ref{qd:late}(iii) hold.

Put $h=\sqrt\tau\,g$ on the active sites and $M_{il}=|h_{il}|^2$, zero if $i$ or $l$ is not active. In Appendix~\ref{qd:grpapp} the kernel is cut to a box $Q$ around the tile. Therefore we allow that $h$ and $M$ are replaced by $\mathbf 1_Qh\mathbf 1_Q$ and
$\mathbf 1_QM\mathbf 1_Q$, where $Q$ contains all sites that can be changed in the tile. Without a cut, $Q$ is the whole torus. The bounds
\begin{equation}\label{qd:slotk}
 \begin{gathered}
 |h_{il}|\le C\sqrt\tau,\qquad\sum_lM_{il}\le C,\qquad\sum_lM_{il}^2\le C\tau^{1+\delta},\\
 \|h\|\le C\tau^{-1/2},\qquad\|\operatorname{diag}(h_{i:})h\|\le\beta_1\le C\tau^{\delta/4}
 \end{gathered}
\end{equation}
hold with and without the cut. The last one is Lemma~\ref{qd:mult}, and it also holds with $\bar h$ in place of $h$ and for the columns, since $h$ is symmetric.

The \emph{mass} $m_i$ is $1$ before the visit of $i$ and $q$ after it. Let $\bar{\mathsf a}_i=|A_i^0|+C\sqrt\tau$ with $A_i^0$ the value at the beginning of the stage, so that $|A_i|\le\bar{\mathsf a}_i\le(1+C\sqrt\tau)|A_i|$ during the sweep. Put
\begin{equation}\label{qd:slotb}
 \begin{gathered}
 \beta=t_{n'}/\tau\in[\alpha,q],\qquad b_i=\bar{\mathsf a}_i^2(m_i-\beta)\ge0,\\
 \Lambda=(1-Mb)^{-1},\qquad\Psi_b(M)=\Lambda M=M+MbM+\cdots ,
 \end{gathered}
\end{equation}
where $b$ also denotes the diagonal matrix, and $b_i=0$ at sites that are not active. The number $\beta$ is fixed during the sweep. It is at most $q$ since $n'\ge k+1$. We call $\Psi_b(M)$ the \emph{potential}. It is what \eqref{qd:grouprec} would give at the end of the group. The visit of a site $x$ lowers $b_x$ by
\[
 \theta_x=(1-q)\,\bar{\mathsf a}_x^2 .
\]

\begin{lemma}\label{qd:slotcon}
Let $v_i=\Im r_i/|A_i|^2$ at active sites and $v_i=1$ elsewhere. Then $C^{-1}\le v_i\le C$, and if $C\tau^{a_*}\le\beta$ then $Mbv\le(1-\beta/2)v$. The matrices $\Lambda$, $\Psi_b(M)$ and $P=b\Lambda$ are nonnegative, $P$ and $\Psi_b(M)$ are symmetric, and all
their row and column sums are at most $C/\beta$.
\end{lemma}

\begin{proof}
By Ward's identity and the bound for $U$, as in the proof of Lemma~\ref{qd:extbound}, $\sum_lM_{il}m_l\Im r_l\le(1+C\tau^{a_*})v_i$. Since $m-\beta\le(1-\beta)m$ for $m\le1$,
\[
 \sum_lM_{il}b_lv_l=\sum_lM_{il}\frac{\bar{\mathsf a}_l^2}{|A_l|^2}(m_l-\beta)\Im r_l\le(1+C\sqrt\tau)(1-\beta)(1+C\tau^{a_*})v_i\le(1-\beta/2)v_i .
\]
So $(Mb)^nv\le(1-\beta/2)^nv$, and the Neumann series of $\Lambda$ converges, with row sums at most $C/\beta$. The matrices $\Psi_b(M)=\sum_n(Mb)^nM$ and $P=\sum_nb(Mb)^n$ are symmetric. Their row sums are at most $C/\beta$, hence also the column sums. Finally
$\Lambda=1+MP$, so the column sums of $\Lambda$ are at most $1+C\cdot C/\beta$.
\end{proof}

\subsection{Weights}\label{qd:slotw}

Let $R=t^{-2u}$, one number for the whole horizon, let $d$ be the $\ell^1$ distance on the torus, and
\[
 \varrho(i,l)=1+\bigl(d(i,l)/R\bigr)^p .
\]
Then $\varrho\ge1$ is symmetric and $\varrho(i,l)\le2^p(\varrho(i,k)+\varrho(k,l))$. If $i,l$ have distance at most $CR$ then $\varrho(i,l)\le C^p$. Put
\begin{equation}\label{qd:slotD}
 \mathcal D=|Q|+\sum_{i,l}\varrho(i,l)M_{il},\qquad\Xi=A\,(4p/\beta)^{4p} ,
\end{equation}
with a constant $A$ that is chosen large in terms of the constants $C$. A power $\Xi^c$ with an absolute exponent $c$ is called \emph{mild}, and so is every quantity that is bounded by it. Factors $C^p$ are mild, with an exponent that does not depend on $C$: if $4p\ge C$ then $C^p\le(4p)^{4p}$, and otherwise $C^p$ is bounded and is absorbed by $A$. In the
applications $p\le K_0S^{1-\delta_0}$, $\beta\ge(pS)^{-40}$ and $\tau\le e^{-S/100}$. Then
\begin{equation}\label{qd:mildsmall}
 \log\Xi\le C(K_0,\delta_0)\,S^{1-\delta_0/2} ,
\end{equation}
so every mild factor is smaller than every fixed negative power of $\tau$, if $S$ is large.

We say that a nonnegative matrix $X$ is \emph{of class $K$} if its row and column sums are at most $K$ and $\sum\varrho X\le K\mathcal D$. If $X,Y$ are of classes $K$ and $K'$, then $XY$ is of class $2^{p+1}KK'$, by the inequality for
$\varrho$ above. The kernel $M$ is of class $C$, so $M+M^2$ is of mild class.

\begin{lemma}\label{qd:slotres}
The matrix $\Lambda_Q=\mathbf 1_Q\Lambda\mathbf 1_Q$ is of mild class.
\end{lemma}

\begin{proof}
Only the weighted sum is in question. We have $\sum\varrho\Lambda_Q\le\sum\Lambda_Q+\sum(d/R)^p\Lambda$, and the first sum is at most $|Q|\,C/\beta$. For the second expand $\Lambda=\sum_n(Mb)^n$. The term $n=0$ vanishes. On a path of $n$ edges with lengths $\ell_1,\dots,\ell_n$ we use
$(\ell_1+\dots+\ell_n)^p\le n^{p-1}\sum\ell_j^p$. By the proof of Lemma~\ref{qd:slotcon} the row sums of $(Mb)^j$ are at most $C(1-\beta/2)^j$, and so are the column sums, since $(Mb)^j$ is the transpose of $b(Mb)^{j-1}M$ for $j\ge1$. Hence
\[
 \sum\Bigl(\frac dR\Bigr)^p\Lambda\le\sum_{n\ge1}n^{p-1}\cdot n\,C\Bigl(1-\frac\beta2\Bigr)^{n-1}\sum_{i,l}\Bigl(\frac{d(i,l)}R\Bigr)^pM_{il}b_l\le C\,p!\,\Bigl(\frac2\beta\Bigr)^{p+1}\mathcal D ,
\]
because $\sum_{n\ge0}(n+1)^pr^n\le p!\,(1-r)^{-p-1}$. The factor is at most $\Xi$.
\end{proof}

The convexity factor $n^{p-1}$ is important. An estimate with $C^n$ in its place would not converge.

A weight that couples the two ends of a product cannot be carried through a signed sum. We therefore replace $\varrho$ by a sum of products.

\begin{lemma}[Cuts]\label{qd:cuts}
There are finitely many \emph{cuts} $e$, each with a number $w_e\ge0$, indicator functions $\varphi_e,\psi_e$ of sets of sites, and a set $S_e$ of sites, such that with $\varrho_*(a,b)=\sum_ew_e\varphi_e(a)\psi_e(b)$ and $C_p=C\cdot10^p$
\begin{equation}\label{qd:cutcomp}
 C_p^{-1}\varrho\le\varrho_*\le C_p\varrho ,
\end{equation}
\begin{equation}\label{qd:cutdec}
 \sum_{e:\,x\notin S_e}w_e\varphi_e(a)\le C_p\,\varrho(a,x),\qquad\sum_{e:\,x\in S_e}w_e\psi_e(b)\le C_p\,\varrho(x,b)
\end{equation}
for all sites $a,b,x$.
\end{lemma}

\begin{proof}
One cut is trivial: $w=1$, $\varphi=\psi=1$, and $S$ is the whole torus. The others are indexed by a scale $s_k=2^kR$, $0\le k<n_0$, and a site $z$. Let $V_k$ be the number of sites in a ball of radius $s_k$, and put
\[
 w=2^{kp}/V_k,\quad\varphi(a)=\mathbf 1\{d(z,a)\le s_k\},\quad\psi(b)=\mathbf 1\{d(z,b)\ge4s_k\},\quad S=\{x:d(z,x)\le2s_k\} .
\]
Here $n_0$ is chosen such that all distances on the torus are less than $5\cdot2^{n_0}R$. A ball of radius $2s_k$ has at most $CV_k$ sites.

If the cut $(k,z)$ contributes to $\varrho_*(a,b)$, then $d(a,b)\ge3s_k$. For fixed $k$ the weights of the possible $z$ add up to at most $2^{kp}$. The sum over the $k$ with $2^k\le d(a,b)/3R$ is at most $2(d(a,b)/R)^p$. This is the upper bound in \eqref{qd:cutcomp}. For the
lower bound the trivial cut suffices if $d(a,b)<5R$. Otherwise let $k<n_0$ be maximal with $5s_k\le d(a,b)$. Then $d(a,b)<10s_k$, and all $z$ with $d(z,a)\le s_k$ contribute. Their total is $2^{kp}\ge(d(a,b)/10R)^p$.

If $x\notin S_e$ and $\varphi_e(a)=1$, then $d(a,x)>s_k$ and $z$ is in the ball of radius $s_k$ about $a$. If $x\in S_e$ and $\psi_e(b)=1$ for a nontrivial cut, then $d(x,b)\ge2s_k$ and $z$ is in the ball of radius $2s_k$ about $x$. Sum as before. The trivial cut adds $1$ to the second
sum.
\end{proof}

The upper bounds remain true if $\varphi_e$ and $\psi_e$ are multiplied by functions $\omega,\omega'$ of the site with values in $[0,1]$. We allow this in the following, so $\varrho_*$ may be $\omega(a)\omega'(b)\sum_ew_e\varphi_e(a)\psi_e(b)$. Only the operator bound in the proof of
Lemma~\ref{qd:first} uses the lower bound in \eqref{qd:cutcomp}, and there the original cuts are taken.

For a function $f\ge0$ and a matrix $X\ge0$ write $(fX)(x)=\sum_af(a)X_{ax}$.

\begin{lemma}\label{qd:decouple}
Let $X,Y$ be of classes $K$ and $K'$, and let $\nu,\nu'$ be shifts of the torus by at most $R$. Then
\begin{gather*}
 \sum_x\sum_ew_e\,(\varphi_eX)(x+\nu)\,(\psi_eY)(x+\nu')\le C^pKK'\mathcal D ,\\
 \sum_x\sum_{e:\,x\notin S_e}w_e(\varphi_eX)(x)\le C_pK\mathcal D,\qquad\sum_x\sum_{e:\,x\in S_e}w_e(\psi_eY)(x)\le C_pK'\mathcal D .
\end{gather*}
\end{lemma}

\begin{proof}
In the first sum $\sum_ew_e\varphi_e(a)\psi_e(b)\le C_p\varrho(a,b)\le C^p(\varrho(a,x+\nu)+\varrho(x+\nu',b))$, because $\varrho\ge1$ and $\varrho(x+\nu,x+\nu')\le C^p$. Sum the factor without weight first, by its column sums, and then the factor with weight. The other two bounds follow
from \eqref{qd:cutdec}.
\end{proof}

\subsection{The exact change of the potential in one slot}\label{qd:slotexact}

Let $x$ be the site of the slot. The slot has random outcomes. For a given outcome let $W$ be the set of sites that are lost, let $h'$ be the new matrix on the survivors, and $M'$ the new kernel, $M'_{il}=|h'_{il}|^2$ for survivors and zero otherwise. Either $W$ is empty, or
$x\in W$. All lost sites have the form $x+\nu$ with $\nu$ in a set $G$ of at most $N_0\le C\tau^{-3u}$ shifts of length at most $R$. On survivors, by \eqref{qd:slot},
\begin{equation}\label{qd:slotupd}
 h'_{il}=h_{il}-\sum_{\nu,\nu'\in G}c_{\nu\nu'}\,h_{i,x+\nu}\,h_{x+\nu',l} .
\end{equation}
There are two kinds of count alarm. If a single exploration would have more than $B$ centers, there is no numerical action, and we put $c=0$ and $W=\{x\}$, as in Section~\ref{qd:sweep}. If more than $B$ centers of the trial lie in one ball of radius $10\tau^{-\chi}$, the outcome keeps its
coefficients and its lost sites, as in \cite[Section 7]{qd:companion}. The run stops after both. In all cases an exploration with a numerical action has at most $B$ centers.

Let $\theta=\theta_x$, $\hat\theta=\theta/(1-\theta M_{xx})$ and
\[
 M^\circ=M+\hat\theta\,M_{:x}M_{x:},\qquad N=\begin{cases}M'&\text{on pairs of survivors,}\\M^\circ&\text{on pairs with a lost site,}\end{cases}
\]
\begin{equation}\label{qd:jump}
 J=N-\frac{\theta\,N_{:x}N_{x:}}{1+\theta N_{xx}}-M .
\end{equation}
The matrix $J$ is called the \emph{jump}. It is symmetric and vanishes off $Q\times Q$.

\begin{lemma}\label{qd:jumprow}
Let $\epsilon_0=C\tau^{\beta_0u}$. For each survivor $i$ and each outcome
\begin{equation}\label{qd:gain}
 \sum_{\nu,\nu'}|c_{\nu\nu'}|\bigl(|h_{i,x+\nu}|+|h_{i,x+\nu'}|\bigr)\le\epsilon_0 .
\end{equation}
The absolute row and column sums of $J$ are at most $C\epsilon_0$.
\end{lemma}

\begin{proof}
If $W=\emptyset$ then only $c_{00}$ is present, and $|c_{00}|\le C$ on a step without reversal at a late stage \cite[Section 7]{qd:companion}. Suppose there is a reversal. For two centers $|c_{\nu\nu'}|\le C\tau^{-1/2}$, there are boundedly many such pairs, and
the complete ball of radius $\tau^{-u}$ about each center has been removed. So by the entry bound \cite[(26)]{qd:companion} a survivor $i$ has $|h_{i,x+\nu}|\le C\tau^{1/2+\beta_0u}$. All other coefficients are at most $CN_0^2$ \cite[Section 7, after (29)]{qd:companion}, and there are at most $N_0^2$ of them, which costs $CN_0^4\sqrt\tau$. This proves \eqref{qd:gain}.

For a survivor $i$ the row of $h'-h$ has $\ell^2$ norm at most $C\epsilon_0$, by \eqref{qd:gain} and the bound for the rows of $h$. By the Cauchy--Schwarz inequality the row of $|h'|^2-|h|^2$ on survivors has $\ell^1$ norm at most $C\epsilon_0$. The terms with $\theta$ and $\hat\theta$ have rows
at most $C\tau$, since $M_{ix}\le C\tau$.
\end{proof}

\begin{proposition}\label{qd:slotchange}
Suppose that $\Xi\,\epsilon_0\le1$. Let $0\le b'\le b-\theta\mathbf 1_{\{x\}}$. For each outcome there is a matrix $Z$ whose absolute row and column sums are at most $C/\beta$, such that entrywise
\begin{equation}\label{qd:slotineq}
 \Psi_{b'}(M')-\Psi_b(M)\le\Lambda\,(J+JZJ)\,\Lambda^{\mathsf T}=\Lambda_Q\,(J+JZJ)\,\Lambda_Q^{\mathsf T} .
\end{equation}
\end{proposition}

\begin{proof}
Write $b^-=b-\theta\mathbf 1_{\{x\}}$. This is nonnegative, since $x$ has mass $1$ and $\beta\le q$. The matrix $N$ is nonnegative and differs from $M$ by a matrix with rows at most $C\epsilon_0$. By Lemma~\ref{qd:slotcon} and the size of $\epsilon_0$ we have $Nb^-v\le(1-\beta/4)v$. All terms of the
Neumann series are nonnegative and $M'\le N$, $b'\le b^-$. So $\Psi_{b'}(M')\le\Psi_{b^-}(N)$.

\emph{The pivot.} We claim that $\Psi_{b^-}(N)=\Psi_b(M+J)$. If $N$ is invertible, then by the formula for a perturbation of rank one $M+J=(N^{-1}+\theta\,e_xe_x^{\mathsf T})^{-1}$, and with $\Psi_b(K)=(K^{-1}-b)^{-1}$ both sides are equal to $(N^{-1}+\theta e_xe_x^{\mathsf T}-b)^{-1}$. Both sides are rational functions of the entries of $N$ that are
regular at the matrices in question. So the identity holds in general.

\emph{Two terms.} With $K=M+J$ we have $1-Kb=(1-Mb)(1-\Lambda Jb)$. From this and $\Lambda^{\mathsf T}=1+b\Lambda M$ one checks that
\[
 \Psi_b(M+J)=\Psi_b(M)+(1-\Lambda Jb)^{-1}\Lambda J\,\Lambda^{\mathsf T} ,
\]
by multiplication with $1-\Lambda Jb$ from the left. Moreover $(1-\Lambda Jb)^{-1}\Lambda J=\Lambda(J+JPJ+JPJPJ+\cdots)=\Lambda(J+JZJ)$ with $Z=P+PJP+\cdots$. By Lemmas~\ref{qd:slotcon} and~\ref{qd:jumprow} the series converges, and $Z$ has absolute row and column sums at most $2C/\beta$. Since
$J$ vanishes off $Q\times Q$, and $\Lambda_{ai}=0$ for $a\notin Q$, $i\in Q$, we may replace $\Lambda$ by $\Lambda_Q$.
\end{proof}

The expansion stops after two terms at the price of a factor $Z$ that depends on the outcome and has no useful structure. The bounds below use only its row and column sums.

\subsection{The form of the jump}\label{qd:slotform}

Let $\mathcal J_{il}=M'_{il}-M^\circ_{il}$ for survivors $i,l$, and $\mathcal J_{il}=0$ otherwise. This is the record \eqref{qd:record}, up to the replacement of $|A_x|$ by $\bar{\mathsf a}_x$.

\begin{lemma}\label{qd:jumpform}
We have $|J_{il}-\mathcal J_{il}|\le C\sqrt\tau\,M_{ix}M_{xl}$ for all $i,l$. For survivors
\begin{equation}\label{qd:recform}
 \mathcal J_{il}=-2\Re\sum c_{\nu\nu'}h_{i,x+\nu}h_{x+\nu',l}\overline{h_{il}}+\sum c_{\nu\nu'}\overline{c_{\mu\mu'}}\,h_{i,x+\nu}\overline{h_{i,x+\mu}}\,h_{x+\nu',l}\overline{h_{x+\mu',l}}-\hat\theta M_{ix}M_{xl} .
\end{equation}
\end{lemma}

\begin{proof}
The second statement is \eqref{qd:recexp}. The operation $N\mapsto N-\theta N_{:x}N_{x:}/(1+\theta N_{xx})$ maps $M^\circ$ to $M$. If $x\in W$, then $N$ and $M^\circ$ have the same column at $x$, so $J=N-M^\circ=\mathcal J$. If $x\notin W$, then nothing is lost, $h'_{ix}=h_{ix}(1-c_{00}h_{xx})$, and
$|\mathcal J_{ix}|\le C\sqrt\tau\,M_{ix}$ because $|c_{00}|\le C$ and $|h_{xx}|\le C\sqrt\tau$. The column of $N$ at $x$ is that of $M^\circ$ times $1+O(\sqrt\tau)$. This gives the bound.
\end{proof}

A mean over all outcomes at $x$ is written $\mathbb E_x$. For the coefficients we use \eqref{qd:coef}, which is about the single update, together with the bounds after it for the difference between the outcome and the single update. The bound for $\mathbb P_x(W\ne\emptyset)$ is in
\cite[Section 7, after (30)]{qd:companion}. Since $\hat\theta-(1-q)|A_x|^2=O(\sqrt\tau)$ we have
\begin{equation}\label{qd:slotmom}
 \begin{gathered}
 |\mathbb E_xc_{00}|\le C\tau^{1/2+a_*},\qquad|\mathbb E_x|c_{00}|^2-\hat\theta|\le C\tau^{a_*},\qquad\mathbb E_x|c_{00}|^2\le C ,\\
 |\mathbb E_xc_{\nu\nu'}|\le CN_0^6\tau^{1-4a},\qquad\mathbb E_x|c_{\nu\nu'}|^2\le CN_0^6\tau^{1-4a}\qquad((\nu,\nu')\ne(0,0)),\\
 |\mathbb E_xc_{\nu\nu'}\overline{c_{\mu\mu'}}|\le CN_0^6\tau^{1/2-4a}\quad\text{if one of the pairs is not }(0,0),\qquad\mathbb P_x(W\ne\emptyset)\le C\tau^{1-2a} .
 \end{gathered}
\end{equation}

\subsection{The first order}

For a cut $e$ let $f_e=\varphi_e\Lambda_Q$ and $g_e=\psi_e\Lambda_Q$, functions of a site. For a matrix $T$ on the sites
\begin{equation}\label{qd:cutsum}
 \mathcal L(T):=\sum_{a,b}\varrho_*(a,b)\bigl(\Lambda_QT\Lambda_Q^{\mathsf T}\bigr)_{ab}=\sum_ew_e\sum_{i,l}f_e(i)\,T_{il}\,g_e(l) .
\end{equation}

\begin{lemma}\label{qd:first}
Let $\mathsf X$ be any set of sites that may be next in the order. Then
\[
 \mathcal L\Bigl(\sum_{x\in\mathsf X}\mathbb E_xJ\Bigr)\le\Xi^c\,\tau^{a_*}\,\mathcal D .
\]
\end{lemma}

\begin{proof}
Write $\mathcal J$ as the right side of \eqref{qd:recform} on all pairs minus the same expression on pairs with a lost site. We bound four contributions. The number of shifts is at most $N_0^4$ in each sum, and $N_0^{20}\tau^{1/2-4a}\le\tau^{1/4}$.

\emph{(a) Means of the linear terms.} Fix $\nu,\nu'$, let $\omega(x)=\mathbb E_xc_{\nu\nu'}$ for $x\in\mathsf X$ and zero otherwise, and $U_{il}=\sum_x\omega(x)h_{i,x+\nu}h_{x+\nu',l}$. Let $\mu=\|h\|\sup|\omega|$. So $\mu\le C\tau^{a_*}$ for $\nu=\nu'=0$, and $\mu\le CN_0^6\tau^{1/2-4a}$ otherwise. We may take
$\mu>0$. We claim
\begin{equation}\label{qd:opclaim}
 \mathcal L\bigl(|U|\circ|h|\bigr)\le\Xi^c\mu\,\mathcal D ,
\end{equation}
with the entrywise product. As $U=h\omega h^{\mathsf T}$ up to shifts, the rows of $U$ have $\ell^2$ norm at most $C\mu$, and so do the columns. Hence the rows and columns of $T=|U|\circ|h|$ have sums at most $C\mu$. By $\varrho_*\le C_p\varrho$ and two applications of the inequality for
$\varrho$ we have $\varrho_*(a,b)\le C^p(\varrho(a,i)+\varrho(i,l)+\varrho(l,b))$. In the first and the third term the weight is on a factor $\Lambda_Q$, and the other sums are bounded by row sums. They cost a mild factor times $\mu\mathcal D$. The middle term is at most a mild factor
times $\sum_{i,l}\varrho(i,l)T_{il}$. For this sum we use the lower bound in \eqref{qd:cutcomp} with the original cuts,
\[
 \sum_{i,l}\varrho(i,l)T_{il}\le C_p\sum_ew_e\sum_{i,l}\varphi_e(i)\psi_e(l)|U_{il}||h_{il}| .
\]
In the sum over $x$ that defines $U$ separate the $x$ with $x+\nu\notin S_e$ from those with $x+\nu\in S_e$, $U=U^{(1)}+U^{(2)}$, where the parts depend on $e$. Then
$|U||h|\le\mu M+\frac1{2\mu}|U^{(1)}|^2+\frac1{2\mu}|U^{(2)}|^2$. The first term contributes $\mu\sum\varrho_*M\le C_pC\mu\mathcal D$. In the second we drop $\psi_e$ and sum over $l$,
\[
 \sum_l|U^{(1)}_{il}|^2\le\|h\|^2\sum_{x+\nu\notin S_e}|\omega(x)|^2M_{i,x+\nu}\le\mu^2\sum_{y\notin S_e}M_{iy} .
\]
So the second term contributes at most $\frac\mu2\sum_y\sum_{e:y\notin S_e}w_e(\varphi_eM)(y)\le C^p\mu\mathcal D$, by Lemma~\ref{qd:decouple}. In the third term we drop $\varphi_e$, sum over $i$, and use the other half of the lemma, together with $\varrho(x+\nu,x+\nu')\le C^p$. This proves
\eqref{qd:opclaim}.

\emph{(b) Means of the quadratic terms.} By \eqref{qd:slotmom} the coefficients have means at most $C\tau^{a_*}$ for the term with four times the site $x$, including $-\hat\theta$, and at most $CN_0^6\tau^{1/2-4a}$ for all others. For the kernels we use
$|h_{i,x+\nu}h_{i,x+\mu}|\le\frac12(M_{i,x+\nu}+M_{i,x+\mu})$ and the same at $l$. So $\mathcal L$ of the sum over $x$ is at most a sum of terms $\sum_x\sum_ew_e(\varphi_e\Lambda_QM)(x+\cdot)(\psi_e\Lambda_QM)(x+\cdot)$, which are mild multiples of $\mathcal D$ by Lemma~\ref{qd:decouple}.

\emph{(c) The difference $J-\mathcal J$.} By Lemma~\ref{qd:jumpform} this is the same kernel with the coefficient $C\sqrt\tau$.

\emph{(d) Lost sites.} Let $i=x+\mu$ be lost, with $\mu\in G$. By \eqref{qd:slotmom} and $|c|\le C\tau^{-1/2}$ the mean of $\mathbf 1_{W\ne\emptyset}|c_{\nu\nu'}|$ is at most $C\tau^{1/2-2a}$, and with two coefficients or $\hat\theta$ it is at most $C\tau^{-2a}$. In a linear term we use $|h_{i,x+\nu}|\le C\sqrt\tau$ and
$|h_{x+\nu',l}h_{il}|\le\frac12(M_{x+\nu',l}+M_{il})$. In a quadratic term we use $|h_{i,x+\nu}h_{i,x+\mu'}|\le C\tau$. With $X=\Lambda_Q$ and $Y=\Lambda_QM$ in Lemma~\ref{qd:decouple} the cost is a mild multiple of $N_0^5\tau^{1-2a}\mathcal D$. The case that $l$ is lost is the same.
\end{proof}

In (a) it is essential that the sum over $x$ is taken before absolute values. We have no useful bound for the norm of the matrix with the entries $|h_{il}|$.

\subsection{The second order}

\begin{lemma}\label{qd:second}
With $Z$ as in Proposition~\ref{qd:slotchange},
\[
 \sum_{x\in\mathsf X}\mathbb E_x\,\bigl|\mathcal L\bigr|(JZJ)\le\Xi^c\bigl(\tau^{\beta_0u}+\tau^{\delta/4}\bigr)\mathcal D ,\qquad
 |\mathcal L|(T):=\sum_ew_e\Bigl|\sum_{i,l}f_e(i)T_{il}g_e(l)\Bigr| .
\]
\end{lemma}

\begin{proof}
For fixed $e$, $x$ and outcome let $\mathsf p_l=\sum_if_e(i)J_{il}$ and $\mathsf q_k=\sum_mJ_{km}g_e(m)$. The quantity in question is $\sum_{l,k}\mathsf p_lZ_{lk}\mathsf q_k$, and by Schur's test it is at most $\frac C\beta\|\mathsf p\|\,\|\mathsf q\|$. Thus no property of $Z$ other than its row and
column sums is used. By symmetry $\mathsf q$ has the same form as $\mathsf p$, with $g_e$ in place of $f_e$.

\emph{Pieces.} Let $\hat f=f_e(M+M^2)$. We have
\begin{equation}\label{qd:linsq}
 \sum_l\Bigl(\sum_if_e(i)|h_{iy}||h_{lz}||h_{il}|\Bigr)^2\le\hat f(y)\,\hat f(z) ,
\end{equation}
because the square is at most $\bigl(\sum_if_e(i)M_{iy}\bigr)\bigl(\sum_if_e(i)M_{il}\bigr)M_{lz}$. Similarly
\begin{equation}\label{qd:threesq}
 \sum_l\Bigl(\sum_if_e(i)|h_{iy}||h_{iy'}||h_{lz}|\Bigr)^2\le C\,\hat f(y)\,\hat f(y') .
\end{equation}
Decompose $J=\mathcal A+\mathcal R$, where $\mathcal A_{il}=-2\Re\,c_{00}h_{ix}h_{xl}\overline{h_{il}}$ on survivors and zero otherwise. The rest $\mathcal R$ consists of linear terms with $(\nu,\nu')\ne(0,0)$, of quadratic terms, of the pivot term, and of $J-\mathcal J$. In a quadratic term with coefficients
$c_{\nu\nu'}$ and $\overline{c_{\mu\mu'}}$ we use \eqref{qd:gain} for the survivor $l$ to remove one coefficient together with its entry at $l$. We keep the other coefficient, and we choose it with a pair of shifts different from $(0,0)$ if there is one. What remains has three entries, two at the outer
index $i$, as in \eqref{qd:threesq}. In the pivot term and in $J-\mathcal J$ we use $|h_{xl}|\le C\sqrt\tau$ once. Therefore
\[
 \|\mathsf p\|\le2|c_{00}|\,\hat f(x)+\sum_\kappa\gamma_\kappa\bigl(\hat f(x+\nu_\kappa)\,\hat f(x+\nu'_\kappa)\bigr)^{1/2} ,
\]
where the random coefficients $\gamma_\kappa$ of the rest satisfy, by \eqref{qd:slotmom},
\[
 \sum_\kappa\bigl(\mathbb E_x\gamma_\kappa^2\bigr)^{1/2}\le C\bigl(\epsilon_0+\sqrt\tau+N_0^{10}\tau^{1/2-2a}\bigr)\le C\tau^{\beta_0u} .
\]
The same holds for $\mathsf q$ with $\hat g=g_e(M+M^2)$.

\emph{Pairs with a piece of the rest.} In $\|\mathsf p\|\|\mathsf q\|$ consider a product of two pieces, not both main terms. By the Cauchy--Schwarz inequality the mean of the product of the two coefficients is at most the product of the square roots of their second moments. After summation over the pieces this is at most $C\tau^{\beta_0u}$. The remaining sums
\[
 \sum_x\sum_ew_e\bigl(\hat f(x+\cdot)\hat f(x+\cdot)\hat g(x+\cdot)\hat g(x+\cdot)\bigr)^{1/2}
\]
are mild multiples of $\mathcal D$ by the inequality between geometric and arithmetic means and Lemma~\ref{qd:decouple}, with $X=Y=\Lambda_Q(M+M^2)$.

\emph{The main pair.} Here $\mathbb E_x|c_{00}|^2$ is of order one, and absolute values are not enough. Suppose first that $x\notin S_e$. We estimate the end with $g_e$ by a signed sum. For a survivor $k$
\[
 |(\mathcal Ag_e)_k|\le2|c_{00}||h_{kx}|\,|z_k|,\qquad z_k=\sum_{m\notin W}\overline{h_{km}}\,h_{xm}\,g_e(m) .
\]
The vector $(h_{kx}z_k)_k$ is $\operatorname{diag}(h_{:x})\bar h$ applied to $(h_{xm}g_e(m)\mathbf 1_{m\notin W})_m$. By \eqref{qd:slotk} and $0\le g_e\le C/\beta$ its norm is at most $C\beta_1/\beta$. The other end is at most $2|c_{00}|\hat f(x)$ by \eqref{qd:linsq}. So the cuts with $x\notin S_e$ contribute at most
\[
 \frac C{\beta^2}\,\beta_1\sum_x\mathbb E_x|c_{00}|^2\sum_{e:\,x\notin S_e}w_e\hat f(x)\le\Xi^c\beta_1\mathcal D
\]
by the second bound in Lemma~\ref{qd:decouple}. If $x\in S_e$, the signed sum is taken at the end with $f_e$, and the third bound is used.
\end{proof}

The cut decides on which side the signed sum is taken. The side with the signed sum loses its profile, and this is allowed exactly because the other profile alone is summable, by \eqref{qd:cutdec}. The mean of $c_{00}^2$ or of $|c_{00}|^2$ is used only through its size.

\subsection{The result for one slot}

\begin{proposition}\label{qd:slotprop}
There are an absolute exponent $c$ and a constant $A$ in \eqref{qd:slotD} with the following property. Let the slot, the kernel $M$ and the set $\mathsf X$ be as above, and let $\Xi^c\tau^{a_*}\le1$. For $x\in\mathsf X$ let $M^{(x)}$ and $b^{(x)}$ be the kernel and the diagonal after a slot at $x$, with
$0\le b^{(x)}\le b-\theta_x\mathbf 1_{\{x\}}$. Then
\begin{equation}\label{qd:slotres1}
 \sum_{x\in\mathsf X}\mathbb E_x\sum_{a,b}\varrho_*(a,b)\bigl[\Psi_{b^{(x)}}(M^{(x)})-\Psi_b(M)\bigr]_{ab}\le\Xi^c\,\tau^{a_*}\,\mathcal D .
\end{equation}
The bound remains true if some of the outcomes are omitted in the first term of the bracket.
\end{proposition}

\begin{proof}
Combine Proposition~\ref{qd:slotchange} with Lemmas~\ref{qd:first} and~\ref{qd:second}. The exponent $a_*$ is smaller than $\beta_0u$ and $\delta/4$. Therefore the hypothesis with $c\ge2$ and a large $A$ contains $\Xi\,\epsilon_0\le1$ and $C\tau^{a_*}\le\beta$, which are used there. For the last statement note that $\Psi_{b^{(x)}}(M^{(x)})\ge0$, so to omit outcomes makes the left side smaller.
\end{proof}

\setcounter{equation}{0}
\section{From one slot to a group of stages}\label{qd:grpapp}

We keep the notation of Appendix~\ref{qd:slotapp}. The slots of a tile, the tiles of a sweep, the resets and the stages of a group are added.

\subsection{Statement}\label{qd:grpstate}

Fix an energy $E\in I$ off the endpoints of cells. For a late stage boundary $n$ let $M_n(i,l)=t_n|g_{il}|^2$ on pairs of active sites and zero otherwise, with $g$ the Green matrix at this boundary, and let $A$ be the moduli with phase at this boundary. For
$\alpha\in(0,1)$ put
\[
 \mathbf M_n=\sum_{i,l}\varrho(i,l)M_n(i,l),\qquad
 \mathbf F_{n,\alpha}=\alpha\sum_{i,l}\varrho(i,l)\bigl[\Psi_{(1-\alpha)|A|^2}(M_n)\bigr]_{il} .
\]
If $n$ and $n+1$ are boundaries, all slots of first trials between them belong to the stage $n$. Let $j_0$ be the first stage with $\log(1/t_{j_0})\ge S/100$. Let $\mathcal A_n$ be the event that
\begin{itemize}
\item the history at $E$ before the boundary $n$ also occurs on some sample that is not discarded before $n$,
\item no site is pending at $E$ at the boundaries $j_0,\dots,n$, and
\item no slot of a first trial in the stages $j_0,\dots,n-1$ is bad at $E$.
\end{itemize}
We say that the sample is \emph{alive} at $n$. This event decreases in $n$. It is determined by the history at $E$, and it contains all samples that are not discarded before $n$ and have the other two properties. A condition on the discard of the sample itself would not be allowed here, since a sample may be discarded because of a
failure at another energy, and this could change the law of the variables that are unread at $E$. The state at $E$ is a function of the history at $E$. So the bounds of Lemma~\ref{qd:late} hold on $\mathcal A_n$. During a sweep we call a sample alive before (or after) a tile if its history at $E$ up to this moment
occurs on some sample that is not discarded until then, if $\mathcal A_s$ holds for the stage $s$, and if no slot of a first trial of this stage was bad so far.

\begin{proposition}\label{qd:groupprop}
There is a constant $A_0\ge1$, which depends only on $\sigma$ and the constants of the construction, with the following property. For all $K_0>0$ and $\delta_0\in(0,1)$ there is $c_0>0$ such that the following holds if $S$ is large. Let $4\le p\le K_0S^{1-\delta_0}$ be even, let
$j_0\le n<n'\le m$, and suppose that $t_n\le(pS)^{40}t_{n'}$. Then with $\alpha=t_{n'}/t_n$
\begin{equation}\label{qd:groupineq}
 \mathbb E\bigl[\mathbf 1_{\mathcal A_{n'}}\mathbf M_{n'}\bigr]\le A_0^p\;\mathbb E\bigl[\mathbf 1_{\mathcal A_n}\mathbf F_{n,\alpha}\bigr]+e^{-c_0S}\Bigl(\mathbb E\bigl[\mathbf 1_{\mathcal A_n}\mathbf M_n\bigr]+N\Bigr) .
\end{equation}
\end{proposition}

With $F_n=|A|M_n|A|$ we have $|A|\,\Psi_{(1-\alpha)|A|^2}(M_n)\,|A|=(1-(1-\alpha)F_n)^{-1}F_n$. So, up to bounded factors, $\mathbf F_{n,\alpha}$ is the weighted sum of \eqref{qd:grouprec}.
The constant $A_0$ is fixed before $K_0$, $\delta_0$ and $S$. This will be used in Appendix~\ref{qd:chainapp}. The factor $A_0^p$ comes from the passage between $\varrho$ and the cuts, which is made only twice for a whole group.

Throughout, $\beta=t_{n'}/\tau$ for the stage with clock $\tau$. We have $\beta\ge\alpha\ge(pS)^{-40}$, so $\Xi$ satisfies \eqref{qd:mildsmall}, and every mild factor times a fixed positive power of $\tau\le e^{-S/100}$ is at most $e^{-cS}$. The number $A$ in \eqref{qd:slotD}
is fixed. The largest value of $\varrho$ on the torus is at most $e^{CS^2}$, where this one constant $C$ depends on $K_0$, and $N\le e^{CS}$.

\subsection{Locality}

Let $\nu=c_1\beta\tau^3$ with a small constant $c_1$.

\begin{lemma}\label{qd:local}
Let $M$ and $b$ be the kernel and the diagonal \eqref{qd:slotb} at some state as in Subsection~\ref{qd:slotpot}. Then
\[
 \sum_l\Lambda_{al}\,e^{\nu d(a,l)}\le C/\beta,\qquad\sum_l\Psi_b(M)_{al}\,e^{\nu d(a,l)}\le C/\beta .
\]
Let $M_1,b_1$ and $M_2,b_2$ be two such pairs, possibly with a cut to a box, and $U$ a set of sites such that $b_1=b_2$ on $U$ and $\sum_{l\in U}|M_1-M_2|(i,l)\le e^{-\tau^{-2}}$ for $i\in U$. If $a$ has distance at least $\tau^{-5}/8$ from all sites that are not in $U$, then
\begin{equation}\label{qd:localeq}
 \sum_l\bigl|\Psi_{b_1}(M_1)-\Psi_{b_2}(M_2)\bigr|(a,l)\le\exp(-\tau^{-3/2}) .
\end{equation}
\end{lemma}

\begin{proof}
By \cite[Lemmas 3.1 and 3.2]{qd:companion}
\[
 M_{il}\le C\tau^{-1}\exp\bigl(C\tau^{-.03}-c\tau d(i,l)\bigr) .
\]
Let $M^\nu_{il}=M_{il}e^{\nu d(i,l)}$. For $d(i,l)\le\tau^{-3}$ the additional factor is at most $1+2c_1\beta$. The part of $M^\nu$ with $d(i,l)>\tau^{-3}$ has row sums at most $\exp(-c\tau^{-2})$. With Lemma~\ref{qd:slotcon} we get $M^\nu bv\le(1-\beta/4)v$. Every
path from $a$ to $l$ has length at least $d(a,l)$. So the two sums of the lemma are at most the row sums of $(1-M^\nu b)^{-1}$ and of $(1-M^\nu b)^{-1}M^\nu$.

For the second part we use, with $\Lambda_1$ the resolvent for $M_1,b_1$,
\[
 \Psi_{b_1}(M_1)-\Psi_{b_2}(M_2)=\Lambda_1\bigl[(M_1-M_2)+(M_1b_1-M_2b_2)\Psi_{b_2}(M_2)\bigr] .
\]
In row $a$, a pair $(i,l)\in U\times U$ of $M_1-M_2$ contributes the small number. If $i\notin U$ or $l\notin U$, then $d(a,i)+d(i,l)\ge\tau^{-5}/8$, so we gain $\exp(-\nu\tau^{-5}/8)=\exp(-c\beta\tau^{-2})$ from the exponential weights. The powers of $1/\beta$ are mild.
\end{proof}

For a tile $\mathsf t$ of the stage let $\mathsf C_{\mathsf t}\subset Q_{\mathsf t}$ be the sets of sites at distance at most $\tau^{-5}/4$ and $\tau^{-5}/2$ from the tile. The boxes $Q_{\mathsf t}$ of the tiles of one color are disjoint, by the choice of the colors in the companion paper.
In the first trial of the tile all changed sites have distance at most $\tau^{-5}/16$ from it. If $i$ and $l$ have distance at least $\tau^{-5}/8$ from the tile, then $M_{il}$ changes by at most $\exp(-c\tau^{-4})e^{-c\tau d(i,l)}$ in the whole trial, because every term in \eqref{qd:slotupd} contains
two long factors, and $b$ does not change there.

Let $\mathbf Y=\sum\varrho_*\Psi_b(M)$ be the observable on the torus and $\mathbf Y_{\mathsf t}=\sum\varrho_*\Psi_b(\mathbf 1_{Q_{\mathsf t}}M\mathbf 1_{Q_{\mathsf t}})$ the one in the box. Since all terms are nonnegative, $\mathbf Y_{\mathsf t}\le\mathbf Y$. A prime denotes the state at the end of the trial.

\begin{lemma}\label{qd:torusbox}
If no slot of the first trial is bad, then $\mathbf Y'\le\mathbf Y+(\mathbf Y'_{\mathsf t}-\mathbf Y_{\mathsf t})+e^{-1/\tau}$. If $\mathsf t_1\ne\mathsf t$ is a tile of the same color, then $|\mathbf Y'_{\mathsf t_1}-\mathbf Y_{\mathsf t_1}|\le e^{-1/\tau}$ in the trial of $\mathsf t$.
\end{lemma}

\begin{proof}
Compare rows $a$ of the potentials. If $a\in\mathsf C_{\mathsf t}$, then Lemma~\ref{qd:local} with $U=Q_{\mathsf t}$ shows that the rows on the torus and in the box agree up to $\exp(-\tau^{-3/2})$, before and after the trial. If $a\notin\mathsf C_{\mathsf t}$, take for $U$ the sites at distance at least $\tau^{-5}/8$ from the
tile. Then neither the row on the torus nor that in the box changes by more than this amount. Multiply by the largest weight $e^{CS^2}$ and by $N$. For the second claim the box of $\mathsf t_1$ is contained in this set $U$.
\end{proof}

\subsection{One tile}

\begin{lemma}\label{qd:tilemean}
There is an absolute exponent $c$ such that with $\kappa_1=\Xi^c\tau^{a_*}\log(2/\tau)$ the following holds for each tile, conditionally on the history at $E$ before the tile and if the sample is alive before it:
\[
 \mathbb E\bigl[\mathbf 1\{\text{no slot of the first trial is bad}\}\,\mathbf Y'\bigm|\text{history}\bigr]\le\mathbf Y+\kappa_1\bigl(\mathbf Y_{\mathsf t}+|Q_{\mathsf t}|\bigr)+e^{-1/\tau} .
\]
\end{lemma}

\begin{proof}
Let $n_{\mathsf t}\le C\tau^{-20}$ be the number of slots. Let $z_k$ be the observable $\mathbf Y_{\mathsf t}$ after $k$ slots of the first trial, and zero from the first slot on that is bad. Whether the prestate of a slot violates a bound is known before the slot is drawn. Given the history at $E$ and the first $k$ slots without
alarm, the next slot is uniform among the $n_{\mathsf t}-k$ remaining ones, and the replies have their product law, as in Section~\ref{qd:sweep}. A slot whose site is no longer active changes nothing. If $z_k$ has been set to zero, or if the prestate of the next slot violates a global bound, then $z_{k+1}=0$ and there is nothing to prove. Otherwise
Proposition~\ref{qd:slotprop} applies to the box and the set $\mathsf X$ of the active sites of remaining slots. The mean in it is over all outcomes. The outcomes at which the slot is bad, that is, an inner test fails or a count alarm of either kind occurs, are omitted in the first term. This gives
\[
 \mathbb E[z_{k+1}\mid\text{past}]\le z_k+\frac{\Xi^c\tau^{a_*}}{n_{\mathsf t}-k}\,\bigl(|Q_{\mathsf t}|+\sum\varrho\,\mathbf 1_{Q_{\mathsf t}}M\mathbf 1_{Q_{\mathsf t}}\bigr)
 \le z_k+\frac{\Xi^{c'}\tau^{a_*}}{n_{\mathsf t}-k}\,\bigl(z_k+|Q_{\mathsf t}|\bigr),
\]
since $\varrho\le C_p\varrho_*$ and a kernel is at most its potential. We iterate this for $\mathbb E z_k+|Q_{\mathsf t}|$. The sum of $1/(n_{\mathsf t}-k)$ is at most $C\log(2/\tau)$, and the exponent in the product
is less than one. So
$\mathbb E[z_{n_{\mathsf t}}|\text{history}]\le z_0+\kappa_1(z_0+|Q_{\mathsf t}|)$. Now use the first part of Lemma~\ref{qd:torusbox} on the samples without bad slot, and $\mathbf Y\ge\mathbf Y_{\mathsf t}$ on the others.
\end{proof}

The law of the first trial is the unconditioned one. Nothing is assumed about its success. A failure only makes the left side smaller. On a sample that is alive after the tile the first trial is the committed one, by the proof of Lemma~\ref{qd:late}(i).

\subsection{One sweep}

\begin{lemma}\label{qd:sweepmean}
Let $y_0$ and $y_1$ be the means of $\mathbf Y$ at the beginning and at the end of the sweep, over the samples that are alive at that moment. Then $y_1\le y_0+C\,\Xi^c\kappa_1(y_0+N)$.
\end{lemma}

\begin{proof}
Take the tiles of one color one after another. By the second part of Lemma~\ref{qd:torusbox}, $\mathbf Y_{\mathsf t}$ just before the tile $\mathsf t$ is at most its value at the beginning of the color plus $Ne^{-1/\tau}$. The potentials of the disjoint boxes live on disjoint blocks and are bounded by the potential of the
torus. Therefore the sum of $\mathbf Y_{\mathsf t}$ over the color, at the beginning of the color, is at most $\mathbf Y$. The sum of $|Q_{\mathsf t}|$ is at most $N$. Take means in Lemma~\ref{qd:tilemean} and add. The mean over the samples alive changes in one color from $y$ to at most
$y+\kappa_1(y+N)+CN^2e^{-1/\tau}$, and the last term is smaller than $\kappa_1N$. The number of colors is fixed.
\end{proof}

\subsection{The end of a stage}

At the end of the sweep all active sites have been visited, so all masses are $q$. Let $M$ be the kernel at the clock $\tau$ at this moment. Pass to the clock $q\tau$. The kernel becomes $qM$, the masses become $1$, the number $\beta$ becomes $\beta/q$, and $b_i=\bar{\mathsf a}_i^2(q-\beta)$ becomes
$\bar{\mathsf a}_i^2(1-\beta/q)=b_i/q$. The bounds \eqref{qd:slotk} hold at the end of the sweep, between the resets and at the next boundary by (A4) in Appendix~\ref{qd:induction}. Clearly $\Psi_{b/q}(qM)=q\,\Psi_b(M)$. Hence
\begin{equation}\label{qd:clockinv}
 \beta\,\Psi_b(M)\quad\text{does not change.}
\end{equation}
It remains to insert the resets and the moduli of the next boundary. We work on the whole torus, with $Q$ equal to the torus in \eqref{qd:slotD}.

\begin{lemma}\label{qd:smallchange}
Let $h$ and $h'$ be symmetric matrices with $h'-h=h\zeta h'$, $\zeta$ diagonal, that satisfy the first four bounds in \eqref{qd:slotk}, and let $\|\zeta\|\le\varepsilon\sqrt\tau$ with $\Xi\varepsilon\le1$. Then the matrix $\bigl||h'_{il}|^2-|h_{il}|^2\bigr|$ is of class $\Xi^c\varepsilon$.
\end{lemma}

\begin{proof}
Let $T=h\zeta h'$. The rows of $T$ have $\ell^2$ norm at most $\|h'\|\|\zeta\|C\le C\varepsilon$. This gives the row sums. For the weighted sum consider one cut of Lemma~\ref{qd:cuts} and write $T=T^{(1)}+T^{(2)}$, where the middle site is outside $S_e$ in the first part and inside in the second part. Then
\[
 \sum_l|T^{(1)}_{il}|^2\le C\varepsilon^2\sum_{x\notin S_e}|h_{ix}|^2,\qquad\sum_i|T^{(2)}_{il}|^2\le C\varepsilon^2\sum_{x\in S_e}|h'_{xl}|^2 .
\]
With \eqref{qd:cutdec} we get $\sum\varrho|T|^2\le C^p\varepsilon^2\bigl(\sum\varrho|h|^2+\sum\varrho|h'|^2\bigr)$. Finally
$\bigl||h'|^2-|h|^2\bigr|\le\varepsilon|h|^2+\frac2\varepsilon|T|^2$. If $A$ is large, this first gives $\sum\varrho|h'|^2\le3\sum\varrho|h|^2$ and then the claim.
\end{proof}

By Lemma~\ref{qd:late}(iv) each of the at most two resets satisfies the hypothesis with $\varepsilon=C\tau^{a_1}$. For the change of the potential we use
\begin{equation}\label{qd:potdiff}
 \Psi_b(M')-\Psi_b(M)=\Lambda'(M'-M)\Lambda^{\mathsf T},\qquad\Psi_{b'}(M)-\Psi_b(M)=\Psi_{b'}(M)\,(b'-b)\,\Psi_b(M),
\end{equation}
where $\Lambda'$ is the resolvent for $M'$ and $b$. For the intermediate pairs of a kernel and a diagonal the numbers $|A_i|$ and $\bar{\mathsf a}_i$ agree up to a factor $1+O(\tau^{a_1})$. Since $\tau^{a_1}$ is much smaller than
$\beta$, the proofs of Lemmas~\ref{qd:slotcon} and~\ref{qd:slotres} apply, and all factors are of mild class. The moduli in $b$ change by at most $C\tau^{a_1}$, by parts (iii) and (iv) of Lemma~\ref{qd:late}. So the total change of $\sum\varrho_*\Psi$ is at most
$\Xi^c\tau^{a_1}(\sum\varrho M+N)\le\Xi^{c'}\tau^{a_1}(\sum\varrho_*\Psi_b(M)+N)$.

\begin{lemma}\label{qd:stagestep}
For $n\le s\le n'$ let $\beta_s=t_{n'}/t_s$, let $\bar{\mathsf a}$ be the numbers $|A|+C\sqrt{t_s}$ at the boundary $s$, and
\[
 \mathbf y_s=\beta_s\,\mathbb E\Bigl[\mathbf 1_{\mathcal A_s}\sum_{i,l}\varrho_*(i,l)\bigl[\Psi_{(1-\beta_s)\bar{\mathsf a}^2}(M_s)\bigr]_{il}\Bigr] .
\]
There is $c>0$ with $\mathbf y_{s+1}\le\mathbf y_s+e^{-cS}(\mathbf y_s+N)$ for $n\le s<n'$, if $S$ is large.
\end{lemma}

\begin{proof}
Combine Lemma~\ref{qd:sweepmean}, \eqref{qd:clockinv} and the last estimate. The factors $\beta_s$ and $1/\beta_s$ are mild, and $\mathcal A_{s+1}$ is contained in the event that the sample is alive at the end of the sweep.
\end{proof}

\subsection{The group}

\begin{proof}[Proof of Proposition~\ref{qd:groupprop}]
There are at most $CS$ stages between $n$ and $n'$. By Lemma~\ref{qd:stagestep}, with a smaller $c$,
\[
 \mathbf y_{n'}\le2\mathbf y_n+e^{-cS}N .
\]
At the boundary $n'$ we have $\beta=1$, the diagonal is zero, and the potential is the kernel itself. Therefore $\mathbf y_{n'}=\mathbb E[\mathbf 1_{\mathcal A_{n'}}\sum\varrho_*M_{n'}]\ge C_p^{-1}\,\mathbb E[\mathbf 1_{\mathcal A_{n'}}\mathbf M_{n'}]$.

At the boundary $n$ we have $\beta=\alpha$, and the diagonal is $(1-\alpha)\bar{\mathsf a}^2$. It differs from $(1-\alpha)|A|^2$ by at most $C\sqrt{t_n}$. The second formula in \eqref{qd:potdiff} gives
\[
 \mathbf y_n\le C_p\,\mathbb E\bigl[\mathbf 1_{\mathcal A_n}\mathbf F_{n,\alpha}\bigr]+\Xi^c\sqrt{t_n}\;\mathbb E\bigl[\mathbf 1_{\mathcal A_n}(\mathbf M_n+N)\bigr] .
\]
Since $C_p=C\cdot10^p$, the claim follows with $A_0^p\ge2C_p^2$.
\end{proof}

\setcounter{equation}{0}
\section{Density, the chain and the recursion}\label{qd:chainapp}

We bound the right side of \eqref{qd:groupineq} by moments of the present kernel and close the recursion. This proves Theorem~\ref{qd:momA}. A sample and an energy $E$ off the endpoints of cells are fixed until the last subsection. The constants $C$ do not depend on the order
$p$, on the horizon, on $K_0$ or on $\delta_0$. They may depend on $\sigma$.

\subsection{The chain at a boundary}\label{qd:chaindef}

Let $n$ be a late boundary with clock $\tau=t_n$, and consider a sample in $\mathcal A_n$. Then all active sites are coupled at $n$. Let $D$ be the active set, $\mathsf a_x=|A_x|$, $d_x=\Im r_x$ and $p_x=d_x/\mathsf a_x$ as in Section~\ref{qd:good}. The letter $p$ with a site as index is this vector, and without
index it is the order of the moment. All three are bounded above and below. The kernel
\[
 F_{xy}=\tau\,\mathsf a_x|g_{xy}|^2\mathsf a_y=\mathsf a_xM_n(x,y)\mathsf a_y\qquad(x,y\in D)
\]
contains its diagonal. By Ward's identity and $d_x\Im g_{xx}=(1+\tau|r_x|^2)p_x^2$, see the proof of (G2) in Section~\ref{qd:good},
\begin{equation}\label{qd:chrow}
 \sum_yF_{xy}p_y=\mathsf a_x\Im g_{xx}=(1+\tau|r_x|^2)\,p_x\le(1+\varepsilon)\,p_x,\qquad\varepsilon=C\tau .
\end{equation}
Let $\pi_x=p_x^2$. The \emph{chain} is the Markov matrix
\begin{equation}\label{qd:chP}
 P_{xy}=\frac{F_{xy}\,p_y}{(1+\varepsilon)\,p_x}\quad(x\ne y),\qquad P_{xx}=1-\sum_{y\ne x}P_{xy} .
\end{equation}
Then $P_{xx}\ge F_{xx}/(1+\varepsilon)$, and $\pi_xP_{xy}=p_xF_{xy}p_y/(1+\varepsilon)$ is symmetric for $x\neq y$. So $P$ is reversible with respect to $\pi$. In general it is not symmetric. By induction
\begin{equation}\label{qd:chpow}
 p_x(F^k)_{xy}\,p_y\le(1+\varepsilon)^k\,\pi_x(P^k)_{xy}\qquad(k\ge0).
\end{equation}
Write $\langle u,v\rangle_\pi=\sum\pi_xu_xv_x$, $|u|_\pi^2=\langle u,u\rangle_\pi$, $\Pi=\sum\pi_x\le CN$, and $\mathcal E_P(u)=\frac12\sum\pi_xP_{xy}(u_x-u_y)^2$. This is $(1+\varepsilon)^{-1}$ times the form \eqref{qd:dir}.

For a function $v$ on the torus $\Lambda_L$ let $|\nabla v|^2=\sum_x\sum_{e}(v(x+e)-v(x))^2$ with the three unit vectors $e$. Put $b=\theta\tau$ with $\theta=t_0$. Then $c\sigma^2\le\theta\le1$. We use the two bounds \eqref{qd:broad} with this $\theta$. For the present construction, in which the ratio of the clocks is fixed, they are \cite[(5)]{qd:companion}, by Proposition~\ref{qd:construction}.

\begin{lemma}\label{qd:chform}
For every $v:\Lambda_L\to\mathbb R$ we have $\mathcal E_P(v|_D)\le Cb^{-1}|\nabla v|^2$. For every $u:D\to\mathbb R$ there is $v:\Lambda_L\to\mathbb R$ with $|u-v|_\pi^2+b^{-1}|\nabla v|^2\le C\,\mathcal E_P(u)$.
\end{lemma}

\begin{proof}
All forms are finite-dimensional. We have $\mathcal E(u)=\sup_z\{2\langle z,u\rangle-X(z)\}$, where $z$ runs through the neutral charges on $D$ and $X$ is the inverse form. For the first claim use $X(z)\ge cb\Lambda^+(z)$ and
$2\langle z,v\rangle\le cb\Lambda^+(z)+(cb)^{-1}|\nabla v|^2$. For the second one, by duality of quadratic forms,
\begin{align*}
 \inf_v\Bigl\{\sum_{x\in D}(u_x-v_x)^2+b^{-1}|\nabla v|^2\Bigr\}&=\sup_z\bigl\{2\langle z,u\rangle-\|z\|^2-b\Lambda^+(z)\bigr\}\\
 &\le\sup_z\bigl\{2\langle z,u\rangle-C^{-1}X(z)\bigr\}=C\,\mathcal E(u) ,
\end{align*}
by the upper bound in \eqref{qd:broad}. The infimum is attained.
\end{proof}

\begin{lemma}\label{qd:chpoin}
If $\tau^{-1/2}\le R\le L$ and $\tau$ is small, then for every $v:\Lambda_L\to\mathbb R$
\[
 \sum_xv(x)^2\le C\Bigl(\sum_{x\in D}v(x)^2+R^2|\nabla v|^2\Bigr) .
\]
\end{lemma}

\begin{proof}
Let $B$ be the cube of side $\lfloor R\rfloor$, as a set of translations. By Lemma~\ref{qd:late}(v) at least half of $x+B$ is active for each $x$, since $R^3$ is much larger than $\tau^{-1.03}$. If $x+c\in D$, then $v(x)^2\le2v(x+c)^2+2(v(x+c)-v(x))^2$. Sum over these $c\in B$ and over $x$:
\[
 \tfrac12|B|\sum_xv(x)^2\le2|B|\sum_{y\in D}v(y)^2+2\sum_{c\in B}\sum_x(v(x+c)-v(x))^2 .
\]
The translation by $c$ is a path of at most $3R$ unit steps. By the Cauchy--Schwarz inequality the last inner sum is at most $(3R)^2|\nabla v|^2$.
\end{proof}

\subsection{Truncated jumps}

Let $f:\Lambda_L\to[0,\infty)$ satisfy $|f(x+e)-f(x)|\le1$ for all unit vectors $e$. Let $0<\alpha\le\frac12$ and
\begin{equation}\label{qd:chscale}
 R_*=(\alpha b)^{-1/2}\le L,\qquad a_{xy}=\min\Bigl(1,\frac{|f(x)-f(y)|^2}{R_*^2}\Bigr) .
\end{equation}
Then $R_*\ge\tau^{-1/2}$.

\begin{lemma}\label{qd:chjump}
There is a constant $K_1\ge1$ with $\sum_{x,y}\pi_xP_{xy}\,a_{xy}\,u_x^2\le K_1\bigl(\mathcal E_P(u)+\alpha|u|_\pi^2\bigr)$ for all $u:D\to\mathbb R$.
\end{lemma}

\begin{proof}
Let $v$ be the function that Lemma~\ref{qd:chform} gives for $u$. Since $u_x^2\le2(u_x-v_x)^2+2v_x^2$ and $a\le1$, the left side is at most $2|u-v|_\pi^2+2\sum\pi_xP_{xy}a_{xy}v_x^2$, and the first term is at most $C\mathcal E_P(u)$. For $z\in\mathbb N_0$ let
$\eta_z(s)=\max(0,1-|s-z|)$. For $s,s'\ge0$
\[
 \min(1,(s-s')^2)\le2\sum_z(\eta_z(s)-\eta_z(s'))^2,\qquad\sum_z\eta_z(s)^2\le1 .
\]
Write $\eta_z$ also for the function $\eta_z(f/R_*)$, and $v_z=v\eta_z$. From $v_x(\eta_z(x)-\eta_z(y))=(v_z(x)-v_z(y))-\eta_z(y)(v_x-v_y)$ we get
\[
 \sum_{x,y}\pi_xP_{xy}a_{xy}v_x^2\le C\sum_z\mathcal E_P(v_z)+C\,\mathcal E_P(v)\le\frac Cb\Bigl(\sum_z|\nabla v_z|^2+|\nabla v|^2\Bigr) .
\]
At each edge at most four functions $\eta_z$ do not vanish, and they change by at most $1/R_*$. So $\sum_z|\nabla v_z|^2\le C(|\nabla v|^2+R_*^{-2}\sum_xv(x)^2)$. Now $b^{-1}|\nabla v|^2\le C\mathcal E_P(u)$ and $b^{-1}R_*^{-2}=\alpha$. By Lemma~\ref{qd:chpoin} with $R=R_*$
\[
 \alpha\sum_xv(x)^2\le C\alpha|v|_\pi^2+Cb^{-1}|\nabla v|^2\le C\alpha|u|_\pi^2+C|u-v|_\pi^2+Cb^{-1}|\nabla v|^2\le C(\alpha|u|_\pi^2+\mathcal E_P(u)) .\qedhere
\]
\end{proof}

Both sides of \eqref{qd:broad} are needed. With the upper bound for $\mathcal E$ alone, one step of the chain has the right second moment, but nothing prevents many long steps from the same places.

\subsection{Moments at a geometric time}

Fix $\kappa\in(0,1]$ with $\kappa K_1\le\frac14$. This $\kappa$ has nothing to do with the factor in the rules. A matrix $w\ge0$ on $D\times D$ is called \emph{admissible} if
\[
 \bigl|\tfrac12(w_{xy}+w_{yx})-1\bigr|\le\kappa\,a_{xy}\qquad\text{for all }x,y .
\]
Let $P^w_{xy}=P_{xy}w_{xy}$.

\begin{lemma}\label{qd:chform2}
For admissible $w$ and all $u$ we have $|u|_\pi^2-(1-\alpha)\langle u,P^wu\rangle_\pi\ge\frac14\bigl(\mathcal E_P(u)+\alpha|u|_\pi^2\bigr)$.
\end{lemma}

\begin{proof}
Since $|u|^2_\pi-\langle u,Pu\rangle_\pi=\mathcal E_P(u)$, the left side equals
\[
 \alpha|u|_\pi^2+(1-\alpha)\mathcal E_P(u)-(1-\alpha)\sum_{x,y}\pi_xP_{xy}\bigl(\tfrac12(w_{xy}+w_{yx})-1\bigr)u_xu_y .
\]
By $|u_xu_y|\le\frac12(u_x^2+u_y^2)$ and Lemma~\ref{qd:chjump} the last sum is at most $\kappa K_1(\mathcal E_P(u)+\alpha|u|_\pi^2)$ in absolute value. Use $1-\alpha\ge\frac12$.
\end{proof}

For $g:D\to[0,\infty)$ let $s^w_g=\sum_{n\ge0}(1-\alpha)^n(P^w)^ng$. We first take a partial sum $s$. All terms are nonnegative, so $s\le g+(1-\alpha)P^ws$, and Lemma~\ref{qd:chform2} gives
\begin{equation}\label{qd:chen}
 \tfrac14\bigl(\mathcal E_P(s)+\alpha|s|_\pi^2\bigr)\le\langle s,g\rangle_\pi .
\end{equation}

\begin{lemma}\label{qd:chsum}
Let $w$ be admissible. The series $s^w_g$ converges, and:
\begin{enumerate}
\item $\alpha\,\langle1,s_1^w\rangle_\pi\le4\Pi$;
\item if $0\le\chi_{xy}=\chi_{yx}\le a_{xy}$ and $v_x=\sum_yP_{xy}\chi_{xy}$, then $\langle v,s_v^w\rangle_\pi\le4K_1\langle1,v\rangle_\pi$;
\item with $\chi$, $v$ as in \textup{(ii)} and $w=1+\kappa\chi$ one has $\ \alpha^2\sum_{n\ge0}(1-\alpha)^n\bigl(\langle1,(P^w)^n1\rangle_\pi-\Pi\bigr)\le2\kappa\,\langle1,v\rangle_\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the bounds for partial sums. This also gives the convergence.

(i) By \eqref{qd:chen} with $g=1$ we have $\frac\alpha4|s|_\pi^2\le|s|_\pi\Pi^{1/2}$, so $|s|_\pi\le4\Pi^{1/2}/\alpha$ and $\langle1,s\rangle_\pi\le4\Pi/\alpha$.

(ii) By the Cauchy--Schwarz inequality, Lemma~\ref{qd:chjump} and \eqref{qd:chen}
\[
 \langle s,v\rangle_\pi=\sum\pi_xP_{xy}\chi_{xy}s_x\le\langle1,v\rangle_\pi^{1/2}\Bigl(\sum\pi_xP_{xy}a_{xy}s_x^2\Bigr)^{1/2}\le\langle1,v\rangle_\pi^{1/2}\bigl(4K_1\langle s,v\rangle_\pi\bigr)^{1/2} .
\]

(iii) The matrix $w=1+\kappa\chi$ is symmetric and admissible, and $P^w1=1+\kappa v$. Hence $(P^w)^n1=1+\kappa\sum_{i<n}(P^w)^iv$. Multiply by $(1-\alpha)^n$ and sum. This gives
\[
 \alpha\sum_n(1-\alpha)^n\bigl((P^w)^n1-1\bigr)\le\kappa\,s^w_v,\qquad\text{so}\quad\alpha\,s_1^w\le1+\kappa\,s_v^w .
\]
Since $P^w$ is symmetric for $\langle\cdot,\cdot\rangle_\pi$, we have $\langle1,s_v^w\rangle_\pi=\langle s_1^w,v\rangle_\pi$. Therefore the left side in (iii) is at most
\[
 \alpha\kappa\langle1,s_v^w\rangle_\pi=\kappa\,\langle\alpha s_1^w,v\rangle_\pi\le\kappa\bigl(\langle1,v\rangle_\pi+\kappa\langle s_v^w,v\rangle_\pi\bigr)\le\kappa(1+4\kappa K_1)\langle1,v\rangle_\pi .\qedhere
\]
\end{proof}

\begin{proposition}\label{qd:chmom}
Let $\mu\ge1$ be an integer with $|f(x)-f(y)|\le2^\mu R_*$ for all $x,y$. For every integer $p\ge2$
\begin{multline*}
 \alpha\sum_{n\ge0}(1-\alpha)^n\sum_{x,y}\pi_x(P^n)_{xy}|f(x)-f(y)|^p\\
 \le(Cp)^p\Bigl(R_*^p\,\Pi+\mu^{p}\alpha^{-1}\sum_{x,y}\pi_xP_{xy}|f(x)-f(y)|^p\Bigr) .
\end{multline*}
\end{proposition}

\begin{proof}
Let $Y_0,Y_1,\dots$ be the chain started with the finite measure $\pi$, and $\nu$ an independent time with $\mathbb P(\nu=n)=\alpha(1-\alpha)^n$. Write $\mathbf E$ for the integral with respect to this measure of total mass $\Pi$. The left side is
$\mathbf E|f(Y_\nu)-f(Y_0)|^p$. We call a step \emph{short} if $|f(x)-f(y)|\le R_*$. Let $U$ be the sum of the increments of $f$ over the short steps up to time $\nu$, and $V$ the sum over the others. Then
$|f(Y_\nu)-f(Y_0)|^p\le2^{p-1}(|U|^p+|V|^p)$.

\emph{Short steps.} For each sign the matrix $w_{xy}=\exp\bigl(\pm\kappa(f(y)-f(x))R_*^{-1}\mathbf 1\{\text{short}\}\bigr)$ is admissible, since $\cosh s-1\le s^2$ for $|s|\le1$. Lemma~\ref{qd:chsum}(i) says that $\mathbf E\,e^{\pm\kappa U/R_*}\le4\Pi$. So
$\mathbf E|U|^p\le p!\,(R_*/\kappa)^p\,8\Pi$.

\emph{Long steps.} For $0\le k<\mu$ let $\chi_k$ be the indicator of $2^kR_*<|f(x)-f(y)|\le2^{k+1}R_*$, and $n_k$ the number of steps of this class up to time $\nu$. Then $\chi_k\le a$. Let $\lambda=\log(1+\kappa)\ge\kappa/2$. For integers $n\ge0$ we have $(\lambda n)^p\le p!\,(e^{\lambda n}-1)$, so by
Lemma~\ref{qd:chsum}(iii)
\[
 \mathbf E\,n_k^p\le p!\Bigl(\frac2\kappa\Bigr)^p\,\mathbf E\bigl[(1+\kappa)^{n_k}-1\bigr]\le p!\Bigl(\frac2\kappa\Bigr)^p\frac{2\kappa}\alpha\sum_{x,y}\pi_xP_{xy}\chi_k(x,y) .
\]
Since $|V|\le\sum_k2^{k+1}R_*n_k$,
\[
 \mathbf E|V|^p\le\mu^{p-1}\sum_k(2^{k+1}R_*)^p\,\mathbf E\,n_k^p\le\mu^{p-1}\,p!\Bigl(\frac4\kappa\Bigr)^p\frac{2\kappa}\alpha\sum_{x,y}\pi_xP_{xy}|f(x)-f(y)|^p .\qedhere
\]
\end{proof}

The number $\mu$ is of the order of the logarithm of the volume. It is essential that it occurs only in the second term. A factor $\mu^p$ at $R_*^p$ would give Theorem~\ref{qd:momA} with a constant that depends on $S$, and this would not be sufficient in
Appendix~\ref{qd:transapp}.

\subsection{The forward bound}

\begin{proposition}\label{qd:fwd}
There is a constant $C_f$ with the following property. Let $n<n'$ be late boundaries, consider a sample in $\mathcal A_n$, put $\tau=t_n$ and $\alpha=t_{n'}/\tau$, and suppose that $C_f\tau\le\alpha\le\frac12$ and $R_n:=(2/\theta t_{n'})^{1/2}\le L$. Then for every even $p\ge4$
\begin{equation}\label{qd:fwdeq}
 R^p\,\mathbf F_{n,\alpha}\le C_f^p\Bigl(R^pN+p^pR_n^pN+(pS)^p\alpha^{-1}R^p\,\mathbf M_n\Bigr) .
\end{equation}
\end{proposition}

\begin{proof}
Expand the potential. Since $F_{xy}=\mathsf a_xM_n(x,y)\mathsf a_y$,
\[
 \mathsf a_x\bigl[\Psi_{(1-\alpha)\mathsf a^2}(M_n)\bigr]_{xy}\mathsf a_y=\sum_{k\ge0}(1-\alpha)^k(F^{k+1})_{xy} .
\]
Let $\alpha'=\alpha/2$. If $C_f$ is large then $\varepsilon\le\alpha/2$ and $(1-\alpha)(1+\varepsilon)\le1-\alpha'$. By \eqref{qd:chpow}, for every weight $\phi\ge0$
\[
 \alpha\sum_{k\ge0}(1-\alpha)^k\sum_{x,y}\phi(x,y)(F^{k+1})_{xy}\le C\,\alpha'\sum_{k\ge0}(1-\alpha')^k\sum_{x,y}\phi(x,y)\,\pi_x(P^k)_{xy} .
\]
With $\phi=1$ the right side is $C\Pi$. This is the first term.

For the weight $d(x,y)^p$ let $f$ be one of the six functions
\[
 \frac L{2\pi}\Bigl(1+\cos\frac{2\pi x_j}L\Bigr),\qquad\frac L{2\pi}\Bigl(1+\sin\frac{2\pi x_j}L\Bigr)\qquad(j=1,2,3).
\]
They are nonnegative and change by at most $1$ along an edge. The distance of two points on a circle is at most $\frac\pi2$ times the length of the chord. Hence $d(x,y)^p\le C^p\sum_f|f(x)-f(y)|^p$, and conversely $|f(x)-f(y)|\le d(x,y)$. Apply Proposition~\ref{qd:chmom} with $\alpha'$ in place
of $\alpha$. Then $R_*=(\alpha'\theta\tau)^{-1/2}=R_n$. We may take $\mu\le CS$, because the functions are bounded by $L\le4e^{20S}$. In the last term $\pi_xP_{xy}\le CM_n(x,y)$ for $x\ne y$, and $\sum d^pM_n\le R^p\mathbf M_n$.
\end{proof}

\subsection{Proof of Theorem~\ref{qd:momA}}\label{qd:recproof}

\emph{The good event.} The event $\mathcal G$ will be constructed in Appendix~\ref{qd:maskapp}, see Lemma~\ref{qd:goodev}. Here we use only the following. It does not depend on the energy, $\mathbb P(\mathcal G^c)\le Ct^{9000}$, and on $\mathcal G$ the sample is not discarded, no first trial of a late stage has a count
alarm, and no site is pending at a late boundary, for all admissible energies. An energy is \emph{admissible} if it is not in a certain finite set. This set does not depend on the sample. It contains the endpoints of the cells of all samples, which are finitely many. From now on
$E$ is admissible. Let $\mathcal N(E)$ be the event that in some late stage a slot of some first trial violates a prestate bound or an inner test at $E$ before a count alarm. On $\mathcal G\setminus\mathcal N(E)$ no slot of a first
trial of a late stage is bad, so the sample is alive at $m$. By Lemma~\ref{qd:late}(ii) and a union bound over the stages and tiles,
\begin{equation}\label{qd:numprob}
 \mathbb P(\mathcal G\cap\mathcal N(E))\le CS\,N\,\exp\bigl(-c\,t_{j_0}^{-c'}\bigr)\le e^{CS}\exp\bigl(-c\,e^{c'S/100}\bigr) .
\end{equation}

\emph{A crude bound.} For every sample in $\mathcal A_n$ at a late boundary $n$ with clock $\tau$, for every sample that is not discarded, and for $p\ge4$,
\begin{equation}\label{qd:momcrude}
 \sum_{i,l}M(i,l)\,d(i,l)^p\le(Cp)^p\,\tau^{-2p}\,N .
\end{equation}
Indeed $M_{il}\le C\tau^{-1}\exp(C\tau^{-.03}-c\tau d(i,l))$, as in the proof of Lemma~\ref{qd:local}, so $M_{il}\le C\tau^{-1}e^{-c\tau d(i,l)/2}$ for $d(i,l)\ge C'\tau^{-1.03}$. The other pairs contribute at most $(C'\tau^{-1.03})^p\,CN$, by the row sums of $M$. The pairs with larger
distance contribute at most $(p+3)!\,(C/\tau)^{p+4}N$. As $p\ge4$, this is \eqref{qd:momcrude}.

\emph{One group.} Let $4\le p\le K_0S^{1-\delta_0}$ be even. Let $K$ be the least integer with $q^{-(K+1)}>(pS)^{40}$, and $\alpha=q^K$. Then
\[
 (pS)^{-40}\le\alpha\le C(pS)^{-40} .
\]
Consider the boundaries $m,m-K,m-2K,\dots$ that are not smaller than $j_0$, and let $j$ be the smallest one. For these $n$ let
\[
 \mathbf Y_n=t_n^{p/2}R^p\,\mathbb E\bigl[\mathbf 1_{\mathcal A_n}\mathbf M_n\bigr] .
\]
Let $n'=n+K$. Proposition~\ref{qd:groupprop} applies, and so does Proposition~\ref{qd:fwd} on the event $\mathcal A_n$, since $\tau\le e^{-S/100}$ is much smaller than $\alpha$, and $R_n\le Ct^{-1/2}\le L$. We have
\[
 t_{n'}^{p/2}R_n^p=(2/\theta)^{p/2},\qquad t_{n'}^{p/2}R^p\le1,\qquad t_{n'}^{p/2}=\alpha^{p/2}t_n^{p/2} .
\]
The second relation holds because $R=t^{-2u}$ and $t_{n'}\le t^{1/100}$. Multiply \eqref{qd:groupineq} by $t_{n'}^{p/2}R^p$ and insert \eqref{qd:fwdeq}. With a constant $C_1$ that depends on $A_0$, $C_f$ and $\theta$,
\[
 \mathbf Y_{n'}\le(C_1p)^pN+\Bigl[(C_1pS)^p\alpha^{p/2-1}+e^{-c_0S}\alpha^{p/2}\Bigr]\mathbf Y_n .
\]
For $p\ge4$ we have $\alpha^{p/2-1}\le\alpha^{p/4}$. Moreover $C_1pS\,\alpha^{1/8}\le C(pS)^{-4}\le\frac14$ for large $S$. So the bracket is at most $\frac12\alpha^{p/8}$, and
\begin{equation}\label{qd:recstep}
 \mathbf Y_{n'}\le(C_1p)^pN+\tfrac12\,\alpha^{p/8}\,\mathbf Y_n .
\end{equation}
This is where $A_0$ has to be fixed before $K_0$ and $\delta_0$: the constant $C_1$ in the first term must not depend on them.

\emph{Iteration.} We get $\mathbf Y_m\le2(C_1p)^pN+(t_m/t_j)^{p/8}\,\mathbf Y_j$. Since $j<j_0+K$ and $t_{j_0}\ge c\,t^{1/100}$, we have $t_j\ge c\,(pS)^{-40}t^{1/100}\ge t^{1/50}$ for large $S$. By \eqref{qd:momcrude} and the bounded rows of $M$, $\mathbf Y_j\le(Cp)^pt_j^{-2p}N$. Finally
\[
 (t_m/t_j)^{p/8}\,t_j^{-2p}=\bigl(t\,t_j^{-17}\bigr)^{p/8}\le t^{(1-17/50)p/8}\le1 .
\]
So $\mathbf Y_m\le(Cp)^pN$.

\emph{Conclusion.} On $\mathcal A_m$ the sum in \eqref{qd:momAeq} is $t^{p/2}\sum M_m(i,l)d(i,l)^p\le t^{p/2}R^p\mathbf M_m$. So the samples in $\mathcal G\setminus\mathcal N(E)\subset\mathcal A_m$ contribute at most $\mathbf Y_m\le(Cp)^pN$. On $\mathcal G\cap\mathcal N(E)$ we use \eqref{qd:momcrude} at $\tau=t$. By
\eqref{qd:numprob} the contribution is at most
\[
 (Cp)^p\,e^{2pS}\,N\,e^{CS}\exp\bigl(-c\,e^{c'S/100}\bigr)\le(Cp)^pN,
\]
if $S$ is large, since $pS\le K_0S^2$. This proves \eqref{qd:momAeq}, for all admissible energies. \qed

\setcounter{equation}{0}
\section{A mask that does not depend on the energy}\label{qd:maskapp}

The set of terminal sites depends on the energy and on the whole history. We cover the terminal sites of all energies and all stages by one random set with small components, and we construct the event $\mathcal G$ of Theorem~\ref{qd:momA}. The proof only uses that a terminal site is caused by random variables
near it. In contrast to \cite[Proposition 11.1]{qd:companion}, which estimates paths of a given length, we need the distribution of the size of a component with a very small tail.

In this appendix stages are numbered by their end, as in \cite[Section 11]{qd:companion}: the sweep $j$ leads from the clock $t_{j-1}$ to $t_j$, $1\le j\le m$. We write $z_j=\log(1/t_j)$ and use the numbers $j_*$, $W_j=t_j^{-12}$, $\alpha_0$, $A_{\rm tail}$, $P$ of the companion paper. The letter $P$ denotes this exponent in this appendix
only. The stage $n$ of Section~\ref{qd:moment} is the sweep $n+1$ here. So the late stages are the sweeps $j>j_0$. An energy is called \emph{admissible} if it is not in the finite deterministic set that \cite[Proposition 11.1]{qd:companion} excludes, and if it is not an endpoint of a cell of any sample. All constants are independent of the horizon and of $\sigma$.

\subsection{Marks}\label{qd:marks}

Every random variable of the construction is attached to a site: the true signs and the flips to their sites, and the private variables of a tile to a fixed corner of it. Variables at different sites are independent. The true sign is the first sign times the signs of the flips. Since the first sign is fair and independent of the flips, so is the true sign. So the flips are independent of the true signs and of the private variables. An event is \emph{supported in} a set of
sites if it depends only on the variables attached to them. A \emph{flip event} depends on the flips only.

The companion paper defines the following events, for $j\le m$ and sites $x,y$. For the rules (R0) to (R9) these events and their bounds are the same, with other constants, by Subsection~\ref{qd:indprob}. The grid is fixed by (R0). So there is no random translation of it, on which the statements on supports would be conditional.
\begin{itemize}
\item $\mathcal O_j(x)$: a flip occurs, from the index $j-1$ on, at some site in distance at most $\lceil t_{j-1}^{-u}\rceil$ from $x$. It is empty unless $\lambda>t_j^a$. It is a flip event, and $\mathbb P(\mathcal O_j(x))\le Ct_j^{1-2a-3u}$ \cite[(83)]{qd:companion}.
\item $\mathcal S_j(y)$: such flips occur at more than $B$ sites in the ball of radius $Ct_j^{-\chi}\le W_j/10$ around $y$. It is a flip event, and $\mathbb P(\mathcal S_j(y))\le t_j^P$ \cite[(80)]{qd:companion}. Every count alarm in sweep or clearing $j$, at any admissible energy, implies $\mathcal S_j(y)$ for a site $y$
near the place of the alarm.
\item $\mathcal N_j(y)$, $j\le j_*$: a first trial with the label $y$ fails numerically at some energy, in sweep or clearing $j$. Its probability is at most $\exp(-ct_j^{-\gamma})$ with a fixed $\gamma>0$, and it is supported in the ball of radius $W_j/10$ around $y$ \cite[(76), (78)]{qd:companion}.
\item $\mathcal P_j(x)$, $j\le j_*$: an event that contains the event that $x$ is pending after stage $j$ at some admissible energy. It is supported in the ball of radius $W_j$, and $\mathbb P(\mathcal P_j(x))\le t_j^{A_{\rm tail}}$ \cite[Lemma 11.3]{qd:companion}.
\item $\mathcal C_j(x)$, $j\le j_*$: the union of the events $\mathcal P_{j-1}(y)$, $\mathcal S_j(y)$, $\mathcal N_j(y)$ with $d(x,y)\le W_j/2$. If $x$ becomes terminal in the clearing $j$ at some admissible energy, then $\mathcal C_j(x)$ occurs \cite[(82)]{qd:companion}.
\end{itemize}

We need to separate the part of $\mathcal C_j$ that depends on the flips only.

\begin{lemma}\label{qd:splitmark}
There are $c,\xi>0$ and events with $\mathcal C_j(x)\subset\mathcal C_j^{\rm fl}(x)\cup\mathcal C_j^{\rm nu}(x)$ for $1\le j\le j_*$, both supported in the ball of radius $2W_j$ around $x$, such that $\mathcal C_j^{\rm fl}(x)$ is a flip event and
\[
 \mathbb P(\mathcal C_j^{\rm fl}(x))\le t_j^{A_{\rm tail}/2},\qquad\mathbb P(\mathcal C_j^{\rm nu}(x))\le\exp(-c\,t_j^{-\xi}) .
\]
\end{lemma}

\begin{proof}
We recall the definition of $\mathcal P_j(x)$ in the proof of \cite[Lemma 11.3]{qd:companion}. Let $r$ be the last index before $j$ with $z_r\le\alpha_0z_j$, if there is one. Then $\mathcal P_j(x)$ is the union of
\begin{enumerate}
\item the events $\mathcal S_i(y)$ and $\mathcal N_i(y)$ with $i\le j$, $z_i>\alpha_0z_j$ and $d(x,y)\le W_j/2$, and
\item the events $\bigcap_k\mathcal P_r(x_k)$ for all lists of $b_j=\lfloor e^{\nu z_j/5}\rfloor$ sites $x_k$ within $W_j/2$ of $x$ with mutual distances above $3W_r$.
\end{enumerate}
Let $\mathcal P_j^{\rm fl}(x)$ be the union of the events $\mathcal S_i(y)$ in (i), and $\mathcal P_j^{\rm nu}(x)$ the union of all other events. By the choice of $P$ in the companion paper, $P\alpha_0>4A_{\rm tail}+120$, so
\[
 \mathbb P(\mathcal P_j^{\rm fl}(x))\le C(1+z_j)\,t_j^{-36+P\alpha_0}\le t_j^{A_{\rm tail}} .
\]
In $\mathcal P_j^{\rm nu}$ the events $\mathcal N_i(y)$ have $t_i<t_j^{\alpha_0}$, so they contribute at most $C(1+z_j)t_j^{-36}\exp(-ct_j^{-\gamma\alpha_0})$. The events in (ii) have together at most the probability $t_j^{12b_j}$, by the estimate of the second term in \cite[(81)]{qd:companion}. This is at most
$\exp(-ct_j^{-\nu/5})$. So $\mathbb P(\mathcal P_j^{\rm nu}(x))\le\exp(-ct_j^{-\xi'})$ with some $\xi'>0$. No recursion is needed here, because the many events in (ii) are independent.

Now let $\mathcal C_j^{\rm fl}(x)$ be the union of $\mathcal P_{j-1}^{\rm fl}(y)$ and $\mathcal S_j(y)$ over $d(x,y)\le W_j/2$, and $\mathcal C_j^{\rm nu}(x)$ the union of $\mathcal P_{j-1}^{\rm nu}(y)$ and $\mathcal N_j(y)$. For $j=1$ there is no pending set before.
\end{proof}

A site $v$ \emph{carries a mark} if one of the events $\mathcal O_j(v)$, $1\le j\le m$, or $\mathcal C_j^{\rm fl}(v)$, $\mathcal C_j^{\rm nu}(v)$, $1\le j\le j_*$, occurs. The \emph{mask} $\mathcal T$ is the set of all sites that carry a mark. It does not depend on the energy. The \emph{radius} of the mark is
$\lceil t_{j-1}^{-u}\rceil$ or $\lceil2W_j\rceil$. The marks $\mathcal O_j$ and $\mathcal C_j^{\rm fl}$ are called \emph{flip marks}, the marks $\mathcal C_j^{\rm nu}$ \emph{numerical marks}.

\begin{lemma}\label{qd:cover}
Let $n\le m$ and consider a sample that is not discarded before the end of stage $n$. At every admissible energy all sites that are terminal at this moment belong to $\mathcal T$.
\end{lemma}

\begin{proof}
A terminal site has been installed in the sweep of some stage $j\le n$, and then $\mathcal O_j$ occurs there, or in a clearing $j\le j_*$, and then $\mathcal C_j$ occurs there. After $j_*$ there is no clearing with pending sites in a sample that is not discarded.
\end{proof}

\subsection{Chains of marks}

We connect two sites of the mask if their distance is at most $4$. We say that $x$ \emph{reaches} the distance $r$ if there are sites $x=x_0,x_1,\dots,x_k$ of the mask with $d(x_i,x_{i+1})\le4$ and $d(x,x_k)\ge r$. The following lemma is general.

\begin{lemma}\label{qd:perc}
Let $\mathsf J$ be a finite set of types. For $\mathsf j\in\mathsf J$ and each site $v$ let $\mathcal M_{\mathsf j}(v)$ be an event supported in the ball of radius $\rho_{\mathsf j}\ge1$ around $v$, with probability at most $p_{\mathsf j}$. Let $\mathcal T$ be the set of sites at which one of these events occurs.
Let $\beta\ge10$ be an integer and suppose that
\begin{equation}\label{qd:percsum}
 \epsilon=\sum_{\mathsf j}p_{\mathsf j}\,\rho_{\mathsf j}^{\,\beta+3},\qquad18522\cdot1210^\beta\,\epsilon\le1 .
\end{equation}
Then for every $x$ and every integer $r\ge1$
\begin{equation}\label{qd:perc1}
 \mathbb P(x\text{ reaches }r)\le r^{-\beta} .
\end{equation}
If moreover all radii are at most an integer $h\ge121$, then
\begin{equation}\label{qd:perc2}
 \mathbb P(x\text{ reaches }10^kh)\le\exp(-2^k)\qquad(k\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Let $Q(r)$ be the supremum over $x$ of the left side of \eqref{qd:perc1}. We claim that for $r\ge5$
\begin{equation}\label{qd:percstep}
 Q(10r)\le(12r+9)^3Q(r)^2+(20r+9)^3\sum_{\rho_{\mathsf j}>r}p_{\mathsf j} .
\end{equation}
Suppose that $x$ reaches $10r$. We stop the chain when it first has this distance. Then all its sites have distance at most $10r+4$ from $x$. If a mark with radius above $r$ occurs at one of these sites, we are in the second term. Otherwise we use only marks of radius at most $r$. The chain
contains a site $y$ with $6r\le d(x,y)\le6r+4$. With these marks $x$ reaches the distance $r$, and so does $y$, because the rest of the chain goes from $y$ to a distance of at least $10r-(6r+4)\ge r$. Whether $x$ reaches $r$ by means of marks of radius at most $r$ is decided by the variables in the ball of radius $(r+4)+r$
around $x$. The two balls are disjoint since $6r>2(2r+4)$. So the two events are independent. There are at most $(12r+9)^3$ choices of $y$. This proves \eqref{qd:percstep}. Without marks of radius above $r$ the second term is absent.

\emph{Proof of \eqref{qd:perc1}.} A chain starts at a site of the mask, so $Q(r)\le\sum p_{\mathsf j}\le\epsilon\le1210^{-\beta}$. This is sufficient for $r\le1210$. For $r>1210$ let $r'=\lfloor r/10\rfloor\ge121$. Then $r\le11r'$, and by induction and
$\sum_{\rho_{\mathsf j}>r'}p_{\mathsf j}\le\epsilon r'^{-\beta-3}$
\[
 r^\beta Q(r)\le(11r')^\beta\bigl[(13r')^3r'^{-2\beta}+(21r')^3\epsilon\,r'^{-\beta-3}\bigr]=13^3r'^3\Bigl(\frac{11}{r'}\Bigr)^\beta+21^3\,11^\beta\epsilon .
\]
Since $11\le r'^{1/2}$ and $\beta\ge10$, the first term is at most $13^3r'^{3-\beta/2}\le13^3/121^2<\frac12$. The second one is at most $\frac12$ by \eqref{qd:percsum}, since $2\cdot21^3=18522$.

\emph{Proof of \eqref{qd:perc2}.} Now \eqref{qd:percstep} holds for all $r\ge h$ without the second term. Put $r_k=10^kh$ and $K_k=1000(13r_k)^3$. Then $K_{k+1}Q(r_{k+1})\le1000K_k(13r_k)^3Q(r_k)^2=(K_kQ(r_k))^2$. By \eqref{qd:perc1} we have $K_0Q(h)\le1000\cdot13^3h^{3-\beta}\le e^{-1}$. So
$Q(r_k)\le K_kQ(r_k)\le\exp(-2^k)$.
\end{proof}

\subsection{The components of the mask}

For a site $x$ let $\mathcal C_x$ be its connected component in $\mathcal T$, and the empty set if $x\notin\mathcal T$.

\begin{proposition}\label{qd:components}
There are constants $C,c,\eta>0$ such that for sufficiently small $\sigma$, all horizons and all sites $x$ the following holds for every integer $r\ge1$.
\begin{enumerate}
\item $\mathbb P(x\text{ reaches }r)\le r^{-2000003}$.
\item If $x$ reaches $r$, then one of two events $\mathsf B_x(r)$, $\mathsf D_x(r)$ occurs. Here $\mathsf B_x(r)$ is a flip event, and
\[
 \mathbb P(\mathsf B_x(r))\le r^{-10^6},\qquad\mathbb P(\mathsf D_x(r))\le C\exp(-c\,r^\eta) .
\]
\item $\mathbb E|\mathcal C_x|^k\le1+2\cdot27^k$ for $0\le k\le10^5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We apply Lemma~\ref{qd:perc} with $\beta=2000003$ and the marks as types. The contributions to $\epsilon$ are at most
\[
 C\sum_jt_j^{1-2a-3u-(\beta+3)u},\qquad C\sum_jt_j^{A_{\rm tail}/2-12(\beta+3)},\qquad C\sum_jt_j^{-12(\beta+3)}\exp(-ct_j^{-\xi}) .
\]
Here $(\beta+3)u<10^{-13}$, and $A_{\rm tail}>100\cdot12/\alpha_0>10^{21}$. So all exponents of $t_j$ in the first two sums are at least $\frac12$. The $t_j$ decrease geometrically, so $\epsilon\le Ct_0^{1/2}$. This satisfies \eqref{qd:percsum} if $\sigma$ is small.

(ii) Let $h=\lfloor\sqrt r\rfloor$. Let $\mathsf B_x(r)$ be the event that a flip mark of radius above $h$ occurs at a site in distance at most $r+4$ from $x$. Let $\mathsf D_x(r)$ be the event that a numerical mark of radius above $h$ occurs there, or that $x$ reaches $r$ by means of marks of radius at most $h$. By stopping the
chain at the distance $r$ we see that one of the two events occurs if $x$ reaches $r$. Next,
\[
 \mathbb P(\mathsf B_x(r))\le(2r+9)^3\,\epsilon\,(h+1)^{-\beta-3}\le(2r+9)^3\,\epsilon\,r^{-(\beta+3)/2}\le r^{-10^6},
\]
because $(\beta+3)/2=10^6+3$ and $\epsilon$ is small. For the numerical marks $\lceil2t_j^{-12}\rceil>h$ gives $t_j^{-\xi}\ge ch^{\xi/12}$. So they contribute at most
$C(2r+9)^3\exp(-ch^{\xi/12})$, after summation over $j$. For the chains with small radii let $r\ge121^2$ and let $k$ be the largest integer with $10^kh\le r$. Then $10^{k+1}\ge r/h\ge\sqrt r$, and \eqref{qd:perc2} gives $\exp(-2^k)\le\exp(-cr^{\eta'})$ with $\eta'=\frac12\log_{10}2$. For smaller $r$ enlarge $C$.

(iii) If the largest distance of a site of $\mathcal C_x$ from $x$ is $r\ge1$, then $|\mathcal C_x|\le(2r+1)^3\le27r^3$, and $x$ reaches $r$. So $\mathbb E|\mathcal C_x|^k\le1+27^k\sum_{r\ge1}r^{3k-2000003}\le1+2\cdot27^k$.
\end{proof}

The point of (ii) is that $\mathsf B_x(r)$ is independent of the true signs, that is of the operator $H_m$. The bound for $\mathsf D_x(r)$ is much better, but the event depends on the signs in a complicated way.

\subsection{The good event}

\begin{lemma}\label{qd:goodev}
Let $\sigma$ be small and fixed, and let $t=t_m$ be sufficiently small. There is an event $\mathcal G=\mathcal G_m$, which does not depend on the energy, with $\mathbb P(\mathcal G^c)\le Ct^{9000}$, such that for every sample in $\mathcal G$ and every admissible energy
\begin{enumerate}
\item the sample is not discarded;
\item no first trial of a late stage has a count alarm, and no site is pending at a late stage boundary;
\item at every late boundary all active sites are coupled, and all terminal sites belong to $\mathcal T$;
\item no site reaches the distance $\lceil t^{-1/12}\rceil$ in $\mathcal T$.
\end{enumerate}
At the final boundary the terminal sites have their true values.
\end{lemma}

\begin{proof}
Let $\mathcal G^c$ be the union of the following events, where $x$, $y$ run through all sites of the torus:
\begin{itemize}
\item the discard event $\mathcal D_m$, with $\mathbb P(\mathcal D_m)\le Ct^{A_{\rm tail}/2-61}$ \cite[(84)]{qd:companion};
\item $\mathcal P_{j_0}(x)$ for some $x$. The probability is at most $Nt_{j_0}^{A_{\rm tail}}\le Ct^{A_{\rm tail}/100-60}$;
\item $\mathcal S_j(y)$ for some $y$ and $j_0<j\le m$. The probability is at most $CSNt_{j_0}^P\le Ct^{P/100-61}$;
\item $\mathcal N_j(y)$ for some $y$ and $j_0<j\le j_*$. The probability is at most $CSN\exp(-ct_{j_0}^{-\gamma})$;
\item some $x$ reaches $\lceil t^{-1/12}\rceil$. The probability is at most $Nt^{2000003/12}$.
\end{itemize}
Since $N\le64t^{-60}$ and $A_{\rm tail}$, $P>10^{21}$, the sum is at most $Ct^{9000}$ for small $t$.

Note that $j_0<j_*$ for large $S$. Consider a sample in $\mathcal G$ and an admissible energy. No site is pending at the boundary $j_0$. If no site is pending at the beginning of the sweep $j>j_0$, then a site can become pending in the stage $j$ only after a failure of a first trial, by a numerical test or a count alarm. For $j\le j_*$ this
is contained in $\mathcal N_j\cup\mathcal S_j$ and is excluded. For $j>j_*$ the sample would be discarded. So (ii) follows by induction. The count alarms after $j_*$ are excluded by $\mathcal S_j$ as well. An active site that is not coupled is pending at a stage boundary. This gives the first part of (iii),
and the second part is Lemma~\ref{qd:cover}. The last statement is part of \cite[Proposition 11.1]{qd:companion}.
\end{proof}

This is the event that was used in Subsection~\ref{qd:recproof}. Theorem~\ref{qd:momA} is proved.

\setcounter{equation}{0}
\section{From active sites to all sites}\label{qd:transapp}

This appendix proves Theorem~\ref{qd:momB}. The disorder $\sigma$ is fixed and small, and constants may depend on it. The number $\eta$ is that of Proposition~\ref{qd:components}. We may assume $\eta\le1$ and put $\mathsf a=2/\eta\ge2$.

\subsection{Notation}\label{qd:transnot}

Fix a horizon with final clock $t=e^{-S}$. We write $H=H_m$ for the operator on the torus with its true signs. It is a real symmetric matrix. Let $\mathcal T$ be the mask of Appendix~\ref{qd:maskapp} and $\mathsf P$ its complement. Neither depends on the energy. Let $\mathcal G$ be the event of Lemma~\ref{qd:goodev}. For a set $\mathsf X$ of
sites $\mathbf 1_{\mathsf X}$ also denotes the diagonal projection. $\|\cdot\|$ is the operator norm and $\|\cdot\|_2$ the Hilbert--Schmidt norm.

Consider a sample in $\mathcal G$ and an energy $e\in I$ outside a finite set. Let $D=D(e)$ be the final active set. By Lemma~\ref{qd:goodev} we have $\mathsf P\subset D$, all sites of $D$ are coupled, and the final reports at the sites of $D$ and the values at the terminal sites are the true values of $H$. So the matrix that has been inverted
at the end of the construction is $H-e-t\,w$, where $w$ is the diagonal matrix with $w_i=r_i$ on $D$ and $0$ elsewhere. Let $U=(H-e-tw)^{-1}$. On $D\times D$ this is the matrix $g$. We have
\begin{equation}\label{qd:endpt}
 c\le\Im w_i\ (i\in D),\qquad|w_i|\le C,\qquad|U_{ij}|\le C\ (i,j\in D).
\end{equation}
This follows from \cite[(5) and the lines after it]{qd:companion}, by Proposition~\ref{qd:construction}: the numbers $r_i$ stay in a fixed compact subset of the upper half plane, $|A_i|$ is bounded below, the bound for $W_{ij}$ there gives the entries off the diagonal, and $U_i=0$ in the notation there means
$A_ig_{ii}=r_i$.

There are finitely many samples, and for each of them the determinant of $H-e-\mathrm it\mathbf 1_{\mathsf P}$ is a polynomial in $e$ that is not zero. We also exclude its zeros and put
\[
 G^*=(H-e-\mathrm it\mathbf 1_{\mathsf P})^{-1},\qquad\mathsf A=t\,\mathbf 1_DU\mathbf 1_D,\qquad\mathsf Y=t\,\mathbf 1_DG^*\mathbf 1_D,\qquad\mathsf V=\mathrm i\mathbf 1_{\mathsf P}-w .
\]
The star in $G^*$ does not denote an adjoint. The matrix $G^*$ has the absorption $t$ on the fixed set $\mathsf P$ instead of the absorption $tw$ on the set $D(e)$. The matrices $U,G^*,\mathsf A,\mathsf Y$ are symmetric. Since $\mathsf V$ vanishes off $D$,
\begin{equation}\label{qd:YA}
 \mathsf Y=\mathsf A+\mathsf A\mathsf V\mathsf Y=\mathsf A+\mathsf Y\mathsf V\mathsf A .
\end{equation}
If $(H-e-tw)u=\mathbf 1_Df$, then $ct\|\mathbf 1_Du\|^2\le|\Im\langle u,\mathbf 1_Df\rangle|$. With $f=\delta_i$ this bounds the rows. Hence
\begin{equation}\label{qd:Asize}
 \|\mathsf A\|\le1/c,\qquad t\sum_{j\in D}|U_{ij}|^2\le C\ (i\in D),\qquad\|\mathsf A\|_2^2\le CtN .
\end{equation}

\subsection{Removal of the mask}

Let $\mathsf k$ run through the connected components of $\mathcal T$. Two components have distance at least $5$. So the neighborhoods $\mathsf k^{(1)}$ and $\mathsf k^{(2)}$ of sites at distance at most $1$ and $2$ from $\mathsf k$ are disjoint for different $\mathsf k$, and
$\mathsf k^{(2)}\setminus\mathsf k\subset\mathsf P$. The \emph{size} of a site $i$ is $\mathsf n_i=1+125\,|\mathsf k|$ if $i\in\mathsf k^{(2)}$, and $\mathsf n_i=1$ if $i$ is in no such neighborhood. Then $|\mathsf k^{(2)}|\le\mathsf n_i$ for $i\in\mathsf k^{(2)}$. On $\mathcal G$ we have
$\mathsf n_i\le Ct^{-1/4}$ by Lemma~\ref{qd:goodev}(iv), so $t\,\mathsf n_i$ is small. By Proposition~\ref{qd:components}(iii)
\begin{equation}\label{qd:sizemom}
 \mathbb E\sum_i\mathsf n_i^{612}\le CN .
\end{equation}

\begin{lemma}\label{qd:removal}
Let $(H-e-\mathrm it\mathbf 1_{\mathsf P})v=f$ with $f=0$ off $D$, and let $\phi\ge0$ be constant on each $\mathsf k^{(2)}$. Then
\[
 \sum_{i\in D}\phi_i|v_i|^2\le C\sum_i\phi_i\,\mathsf n_i^3\bigl(|f_i|^2+\mathbf 1_{\mathsf P}(i)|v_i|^2\bigr) .
\]
The constant does not depend on $\phi$.
\end{lemma}

\begin{proof}
Only the sites in $D\cap\mathsf k$ have to be considered. Let $\chi$ be the indicator of $\mathsf k^{(1)}$. Then
\[
 (H-e-tw)\chi v=\chi f+t\,\mathsf V\chi v+[H,\chi]v=:s .
\]
The commutator connects neighbors of which one is in $\mathsf k^{(1)}$ and the other one is not. Their distances from $\mathsf k$ are $1$ and $2$, so both are in $\mathsf k^{(2)}\cap\mathsf P$. Therefore $s$ is supported in $\mathsf k^{(2)}\cap D$, and $v_i=\sum_bU_{ib}s_b$ for $i\in D\cap\mathsf k$. By \eqref{qd:endpt} and the
Cauchy--Schwarz inequality
\[
 \sum_{i\in D\cap\mathsf k}|v_i|^2\le C\,|\mathsf k^{(2)}|^2\sum_b|s_b|^2\le C\,|\mathsf k^{(2)}|^2\Bigl(\sum_{b\in\mathsf k^{(2)}}\bigl(|f_b|^2+\mathbf 1_{\mathsf P}(b)|v_b|^2\bigr)+t^2\sum_{b\in D\cap\mathsf k}|v_b|^2\Bigr) .
\]
The last term is absorbed, since $t|\mathsf k^{(2)}|$ is small. Multiply by the constant value of $\phi$ and add over $\mathsf k$.
\end{proof}

\begin{lemma}\label{qd:weighths}
For every integer $s\ge0$, with a constant that does not depend on $s$,
\begin{equation}\label{qd:hsw}
 \sum_{i,l\in D}\mathsf n_i^s\,|\mathsf Y_{il}|^2\le C\,t\sum_i\mathsf n_i^{2s+12} .
\end{equation}
For $h\ge1$ and $\mathsf S_h=\{i\in D:\mathsf n_i\le h\}$ we have $\|\mathbf 1_{\mathsf S_h}\mathsf Y\mathbf 1_{\mathsf S_h}\|\le Ch^3$.
\end{lemma}

\begin{proof}
Ward's identity for $G^*$ is $t\sum_{j\in\mathsf P}|G^*_{ij}|^2=|\Im G^*_{ii}|\le|G^*_{ii}|$.

\emph{The diagonal.} Let $i\in\mathsf P$. From $G^*=U+tU\mathsf VG^*$ and \eqref{qd:Asize} we get $|G^*_{ii}|^2\le C\bigl(1+t\sum_{j\in D}|G^*_{ji}|^2\bigr)$. Apply Lemma~\ref{qd:removal} to the column of $i$ with $\phi=1$, add over $i\in\mathsf P$, and use Ward's identity:
\[
 \sum_{i\in\mathsf P}|G^*_{ii}|^2\le C\sum_i\mathsf n_i^3+C\sum_{j\in\mathsf P}\mathsf n_j^3\,|G^*_{jj}|\le C'\sum_i\mathsf n_i^6+\tfrac12\sum_{j\in\mathsf P}|G^*_{jj}|^2 .
\]
So $\sum_{\mathsf P}|G^*_{ii}|^2\le C\sum\mathsf n_i^6$.

\emph{All entries.} Lemma~\ref{qd:removal} for the column of $l\in D$ with $\phi=\mathsf n^s$, and then for the column of $i\in\mathsf P$ with $\phi=1$, gives
\[
 \sum_{i,l\in D}\mathsf n_i^s|G^*_{il}|^2\le C\sum_i\mathsf n_i^{s+6}+C\sum_{i,l\in\mathsf P}\mathsf n_i^{s+3}\mathsf n_l^3|G^*_{il}|^2 .
\]
We have $\mathsf n_i^{s+3}\mathsf n_l^3\le\mathsf n_i^{s+6}+\mathsf n_l^{s+6}$. By Ward's identity $t$ times the last sum is at most
\[
 2\sum_{i\in\mathsf P}\mathsf n_i^{s+6}|G^*_{ii}|\le\sum_i\mathsf n_i^{2s+12}+\sum_{i\in\mathsf P}|G^*_{ii}|^2\le C\sum_i\mathsf n_i^{2s+12} .
\]
Since $|\mathsf Y_{il}|^2=t^2|G^*_{il}|^2$, this proves \eqref{qd:hsw}.

\emph{The norm.} Let $f$ be supported in $\mathsf S_h$ and $v=tG^*f$. Lemma~\ref{qd:removal} with the right side $tf$ and $\phi=\mathbf 1\{\mathsf n\le h\}$ gives $\|\mathbf 1_{\mathsf S_h}v\|^2\le Ch^3(t^2\|f\|^2+\|\mathbf 1_{\mathsf P}v\|^2)$. Moreover
$t\|\mathbf 1_{\mathsf P}v\|^2=|\Im\langle v,tf\rangle|$, so $\|\mathbf 1_{\mathsf P}v\|^2\le\|\mathbf 1_{\mathsf S_h}v\|\|f\|$. This gives $\|\mathbf 1_{\mathsf S_h}v\|\le Ch^3\|f\|$.
\end{proof}

\begin{lemma}\label{qd:trunc}
There is $C_1$ such that for $h\ge1$ and $M\ge C_1h^3$ there is an orthogonal projection $\mathsf Q$ with
\begin{equation}\label{qd:truncrank}
 \|\mathsf Y\mathsf Q\|\le M,\qquad\operatorname{rank}(\mathsf Y-\mathsf Y\mathsf Q)\le\frac{C\,t}{h^{300}M^2}\sum_i\mathsf n_i^{612} .
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathsf Y_1=\mathbf 1_{\mathsf S_h}\mathsf Y\mathbf 1_{\mathsf S_h}$ and $\mathsf Y_2=\mathsf Y-\mathsf Y_1$. If $C_1$ is large then $\|\mathsf Y_1\|\le M/2$. An entry $(i,l)$ of $\mathsf Y_2$ that is not zero has $\mathsf n_i>h$ or $\mathsf n_l>h$. By symmetry and \eqref{qd:hsw} with $s=300$ we get
$\|\mathsf Y_2\|_2^2\le Ch^{-300}t\sum\mathsf n_i^{612}$. Let $\mathsf Q$ be the spectral projection of the positive matrix $\overline{\mathsf Y}\,\mathsf Y$ for the interval $[0,M^2]$. On the range of $1-\mathsf Q$, whose dimension is the rank in question, $\|\mathsf Yu\|\ge M\|u\|$, hence
$\|\mathsf Y_2u\|\ge\frac M2\|u\|$. So the rank is at most $4\|\mathsf Y_2\|_2^2/M^2$.
\end{proof}

\subsection{The logarithm of a determinant}

For a matrix $Z$ with adjoint $Z^\dagger$ let $\operatorname{ld}(Z)=\log\det(1+Z^\dagger Z)$. Clearly $\operatorname{ld}(Z)=\operatorname{ld}(Z^\dagger)$.

\begin{lemma}\label{qd:ld}
\begin{enumerate}
\item If $\|Zu\|^2\le\sum_i\|A_iu\|^2$ for all $u$, then $\operatorname{ld}(Z)\le\sum_i\operatorname{ld}(A_i)$. In particular $\operatorname{ld}(\sum_{i\le k}A_i)\le\sum_{i\le k}\operatorname{ld}(\sqrt k\,A_i)$, and $\operatorname{ld}(A_1ZA_2)\le\operatorname{ld}(\|A_1\|\|A_2\|Z)$.
\item $\operatorname{ld}(Z)\le\|Z\|_2^2$, and $\|Z\|_2^2\le2\operatorname{ld}(Z)$ if $\|Z\|\le1$.
\item If $Z=A+B$ and $\|Z\|\le\gamma$, then $\operatorname{ld}(Z)\le\|A\|_2^2+\operatorname{rank}(B)\log(1+\gamma^2)$.
\item $2\log|\det(1+A^\dagger B)|\le\operatorname{ld}(A)+\operatorname{ld}(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) follows from the monotonicity of the determinant on positive matrices and from $\det(1+X+X')\le\det(1+X)\det(1+X')$ for $X,X'\ge0$. For the last statement use also $\operatorname{ld}(Z)=\operatorname{ld}(Z^\dagger)$. (ii) follows from $\log(1+x)\le x$ for $x\ge0$ and $\frac x2\le\log(1+x)$ for $0\le x\le1$. (iii) Let $\Pi$ be the
orthogonal projection onto the range of $B^\dagger$. Then $Z(1-\Pi)=A(1-\Pi)$ and $ZZ^\dagger=A(1-\Pi)A^\dagger+Z\Pi Z^\dagger$. By (i) $\operatorname{ld}(Z^\dagger)\le\operatorname{ld}((1-\Pi)A^\dagger)+\operatorname{ld}(\Pi Z^\dagger)$, and $\Pi Z^\dagger$ has at most $\operatorname{rank}(B)$ nonzero singular values, which are at
most $\gamma$. (iv) is the inequality $|\det(X^\dagger X')|^2\le\det(X^\dagger X)\det(X'^\dagger X')$ for the matrices $X=\binom1A$, $X'=\binom1B$. It is the Cauchy--Schwarz inequality for the minors.
\end{proof}

\subsection{A cross block at a real energy}

Let $\mathsf X$ be a real function on the torus with $0\le\mathsf X\le1$ and
\begin{equation}\label{qd:slopeX}
 |\mathsf X_a-\mathsf X_b|\le\varkappa\,\sqrt t\,d(a,b) .
\end{equation}
Let $\mathsf I=\{a\in\mathsf P:\mathsf X_a=0\}$ and $\mathsf J=\{a\in\mathsf P:\mathsf X_a=1\}$. We estimate the block of $\mathsf Y$ between these sets. Put
\[
 \mathsf m_{2r}=\sum_{i,l\in D}t|g_{il}|^2\bigl(\sqrt t\,d(i,l)\bigr)^{2r} .
\]

\begin{proposition}\label{qd:crossblock}
There is a constant $C_2$ such that for all integers $r\ge2$, all $\vartheta\in(0,1]$, $h\ge1$, $M\ge C_1h^3$ and $s\ge0$
\begin{multline}\label{qd:crosseq}
 \operatorname{ld}(s\,\mathbf 1_{\mathsf I}\mathsf Y\mathbf 1_{\mathsf J})\le2\bigl(s\,r!\,(C_2M)^{r+1}\bigr)^2\,t\,\bigl(\vartheta^{2r}CN+\vartheta^{-2r}\varkappa^{2r}\,\mathsf m_{2r}\bigr)\\
 +(r+1)\frac{Ct}{h^{300}M^2}\sum_i\mathsf n_i^{612}\,\log(1+s^2).
\end{multline}
\end{proposition}

\begin{proof}
For a matrix $Z$ on $D$ and $k\ge0$ let $(\partial_kZ)_{ab}=\frac1{k!}(\mathsf X_a-\mathsf X_b)^kZ_{ab}$. Then $\partial_k(ZZ')=\sum_{i+j=k}\partial_iZ\,\partial_jZ'$, and $\partial_i\mathsf V=0$ for $i\ge1$. On the block in question $(\mathsf X_a-\mathsf X_b)^r=(-1)^r$, so
\begin{equation}\label{qd:blockcomm}
 \mathbf 1_{\mathsf I}\mathsf Y\mathbf 1_{\mathsf J}=(-1)^r\,r!\;\mathbf 1_{\mathsf I}(\partial_r\mathsf Y)\mathbf 1_{\mathsf J} .
\end{equation}

\emph{Commutators of $\mathsf A$.} We expand $(\mathsf X_a-\mathsf X_b)^k$ by the binomial formula and get $\|\partial_k\mathsf A\|\le\frac{2^k}{k!}\|\mathsf A\|$. Next, $\partial_k\mathsf A=\mathsf N_k+\mathsf F_k$, where $\mathsf N_k$ contains the entries for which the integers $\lfloor\mathsf X_a/\vartheta\rfloor$ and
$\lfloor\mathsf X_b/\vartheta\rfloor$ differ by at most one. For fixed values $i,j$ of the two integers $|\mathsf X_a-i\vartheta|\le\vartheta$ and $|\mathsf X_b-i\vartheta|\le2\vartheta$. The binomial formula for $(\mathsf X_a-i\vartheta)-(\mathsf X_b-i\vartheta)$ bounds the norm of this block by $(3\vartheta)^k\|\mathsf A\|$. There are three
diagonals of blocks. So
\[
 \|\mathsf N_k\|\le3(3\vartheta)^k\|\mathsf A\|,\qquad\|\mathsf N_k\|_2\le(2\vartheta)^k\|\mathsf A\|_2,\qquad\|\mathsf F_k\|_2\le\vartheta^{-r}\mu\quad(0\le k\le r),
\]
where $\mu^2=\sum(\mathsf X_a-\mathsf X_b)^{2r}|\mathsf A_{ab}|^2$. In the last bound we used that $\vartheta\le|\mathsf X_a-\mathsf X_b|\le1$ on the entries of $\mathsf F_k$. By \eqref{qd:slopeX} we have $\mu^2\le t\,\varkappa^{2r}\,\mathsf m_{2r}$.

\emph{Commutators of $\mathsf Y$.} From \eqref{qd:YA} we have $(1-\mathsf A\mathsf V)^{-1}=1+\mathsf Y\mathsf V$, and for $k\ge1$
\[
 \partial_k\mathsf Y=(1+\mathsf Y\mathsf V)\Bigl[\partial_k\mathsf A+\sum_{i=1}^k\partial_i\mathsf A\,\mathsf V\,\partial_{k-i}\mathsf Y\Bigr] .
\]
Let $\widetilde{\mathsf Y}=\mathsf Y\mathsf Q$ be the truncation of Lemma~\ref{qd:trunc}. Define $Z_0=\widetilde{\mathsf Y}$ and
\[
 Z_k=(1+\widetilde{\mathsf Y}\mathsf V)\Bigl[\partial_k\mathsf A+\sum_{i=1}^k\partial_i\mathsf A\,\mathsf V\,Z_{k-i}\Bigr]\qquad(k\ge1).
\]

\emph{Claim 1:} $\operatorname{rank}(\partial_k\mathsf Y-Z_k)\le(k+1)\operatorname{rank}(\mathsf Y-\widetilde{\mathsf Y})$. We use formal power series in a variable $\zeta$. Let $\mathbf y=\sum_k\partial_k\mathsf Y\,\zeta^k$, $\mathbf z=\sum_kZ_k\zeta^k$ and $\mathbf d=\sum_{k\ge1}\partial_k\mathsf A\,\zeta^k$. The two recursions say
\[
 \mathbf y=\mathsf Y+(1+\mathsf Y\mathsf V)\,\mathbf d\,(1+\mathsf V\mathbf y),\qquad\mathbf z=\widetilde{\mathsf Y}+(1+\widetilde{\mathsf Y}\mathsf V)\,\mathbf d\,(1+\mathsf V\mathbf z) .
\]
Subtract:
\[
 \mathbf y-\mathbf z=(\mathsf Y-\widetilde{\mathsf Y})\bigl[1+\mathsf V\mathbf d(1+\mathsf V\mathbf y)\bigr]+(1+\widetilde{\mathsf Y}\mathsf V)\,\mathbf d\,\mathsf V(\mathbf y-\mathbf z) .
\]
Since $\mathbf d$ has no constant term, $1-(1+\widetilde{\mathsf Y}\mathsf V)\mathbf d\mathsf V$ has an inverse $\mathbf l$, and $\mathbf y-\mathbf z=\mathbf l\,(\mathsf Y-\widetilde{\mathsf Y})\,\mathbf q$ with a power series $\mathbf q$. The coefficient of $\zeta^k$ is a sum of $k+1$ products with the factor
$\mathsf Y-\widetilde{\mathsf Y}$ in the middle. (A direct induction would give only a factor of order $2^k$, which is too large.)

\emph{Claim 2:} with $K=C_2M$ and $0\le k\le r$ we have $\|Z_k\|\le K^{k+1}$ and
\[
 \|Z_k\|_2\le K^{k+1}\bigl(\vartheta^k\|\mathsf A\|_2+\vartheta^{-r}\mu\bigr) .
\]
Let $\bar\alpha,\bar v\ge1$ be bounds for $\|\mathsf A\|$ and $\|\mathsf V\|$, and $\gamma=1+\bar vM$, so that $\|1+\widetilde{\mathsf Y}\mathsf V\|\le\gamma$. For $k=0$ the first bound is clear. For the second one, $\widetilde{\mathsf Y}=\mathsf A(1+\mathsf V\mathsf Y)\mathsf Q=\mathsf A\mathsf Q+\mathsf A\mathsf V\widetilde{\mathsf Y}$ gives
$\|\widetilde{\mathsf Y}\|_2\le\gamma\|\mathsf A\|_2$. Let $k\ge1$. By induction
\[
 \|Z_k\|\le\gamma\bar\alpha\Bigl[2+\bar v\sum_{i=1}^k\frac{2^i}{i!}K^{k-i+1}\Bigr]\le\gamma\bar\alpha\,(2+8\bar v)\,K^k\le K^{k+1}
\]
if $C_2$ is large. For the second norm we write $\partial_i\mathsf A=\mathsf N_i+\mathsf F_i$ in each product, and use the operator norm of $\mathsf N_i$ with $\|Z_{k-i}\|_2$, and $\|\mathsf F_i\|_2$ with the operator norm of $Z_{k-i}$. With $\mathsf g_k=\vartheta^k\|\mathsf A\|_2+\vartheta^{-r}\mu$ and $\vartheta\le1$
\[
 \|Z_k\|_2\le\gamma\Bigl[2^k\mathsf g_k+\bar v\sum_{i=1}^k\bigl(3^{i+1}\bar\alpha+1\bigr)K^{k-i+1}\mathsf g_k\Bigr]\le K^{k+1}\,\mathsf g_k ,
\]
again if $C_2$ is large, since $\sum_{i\ge1}3^{i+1}K^{k-i+1}\le18K^k$ for $K\ge6$.

\emph{Conclusion.} The matrix $t\mathbf 1_{\mathsf P}G^*\mathbf 1_{\mathsf P}$ is a contraction, see \eqref{qd:Bnorm} below. So the block \eqref{qd:blockcomm} times $s$ has norm at most $s$. It is the sum of $\pm s\,r!\,\mathbf 1_{\mathsf I}Z_r\mathbf 1_{\mathsf J}$ and of a matrix of rank at most $(r+1)\operatorname{rank}(\mathsf Y-\widetilde{\mathsf Y})$.
Lemma~\ref{qd:ld}(iii), Claims 1 and 2, \eqref{qd:truncrank} and \eqref{qd:Asize} give \eqref{qd:crosseq}.
\end{proof}

\subsection{From real energies to height \texorpdfstring{$t$}{t}}

For $\Im z>0$, and for real $z$ outside a finite set, let
\[
 \mathcal B(z)=t\,\mathbf 1_{\mathsf P}(H-z-\mathrm it\mathbf 1_{\mathsf P})^{-1}\mathbf 1_{\mathsf P},\qquad\mathcal K(z)=t\,\mathbf 1_{\mathsf P}(H-z)^{-1}\mathbf 1_{\mathsf P} .
\]
If $u=(H-z-\mathrm it\mathbf 1_{\mathsf P})^{-1}\mathbf 1_{\mathsf P}f$, then $\Im z\,\|u\|^2+t\|\mathbf 1_{\mathsf P}u\|^2=|\Im\langle u,\mathbf 1_{\mathsf P}f\rangle|$. Hence
\begin{equation}\label{qd:Bnorm}
 \|\mathcal B(z)\|\le\frac t{t+\Im z} .
\end{equation}
In particular $\|\mathcal B(E+\mathrm it)\|\le\frac12$. The block in Proposition~\ref{qd:crossblock} is $\mathbf 1_{\mathsf I}\mathcal B(e)\mathbf 1_{\mathsf J}$, because $\mathsf I,\mathsf J\subset\mathsf P$. In contrast to $U$ and $D(e)$, the matrix $\mathcal B$ is analytic in the energy, since $\mathsf P$ does not depend on it. This is the reason for
the mask.

\begin{lemma}\label{qd:poisson}
Let $Z(z)$ be a bounded analytic matrix function for $\Im z>0$ with continuous boundary values on $\mathbb R$ outside a finite set. Then
\[
 \operatorname{ld}(Z(E+\mathrm it))\le\frac1\pi\int_{\mathbb R}\frac t{(e-E)^2+t^2}\,\operatorname{ld}(Z(e))\,de .
\]
\end{lemma}

\begin{proof}
Put $Z_0=Z(E+\mathrm it)$ and $f(z)=\det(1+Z_0^\dagger Z(z))$. This is a bounded analytic function and $f(E+\mathrm it)=e^{\operatorname{ld}(Z_0)}$. By Jensen's inequality for bounded analytic functions, transported from the disc to the half plane, $\log|f(E+\mathrm it)|$ is at most the Poisson integral of $\log|f|$ on the real line. By
Lemma~\ref{qd:ld}(iv) $2\log|f(e)|\le\operatorname{ld}(Z_0)+\operatorname{ld}(Z(e))$. Insert this and subtract $\frac12\operatorname{ld}(Z_0)$.
\end{proof}

Let $[c_1,c_2]\subset I$ as in Theorem~\ref{qd:momB}. The interval $I$ is open, so there is $\delta>0$ with $[c_1-\delta,c_2+\delta]\subset I$. (The letter $\delta$ has this meaning only in this appendix.) Let $E\in[c_1,c_2]$, and let $\mathsf I,\mathsf J\subset\mathsf P$ be sets that may depend on the sample but not on the energy. We
apply the lemma to
\[
 Z(z)=s\Bigl(\frac{2\mathrm it}{z-E+\mathrm it}\Bigr)^{\mathsf d}\mathbf 1_{\mathsf I}\mathcal B(z)\mathbf 1_{\mathsf J},\qquad\mathsf d\in\mathbb N .
\]
At $z=E+\mathrm it$ the scalar factor is $1$. On the real line its modulus is at most $2^{\mathsf d}$, and at most $(2t/\delta)^{\mathsf d}$ if $|e-E|\ge\delta$. For these $e$ we use $\operatorname{ld}\le\|\cdot\|_2^2$ and $\|\mathcal B(e)\|_2^2\le N$. Take means over the samples of $\mathcal G$. The result is
\begin{multline}\label{qd:height}
 \mathbb E\bigl[\mathbf 1_{\mathcal G}\operatorname{ld}(s\mathbf 1_{\mathsf I}\mathcal B(E+\mathrm it)\mathbf 1_{\mathsf J})\bigr]\\
 \le\sup_{|e-E|<\delta}\mathbb E\bigl[\mathbf 1_{\mathcal G}\operatorname{ld}(2^{\mathsf d}s\mathbf 1_{\mathsf I}\mathcal B(e)\mathbf 1_{\mathsf J})\bigr]+N\,s^2\Bigl(\frac{2t}\delta\Bigr)^{2\mathsf d},
\end{multline}
where the supremum is over real $e$ outside a finite set.

\subsection{Removal of the absorption}

By the resolvent identity $\mathcal K=\mathcal B-\mathrm i\,\mathcal B\mathcal K$ at the same $z$. Let $z=E+\mathrm it$. So $\|\mathcal B\|\le\frac12$ and $\|\mathcal K\|\le1$.

\begin{lemma}\label{qd:absorb}
Let $\Delta$ be a real function on the sites, $\mathsf I,\mathsf J\subset\mathsf P$ with $\Delta\le0$ on $\mathsf I$ and $\Delta>1$ on $\mathsf J$, and $\mathsf L_a=\{x\in\mathsf P:\Delta(x)\le a\}$. For $\mathsf N\in\mathbb N$ and $s\ge0$
\begin{multline*}
 \operatorname{ld}(s\mathbf 1_{\mathsf I}\mathcal K\mathbf 1_{\mathsf J})\le\sum_{k=0}^{\mathsf N-1}\sum_{j=0}^k\operatorname{ld}\bigl(s(\mathsf N+1)\,\mathbf 1_{\mathsf L_{j/(k+1)}}\mathcal B\,\mathbf 1_{\mathsf P\setminus\mathsf L_{(j+1)/(k+1)}}\bigr)\\
 +\bigl(s(\mathsf N+1)2^{-\mathsf N}\bigr)^2\|\mathcal K\|_2^2 .
\end{multline*}
\end{lemma}

\begin{proof}
Iteration gives $\mathcal K=\sum_{k<\mathsf N}(-\mathrm i)^k\mathcal B^{k+1}+(-\mathrm i\mathcal B)^{\mathsf N}\mathcal K$. The entry of $\mathcal B^{k+1}$ between $x_0\in\mathsf I$ and $x_{k+1}\in\mathsf J$ is a sum over sequences $x_1,\dots,x_k$ in $\mathsf P$. We have $\Delta(x_0)\le0$ and $\Delta(x_{k+1})>1$. Let $j$ be the first index with
$\Delta(x_{j+1})>\frac{j+1}{k+1}$. Then $\Delta(x_j)\le\frac j{k+1}$. The sum over the sequences with this $j$ is the product of a contraction, of the block $\mathbf 1_{\mathsf L_{j/(k+1)}}\mathcal B\mathbf 1_{\mathsf P\setminus\mathsf L_{(j+1)/(k+1)}}$, and of $\mathcal B^{k-j}\mathbf 1_{\mathsf J}$. Together with the
remainder these are at most $(\mathsf N+1)^2$ terms. Use Lemma~\ref{qd:ld}(i) and (ii).
\end{proof}

For the block with the indices $k,j$ we use the function $\mathsf X=\max(0,\min(1,(k+1)\Delta-j))$. It is $0$ on $\mathsf L_{j/(k+1)}$ and $1$ off $\mathsf L_{(j+1)/(k+1)}$. If $\Delta$ satisfies \eqref{qd:slopeX} with $\varkappa_0$ then $\mathsf X$ satisfies it with $\mathsf N\varkappa_0$.

\subsection{Choice of the parameters}

A \emph{scale} is a number $\ell$ with $\ell_0\le\ell\le20S$, where $\ell_0\ge2$ is a constant. With each scale we associate
\begin{equation}\label{qd:ychoice}
 y=\min(S,\ell^{\mathsf a}),\qquad\text{so that }\ \ell/20\le y\le S .
\end{equation}

\begin{proposition}\label{qd:scaleblock}
For each $C_3>0$ there are $\ell_0$, $S_0$ such that for $S\ge S_0$ and each scale $\ell$ the following holds. Let $\Delta$ be a function on the torus, which may depend on the sample but not on the energy, with $|\Delta(a)-\Delta(b)|\le2e^{-\ell}\sqrt t\,d(a,b)$, and let $\mathsf I,\mathsf J\subset\mathsf P$ with $\Delta\le0$ on
$\mathsf I$ and $\Delta>1$ on $\mathsf J$. Then for $E\in[c_1,c_2]$
\begin{equation}\label{qd:scaleeq}
 \mathbb E\bigl[\mathbf 1_{\mathcal G}\operatorname{ld}\bigl(e^{C_3y}\mathbf 1_{\mathsf I}\mathcal K(E+\mathrm it)\mathbf 1_{\mathsf J}\bigr)\bigr]\le e^{-10\ell}\bigl(tN+\mathbb E\|\mathcal K(E+\mathrm it)\|_2^2\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Let $s=e^{C_3y}$ and $\mathsf N=\mathsf d=\lceil C_4y\rceil$, where $C_4$ depends on $C_3$. We have $\ell\le20y$. If $C_4$ is large, then
$(s(\mathsf N+1)2^{-\mathsf N})^2\le e^{-10\ell}$. This is the last term of Lemma~\ref{qd:absorb}. To the other terms, of which there are at most $\mathsf N(\mathsf N+1)$, we apply \eqref{qd:height} with $s(\mathsf N+1)$ in place of $s$. The second term in \eqref{qd:height} gives in total at most
\[
 \mathsf N(\mathsf N+1)\,N\,\bigl(s(\mathsf N+1)(2t/\delta)^{\mathsf d}\bigr)^2\le e^{Cy-2C_4yS}N\le\tfrac12e^{-10\ell}\,tN,
\]
where $C$ depends on $C_3$, $C_4$ and $\delta$, if $C_4\ge1$ and $S_0$ is large.

It remains to estimate the blocks at real energies, with the factor $s'=2^{\mathsf d}s(\mathsf N+1)\le e^{C_5y}$. Here $C_5$ depends on $C_3$ and $C_4$ only. We use Proposition~\ref{qd:crossblock} with $\varkappa=2\mathsf Ne^{-\ell}$ and
\[
 \vartheta=e^{-\ell/2},\qquad h=e^{\ell/24},\qquad M=C_1e^{\ell/8},\qquad r=\lceil4C_5y/\ell\rceil+40 .
\]
Since $y\le\ell^{\mathsf a}$ we have $y/\ell\le y^{1-1/\mathsf a}\le S^{1-1/\mathsf a}$. So $4\le2r\le K_0S^{1-\delta_0}$ with $\delta_0=1/\mathsf a$ and a number $K_0$ that depends on $C_5$ only. We now apply Theorem~\ref{qd:momA} with these $K_0$ and $\delta_0$. It gives
\[
 \mathbb E[\mathbf 1_{\mathcal G}\,\mathsf m_{2r}]\le(2C_Ar)^{2C_Ar}N .
\]
Here it is essential that $C_A$ does not depend on $K_0$ and $\delta_0$ and that no factor with $S$ occurs. The mean of the first line of \eqref{qd:crosseq}, with $s'$ for $s$, is at most
\[
 C\,tN\,e^{2C_5y}\,(r!)^2(C_2C_1)^{2r+2}\,e^{(r+1)\ell/4}\,e^{-r\ell}\bigl(1+(2\mathsf N)^{2r}(2C_Ar)^{2C_Ar}\bigr) .
\]
Now $r$ and $\mathsf N$ are at most $C\ell^{\mathsf a}$. So the product of all factors that are not exponentials in $\ell$ or $y$ is at most $\exp(C'r\log(C'\ell^{\mathsf a}))\le e^{r\ell/8}$, if $\ell_0$ is large. As $\frac{r+1}4+\frac r8\le\frac r2$ and $r\ell\ge4C_5y+40\ell$, the whole expression is at most $C\,tN\,e^{-20\ell}$. The mean of the
second line is, by \eqref{qd:sizemom}, at most
\[
 C(r+1)\,tN\,e^{-300\ell/24-\ell/4}\,(1+2C_5y)\le tN\,e^{-12\ell} .
\]
Multiply by the number $\mathsf N(\mathsf N+1)\le C\ell^{2\mathsf a}$ of blocks. For large $\ell_0$ the result is at most $\frac12e^{-10\ell}tN$.
\end{proof}

Write $R(E)=(H-E-\mathrm it)^{-1}$, and
\[
 \mathsf g_{xl}=\int_{c_1}^{c_2}t\,|R_{xl}(E)|^2dE .
\]
These numbers depend only on the true signs. By Ward's identity and the spectral theorem
\begin{equation}\label{qd:rowmass}
 \sum_l\mathsf g_{xl}\le\int_{\mathbb R}\Im R_{xx}(E)\,dE=\pi,\qquad\mathsf g_{xl}=\mathsf g_{lx},\qquad\int_{c_1}^{c_2}\|\mathcal K(E+\mathrm it)\|_2^2dE\le\pi tN .
\end{equation}

\subsection{All end points}

The blocks above have their end points in $\mathsf P$. We now express rows of $R$ at other sites by rows at sites of $\mathsf P$.

\begin{lemma}\label{qd:rows}
There is a constant $C_3$ with the following property. Let $S$ and $\ell_0$ be large, let $\ell$ be a scale, and consider a sample in $\mathcal G$ and $E\in[c_1,c_2]$. If $y<S$, let $\mathsf Z$ be the set of sites that do not reach the distance $\lceil y\rceil$ in $\mathcal T$. If $y=S$, let $\mathsf Z$ be the set of all sites. There are an integer
$\mathsf w$, which depends only on $\ell$ and $S$, with $4\mathsf w\le e^\ell/\sqrt t$, and numbers $A_{xb}$, $x\in\mathsf Z$, $b\in\mathsf P$, that vanish for $d(x,b)>\mathsf w$, such that
\begin{equation}\label{qd:rowseq}
 R_{xl}=\sum_{b\in\mathsf P}A_{xb}R_{bl}\qquad\text{for }x\in\mathsf Z\text{ and all }l\text{ with }d(x,l)>\mathsf w ,
\end{equation}
and all row and column sums of $|A|$ are at most $e^{C_3y/2}$.
\end{lemma}

\begin{proof}
For $x\in\mathsf P$ take $A_{xb}=\delta_{xb}$. Let $x\in\mathcal T$, and let $\mathsf k$ be its component.

\emph{Case $y<S$.} Let $Y=\lceil y\rceil$. All sites of $\mathsf k$ have distance less than $Y$ from $x$. Let $\mathbf e_1$ be the first unit vector. For a site $u$ the equation $((H-E-\mathrm it)R)_{il}=0$ at $i=u+\mathbf e_1\ne l$ reads
\[
 R_{ul}=(\sigma X_i-E-\mathrm it)R_{il}-\sum_{i'}R_{i'l} ,
\]
where $i'$ runs through the five neighbors of $i$ other than $u$. We start with $u=x$ and use this equation for each site $u\in\mathsf k$ that appears on the right side, as long as there is one. The sites $i$, $i'$ have distance at most $2$ from $u\in\mathsf k$. So they are in $\mathsf k$ or in $\mathsf P$. Their first coordinates are
larger than that of $u$, by one or, for $i'=u+2\mathbf e_1$, by two. On $\mathsf k$ the first coordinate, measured from $x$, is less than $Y$. Hence the procedure ends after at most $Y$ rounds, all sites that occur have distance at most $2Y$ from $x$, and the sum of the absolute values of the coefficients is at
most $(\sigma+|E|+t+5)^Y$. This holds for all $l$ with $d(x,l)>2Y=:\mathsf w$. For given $b$ there are at most $(4Y+1)^3$ sites $x$ with $A_{xb}\ne0$. This gives the bound for the columns. Since $y\le\ell^{\mathsf a}$, we have $4\mathsf w\le e^\ell/\sqrt t$.

\emph{Case $y=S$.} Let $\chi$ be the indicator of $\mathsf k^{(1)}$. For $l\notin\mathsf k^{(1)}$
\[
 R_{xl}=(\chi R-R\chi)_{xl}=\bigl(R\,[H,\chi]\,R\bigr)_{xl} .
\]
The commutator connects sites of $\mathsf k^{(2)}\cap\mathsf P$ only, as in the proof of Lemma~\ref{qd:removal}. So \eqref{qd:rowseq} holds with $A_{xb}=\sum_aR_{xa}[H,\chi]_{ab}$ and $|A_{xb}|\le6/t$. By Lemma~\ref{qd:goodev}(iv) all distances that occur are at most $\mathsf w=\lceil t^{-1/12}\rceil+2$. So the row and column
sums are at most $C\mathsf w^3/t\le e^{2S}$.
\end{proof}

With this constant $C_3$ we fix $\ell_0$ and $S_0$ such that Proposition~\ref{qd:scaleblock} and Lemma~\ref{qd:rows} hold. For a scale $\ell$ let
\[
 \rho=\rho_\ell=\lceil e^\ell/\sqrt t\,\rceil .
\]

\begin{lemma}\label{qd:twosets}
Let $\mathsf X_1,\mathsf X_2$ be two sets of sites with $d(x,l)>\rho_\ell$ for $x\in\mathsf X_1$, $l\in\mathsf X_2$, which do not depend on the sample. Then
\[
 \mathbb E\Bigl[\mathbf 1_{\mathcal G}\sum_{x\in\mathsf X_1\cap\mathsf Z}\ \sum_{l\in\mathsf X_2\cap\mathsf Z}\mathsf g_{xl}\Bigr]\le Ce^{-10\ell}N .
\]
\end{lemma}

\begin{proof}
Let $\mathsf I$ and $\mathsf J$ be the sets of sites $b\in\mathsf P$ with distance at most $\mathsf w$ from $\mathsf X_1$ and $\mathsf X_2$, respectively, and
$\Delta(b)=\frac2\rho(\operatorname{dist}(b,\mathsf X_1)-\mathsf w)$. Then $\Delta\le0$ on $\mathsf I$. On $\mathsf J$ the distance from $\mathsf X_1$ is more than $\rho-\mathsf w$, so $\Delta>\frac2\rho(\rho-2\mathsf w)\ge1$, since $4\mathsf w\le\rho$. The slope is $2/\rho\le2e^{-\ell}\sqrt t$.

Apply \eqref{qd:rowseq} to $x\in\mathsf X_1\cap\mathsf Z$, and then, by the symmetry of $R$, to the row of $l\in\mathsf X_2\cap\mathsf Z$. This is allowed for the columns $b\in\mathsf I$, because $d(l,b)>\rho-\mathsf w>\mathsf w$. So the block of $tR$ between $\mathsf X_1\cap\mathsf Z$ and $\mathsf X_2\cap\mathsf Z$ is
$A_1\,(\mathbf 1_{\mathsf I}\mathcal K\mathbf 1_{\mathsf J})\,A_2^{\mathsf T}$, where $A_1,A_2$ are parts of $A$. By Schur's test $\|A_1\|\|A_2\|\le e^{C_3y}$. The block is a contraction, since $\|tR\|\le1$. By Lemma~\ref{qd:ld}(ii) and (i) the square of its Hilbert--Schmidt norm is at most
$2\operatorname{ld}(e^{C_3y}\mathbf 1_{\mathsf I}\mathcal K\mathbf 1_{\mathsf J})$. The sets $\mathsf I$, $\mathsf J$ and the function $\Delta$ do not depend on the energy. Now use Proposition~\ref{qd:scaleblock}, integrate over $E$, divide by $t$, and use \eqref{qd:rowmass}.
\end{proof}

The exponential factor $e^{C_3y}$ from the rows occurs only inside of the logarithm. That is why it does no harm.

\begin{proposition}\label{qd:farmass}
For $S\ge S_0$ and each scale $\ell$
\[
 \mathbb E\sum_{d(x,l)>4\rho_\ell}\mathsf g_{xl}\le Ce^{-10\ell}N .
\]
\end{proposition}

\begin{proof}
\emph{Bad end points.} Suppose first that $y=\ell^{\mathsf a}<S$, and let $Y=\lceil y\rceil$. By Proposition~\ref{qd:components}(ii) for a site $x\notin\mathsf Z$ one of the events $\mathsf B_x(Y)$, $\mathsf D_x(Y)$ occurs. The event $\mathsf B_x(Y)\cup\mathsf B_l(Y)$ depends only on the flips and has probability at most $\frac12$. The number
$\mathsf g_{xl}$ depends only on the true signs, which are independent of the flips. Hence for each pair
\begin{equation}\label{qd:pairtwo}
 \mathbb E\,\mathsf g_{xl}\le2\,\mathbb E\bigl[\mathsf g_{xl}\,\mathbf 1\{\text{neither }\mathsf B_x(Y)\text{ nor }\mathsf B_l(Y)\}\bigr] .
\end{equation}
Only now we add over the pairs and introduce $\mathcal G$, which is not independent of the signs. On $\mathcal G$, outside $\mathsf D_x(Y)\cup\mathsf D_l(Y)$, both sites are in $\mathsf Z$. For the other samples we use \eqref{qd:rowmass}. So
\[
 \mathbb E\sum_{d(x,l)>4\rho}\mathsf g_{xl}\le2\,\mathbb E\Bigl[\mathbf 1_{\mathcal G}\sum_{\substack{x,l\in\mathsf Z\\d(x,l)>4\rho}}\mathsf g_{xl}\Bigr]+2\pi N\,\mathbb P(\mathcal G^c)+4\pi\sum_x\mathbb P(\mathsf D_x(Y)) .
\]
We have $\mathbb P(\mathcal G^c)\le Ce^{-9000S}\le Ce^{-10\ell}$, and $\mathbb P(\mathsf D_x(Y))\le C\exp(-c\,\ell^{\mathsf a\eta})=C\exp(-c\,\ell^2)\le C'e^{-10\ell}$. If $y=S$, then $\mathsf Z$ contains all sites, and the same inequality holds without the last term.

\emph{From two sets to all pairs.} Let $\mathsf W$ be a maximal set of sites with mutual distances larger than $\rho$. For a site $x$ let $\mathsf W(x)$ be the set of $b\in\mathsf W$ with $d(x,b)\le2\rho$. Since the balls of radius $\rho/2$ around the points of $\mathsf W$ are disjoint, $|\mathsf W(x)|\le C_6$. By maximality some $b\in\mathsf W$ has
$d(x,b)\le\rho$. Color the points of $\mathsf W$ red or white, independently with probability $\frac12$. Let $\mathsf X_1$ be the set of all $x$ for which all points of $\mathsf W(x)$ are red, and $\mathsf X_2$ the same with white. If $x\in\mathsf X_1$ and $l\in\mathsf X_2$, then $d(x,l)>\rho$. Otherwise a point $b\in\mathsf W$ with
$d(x,b)\le\rho$ would belong to $\mathsf W(x)$ and to $\mathsf W(l)$. If $d(x,l)>4\rho$, then $\mathsf W(x)$ and $\mathsf W(l)$ are disjoint, and $x\in\mathsf X_1$, $l\in\mathsf X_2$ holds with probability at least $4^{-C_6}$. Therefore the sum over all pairs $x,l\in\mathsf Z$ with $d(x,l)>4\rho$ is at most $4^{C_6}$ times the mean over the
colors of the sums in Lemma~\ref{qd:twosets}. The colors are independent of the sample.
\end{proof}

\subsection{Proof of Theorem~\ref{qd:momB}}

Let $S\ge S_0$. The left side of \eqref{qd:momBeq} is $N^{-1}\,\mathbb E\sum_{x,l}\mathsf g_{xl}(1+\sqrt t\,d(x,l))^4$. We may take $\ell_0$ to be an integer. The pairs with $d(x,l)\le4\rho_{\ell_0}$ contribute at most a constant, by \eqref{qd:rowmass}. For an integer $j\ge\ell_0$ the weight is at most $Ce^{4j}$ on the pairs with
$4\rho_j<d(x,l)\le4\rho_{j+1}$. By Proposition~\ref{qd:farmass} these pairs contribute at most $Ce^{4j-10j}$ as long as $j\le20S$. There are no other pairs: a distance on the torus is at most $\frac32L\le6t^{-20}$, and this is less than $4\rho_{j+1}$ for the last integer $j\le20S$, since $4\rho_{j+1}\ge4e^{20S+S/2}$. The sum over $j$ converges.
\qed

\setcounter{equation}{0}
\section{Times and the lattice}\label{qd:timeapp}

This appendix deduces Theorems~\ref{qd:momC} and~\ref{qd:momL} from Theorem~\ref{qd:momB}. The disorder $\sigma\le1$ is fixed, and constants may depend on it. All lemmas of this appendix hold for all signs.

\subsection{Second commutators}\label{qd:commapp}

Let $X$ be a real function on a finite set $\Lambda$. For a matrix $Z$ on $\Lambda$ let $(\partial Z)_{ab}=(X_a-X_b)Z_{ab}$, the commutator with $X$. It is a derivation, $\partial(Z^\dagger)=-(\partial Z)^\dagger$, and $\langle\partial Z,Z'\rangle=\langle Z,\partial Z'\rangle$ for the scalar product $\langle Z,Z'\rangle=\operatorname{tr}Z^\dagger Z'$. Let
$\|\cdot\|$ be the operator norm, $\|\cdot\|_2$ the Hilbert--Schmidt norm and $\|Z\|_4^4=\operatorname{tr}(Z^\dagger Z)^2$.

\begin{lemma}\label{qd:product}
For all matrices $Z,Z'$ on $\Lambda$
\begin{gather}
 \|\partial Z\|_4^2\le3\,\|Z\|\,\|\partial^2Z\|_2,\qquad\|\partial Z\|_2^2\le\|Z\|_2\,\|\partial^2Z\|_2,\label{qd:interp}\\
 \|\partial^2(ZZ')\|_2\le4\bigl(\|Z'\|\,\|\partial^2Z\|_2+\|Z\|\,\|\partial^2Z'\|_2\bigr).\label{qd:second2}
\end{gather}
\end{lemma}

\begin{proof}
Let $B=\partial Z$. Then $\|B\|_4^4=\langle\partial Z,BB^\dagger B\rangle=\langle Z,\partial(BB^\dagger B)\rangle$. By the product rule this is a sum of three terms. Up to a sign they are
\[
 \operatorname{tr}\bigl(Z^\dagger\,\partial^2Z\,B^\dagger B\bigr),\qquad\operatorname{tr}\bigl(BZ^\dagger B\,(\partial^2Z)^\dagger\bigr),\qquad\operatorname{tr}\bigl(BB^\dagger\,\partial^2Z\,Z^\dagger\bigr).
\]
Each of them is at most $\|Z\|\|\partial^2Z\|_2\|B\|_4^2$ by H\"older's inequality. Divide by $\|B\|_4^2$. The second bound is $\langle\partial Z,\partial Z\rangle=\langle Z,\partial^2Z\rangle$. Next, $\partial^2(ZZ')=(\partial^2Z)Z'+2\,\partial Z\,\partial Z'+Z\,\partial^2Z'$, and by the first bound
\[
 2\|\partial Z\,\partial Z'\|_2\le2\|\partial Z\|_4\|\partial Z'\|_4\le6\bigl(\|Z'\|\|\partial^2Z\|_2\cdot\|Z\|\|\partial^2Z'\|_2\bigr)^{1/2} .
\]
Now use $6\sqrt{uv}\le3u+3v$.
\end{proof}

From now on let $\Lambda$ be the torus with side $L$ and $N=L^3$ sites, and let $X$ be one of the six functions
\[
 \frac L{2\pi}\cos\frac{2\pi x_j}L,\qquad\frac L{2\pi}\sin\frac{2\pi x_j}L\qquad(j=1,2,3).
\]
As in the proof of Proposition~\ref{qd:fwd},
\begin{equation}\label{qd:sixX}
 c\,d(a,b)^4\le\sum_X|X_a-X_b|^4\le C\,d(a,b)^4 .
\end{equation}
Let $H$ be the operator on the torus, for any signs. Its spectrum is contained in $[-7,7]$. The matrices $\partial H$ and $\partial^2H$ connect a site only with its two neighbors in one direction, with entries at most $1$. So their norms are at most $2$. By Duhamel's formula $\|\partial e^{\mathrm i\xi H}\|\le2|\xi|$ and
$\|\partial^2e^{\mathrm i\xi H}\|\le2|\xi|+4\xi^2$. For a function $f$ with support in $[-8,8]$ and four continuous derivatives we write $f(H)=\int\hat f(\xi)e^{\mathrm i\xi H}d\xi$, and $|\hat f(\xi)|\le C(1+|\xi|)^{-4}\|f\|_{C^4}$. Hence
\begin{equation}\label{qd:fcalc}
 \|f(H)\|+\|\partial f(H)\|+\|\partial^2f(H)\|\le C\,\|f\|_{C^4} .
\end{equation}

\subsection{The filter}

\begin{lemma}\label{qd:filter}
Let $c_1<c_2$, and let $F$ be smooth with compact support in $(c_1,c_2)\subset[-7,7]$. There is $C$, which depends on $F$, $c_1$, $c_2$ only, such that for $0<t\le1$, all $L$ and all signs, with $R(E)=(H-E-\mathrm it)^{-1}$,
\[
 \int_{\mathbb R}\|\partial^2(F(H)R(E))\|_2^2\,dE\le C\int_{c_1}^{c_2}\|\partial^2R(E)\|_2^2\,dE+CN .
\]
\end{lemma}

\begin{proof}
Let $E\notin(c_1,c_2)$. Then $F(H)R(E)=f(H)$ with $f(x)=F(x)/(x-E-\mathrm it)$, and $\|f\|_{C^4}\le C/(1+|E|)$, since $E$ has a positive distance from the support of $F$. By \eqref{qd:fcalc} $\|\partial^2f(H)\|_2^2\le N\|\partial^2f(H)\|^2\le CN/(1+|E|)^2$. This is integrable.

Let $E\in(c_1,c_2)$. The function $q(x)=(F(x)-F(E))/(x-E)=\int_0^1F'(E+u(x-E))\,du$ is smooth. Multiply it by a fixed smooth function that is $1$ on $[-7,7]$ and has its support in $[-8,8]$, and let $W$ be the value of the product at $H$. By \eqref{qd:fcalc} the norms of $W,\partial W,\partial^2W$ are at most $C$, uniformly in $E$. From
$(x-E)/(x-E-\mathrm it)=1+\mathrm it/(x-E-\mathrm it)$ we get
\[
 F(H)R=F(E)R+W+\mathrm it\,WR .
\]
We have $t\|R\|\le1$, so $t\|R\|_2\le\sqrt N$. By \eqref{qd:interp} $t\|\partial R\|_2\le\frac12(t\|R\|_2+t\|\partial^2R\|_2)$. The product rule gives
\[
 t\|\partial^2(WR)\|_2\le Ct\bigl(\|R\|_2+\|\partial R\|_2+\|\partial^2R\|_2\bigr)\le C\sqrt N+C\|\partial^2R\|_2 .
\]
So $\|\partial^2(F(H)R)\|_2^2\le C\|\partial^2R\|_2^2+CN$.
\end{proof}

\subsection{Deterministic times on the torus}

\begin{proposition}\label{qd:torustime}
Let $F$ be smooth with compact support in $I$. There is $C$ such that for every horizon with sufficiently small final clock $t$ and every $T$ with $t\le1/T\le Qt$
\[
 \mathbb E\sum_xd(x,0)^4\,\bigl|(e^{-\mathrm iTH_m}F(H_m))_{x0}\bigr|^2\le C\,T^2 .
\]
\end{proposition}

\begin{proof}
Write $H=H_m$. Choose $[c_1,c_2]\subset I$ and a smooth function $G$ such that $F$ and $G$ have compact support in $(c_1,c_2)$ and $GF=F$. For $0\le v\le T$
\[
 e^{-\mathrm iTH}F(H)=\bigl(e^{-\mathrm ivH}F(H)\bigr)\bigl(e^{-\mathrm i(T-v)H}G(H)\bigr) .
\]
The norms of the two factors are bounded. Apply \eqref{qd:second2} and integrate over $v$:
\[
 T\,\|\partial^2(e^{-\mathrm iTH}F(H))\|_2^2\le C\int_0^T\Bigl(\|\partial^2(e^{-\mathrm ivH}F(H))\|_2^2+\|\partial^2(e^{-\mathrm ivH}G(H))\|_2^2\Bigr)dv .
\]
For $v\le T$ we have $1\le e^2e^{-2tv}$, since $tT\le1$. The Fourier transform of the matrix function $\mathbf 1\{v>0\}e^{-tv}e^{-\mathrm ivH}F(H)$ is $\int_0^\infty e^{\mathrm ivE}e^{-tv}e^{-\mathrm ivH}F(H)\,dv=-\mathrm i\,R(E)F(H)$. By Plancherel's formula for each entry
\[
 \int_0^\infty e^{-2tv}\|\partial^2(e^{-\mathrm ivH}F(H))\|_2^2\,dv=\frac1{2\pi}\int_{\mathbb R}\|\partial^2(F(H)R(E))\|_2^2\,dE ,
\]
and the same holds for $G$. Lemma~\ref{qd:filter} bounds the right side. Add over the six functions $X$, use \eqref{qd:sixX}, take the mean and divide by $N$. By Theorem~\ref{qd:momB}
\[
 \frac1N\,\mathbb E\int_{c_1}^{c_2}\sum_{x,l}|R_{xl}(E)|^2d(x,l)^4\,dE\le C\,t^{-3} .
\]
So $\frac TN\,\mathbb E\sum_{x,l}d(x,l)^4|(e^{-\mathrm iTH}F(H))_{xl}|^2\le C(t^{-3}+1)\le C'T^3$, since $t^{-1}\le QT$. The law of the true signs is invariant under the translations of the torus. So the sum over $x$ has the same mean for each $l$, and we may take $l=0$.
\end{proof}

\subsection{Comparison of dampings on the torus}

\begin{lemma}\label{qd:widths}
Let $0<t\le s\le Qt$. There is a constant $C$, which depends on $Q$ only, such that for all $L$, all signs and all real $E$
\[
 \sum_{x,l}s^3\bigl|(H-E-\mathrm is)^{-1}_{xl}\bigr|^2d(x,l)^4\le C\sum_{x,l}t^3\bigl|(H-E-\mathrm it)^{-1}_{xl}\bigr|^2d(x,l)^4 .
\]
\end{lemma}

\begin{proof}
Let $Z_t=t(H-E-\mathrm it)^{-1}$. Then $\|Z_t\|\le1$. Suppose first that $s=(1+\theta)t$ with $0\le\theta\le\frac14$. The resolvent identity is $Z_s=(1+\theta)Z_t+\mathrm i\theta\,Z_tZ_s$. By the proof of \eqref{qd:second2}, with $u=\|\partial^2Z_t\|_2$ and $v=\|\partial^2Z_s\|_2$,
\[
 v\le(1+\theta)u+\theta\bigl(u+v+6\sqrt{uv}\bigr)\le\tfrac32u+\tfrac14v+\tfrac32\sqrt{uv} .
\]
Since $\frac32\sqrt{uv}\le\frac94u+\frac14v$, this gives $v\le\frac{15}2u$. In general we use at most $k$ such steps, where $(5/4)^k\ge Q$. Square, add over the functions $X$, use \eqref{qd:sixX} and $s\le Qt$.
\end{proof}

\subsection{From the torus to the lattice}

For given signs on $\mathbb Z^3$ let $H_\sigma$ be the operator on the lattice, and let $H$ be the operator on the torus $\mathbb Z^3/L\mathbb Z^3$ with the signs at the representatives in $(-L/2,L/2]^3$.

\begin{lemma}\label{qd:compare}
There is an absolute constant $C$ such that for all even $L\ge40$, all signs and every function $f:[-7,7]\to\mathbb C$ with five continuous derivatives
\[
 \sum_{x\in\mathbb Z^3}|x|^4\,\bigl|(f(H_\sigma)\delta_0)(x)\bigr|^2\le2\sum_xd(x,0)^4\,\bigl|f(H)_{x0}\bigr|^2+\frac CL\,\|f^{(5)}\|_\infty^2 .
\]
\end{lemma}

\begin{proof}
For $k\ge5$ let $\varepsilon_k$ be the distance, in the supremum norm on $[-7,7]$, of $f$ from the polynomials of degree less than $k$. We claim that $\varepsilon_k\le Ck^{-9/2}\|f^{(5)}\|_\infty$. We may subtract from $f$ its Taylor polynomial of degree $4$ at $0$. Then $\|f^{(j)}\|_\infty\le C\|f^{(5)}\|_\infty$ for $j\le5$. The function $\theta\mapsto f(7\cos\theta)$ is even and
periodic, and its fifth derivative is at most $C\|f^{(5)}\|_\infty$. So it is the sum of a series $\sum_jc_j\cos j\theta$ with $\sum_jj^{10}|c_j|^2\le C\|f^{(5)}\|_\infty^2$. Since $\cos j\theta$ is a polynomial of degree $j$ in $\cos\theta$, we have $\varepsilon_k\le\sum_{j\ge k}|c_j|$, and the claim follows from the Cauchy--Schwarz inequality.

Let $|x|_1$ be the $\ell^1$ norm, so that $|x|\le|x|_1$. The spectra of both operators are in $[-7,7]$.

If $k=|x|_1\ge5$ and $p$ is a polynomial of degree less than $k$, then $(p(H_\sigma)\delta_0)(x)=0$. Hence $|(f(H_\sigma)\delta_0)(x)|\le\varepsilon_k$. Let $n=\lfloor L/4\rfloor$. The sites with $|x|_1\ge n$ contribute at most
\[
 C\|f^{(5)}\|_\infty^2\sum_{|x|_1\ge n}|x|_1^4\,|x|_1^{-9}\le\frac C{n^2}\,\|f^{(5)}\|_\infty^2 .
\]

For $|x|_1<n$ the distance of $x$ and $0$ on the torus is $|x|_1$, and these sites are different points of the torus. Let $p$ be a polynomial of degree less than $n$ with $|f-p|\le2\varepsilon_n$ on $[-7,7]$. The numbers $(p(H_\sigma)\delta_0)(x)$ and $p(H)_{x0}$ are sums over paths with fewer than $n$ steps that start at $0$. No such path leaves the cube of the
representatives. So the two numbers are equal. The $\ell^2$ norm of the difference of the two columns on these sites is therefore at most $4\varepsilon_n$, and
\[
 \sum_{|x|_1<n}|x|^4\,\bigl|(f(H_\sigma)\delta_0)(x)\bigr|^2\le2\sum_xd(x,0)^4\,|f(H)_{x0}|^2+32\,n^4\varepsilon_n^2 .
\]
The last term is at most $Cn^{-5}\|f^{(5)}\|_\infty^2$.
\end{proof}

\subsection{Proof of Theorems~\ref{qd:momC} and~\ref{qd:momL}}

The side $L$ of the torus of a horizon with final clock $t$ is a power of two and at least $t^{-20}$. So it is even, and at least $40$ for small $t$.

\emph{Theorem~\ref{qd:momC}.} Let $T$ be large. There is a horizon whose final clock $t=t_m$ satisfies $t\le1/T\le Qt$. It is small if $T$ is large. If the signs on the lattice are fair and independent, then so are the signs that $H$ in Lemma~\ref{qd:compare} takes from them. So $H$ has the law of $H_m$. We apply the
lemma to $f(x)=e^{-\mathrm iTx}F(x)$. Here $\|f^{(5)}\|_\infty\le CT^5$, and $L\ge t^{-20}\ge T^{20}$. The last term of the lemma is at most $CT^{10-20}$. Take the mean and use Proposition~\ref{qd:torustime}. \qed

\emph{Theorem~\ref{qd:momL}.} Let $\mathsf K\subset[c_1,c_2]\subset I$ and let $\eta>0$ be small. There is a horizon whose final clock $t$ satisfies $t\le\eta\le Qt$. For $E\in\mathsf K$ we apply Lemma~\ref{qd:compare} to $f(x)=(x-E-\mathrm i\eta)^{-1}$. Here $\|f^{(5)}\|_\infty\le120\,\eta^{-6}$ and $L\ge t^{-20}\ge\eta^{-20}$, so the last
term of the lemma, times $\eta^3$, is at most $C\eta^{3+20-12}\le C$. The mean of the first term, times $\eta^3$ and integrated over $\mathsf K$, is by the invariance under translations and Lemma~\ref{qd:widths} at most
\[
 \frac CN\,\mathbb E\int_{c_1}^{c_2}\sum_{x,l}t^3\bigl|(H_m-E-\mathrm it)^{-1}_{xl}\bigr|^2d(x,l)^4\,dE ,
\]
and this is bounded by Theorem~\ref{qd:momB}. \qed

With this the proofs of the four theorems of Section~\ref{qd:moment} are complete.

\end{document}